%% file: main.tex
\documentclass[11pt]{article}

\input{preamble}

\input{macros-common}

\input{macros}

\title{Non-Interactive Classical Verification of $\QMA$\\
in the Plain Model from Oblivious State Preparation}

\date{}

\author{Alper Cakan\thanks{Carnegie Mellon University. \texttt{alpercakan98@gmail.com}.}}

\makeatletter
\patchcmd{\@maketitle}{\vskip 2em}{\vskip 0pt}{}{}
\patchcmd{\@maketitle}{\vskip 1em}{\vskip 0pt}{}{}
\makeatother
\begin{document}
\maketitle

\vspace{-1.2em}
\begingroup
\setlength{\fboxsep}{6pt}%
\setlength{\fboxrule}{0.45pt}%
\noindent\makebox[\linewidth][c]{%
  \fcolorbox{black!42}{black!3}{%
    \parbox{\dimexpr\linewidth-4em-2\fboxsep-2\fboxrule\relax}{%
      \centering\small\textbf{Work-in-progress draft}\par
      The results were obtained through extended interaction with ChatGPT 6.2 and 6.3 Astra.\par
      ChatGPT and Claude were also used for drafting the text.}}}%
\par\endgroup

\input{abstract}

\newpage\enlargethispage{5\baselineskip}\tocloftpagestyle{empty}\tableofcontents

\newpage\input{intro}
\section*{Acknowledgments}
\input{acknowledgments}

\paragraph{Use of AI.} The results of this work were obtained with the help of interaction with ChatGPT 6.2 and 6.3 Astra over a long period of time. ChatGPT and Claude were also used for drafting the text.

\input{tech-overview}

\newpage\input{sections/prelim}

\newpage\input{sections/verification-defs}
\newpage\input{sections/crypto-defs}

\paperpart{The Measurement Protocol}\label{part:measurement}
\input{sections/mp-defs}
\newpage\input{sections/eccz}
\newpage\input{sections/hcm}
\newpage\input{sections/mp}
\newpage\input{sections/correlation}

\paperpart{Verification Protocols for $\QMA$ and $\SampBQP$}\label{part:protocols}
\input{sections/history}
\newpage\input{sections/restricted}
\newpage\input{sections/qma}
\newpage\input{sections/samp}

\paperpart{Verification with a Single Witness Copy}\label{part:single}
\input{sections/te-def}
\newpage\input{sections/te}
\newpage\input{sections/single}

\newpage\input{references} %

\newpage\appendix
\part*{Appendix}\addcontentsline{toc}{part}{Appendix}
\input{appendices/amplify}
\newpage\input{appendices/ntcf}
\newpage\input{appendices/lwe}
\newpage\input{appendices/prf}
\newpage\input{appendices/reuse}

\end{document}

%% file: preamble.tex
\usepackage[utf8]{inputenc}

\usepackage[pdftex,left=1in,top=1in,bottom=1in,right=1in]{geometry}
\usepackage{amsthm}

\usepackage{amsmath,amssymb,dsfont,mathrsfs}

\usepackage{braket}
\usepackage{physics}
\usepackage{mathtools}

\usepackage{xcolor}
\usepackage[framemethod=tikz]{mdframed}
\usepackage{graphicx}
\usepackage{caption}
\usepackage{bm}

\usepackage{verbatim} 
\usepackage{enumitem}

\usepackage[colorlinks=true,citecolor=blue,linkcolor=blue]{hyperref}
\usepackage[nameinlink, noabbrev, capitalize]{cleveref}

\hypersetup{
    colorlinks,
    linkcolor={red!50!black},
    citecolor={blue!50!black},
    urlcolor={blue!80!black}
}

\usepackage{tocloft}

\definecolor{darkgreen}{rgb}{0,0.5,0}
\definecolor{darkblue}{rgb}{0,0,0.6}

\allowdisplaybreaks

\usepackage{tabularx}

%% file: macros-common.tex
\DeclareMathAlphabet{\mathpzc}{OT1}{pzc}{m}{it}

\newcommand{\varr}[1]{\mathrm{{#1}}} %

\newcommand{\samp}{\leftarrow} %

\newcommand{\F}{\mathds{F}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\E}{\mathds{E}}

\newcommand{\zo}{\{0,1\}}
\newcommand{\poly}{\mathsf{poly}}

\newcommand{\herm}{\dagger} %

\newcommand{\hyb}{\mathsf{Hyb}}

\newcommand{\io}{i\mathcal{O}}

\newcommand{\pk}{\varr{pk}}
\newcommand{\sk}{\varr{sk}}

\newcommand{\negl}{\mathsf{negl}}
\newcommand{\adve}{\mathcal{A}}

\newtheorem{theorem}{Theorem}
 
 \newtheorem{claim}{Claim}
 \newtheorem{lemma}{Lemma}
 
 \newtheorem{corollary}{Corollary}
 
 \newtheorem{definition}{Definition}
 
 \newtheorem{remark}{Remark}

%% file: macros.tex
\usepackage{needspace}

\crefname{claim}{Claim}{Claims}
\Crefname{claim}{Claim}{Claims}
\newcommand{\paperpart}[1]{\clearpage\part{#1}}

\newenvironment{algobox}[1]{\begin{mdframed}[skipabove=8pt,skipbelow=8pt,innertopmargin=7pt,innerbottommargin=7pt,nobreak=true]
  \noindent\textbf{\underline{#1}}\par\smallskip\normalfont
}{\end{mdframed}}

\setlist[enumerate,2]{label=\arabic{enumi}.\arabic*.,ref=\arabic{enumi}.\arabic*,leftmargin=*}

\newcommand{\QMA}{\mathsf{QMA}}
\newcommand{\QCMA}{\mathsf{QCMA}}
\newcommand{\BQP}{\mathsf{BQP}}
\newcommand{\NP}{\mathsf{NP}}
\newcommand{\SampBQP}{\mathsf{SampBQP}}

\newcommand{\Lang}{\mathsf{L}}
\newcommand{\Lyes}{\mathsf{L}_{\mathsf{yes}}}
\newcommand{\Lno}{\mathsf{L}_{\mathsf{no}}}

\newcommand{\Ftwo}{\F_2}
\newcommand{\GL}{\mathsf{GL}}
\newcommand{\SD}{\mathsf{SD}}
\newcommand{\TD}{\mathsf{TD}}
\newcommand{\Bin}{\mathrm{Bin}}
\newcommand{\ind}[1]{\mathbf{1}[#1]}
\newcommand{\transp}{\top}
\newcommand{\invtransp}{-\top}
\newcommand{\ceil}[1]{\left\lceil #1 \right\rceil}
\newcommand{\floor}[1]{\left\lfloor #1 \right\rfloor}
\newcommand{\opnorm}[1]{\left\| #1 \right\|_{\mathrm{op}}}
\newcommand{\eqd}{\equiv}
\newcommand{\size}[1]{|#1|}
\newcommand{\kap}{\kappa}

\newcommand{\rg}[1]{\mathsf{#1}}
\newcommand{\CCZ}{\mathsf{CCZ}}
\newcommand{\CZ}{\mathsf{CZ}}
\newcommand{\CZx}{\mathsf{CZ}^{\times}}
\newcommand{\CNOT}{\mathsf{CNOT}}
\newcommand{\Tof}{\mathsf{Tof}}
\newcommand{\SWAP}{\mathsf{SWAP}}
\newcommand{\gateset}{\mathbb{G}}

\newcommand{\OSP}{\mathsf{OSP}}
\newcommand{\OSPSen}{\mathsf{OSP.Sen}}
\newcommand{\OSPRec}{\mathsf{OSP.Rec}}
\newcommand{\OSPDec}{\mathsf{OSP.Dec}}
\newcommand{\msgS}{\mathsf{msg}_S}
\newcommand{\stS}{\mathsf{st}_S}
\newcommand{\msgR}{\mathsf{msg}_R}
\newcommand{\epscorr}{\varepsilon_{\mathsf{corr}}}
\newcommand{\epsosp}{\varepsilon_{\mathsf{OSP}}}

\newcommand{\ECCZ}{\mathsf{ECCZ}}
\newcommand{\ECCZGen}{\mathsf{ECCZ.Gen}}
\newcommand{\ECCZApply}{\mathsf{ECCZ.Apply}}
\newcommand{\ECCZDec}{\mathsf{ECCZ.Dec}}
\newcommand{\ek}{\mathsf{ek}}
\newcommand{\dk}{\mathsf{dk}}
\newcommand{\resp}{\mathsf{resp}}
\newcommand{\epsgcorr}{\varepsilon_{\mathsf{corr}}'}
\newcommand{\epsgate}{\varepsilon_{\mathsf{ECCZ}}}
\newcommand{\respdist}{\mathcal{D}}

\newcommand{\HCM}{\mathsf{HCM}}
\newcommand{\HCMGen}{\mathsf{HCM.Gen}}
\newcommand{\HCMPhase}{\mathsf{HCM.Phase}}
\newcommand{\HCMOpen}{\mathsf{HCM.Open}}
\newcommand{\HCMMeas}{\mathsf{HCM.Meas}}
\newcommand{\HCMDec}{\mathsf{HCM.Dec}}
\newcommand{\qk}{\mathsf{qk}}
\newcommand{\grp}{\mathcal{G}}
\newcommand{\forms}{\mathcal{F}}

\newcommand{\MP}{\mathsf{MP}}
\newcommand{\MPGen}{\mathsf{MP.Gen}}
\newcommand{\MPFwd}{\mathsf{MP.Fwd}}
\newcommand{\MPBwd}{\mathsf{MP.Bwd}}
\newcommand{\MPMeas}{\mathsf{MP.Meas}}
\newcommand{\MPDec}{\mathsf{MP.Dec}}
\newcommand{\MPFrame}{\mathsf{MP.Frame}}
\newcommand{\fw}{\mathsf{fw}}
\newcommand{\bw}{\mathsf{bw}}
\newcommand{\Cal}{\mathsf{Cal}}
\newcommand{\Pass}{\mathsf{Pass}}
\newcommand{\Tab}{\mathsf{Tab}}
\newcommand{\mon}{\mathsf{mon}}
\newcommand{\lin}{\mathsf{lin}}
\newcommand{\labels}{\mathcal{L}}
\newcommand{\indset}{\mathcal{I}}
\newcommand{\polyfam}{\mathcal{P}}
\newcommand{\frm}{\mathsf{fr}}
\newcommand{\flag}{\beta}

\newcommand{\desc}{\mathsf{desc}}
\newcommand{\anc}{\mathsf{anc}}
\newcommand{\init}{\mathsf{init}}
\newcommand{\outf}{\mathsf{out}}
\newcommand{\gray}{\mathsf{g}}
\newcommand{\Rej}{\mathsf{Rej}}
\newcommand{\samptag}{\mathsf{samp}}

\newcommand{\Setup}{\mathsf{Setup}}
\newcommand{\Prove}{\mathsf{Prove}}
\newcommand{\Ver}{\mathsf{Ver}}
\newcommand{\Vpar}{V^{\mathsf{par}}}
\newcommand{\Vseq}{V^{\mathsf{seq}}}
\newcommand{\dist}{\mathcal{D}}

\newcommand{\Com}{\mathsf{Com}}
\newcommand{\ComGen}{\mathsf{Com.Gen}}
\newcommand{\ComCommit}{\mathsf{Com.Commit}}
\newcommand{\ComBell}{\mathsf{Com.Bell}}
\newcommand{\OpenZ}{\mathsf{Com.Open}_Z}
\newcommand{\OpenX}{\mathsf{Com.Open}_X}
\newcommand{\ReadZ}{\mathsf{Com.Read}_Z}
\newcommand{\ReadX}{\mathsf{Com.Read}_X}
\newcommand{\ComExt}{\mathsf{Com.Ext}}
\newcommand{\ck}{\mathsf{ck}}
\newcommand{\td}{\mathsf{td}}
\newcommand{\cm}{\mathsf{cm}}
\newcommand{\opz}{\mathsf{op}_Z}
\newcommand{\opx}{\mathsf{op}_X}
\newcommand{\epscom}{\varepsilon_{\mathsf{Com}}}

\newcommand{\PRFGen}{\mathsf{PRF.Gen}}
\newcommand{\PRFPunc}{\mathsf{PRF.Puncture}}
\newcommand{\epsio}{\varepsilon_{i\mathcal{O}}}
\newcommand{\epsprf}{\varepsilon_{\mathsf{PRF}}}
\newcommand{\lout}{\ell_{\mathsf{out}}}

\newcommand{\TE}{\mathsf{TE}}
\newcommand{\TEGen}{\mathsf{TE.Gen}}
\newcommand{\TEEval}{\mathsf{TE.Eval}}
\newcommand{\TEVer}{\mathsf{TE.Ver}}
\newcommand{\TEPhase}{\mathsf{TE.Phase}}
\newcommand{\TESimGen}{\mathsf{TE.SimGen}}
\newcommand{\TESimVer}{\mathsf{TE.SimVer}}
\newcommand{\TEExt}{\mathsf{TE.Ext}}
\newcommand{\ok}{\mathsf{ok}}
\newcommand{\vk}{\mathsf{vk}}
\newcommand{\pred}{\mathsf{pred}}
\newcommand{\pre}{\mathsf{pre}}
\newcommand{\addr}{\mathsf{ad}}
\newcommand{\com}{\mathsf{com}}
\newcommand{\opn}{\mathsf{op}}
\newcommand{\tagg}{\mathsf{tag}}
\newcommand{\aux}{\mathsf{aux}}
\newcommand{\rec}{\mathsf{rec}}
\newcommand{\Prog}{\mathsf{Prog}}
\newcommand{\epssim}{\varepsilon_{\mathsf{sim}}}
\newcommand{\lpred}{\ell_{\mathsf{pred}}}

\newcommand{\NTCFGen}{\mathsf{NTCF.Gen}}
\newcommand{\NTCFChk}{\mathsf{NTCF.Chk}}
\newcommand{\NTCFSamp}{\mathsf{NTCF.Samp}}
\newcommand{\NTCFInv}{\mathsf{NTCF.Inv}}
\newcommand{\ftd}{\mathsf{ftd}}

%% file: abstract.tex
\begin{abstract}
  Classical verification of $\QMA$ allows a quantum prover that holds a quantum witness to convince a classical verifier, over a classical channel, that a statement is true. Starting with the breakthrough work of Mahadev (FOCS'18), all known protocols in the plain model have at least four messages. Protocols with two messages, and in particular non-interactive protocols with a setup that does not depend on the statement, are known only in the quantum random oracle model (Alagic, Childs, Grilo, Hung, TCC'20 and Chia, Chung, Yamakawa, TCC'20). Further, the honest prover needs polynomially many copies of the witness in all known protocols except that of Kalai, Khurana, Raizes (2026), which has polynomially many rounds of interaction.

  In this work, for the first time, we construct non-interactive classical verification protocols for quantum computations in the plain model, and all of our protocols satisfy adaptive soundness.
  \begin{itemize}
    \item \textbf{$\QMA$.} Assuming a subexponentially secure two-round oblivious state preparation scheme (Bartusek, Khurana, CRYPTO'25), we construct a non-interactive classical verification protocol for $\QMA$ where the honest prover uses polynomially many copies of the witness. In particular, this gives non-interactive classical verification for $\QCMA$ and $\BQP$.
    \item \textbf{$\QMA$ with a single witness copy.} Assuming subexponentially secure dual-mode classical commitments to qubits and subexponentially secure indistinguishability obfuscation (iO) for classical circuits, we construct a non-interactive classical verification protocol for $\QMA$ where the honest prover uses a \emph{single} copy of the witness. For a true statement, a witness that the $\QMA$ verifier accepts with probability $p$ yields an accepting proof with probability at least $2p - 1$, up to a negligible error.
    \item \textbf{Sampling.} Under the assumption of our first result, we construct a non-interactive classical verification protocol for $\SampBQP$ with any inverse polynomial error.
  \end{itemize}
  The oblivious state preparation scheme and the commitments above can be instantiated from the subexponential hardness of learning with errors (LWE) with a polynomial modulus. Thus, our first and third results follow from this assumption alone, and our second result follows if we additionally assume subexponentially secure iO.

  Under these two assumptions, we also give variants of our single-copy protocol where the verifier's key can be reused for an unbounded number of proofs, even when the prover has quantum access to the verification algorithm, and where honest proofs that are accepted with overwhelming probability can be simulated from the setup randomness without the witness.

  At the core of our results is a new \emph{non-interactive measurement protocol}, which we construct from oblivious state preparation and which forces the answers of any efficient prover for different measurement bases, none of which it learns, to be consistent with each other.

\end{abstract}
\vfill\par\textbf{Keywords:} Quantum cryptography, non-interactive arguments, classical verification of quantum computation.

%% file: intro.tex
\section{Introduction}\label{sec:intro}
Can a classical computer verify the result of a quantum computation? This question, which goes back to Gottesman (see \cite{Aar07}), asks whether a classical verifier that exchanges only classical messages with an untrusted quantum prover can be convinced of the outcome of a $\BQP$ computation. More generally, one can ask the same question for $\QMA$, the quantum analogue of $\NP$. Here, the prover holds a quantum witness $\ket{\xi}$ for a statement $x$, and it wants to convince the classical verifier, which can neither receive nor measure the witness, that $x$ is true.

In a breakthrough result, Mahadev (\cite{FOCS:Mahadev18a}) gave the first classical verification protocol for $\BQP$, assuming the hardness of the learning with errors (LWE) problem (\cite{STOC:Regev05}). Her protocol has four messages, and subsequent works (\cite{TCC:ACGH20,TCC:ChiChuYam20}) showed how to obtain negligible soundness error with the same number of messages. These protocols also handle $\QMA$, as long as the honest prover is given polynomially many copies of the witness $\ket{\xi}$ (\cite{TCC:ACGH20,EC:VidZha21}).

\paragraph{Non-Interactive Verification.} Ideally, a verification protocol would be \emph{non-interactive}. In such a protocol, the verifier runs a setup algorithm once, for a given bound on the length of the statements, and it publishes a public key $\pk$ and keeps a secret key $\sk$. Later, any prover can choose a statement $x$ and send a single classical proof $\pi$, which the verifier checks with a classical verification algorithm $\Ver(\sk, x, \pi)$ that needs $\sk$, so that the protocol is privately verifiable. Since the public key $\pk$ is published before any statement is chosen, the natural security requirement is \emph{adaptive soundness}, which says that, except with negligible probability, no efficient cheating prover that is given $\pk$ finds a false statement and an accepting proof for it.

For classical computations, non-interactive protocols are known from standard assumptions, including LWE (\cite{STOC:KalRazRot14,FOCS:ChoJaiJin21}). For quantum computations, however, protocols with fewer than four messages, including the public key, are known only in idealized models, most notably the quantum random oracle model (\cite{TCC:ACGH20,TCC:ChiChuYam20}), or from the obfuscation of quantum circuits, which is not known from standard assumptions (see \cref{sec:related}). In the quantum random oracle model, the last three messages of a four-message protocol are collapsed into one, and \cite{TCC:ACGH20} additionally make the first message independent of the statement, which gives a non-interactive protocol. It is well known that security proofs in this model do not necessarily carry over to instantiations with a concrete hash function (\cite{STOC:CanGolHal98,FOCS:GolKal03}). Thus, despite significant progress on classical verification since \cite{FOCS:Mahadev18a}, the following question has remained open.
\begin{center}
\textit{
    Is there a non-interactive classical verification protocol for $\QMA$ in the plain model?
}
\end{center}

\paragraph{The Number of Witness Copies.} A second shortcoming of the existing protocols concerns the witness. A quantum verifier for $\QMA$ needs only a single copy of the witness $\ket{\xi}$, which matters since a quantum witness cannot be copied in general. In contrast, the classical verification protocols above consume polynomially many copies. Very recently, Kalai, Khurana and Raizes (\cite{KKR26}) gave the first protocol where the honest prover needs only a single copy, but with polynomially many rounds of interaction. Hence, we also ask the following question.
\begin{center}
\textit{
    Is there a non-interactive classical verification protocol for $\QMA$ in which the honest prover\\ uses a single copy of the witness?
}
\end{center}

\subsection{Our Results}\label{sec:results}
In this work, we answer both questions affirmatively. All of our protocols have the form described above, which we call \emph{non-interactive classical verification} (\cref{def:nicv,def:single-copy,def:nicv-samp}), and they satisfy adaptive soundness in the plain model, that is, without a random oracle or a trusted setup. Throughout, $\lambda$ denotes the security parameter of our protocols. We first state our results in terms of generic cryptographic primitives\footnote{We say that a primitive is subexponentially secure if there is a constant $\alpha > 0$ such that every \emph{polynomial-size} quantum adversary has advantage at most $2^{-\kap^{\alpha}}$ for all sufficiently large values of the security parameter $\kap$ of the primitive. We also require the primitives to have negligible correctness error.}, and then instantiate them.

\paragraph{Non-Interactive Verification of $\QMA$.} Our first result is a non-interactive classical verification protocol for $\QMA$ from two-round \emph{oblivious state preparation}. This primitive, recently introduced by Bartusek and Khurana (\cite{C:BarKhu25}), allows a classical sender to make a quantum receiver prepare a qubit in the standard or the Hadamard basis, without revealing which one.
\begin{theorem}[Informal, \cref{thm:qma}]\label{thm:intro-qma}
    Assuming the existence of a subexponentially secure two-round oblivious state preparation scheme, there exists a non-interactive classical verification protocol for $\QMA$ in the plain model that satisfies adaptive soundness. The honest prover uses polynomially many copies of the witness.
\end{theorem}
Since a classical witness can be copied and a $\BQP$ computation needs no witness, we obtain as special cases protocols for $\QCMA$, where the honest prover uses a single classical witness, and for $\BQP$. Further, our protocol satisfies \emph{simultaneous completeness}: With overwhelming probability over the setup, the honest proof is accepted with overwhelming probability simultaneously for all true statements up to the length bound and all witnesses that the $\QMA$ verifier accepts with probability at least $2/3$.

\paragraph{A Single Witness Copy.} In our second result, the honest prover uses a single copy of the witness. For this, we use indistinguishability obfuscation for classical circuits together with \emph{dual-mode classical commitments to qubits} (\cref{def:qcm}), which are a variant of the commitments underlying the protocol of \cite{FOCS:Mahadev18a}. Such a commitment is a classical string that commits to a qubit and can later be opened in the standard or the Hadamard basis, and its key has two indistinguishable modes, a binding mode and a hiding mode.
\begin{theorem}[Informal, \cref{thm:single}]\label{thm:intro-single}
    Assuming the existence of subexponentially secure dual-mode classical commitments to qubits and subexponentially secure indistinguishability obfuscation for classical circuits, there exists a non-interactive classical verification protocol for $\QMA$ in the plain model that satisfies adaptive soundness, and in which the honest prover uses a single copy of the witness. For every true statement $x$, if the $\QMA$ verifier $V$ accepts a witness $\ket{\xi}$ with probability $p$, then the honest proof generated from $\ket{\xi}$ is accepted with probability at least $2p - 1 - \negl(\lambda)$.
\end{theorem}
In particular, any witness that $V$ accepts with overwhelming probability also convinces our classical verifier with overwhelming probability, and for $p \geq 2/3$, the bound is at least $1/3 - \negl(\lambda)$, as in the protocol of \cite{KKR26}. A variant of our protocol improves the latter bound to $1/2 - \delta$ for any inverse polynomial $\delta$ (\cref{rem:threshold}).

\paragraph{Sampling.} Our techniques also apply to the class $\SampBQP$, where the statement is a quantum circuit $C$ and the goal of the verifier is to obtain a sample from its output distribution $\dist_C$ rather than a single bit. We extend the definition of Chung, Lee, Lin and Wu (\cite{EC:CLLW22}), who gave a four-message protocol for this task, to provers that choose the circuit $C$ after they see the public key. Let $v$ be the verdict of the verifier and $o$ its output. Then, \emph{adaptive soundness with error $\varepsilon$} requires that for every efficient prover, the joint distribution of $(C, v, o)$ is within statistical distance $\varepsilon$ of that of $(C, v, o^*)$, where, whenever the verifier accepts, the output is replaced by a fresh sample $o^* \samp \dist_C$.
\begin{theorem}[Informal, \cref{thm:samp}]\label{thm:intro-samp}
    Assuming the existence of a subexponentially secure two-round oblivious state preparation scheme, for any inverse polynomial $\delta$, there exists a non-interactive classical verification protocol for $\SampBQP$ in the plain model that satisfies adaptive soundness with error $\delta + \negl(\lambda)$.
\end{theorem}
In fact, we also bound the error in the output conditioned on acceptance (\cref{thm:samp}).

\paragraph{Instantiations.} Two-round oblivious state preparation is known from LWE with a polynomial modulus-to-noise ratio (\cite{C:BarKhu25}). Further, we show that the subexponential hardness of LWE with a polynomial modulus gives both this primitive and dual-mode classical commitments to qubits with subexponential security (\cref{thm:poly-lwe}). Thus, we obtain the following corollary.
\begin{corollary}[Informal, \cref{cor:qma-lwe,cor:samp-lwe,cor:single-lwe}]\label{cor:intro-lwe}
    Assuming the subexponential hardness of LWE with a polynomial modulus, there exist non-interactive classical verification protocols in the plain model for $\QMA$ (with polynomially many copies of the witness) and for $\SampBQP$. Additionally assuming subexponentially secure indistinguishability obfuscation for classical circuits, there exists such a protocol for $\QMA$ with a single copy of the witness.
\end{corollary}

\paragraph{Relation to the Black-Box Barrier.} Recently, Barhoush, Morimae, Nishimaki and Yamakawa (\cite{BMNY26}) showed, assuming a subexponential $\QMA$-$\QCMA$ gap problem, that the adaptive soundness of non-interactive classical verification for $\QMA$ cannot be proven by a quantum black-box reduction to a falsifiable assumption. Our results are consistent with this barrier for two reasons. First, it concerns reductions with a polynomial loss in the advantage, whereas ours lose exponential factors, already in the soundness of our measurement protocol and again in the sum over all statements up to the length bound, which is why we assume subexponential security. Second, our setup depends on this bound, unlike the setup considered there (see \cref{sec:related}).

\paragraph{Reusing the Key and Simulating Proofs.} The above results state soundness for a single proof. However, for both of our $\QMA$ protocols, the key can be reused for any polynomial number of proofs fixed in advance, even when the prover learns the verdict on each proof (\cref{sec:classical-verdicts}). Further, under the same assumptions, we give a variant of our single-copy protocol whose key can be reused for an unbounded number of proofs, even when the prover has \emph{quantum} oracle access to $\Ver(\sk, \cdot, \cdot)$ (\cref{cor:reuse}). Finally, if the commitments also hide the standard basis outcome (\cref{def:proof-mask}), as ours from LWE do, we give another variant where an honest proof can be simulated efficiently from the setup randomness, without the witness, up to a negligible error plus the probability that the proof is rejected (\cref{cor:proof-sim,cor:extensions-lwe}). Thus, up to this error, an honest proof reveals nothing about the witness beyond the validity of the statement to a verifier that generated its key honestly, but this is not zero knowledge against one that chooses its key maliciously.

\paragraph{Technical Contributions.} At the core of our results is a new \emph{non-interactive measurement protocol} from oblivious state preparation, which we believe to be of independent interest. It lets a prover measure its state in a product basis that it does not learn, and it forces the answers of any efficient prover for different bases to be consistent with each other, even though the prover sees the whole query before it commits to anything. Along the way, we introduce several further tools (see \cref{sec:overview}), such as an encrypted $\CCZ$ gate with diagonal corrections, hidden cubic measurements, a weak form of positivity that suffices for energy bounds, and a primitive called \emph{tagged evaluation} that lets a prover certify that its quantum state satisfies a predicate without measuring the state.

\subsection{Organization}\label{sec:organization}
We give a technical overview and discuss related work in \cref{sec:overview}, and we fix our notation and define explicit vectors and matrices in \cref{sec:prelim}. We then define non-interactive classical verification in \cref{sec:verification-defs} and our cryptographic primitives in \cref{sec:crypto-defs}.

In \cref{part:measurement}, we define encrypted $\CCZ$ gates, hidden cubic measurements and measurement protocols (\cref{sec:mp-defs}), and we construct them in this order (\cref{sec:eccz,sec:hcm,sec:mp}). We then prove our main lemma, the correlation lemma (\cref{sec:correlation}).

In \cref{part:protocols}, we construct the history tests (\cref{sec:history}) and derive the consequences of restricted positivity that our soundness proofs need (\cref{sec:restricted}), and we then give our protocols for $\QMA$ with many copies (\cref{sec:qma}) and for $\SampBQP$ (\cref{sec:samp}).

In \cref{part:single}, we define and construct tagged evaluation (\cref{sec:te-def,sec:te}), and we then give our single-copy protocol for $\QMA$ (\cref{sec:single}).

In the appendix, we prove the amplification lemma for $\QMA$ verifiers (\cref{sec:amplify-proof}), construct our primitives from claw-free functions and from LWE (\cref{sec:ntcf,sec:lwe}) and puncturable pseudorandom functions from oblivious state preparation (\cref{sec:prf}), and prove our results on key reuse and proof simulation (\cref{sec:reuse}).

%% file: acknowledgments.tex
Alper Cakan was supported in part by a Carnegie Mellon University CyLab Presidential Fellowship and in part by the following grants of Vipul Goyal: NSF award 1916939, the DARPA SIEVE program, a gift from Ripple, a U.S. Department of Energy NETL award, a J.P. Morgan Faculty Fellowship, a PNC Center for Financial Services Innovation Award, and a Carnegie Mellon University CyLab seed funding award.

%% file: tech-overview.tex
\section{Technical Overview}\label{sec:overview}
In this section, we give a technical overview of our results and discuss related work. Formal definitions, constructions and proofs can be found in the relevant sections (see \cref{sec:organization}).

As in the protocol of \cite{FOCS:Mahadev18a}, our goal is to make the prover measure a state of its choice (later, a history state of the verification circuit) in a product basis $\theta \in \zo^m$ chosen by the verifier, where $\theta_i = 0$ and $\theta_i = 1$ stand for the standard and the Hadamard basis on the $i$-th qubit. The prover should not learn $\theta$, and the verifier should be able to decode the outcome. In an interactive protocol, the prover first commits to its state and only then learns how to open the commitment. In a non-interactive protocol, however, the prover sees the whole query of the verifier before it commits to anything. Thus, the main difficulty is to relate the answers that a cheating prover would give for different bases, even though we only ever see its answer for one of them.

\paragraph{Organization of the Overview.} In \cref{sec:overview-toy}, we explain the main difficulty and our approach with a one-qubit toy problem. In \cref{sec:overview-hcm,sec:overview-w,sec:overview-pos}, we develop our measurement protocol. We then give our protocols for $\QMA$ (\cref{sec:overview-qma}), for sampling (\cref{sec:overview-samp}) and for $\QMA$ with a single witness copy (\cref{sec:overview-single}). Finally, we discuss related work in \cref{sec:related}.

\subsection{A Toy Problem and Our Approach}\label{sec:overview-toy}
We start with the simplest setting that already captures the difficulty.

\paragraph{The One-Qubit Test.} Suppose that the verifier wants the prover to measure a qubit in a uniformly random basis $b \in \zo$, encoded as above, and that it accepts if the outcome is $0$. Observe that for any qubit state $\rho$, the test accepts with probability
\begin{equation*}
    \frac{1}{2}\bra{0}\rho\ket{0} + \frac{1}{2}\bra{+}\rho\ket{+} = \frac{1}{2} + \frac{1}{4}\tr(\rho(Z + X)) \leq \frac{1}{2} + \frac{1}{2\sqrt{2}},
\end{equation*}
since the largest eigenvalue of $Z + X$ is $\sqrt{2}$. Of course, a prover that knows the basis $b$ can simply answer $0$, and so $b$ must be hidden.

\paragraph{A Solution with One Qubit of Quantum Communication.} If the verifier can send a single qubit, it can send the state $H^b\ket{s}$ for a random bit $s$. The prover performs a Bell measurement on its qubit and the received one, that is, it measures $Z \otimes Z$ and $X \otimes X$ to obtain eigenvalues $(-1)^p$ and $(-1)^q$, and it sends $(p, q)$. The verifier decodes the outcome as $s + p$ if $b = 0$ and as $s + q$ if $b = 1$. Clearly, the decoded bit of the honest prover is distributed as a measurement of its qubit in basis $b$. For soundness, observe that the verifier could equivalently prepare a Bell pair, send one half, and measure the other half in basis $b$ only after it receives $(p, q)$. Since the state of this half does not depend on $b$ and the decoded bit is the outcome of measuring it in basis $b$ after the Pauli correction $X^pZ^q$, the bound above applies to any prover.

\paragraph{First Attempt: Replacing the Qubit by Oblivious State Preparation.} A two-round oblivious state preparation (OSP) scheme (\cite{C:BarKhu25}) is a way of sending $H^b\ket{s}$ over a classical channel. The sender computes a message $\msgS$ from the basis $b$, the receiver uses $\msgS$ to prepare a qubit and replies with a classical message $\msgR$, and the sender then decodes a bit $s$ from $\msgR$ using its secret state. The guarantees are that the qubit of the \emph{honest} receiver is close to $H^b\ket{s}$, and that $\msgS$ computationally hides $b$. Thus, a natural attempt is to use OSP in place of the quantum message.

Unfortunately, this is not sound in general. Indeed, modify any OSP scheme so that the sender keeps $b$ and decodes a special reply of the form $(\star, c_0, c_1)$ to $c_b$. The modified scheme is still correct and hides the basis, since the honest receiver never sends the special reply and the sender message is unchanged. However, a cheating prover that sends $(\star, 0, 0)$ together with $p = q = 0$ now passes the one-qubit test with certainty. The root cause is that an OSP scheme promises nothing about the bit decoded from a malicious reply. In particular, a reduction of soundness to basis hiding is given the reply of the prover but not the secret state that decodes it, and so it cannot tell whether the prover passed the test.

\paragraph{Our Approach.} Our starting observation is that if the reply of the prover encodes many bits, each decoded with a different key, and we are only interested in a \emph{parity} of the decoded bits, then this parity may be computable without some of the keys, and for those keys a reduction is free to change the hidden values. Building on this observation, we develop our measurement protocol in three steps.
\begin{enumerate}
    \item \textbf{Comparing parities (\cref{sec:overview-hcm}).} We hide the basis inside a cubic polynomial $f$ over $\Ftwo$ and construct a \emph{hidden cubic measurement} for which the bias of a parity $d \cdot \hat{w}$ of the decoded outcome $\hat{w}$ depends, for any efficient prover, approximately only on the derivative of $f$ in the direction $d$.
    \item \textbf{Consistency (\cref{sec:overview-w}).} We use this to show that for any efficient prover there is a \emph{single} matrix $W$ such that for every basis $\theta$, the decoded outcome equals $y$ with probability approximately $\tr(W\Pi^\theta_y)$, where $\Pi^\theta_y$ is the projector onto outcome $y$ in basis $\theta$.
    \item \textbf{Restricted positivity (\cref{sec:overview-pos}).} The matrix $W$ need not be a density matrix, but we show that $r^\transp W r$ is nearly nonnegative for every vector $r$ that the analysis of our tests needs, which suffices to bound the probability that the prover passes.
\end{enumerate}

\subsection{Hidden Cubic Measurements and Comparing Parities}\label{sec:overview-hcm}
We now describe the first step. Throughout, we identify a Boolean function $f$ with its multilinear polynomial over $\Ftwo$, and we write $U_f$ for the diagonal unitary $U_f\ket{w} = (-1)^{f(w)}\ket{w}$ and $(\Delta_d f)(w) = f(w + d) + f(w)$ for the derivative of $f$ in the direction $d$.

\paragraph{A Basis Choice as a Phase.} To express a basis choice as a phase, suppose that the prover holds a state $\ket{\psi}$ on $m$ data qubits with standard basis labels $u \in \Ftwo^m$, adjoins $m$ auxiliary qubits in the state $\ket{+}$, with labels $x \in \Ftwo^m$, applies the phase $U_{f_\theta}$ for the polynomial
\begin{equation*}
    f_\theta(u, x) = \sum_{i : \theta_i = 0} u_i x_i,
\end{equation*}
and measures all $2m$ qubits in the Hadamard basis. If $\theta_i = 1$, the outcome of the $i$-th data qubit is a Hadamard basis measurement of it. If $\theta_i = 0$, the phase $(-1)^{u_i x_i}$ turns the $i$-th auxiliary qubit into $H\ket{u_i}$, and so its outcome is the standard basis value $u_i$. Thus, it suffices to let the prover apply $U_f$ for a \emph{hidden} polynomial $f$. In general, for a polynomial $f$ on $N$ variables $w$ and a state $\ket{\Psi} = \ket{\psi}\ket{+}^{\otimes (N - m)}$, we call the experiment that measures $U_f\ket{\Psi}$ in the Hadamard basis, with outcome $\hat{w} \in \Ftwo^N$, the \emph{ideal cubic measurement} of $f$.

\paragraph{Parities See Only Derivatives.} Now consider the parity $d \cdot \hat{w}$ of this outcome for a direction $d \in \Ftwo^N$. Since $(-1)^{d \cdot \hat{w}}$ is the eigenvalue of $X^d$, we have
\begin{equation}\label{eq:overview-fourier}
    \E\left[(-1)^{d \cdot \hat{w}}\right] = \bra{\Psi}U_f X^d U_f\ket{\Psi} = \bra{\Psi}X^d U_{\Delta_d f}\ket{\Psi}.
\end{equation}
Thus, for the honest prover, this bias depends on $f$ only through the derivative $\Delta_d f$. Our goal is a protocol in which the same is true, approximately, for \emph{every} efficient prover. We will need this for cubic polynomials, since later each quadratic monomial will be multiplied by an additional variable.

\paragraph{One Hidden Monomial: Encrypted $\CCZ$.} A cubic phase is a product of $\CCZ$ gates, if we allow repeated inputs, and so the basic building block is a protocol that lets the prover apply $\CCZ^c$ to three qubits for a hidden bit $c$. As in the encrypted $\mathsf{CNOT}$ of \cite{FOCS:Mahadev18b}, which \cite{C:BarKhu25} obtain from OSP, we allow a Pauli correction that the verifier can compute, but we require it to be \emph{diagonal}, so that it commutes with all later gates. In our construction, on a standard basis input $\ket{v}$ with $v \in \Ftwo^3$, the prover prepares
\begin{equation*}
    \frac{1}{\sqrt{8}}\sum_{y \in \Ftwo^3} (-1)^{v \cdot \chi(y)}\ket{v}\ket{y}_{\rg{B}}\ket{y + v}_{\rg{C}}, \qquad \text{where } \chi(y) = (y_2y_3,\, y_1y_3,\, y_1y_2),
\end{equation*}
and then $\rg{B}$ is measured in basis $c$ and $\rg{C}$ in basis $1 - c$. These measurements are performed by Bell measurements with six OSP qubits, as in the toy protocol, so that the prover does not learn $c$. Let $t$ and $z$ be the outcomes of the registers measured in the standard and in the Hadamard basis, respectively. For both values of $c$, the latter register holds $t + v$, and so $z$ contributes the phase $(-1)^{z \cdot (t + v)}$, which is linear in $v$. If $c = 0$ then $y = t$, and if $c = 1$ then $y = t + v$, in which case the initial phase becomes $(-1)^{v \cdot \chi(t + v)}$. Now, it is easy to verify the identity
\begin{equation*}
    v \cdot \chi(t + v) + v \cdot \chi(t) = v_1v_2v_3,
\end{equation*}
and hence in both cases the operation applied to the input is $Z^{e}\,\CCZ^c$ up to a global phase, where $e = z + \chi(t)$ is computed by the verifier.

\paragraph{Why the Choice of Gates Matters.} Since all corrections are diagonal, the prover can apply many encrypted gates in sequence and all corrections can be handled at the end. Now, suppose that the $j$-th gate is applied to three linear forms $A_j w$ of the variables, where $A_j \in \Ftwo^{3 \times N}$, with a hidden control bit $c_j$ and correction $e_j$. Then, up to the corrections $Z^{A_j^\transp e_j}$ on $w$, the total phase is $\sum_j c_j p_j(w)$ for the products $p_j(w) = \prod_{i=1}^{3}(A_j w)_i$, and so the outcome $h$ of the final Hadamard measurement is decoded as
\begin{equation}\label{eq:overview-decode}
    \hat{w} = h + \sum_j A_j^\transp e_j, \qquad\text{so that}\qquad d \cdot \hat{w} = d \cdot h + \sum_j (A_j d) \cdot e_j.
\end{equation}
We now observe that the parity $d \cdot \hat{w}$ does not involve the correction $e_j$ of any gate with $A_j d = 0$, and so it can be computed without the decoding key of such a gate. This is exactly the situation of our starting observation, even for a cheating prover that makes $e_j$ depend on $c_j$, as in the attack above. To compare two polynomials $f, f'$ with $\Delta_d f = \Delta_d f'$, we would like to change the control bits one at a time, using only gates with $A_j d = 0$. Since $f + f'$ is invariant under the translation by $d$, we need that every such polynomial is a sum of gate products $p_j$ with $A_j d = 0$, which fails with one gate per monomial. For example, $(w_1 + w_2)w_3$ is invariant under the translation that flips $w_1$ and $w_2$, but neither of its monomials is. Therefore, we use one gate for every ordered triple of linear forms $w_i$ or $w_i + w_k$. We show that these gates suffice (\cref{lem:invariant-sites}), and the verifier encrypts a uniformly random decomposition of its polynomial.

\paragraph{Relating Different Directions.} To relate different directions $d$, as needed in \cref{sec:overview-w}, the verifier additionally relabels the auxiliary variables by a uniformly random invertible affine map $(\Phi, b)$ that fixes the data variables, and it adds a uniformly random linear mask $a \cdot w$. That is, it encrypts $f(\Phi w + b) + f(b) + a \cdot w$, where $f(b)$ only changes a global sign, and the decoding undoes both changes. As a result, a change of the auxiliary variables in the polynomial is absorbed by $(\Phi, b, a)$ and only relabels the decoded outcome, for every prover. Finally, to keep track of events of small probability (\cref{sec:overview-qma}), we let the prover output a \emph{flag} bit $\flag$, which is not part of the protocol, together with its reply, and we work with the unnormalized coefficients $T_f(d) = \E[\flag \cdot (-1)^{d \cdot \hat{w}}]$ in the experiment with the query for $f$. We obtain the following.

\begin{theorem}[Informal, \cref{thm:hcm}]\label{thm:overview-hcm}
    Assuming an encrypted $\CCZ$ protocol $\ECCZ$ in which the control bit is hidden up to advantage $\epsgate$, there is a hidden cubic measurement protocol $\HCM$ with $S = \poly(N)$ encrypted gates per query such that the honest prover performs the ideal cubic measurement, up to $S$ times the correctness error of $\ECCZ$, and the following hold for every efficient prover with a flag.
    \begin{itemize}
        \item \textbf{Derivative comparison.} If $\Delta_d f = \Delta_d f'$, then $|T_f(d) - T_{f'}(d)| \leq 2S\epsgate$.
        \item \textbf{Affine covariance.} Let $w \mapsto Dw + t$ be an invertible affine map that fixes the data variables, and let $f'(w) = f(Dw + t) + a' \cdot w + f(t)$. Then the pair $(\flag, \hat{w})$ in the experiment for $f'$ has the same distribution as the pair $(\flag, D^\transp\hat{w} + a')$ in the experiment for $f$.
    \end{itemize}
\end{theorem}

\subsection{A Single Matrix for Every Basis}\label{sec:overview-w}
We now move to the second step. For a prover with a flag, let $p_\theta(y)$ be the probability that the flag is $1$ and the decoded outcome for the basis $\theta$ is $y$. Our goal is a single real symmetric matrix $W$ with $p_\theta(y) \approx \tr(W\Pi^\theta_y)$ for all $\theta$ and $y$.

\paragraph{Correlations of the Honest Prover.} To see what $W$ should be, consider the honest prover with a real state $\rho$ (which suffices, since the projectors $\Pi^\theta_y$ are real) and a query polynomial $f(u, x)$. By \cref{eq:overview-fourier}, for a data direction $\gamma$ and an auxiliary direction $\gamma'$,
\begin{equation}\label{eq:overview-honest-corr}
    \E\left[(-1)^{\gamma \cdot \hat{u} + \gamma' \cdot \hat{x}}\right] = \sum_{u}\rho_{u, u + \gamma}\, \E_{x}\left[(-1)^{q(u, x)}\right], \qquad\text{where } q = \Delta_{(\gamma, \gamma')}f.
\end{equation}
Thus, for a cheating prover and for each $\gamma$, we look for one experiment, independent of $f$ and $\gamma'$, that outputs a point $(u, x)$ and a sign such that the left hand side is the expectation of the sign times $(-1)^{q(u, x)}$, and the weight of the outcomes with a given $u$ will then define the entry $W_{u, u + \gamma}$.

\paragraph{One Measurement That Evaluates Every Quadratic Polynomial.} Observe that $q$ has degree at most two. To evaluate all such polynomials with one measurement, we add one \emph{label} qubit $\ell_i$ or $\ell_{ij}$ for every monomial $V_i$ or $V_iV_j$ of the variables $V = (u, x)$, and we consider the cubic phase $\ell \cdot \mon(V)$ for the vector $\mon(V)$ of all these monomials. In the ideal cubic measurement of this polynomial, the outcome $\hat{\ell}$ of the label qubits is the \emph{table} $\mon(V)$ at one point $V$, and from it we can compute $q(V) = q_0 + \mu \cdot \hat{\ell}$ for every $q$, where $q_0$ and $\mu$ are the coefficients of $q$.

However, the direction of our parity contains the data shift $\gamma$, which moves the point at which the table is evaluated. We solve this with a \emph{spare} variable $x_0$ and the \emph{table polynomial}
\begin{equation*}
    \Tab_\gamma(w) = \ell \cdot \mon(u + x_0\gamma,\, x).
\end{equation*}
Now the joint shift $u \mapsto u + \gamma$, $x_0 \mapsto x_0 + 1$ leaves the point unchanged. Hence, after the change of variables $x \mapsto x + x_0\gamma'$, $\ell \mapsto \ell + x_0\mu$, a shift of $(u, x_0, x)$ by $(\gamma, 1, \gamma')$, the direction of our parity extended by $x_0$, only adds $\mu$ to the labels, and so the derivative of $\Tab_\gamma$ in this direction is the non-constant part $q + q_0$ of $q$, which is invariant under shifts by $(\gamma, \gamma')$. Then, for $(\gamma, \gamma') \neq 0$, derivative comparison and affine covariance transfer our parity to the \emph{table experiment}, which exists only in the analysis and where the query is for $\Tab_\gamma$ instead of $f$. That is, if $\E_f$ and $\E_{\Tab_\gamma}$ denote the expectations for these two queries and $\varsigma = \gamma \cdot \hat{u} + \hat{x}_0$, then
\begin{equation}\label{eq:overview-transfer}
    \E_{f}\left[\flag \cdot (-1)^{\gamma \cdot \hat{u} + \gamma' \cdot \hat{x}}\right] \approx \E_{\Tab_\gamma}\left[\flag \cdot (-1)^{\varsigma + q_0 + \mu \cdot \hat{\ell}}\right].
\end{equation}

\paragraph{Making the Table Trustworthy.} If the table $\hat{\ell}$ were always \emph{consistent}, that is, equal to $\mon(\hat{V})$ for a point $\hat{V}$, then the exponent $q_0 + \mu \cdot \hat{\ell}$ would be $q(\hat{V})$ and we would be done. However, a cheating prover may return an inconsistent table, which the verifier cannot check directly. To solve this, we add $k$ \emph{calibration variables} $\varrho$ to the variables $V$, also in the point of $\Tab_\gamma$, and the verifier adds to its actual query the \emph{calibration polynomial}
\begin{equation*}
    \Cal(\varrho, \ell) = \sum_{i}\ell_i\varrho_i + \sum_{i < j}\ell_{ij}\varrho_i\varrho_j,
\end{equation*}
where $i, j$ range over the calibration variables. The verifier then performs the \emph{calibration check} $\hat{\ell}_{ij} = \hat{\ell}_i\hat{\ell}_j$ on the decoded labels, which the honest prover always passes. In the analysis, we can transfer this check to the table experiment, where, by affine covariance, the calibration variables behave like $k$ uniformly random linear combinations of \emph{all} the variables. Hence, a table that passes the check is consistent in $k$ random directions, which happens for an inconsistent table only with probability $O(2^{-k})$. The resulting protocol is as follows.

\begin{algobox}{Measuring in the basis $\theta$ (sketch)}
\begin{itemize}[leftmargin=*,itemsep=2pt]
    \item \emph{Query.} The verifier sends a hidden cubic measurement query for the polynomial $f_\theta + \Cal$ on the variables $w = (u, x_0, x, \varrho, \ell)$.
    \item \emph{Response.} The prover adjoins auxiliary qubits in the state $\ket{+}$, applies the hidden phase, measures all qubits in the Hadamard basis and sends its response.
    \item \emph{Decoding.} The verifier decodes $\hat{w} = (\hat{u}, \hat{x}_0, \hat{x}, \hat{\varrho}, \hat{\ell})$ and rejects if the calibration check fails. Otherwise, it outputs $y$ where $y_i = \hat{x}_i$ if $\theta_i = 0$ and $y_i = \hat{u}_i$ if $\theta_i = 1$.
\end{itemize}
\end{algobox}

\paragraph{Sketch of the Analysis.} To obtain $W$, fix a prover and a shift $\gamma$, and consider the \emph{correlation} $C_f(\gamma, \gamma') = \E[\flag \cdot \ind{\Pass} \cdot (-1)^{\gamma \cdot \hat{u} + \gamma' \cdot \hat{x}}]$ for a cubic polynomial $f(u, x)$, where $\Pass$ is the event that the calibration check passes and the query is for $f + \Cal$.
\begin{itemize}
    \item \emph{Moving the check to the table experiment.} We expand the indicator of $\Pass$ into parities of the calibration labels. Since exactly $2^k$ assignments pass, the absolute values of the coefficients sum to at most $2^k$, and each parity is transferred as in \cref{eq:overview-transfer}, except the trivial one if $(\gamma, \gamma') = 0$, whose coefficient is $2^{-\binom{k}{2}}$. This costs $2^{k+1}S\epsgate + O(2^{-k})$ in total.
    \item \emph{Detecting inconsistent tables.} We define the \emph{defect matrix} $\Theta$ of a table $\hat{\ell}$ by $\Theta_{ij} = \hat{\ell}_{ij} + \hat{\ell}_i\hat{\ell}_j$, so that the table is consistent if and only if $\Theta = 0$, and the check passes if and only if the calibration block of $\Theta$ vanishes. By affine covariance, the table experiment is symmetric under invertible linear maps $\hat{D}$ that fix the data variables, which act as $\Theta \mapsto \hat{D}\Theta\hat{D}^\transp$. Since a nonzero $\Theta$ is symmetric with zero diagonal, it has rank at least two, and we show that the calibration block of $\hat{D}\Theta\hat{D}^\transp$ vanishes with probability $O(2^{-k})$ for a random $\hat{D}$.
    \item \emph{Reading off the matrix.} By the symmetry under translations of the auxiliary variables, which do not change $\Theta$, the auxiliary part $\hat{\ell}_X$ of the linear labels $\hat{\ell}_i$ is uniform and independent of $(\flag, \varsigma, \Theta)$ and of their data part $\hat{\ell}_U$. We thus define
    \begin{equation*}
        W_{u, u + \gamma} = \E_{\Tab_\gamma}\left[\flag \cdot \ind{\Theta(\hat{\ell}) = 0} \cdot \ind{\hat{\ell}_U = u} \cdot (-1)^{\varsigma}\right],
    \end{equation*}
    which gives $W = \rho$ for the honest prover with a real state $\rho$.
\end{itemize}
Putting these together, we obtain the main lemma of our measurement protocol.

\begin{lemma}[Correlation Lemma, Informal, \cref{lem:correlation}]\label{lem:overview-correlation}
    For every efficient prover with a flag, there is a real symmetric matrix $W$ such that for all cubic polynomials $f(u, x)$ and all directions $(\gamma, \gamma')$,
    \begin{equation*}
        \left|C_f(\gamma, \gamma') - \sum_{u}W_{u, u + \gamma}\,\E_{x}\left[(-1)^{(\Delta_{(\gamma, \gamma')}f)(u, x)}\right]\right| \leq \eta, \qquad\text{where } \eta = 2^{k+1}S\epsgate + O(2^{-k}).
    \end{equation*}
\end{lemma}
Note that this is exactly \cref{eq:overview-honest-corr} with $W$ in place of $\rho$, and consistency now follows easily. Indeed, for the polynomial $f_\theta$, every parity of the outcome $y$ is such a correlation, which the lemma shows to be $\eta$-close to $\tr(WP)$ for the corresponding Pauli operator $P$, and so, by Fourier inversion, $|p_\theta(y) - \tr(W\Pi^\theta_y)| \leq \eta$ for all $\theta$ and $y$.

\subsection{Positivity and Energy Bounds}\label{sec:overview-pos}
We now describe the third step, in which we prove a restricted form of positivity of $W$.

\paragraph{Consistency Does Not Suffice.} The matrix $W = (I + Z + X)/2$ on one qubit has trace one, and yet $\tr(W\ketbra{0}) = \tr(W\ketbra{+}) = 1$, so it predicts that the one-qubit test from \cref{sec:overview-toy} passes with certainty. Thus, we need some form of positivity of $W$.

\paragraph{Queries That the Verifier Never Sends.} The key point is that the correlation lemma holds for \emph{all} cubic polynomials $f$, not only for the polynomials $f_\theta$ that the verifier uses. Averaging the lemma over uniformly random directions $(\gamma, \gamma')$ turns the left hand side into the probability of an event and the right hand side into a quadratic form:
\begin{equation*}
    0 \leq \Pr\left[\flag = 1 \wedge \Pass \wedge \hat{u} = 0 \wedge \hat{x} = 0\right] \leq 2^{-m}\, v_f^\transp W v_f + \eta, \qquad\text{where } v_f(u) = \E_{x}\left[(-1)^{f(u, x)}\right].
\end{equation*}
For example, for one data qubit, two auxiliary variables and $f = (1 + u)x_1x_2 + u$, we get $v_f = (1/2, -1)$ and $v_f^\transp W v_f = -1/4$ for the matrix $W$ above, which rules it out. In general, our protocol uses at least $3L + 1$ auxiliary variables, and we show that the vectors $v_f$ then include, up to scaling, every vector whose entries are signed sums over exponentially many paths, where the contribution of each path is computed by a circuit of size $L$, and we call such vectors \emph{$L$-explicit} (\cref{def:explicit}). The idea is to enforce the computation of the circuit with a cubic phase, as in path-sum representations of quantum circuits. The scaling costs a factor of at most $2^{4L}$, and thus we get $r^\transp W r \geq -2^{4L + m}\eta$ for every $L$-explicit vector $r$, which we call \emph{restricted positivity}. Finally, we first choose $L$, which is determined by the test, then $k$ so that $2^{4L + m} \cdot 2^{-k}$ is small, and then, using subexponential security, the security parameter $\kap$ of the OSP scheme so that $2^{4L + m} \cdot 2^{k}S\epsgate$ is small.

\begin{theorem}[Measurement Protocol, Informal, \cref{thm:mp,cor:mp}]\label{thm:overview-mp}
    Assume a subexponentially secure two-round OSP scheme. For all polynomials $m, L, E$, there is a non-interactive measurement protocol $\MP$ on $m$ qubits such that the decoded outcome of the honest prover is distributed as a measurement in the basis $\theta$ up to a negligible error, and for every efficient prover with a flag, there is a real symmetric matrix $W$ with $\sum_{u, u'}|W_{u, u'}| \leq 2^m$ and
    \begin{equation*}
        \left|p_\theta(y) - \tr(W\Pi^\theta_y)\right| \leq 2^{-E} \;\text{ for all } \theta, y \qquad\text{and}\qquad r^\transp W r \geq -2^{-E} \;\text{ for all $L$-explicit vectors } r.
    \end{equation*}
\end{theorem}

\paragraph{Energy Bounds from Restricted Positivity.} Suppose that a test is described by a Hamiltonian $A$ with $A \succeq 2g \cdot I$, so that every state is rejected with probability at least $2g$. We would like to conclude that $\tr(WA) \gtrsim g\tr(W)$. For a density matrix, this follows by expanding in an eigenbasis of $A$, but the eigenvectors of $A$ need not be explicit. Instead, we write $A - gI \approx Y^\transp Y$, where $Y$ is a polynomial in $A$ given by a truncated binomial series for $\sqrt{A - gI}$. If $A$ is explicit, then so are the rows $r$ of $Y$, and since the normalization of $W$ gives $|\tr(WF)| \leq 2^m\|F\|$ for every matrix $F$, we get $\tr(W(A - gI)) \approx \sum_{r}r^\transp W r$, which restricted positivity bounds from below (\cref{thm:restricted}).

\subsection{Non-Interactive Verification of $\QMA$}\label{sec:overview-qma}
We now describe how we obtain our protocol for $\QMA$ from the measurement protocol.

\paragraph{History Tests with Fixed Bases.} As in \cite{FOCS:Mahadev18a}, the prover prepares a history state of the verification circuit, and the verifier tests it by measuring it in a product basis. In our setting, however, the verifier publishes its queries before the statement is known, and so the bases of the test must not depend on the circuit. We achieve this by testing the history state of a fixed universal circuit, which receives the actual circuit $C$ as part of its input, so that $C$ only affects the predicate that the verifier evaluates on the decoded outcome. For the test, we use a clock that follows a Gray code, so that consecutive clock values differ in one bit, and gates $G_t$ that are real involutions diagonal in a product basis. Then, the propagation at step $t$ is correct exactly when the part of the state at times $t - 1$ and $t$ is a $+1$ eigenstate of $X \otimes G_t$ on the changing clock bit and the data, which can be tested by a product basis measurement. We show that if $C$ accepts every witness with probability at most $1/2$, then every state is rejected with probability at least $1/(32B^3)$, where $B$ is the number of clock values, and that the Hamiltonian $A$ of the test is explicit (\cref{thm:history}).

\begin{algobox}{Non-interactive verification of $\QMA$ (sketch)}
\begin{itemize}[leftmargin=*,itemsep=2pt]
    \item \emph{Setup.} For $i = 1, \dots, M$, the verifier samples a uniformly random check $j_i$ of the history test and publishes a measurement query for its basis $\theta_{j_i}$.
    \item \emph{Proof.} Given a statement $x$, the prover prepares $M$ history states of the amplified verification circuit $C_x$, each from fresh copies of the witness, and answers the $i$-th query with the $i$-th one.
    \item \emph{Verification.} The verifier decodes all outcomes, and accepts if no decoding fails and every outcome passes the predicate of its check for the circuit $C_x$.
\end{itemize}
\end{algobox}

\paragraph{Soundness with Many Tests.} Each test rejects with only inverse polynomial probability, and so we need to combine $M$ tests, against a prover that chooses the false statement after it sees all the queries. A natural approach is to condition on the event that the prover chose a statement $x^*$ and passed the first $i - 1$ tests. However, conditioning on this event, which may have tiny probability, would blow up the additive errors of the measurement protocol. Instead, we use the flag. Let $q_i(x^*)$ be the probability that the prover chooses $x^*$ and passes the first $i$ tests, and consider a prover for a single measurement query that embeds its query at position $i$, generates all other queries and their decoding keys on its own, runs the cheating prover, and raises the flag if the statement is $x^*$ and the first $i - 1$ tests pass. Applying \cref{thm:overview-mp} to this prover, we get a matrix $W$ with $\tr(W) - \tr(WA) \approx q_i(x^*)$ and $\tr(W) \lesssim q_{i-1}(x^*)$. Since $\tr(WA) \gtrsim g\tr(W)$ by the energy bound, we obtain the \emph{single-test bound} (\cref{lem:single-test})
\begin{equation*}
    q_i(x^*) \leq (1 - g)\,q_{i-1}(x^*) + 2^{-E'},
\end{equation*}
where $g$ is half the gap of the test and $E'$ can be any polynomial. Iterating and summing over all false statements $x^*$ of length at most $n$, we bound the soundness error by $(1 - g)^M + 2^{n + 1} \cdot 2^{-E'}/g$. Since the events for different statements are disjoint, only the additive error is multiplied by the number of statements, and so this is negligible for suitable $M$ and $E'$.

\subsection{Sampling}\label{sec:overview-samp}
We now turn to $\SampBQP$, where the verifier wants a sample from the output distribution $\dist_C$ of a circuit $C$ without a witness, so that the history state $\ket{h_C}$ is unique and the Hamiltonian $A$ of the history test has a spectral gap above it.

\paragraph{The Output Position.} Our protocol again uses $M$ history states, but now the verifier secretly reserves one position, the \emph{output position}, where it asks for a standard basis measurement and reads the output of the circuit from the outcome. All other positions are tested as before. However, a cheating prover may cause a rejection whenever the sample is unfavorable, and so we bound the error in the output relative to the probability of acceptance. Further, the verifier now rejects each violation of a check only with probability $1/2$. Indeed, if every violation caused a rejection, then a proof with exactly one violating position would be accepted exactly when it is the output position, and so passing the tests would say little about the output.

\paragraph{Sketch of the Analysis.} We compare the experiment that reads the output at a random position with the experiment that tests the same position, using one prover for both, so that \cref{thm:overview-mp} gives the \emph{same} matrix $W$. Relative to its probability of acceptance, a proof with few violations rarely has one at this uniformly random position, and a proof with many violations is rarely accepted. Hence, the energy $\tr(WA)$ is small compared to the probability of acceptance, and restricted positivity turns this bound into closeness of the predicted output distribution to that of $\ket{h_C}$.

\subsection{Using a Single Copy of the Witness}\label{sec:overview-single}
Finally, we describe our protocol in which the honest prover has only one copy of the witness. The protocol of \cref{sec:overview-qma} needs a fresh history state for each of the $M$ tests, since the measurement destroys it.

\paragraph{Reversing the Measurement.} First, let the \emph{spectral subspace for $[1/2, 1]$} be the span of the eigenvectors with eigenvalue at least $1/2$ of the acceptance operator of the $\QMA$ verifier, whose expectation in a witness is the acceptance probability. By witness-preserving amplification (\cite{MW05}, \cref{lem:amplification}), we can assume that the circuit accepts every witness in this subspace with probability at least $1 - 2^{-\lambda}$, and then the history state passes each check with overwhelming probability. Now, the verifier only needs a single bit from each test, namely whether the decoded outcome passes the check. If the prover could compute this bit coherently and measure only it, its state would hardly be disturbed, and it could then run the measurement protocol \emph{backwards} to recover the history state for the next test. We show that our measurement protocol is indeed \emph{reversible}: If the prover applies the hidden phase a second time instead of measuring and then measures only the auxiliary qubits, it gets its data qubits back up to a Pauli correction that the verifier can compute. Indeed, by \cref{eq:overview-fourier}, the two phases cancel up to Pauli corrections and, if a phase error occurs in between, a derivative of $f_\theta + \Cal$, which is linear in the data variables up to a function of the relabeled auxiliary variables.

\paragraph{A Certificate for One Bit.} The problem is that the check depends on the secret decoding key. Thus, the verifier publishes an obfuscated program that contains the decoding key and outputs a secret string, called a \emph{tag}, on inputs that pass the check, and the prover includes the tags in its proof. However, such a program can be evaluated on many inputs, and soundness requires that a tag is bound to a single response. Therefore, the prover first \emph{commits} to the content $h$ of its register, without measuring it, using a dual-mode classical commitment to qubits. The program then takes a commitment and an opening to a value $h$, and outputs as its tag one of two pseudorandom functions of the commitment string, depending on whether $h$ passes the check. In the hiding mode of the commitment, which the real protocol uses, the honest prover can uncompute the opening after it obtains the tag and recover its state up to a phase that the verifier can compute. In the binding mode, which only the proof uses, the commitment determines $h$, and so a simulated verifier can extract $h$ and perform the check on its own. We call this primitive \emph{tagged evaluation}, and we construct it from dual-mode commitments, indistinguishability obfuscation and puncturable pseudorandom functions (\cref{thm:te}), where the latter can be obtained from the commitments. The security proof goes through all $2^D$ inputs of length $D$ of these functions, and so it relies on subexponential security.

\begin{algobox}{Verification of $\QMA$ with a single witness copy (sketch)}
\begin{itemize}[leftmargin=*,itemsep=2pt]
    \item \emph{Setup.} For $i = 1, \dots, M$, the verifier samples a check $j_i$, a measurement query for its basis, and a tagged evaluation key for the predicate of the $i$-th test. It publishes the queries and the evaluation keys.
    \item \emph{Proof.} The prover prepares one history state. For $i = 1, \dots, M$, it runs the measurement protocol forward on its state, obtains a tag $\tagg_i$ by tagged evaluation without measuring the response, and runs the measurement protocol backward. The proof consists of the classical strings produced along the way, called the \emph{records}, and the tags.
    \item \emph{Verification.} The verifier accepts if all tags are valid.
\end{itemize}
\end{algobox}
Here, the predicate of the $i$-th test accounts for the Pauli corrections determined by the records of the earlier tests.

\paragraph{Sketch of the Analysis.} For completeness, we show that after each test, the prover holds the history state up to the Pauli correction that the next predicate expects. For an arbitrary witness that the $\QMA$ verifier accepts with probability $p$, we use that its component in the spectral subspace for $[1/2, 1]$ has weight at least $2p - 1$. For soundness, we would like to apply the analysis of \cref{sec:overview-qma} to each test. The obstacle is that the decoding key of the $i$-th measurement query is contained in the $i$-th program, and also in all later programs, since their predicates compute the earlier Pauli corrections. We resolve this by switching the evaluation keys to simulated ones in \emph{reverse} order, from the last test down to the $i$-th. Once this is done, a prover for a single measurement query can generate everything else on its own, extract the response $h_i$ from the commitment, and compute the flag and the Pauli correction from the earlier records. We then apply the single-test bound, in a form that allows a Pauli error chosen by the prover.

\paragraph{Reusing the Key and Simulating Proofs.} To make the key reusable, the verifier instead publishes an obfuscated circuit that derives a separate public key for every statement and every index chosen by the prover. If the prover further replaces its proof by a commitment to it and a tag certifying the verdict, then honest proofs can be simulated from the setup randomness (\cref{sec:reuse}).

\subsection{Related Work}\label{sec:related}

\paragraph{Classical Verification of Quantum Computation.} Early works on verifying quantum computations considered a verifier with a small quantum device (\cite{FOCS:BroFitKas09,ITCS:AhaBenEba10,FHM18}) or several entangled provers that cannot communicate (\cite{ITCS:ReiUngVaz13}). The first protocol with a single prover and a classical verifier is due to \cite{FOCS:Mahadev18a}, and later works improved its soundness error and round complexity in the random oracle model (\cite{TCC:ACGH20,TCC:ChiChuYam20}), its communication (\cite{C:BKLMMV22,FOCS:MetNatZha24}) and the running time of its verifier (\cite{FOCS:Zhang22}). The idea of testing a history state with single-qubit measurements, on which the protocol of \cite{FOCS:Mahadev18a} and ours rely, goes back to \cite{BL08,MNS16,FHM18}.

There are several ways of tying the classical replies of a prover to quantum measurements: the measurement protocol of \cite{FOCS:Mahadev18a}, remote state preparation (\cite{FOCS:GheVid19}), compiled nonlocal games (\cite{STOC:KLVY23,FOCS:NatZha23,C:BKMSW25}) and classical commitments to quantum states (\cite{STOC:GKNV25}). All of these are interactive, in that the prover is bound to a state by a first message before it receives a challenge. To the best of our knowledge, our measurement protocol is the first one in the plain model where the prover sends a single message after seeing the whole query.

\paragraph{Protocols with Fewer Messages.} Besides the protocols of \cite{TCC:ACGH20,TCC:ChiChuYam20} in the quantum random oracle model, protocols with fewer than four messages are known in other idealized models and from the obfuscation of quantum circuits. In the quantum random oracle model, \cite{Man26} gives publicly verifiable protocols with a single message for $\BQP$ and $\SampBQP$, and also for $\QMA$ when the honest prover has polynomially many copies of the witness. Relative to a classical oracle, \cite{BGMS26} obtain a publicly verifiable non-interactive protocol for quantum computations from quantum fully homomorphic encryption with public verification. For non-interactive zero-knowledge arguments for $\QMA$ with preprocessing, see \cite{C:ColVidZha20,AC:MorYam22}. Further, \cite{ITCS:BarMal22} obtain publicly verifiable non-interactive arguments for $\QMA$ in the common reference string model from the obfuscation of null quantum circuits, and \cite{GGHL26} obtain two-message protocols for $\BQP$ in the plain model from indistinguishability obfuscation for quantum circuits, where the first message depends on the circuit. These obfuscation schemes are not known to follow from standard assumptions in the plain model. In contrast, our protocols with many witness copies rely on LWE alone, and our single-copy protocol uses obfuscation only for classical circuits.

\paragraph{Oblivious State Preparation and Encrypted Gates.} Our starting point is the two-round oblivious state preparation of \cite{C:BarKhu25}, which builds on \cite{AC:CCKW19}. Our encrypted $\CCZ$ gate measures auxiliary qubits in hidden bases, as does the encrypted $\mathsf{CNOT}$ of \cite{C:BarKhu25}, which in turn follows \cite{FOCS:Mahadev18b}. The new feature of our gate is that all corrections are diagonal, which allows us to say exactly which corrections cancel in a given parity of the outcome. This is what makes it possible to compare the replies of the prover for different queries without a second challenge. As for the instantiation from LWE with a polynomial modulus, \cite{C:BarKhu25} obtain OSP using the amplification technique of \cite{C:GupVai24}. Our commitments additionally need perfect extraction, and we obtain them with a simple parity sharing that preserves it.

\paragraph{The Plain Model.} By the plain model, we mean that there is neither a random oracle nor a trusted common reference string, and the only setup is the key pair that the verifier samples and whose secret part it keeps, so that our protocols are privately verifiable. As usual in this setting, soundness for a single proof does not directly extend to a reused key, since the verdicts may reveal information about the secret key, and we handle this in \cref{sec:reuse}.

\paragraph{The Fiat--Shamir Transform.} In the plain model, the Fiat--Shamir transform is known to be sound for certain statistically sound protocols, with hash functions that are correlation intractable for efficiently computable functions and can be based on LWE (\cite{STOC:CCHLRR19,C:PeiShi19}). However, the four-message protocols for quantum computations are only computationally sound, since they rely on the computational binding of the prover's first message, for which accepting answers to all challenges may exist, and so these hash functions do not apply directly.

\paragraph{The Barrier of \cite{BMNY26}.} Recently, \cite{BMNY26} showed that, assuming a subexponential $\QMA$-$\QCMA$ gap problem, whose efficiently samplable yes instances are hard to distinguish from no instances even with a $\QCMA$ oracle, there is no quantum black-box reduction of the adaptive soundness of non-interactive classical verification of $\QMA$ to a falsifiable assumption (\cite{C:Naor03,STOC:GenWic11}). Our results do not contradict this barrier, since neither our reductions nor our setup is of the form that it considers.
\begin{itemize}
    \item \emph{Reductions.} In \cite{BMNY26}, a quantum black-box reduction is a quantum polynomial-time oracle algorithm that turns every prover with inverse polynomial success probability into an adversary with inverse polynomial advantage against the assumption. Our proofs, however, only turn a prover with constant success probability into adversaries with exponentially small advantage, which is why we assume subexponential security. Indeed, they lose the factors $2^k$ in the calibration check, $2^{4L + m}$ in the error of restricted positivity, $2^{n + 1}$ in the sum over all statements of length at most $n$ and, in our single-copy protocol, $2^D$ in the hybrids of tagged evaluation (\cref{rem:subexp,thm:te}). Here, the factor $2^{n + 1}$ is the usual cost of proving adaptive soundness by complexity leveraging.
    \item \emph{Setup.} The setup of \cite{BMNY26} receives only the security parameter, and soundness must hold for statements of every length. Their proof uses this, since it needs statements that are longer than the running time of the setup. Our setup, on the other hand, receives the bound $n$ on the length of the statements and, because of the factor $2^{n + 1}$, runs in time larger than $n$.
\end{itemize}

\paragraph{Sampling.} Chung et al.~\cite{EC:CLLW22} gave a four-message protocol for $\SampBQP$ with inverse polynomial computational error. The concurrent and independent works of Chung, Cojocaru, Lee, Lin and Malavolta~\cite{CCLLM26} and of Kalai, Khurana and Raizes~\cite{KKR26b} achieved negligible computational soundness error for a prescribed sampler. Their interactive protocols rely on quantum-secure trapdoor claw-free functions and the quantum hardness of LWE, respectively. Kulpe et al.~\cite{KMSW26} used nonlocal sampling games with two provers or, assuming oblivious state preparation or trapdoor claw-free functions, one prover. Mantri~\cite{Man26} gave a publicly verifiable one-message protocol in the quantum random oracle model. Our non-interactive protocol in the plain model bounds the statistical error of the joint distribution of the circuit, verdict and sample, even conditioned on acceptance and on the chosen circuit lying in a given set (\cref{thm:samp}).

\paragraph{A Single Witness Copy.} The interactive protocol of \cite{KKR26} was the first to use a single copy of the witness, and it assumes only LWE with a superpolynomial modulus-to-noise ratio. Every witness that the $\QMA$ verifier accepts with probability at least $2/3$ is accepted in their protocol with probability at least $1/3 - \negl(\lambda)$, which is also what our bound $2p - 1$ gives (see also \cref{rem:threshold}), and their protocol is an argument of knowledge. Further, it returns the witness nearly undisturbed when the $\QMA$ verifier accepts it with overwhelming probability, whereas our honest prover ends with the history state up to a Pauli correction that it does not know. As in their work, our analysis of arbitrary witnesses decomposes the witness into spectral subspaces. The new difficulty in our setting is that the prover has to recover its state between two tests without any message from the verifier, which is why we introduce tagged evaluation. Tagged evaluation relies on indistinguishability obfuscation, which \cite{KKR26} avoid and for which there are candidates that are plausibly secure against quantum adversaries (\cite{EC:BDGM20,STOC:GayPas21,EC:WeeWic21}). Unlike in obfuscation-based arguments for $\NP$, such as the adaptively sound succinct arguments of \cite{STOC:WatWu24}, our honest prover evaluates the obfuscated program coherently and then undoes this evaluation.

\paragraph{Concurrent and Independent Work.} This work and our companion paper~\cite{Cak26} are concurrent with and independent of the papers by Chen, Cheng and Yu~\cite{CCY26}, Shmueli~\cite{Shm26}, Datta, Shmueli and Solomon~\cite{DSS26}, and Shmueli and Solomon~\cite{SS26}.

Chen, Cheng and Yu~\cite{CCY26} give adaptively sound non-interactive classical verification of $\BQP$ from subexponential quantum hardness of polynomial-modulus LWE. A single key supports polynomially many proofs if the prover receives no verdicts. They estimate the energy of a history state via hidden Pauli measurements. In one trial the expected signs decoded from any efficient prover agree up to negligible error with the Pauli expectations of a common pseudo-state. Its nonnegativity on stabilizer states plays a role similar to the restricted positivity of our matrix $W$.

Shmueli~\cite{Shm26} gives a publicly verifiable non-interactive zero-knowledge proof for $\QMA$ with a classical common reference string, a quantum proof and quantum verification. It achieves adaptive multi-theorem zero knowledge and is a statistical proof of knowledge. The prover uses one copy of a witness accepted with overwhelming probability. The assumptions are subexponentially secure classical indistinguishability obfuscation and subexponential quantum hardness of LWE with a polynomial modulus-to-noise ratio.

Datta, Shmueli and Solomon~\cite{DSS26} obtain reusable non-interactive classical verification of $\QMA$ from the subexponential quantum hardness of polynomial-modulus LWE alone. They introduce programmable oblivious state preparation to hide statement-dependent measurement bases. To handle pseudo-states, they analyze high powers of a history test. We use restricted positivity to bound the energy. For every key pair and every witness accepted with probability at least $2/3$, their prover achieves completeness error at most $2^{-\lambda}$ using polynomially many independent copies. Their soundness error is at most $2^{-\lambda}$ against adversaries of size at most $2^\lambda$ making up to $2^\lambda$ superposition queries. Our reusable protocol (\cref{sec:reuse}) allows polynomially many superposition queries and uses one witness copy per proof. It additionally assumes subexponentially secure indistinguishability obfuscation ($\io$) for classical circuits. Except with negligible probability over setup, a witness accepted with probability $p$ gives an honest proof accepted with probability at least $2p-1-\negl(\lambda)$.

Shmueli and Solomon~\cite{SS26} obtain negligible statistical error for one-use sampling from the subexponential quantum hardness of polynomial-modulus LWE alone. Adding polynomially secure one-shot signatures and subexponentially secure classical $\io$ gives computational security for adaptive classical queries with feedback of verdicts and samples. Our sampling protocol achieves inverse polynomial statistical error from subexponentially secure two-round oblivious state preparation. In our companion paper~\cite{Cak26}, adding subexponentially secure short lossy encryption and classical $\io$ gives negligible statistical error.

%% file: sections/prelim.tex
\section{Preliminaries}\label{sec:prelim}
In this section, we fix our notation and conventions, including those for concrete security (\cref{sec:notation}), and we then define the class of explicit vectors and matrices that we use throughout the paper and prove its closure properties (\cref{sec:explicit}).

\subsection{Notation and Conventions}\label{sec:notation}
In this section, we highlight some of our notation and conventions, which follow those commonly used in quantum cryptography. We refer the reader to \cite{Goldreich_2001,Goldreich_2004} for a preliminary on cryptography and to \cite{NC10} for a preliminary on quantum information and computation. All of our cryptographic assumptions are post-quantum, even though most of the time we do not write this explicitly.

\paragraph{Security Parameters.} We use two security parameters, where $\lambda$ is the security parameter of our verification protocols and $\kap$ is the security parameter of the underlying primitives. Later, we will choose $\kap$ as a polynomially bounded function of $\lambda$ and of the precision that we need, for example from our measurement protocol (\cref{cor:mp}). Further, when we describe a function, such as a polynomial, without mentioning its input, the input is implicitly the security parameter, which is $\kap$ for a primitive and $\lambda$ for a verification protocol.

\paragraph{Strings and Matrices.} We write $[n] = \{1, \dots, n\}$, and all logarithms are to the base $2$. We identify bit strings with column vectors over $\Ftwo$, and we write $x \cdot y = x^\transp y$ for the inner product of $x, y \in \Ftwo^n$. Further, we write $\GL_n(\Ftwo)$ for the group of invertible $n \times n$ matrices over $\Ftwo$, and $A^{\invtransp}$ for the inverse of the transpose of a matrix $A$. For a complex matrix $A$, we write $A^\herm$ for its conjugate transpose and $\opnorm{A}$ for its operator norm, and for Hermitian matrices $A$ and $B$, we write $A \preceq B$, or $B \succeq A$, if $B - A$ is positive semidefinite.

\paragraph{Distributions and Algorithms.} For a distribution $\mathcal{D}$, we write $x \samp \mathcal{D}$ to mean that $x$ is sampled from $\mathcal{D}$, and for a finite set $S$, we write $x \samp S$ to mean that $x$ is sampled uniformly at random from $S$. Similarly, we write $x \samp \mathcal{B}(a)$ to mean that $x$ is the output of the randomized or quantum algorithm $\mathcal{B}$ on the input $a$, and we use the same notation when an input or an output is a quantum register. We write $\ind{E}$ for the indicator of an event $E$, and we write $X \eqd Y$ when the random variables $X$ and $Y$ have the same distribution. Finally, we write $\SD$ for the statistical distance, normalized with the factor $1/2$.

\paragraph{Quantum Registers and States.} We write $\rg{X}, \rg{W}$ and so on for quantum registers, and when we say that a quantum state contains classical values, such as keys or measurement outcomes, we mean that the state is block diagonal with respect to the standard basis of the corresponding registers. We compare quantum states using the trace distance $\TD$, which we also normalize with the factor $1/2$.

\paragraph{Adversaries.} We model adversaries as non-uniform families of quantum circuits, where the size $\size{\adve}$ of an adversary $\adve$ counts its gates and the qubits of its advice state\footnote{All of our results also hold if the advice is restricted to be classical, with the same proofs.}. Further, we say that an adversary is \emph{efficient}, or QPT, if its size is polynomial in the respective security parameter.

\paragraph{Concrete Security.} In this work, we keep track of the sizes and the advantages of adversaries explicitly, since negligible bounds do not suffice for our proofs. Indeed, our reductions lose exponential factors in the advantage, both in the soundness proof of our measurement protocol and in the sum over all false statements that gives adaptive soundness (\cref{rem:subexp}). Accordingly, we use the following notions of concrete security.

\begin{definition}[Concrete Security]\label{def:concrete-security}
    Let $s$ and $\varepsilon$ be functions of the security parameter $\kap$. We say that two distributions (or quantum states) $\mathcal{D}_0$ and $\mathcal{D}_1$ indexed by $\kap$ are \emph{$(s, \varepsilon)$-indistinguishable} if for every adversary $\adve$ of size at most $s(\kap)$,
    \begin{equation*}
        \left|\Pr_{x \samp \mathcal{D}_0}[\adve(x) = 1] - \Pr_{x \samp \mathcal{D}_1}[\adve(x) = 1]\right| \leq \varepsilon(\kap).
    \end{equation*}
    Similarly, we say that a primitive is \emph{$(s, \varepsilon)$-secure} if every adversary of size at most $s(\kap)$ has advantage at most $\varepsilon(\kap)$ in the security property of its definition (\cref{sec:crypto-defs}). For example, a two-round oblivious state preparation (OSP) scheme is $(s, \varepsilon)$-secure if it is $(s, \varepsilon)$-basis hiding (\cref{def:osp}).
\end{definition}
Except for the security of indistinguishability obfuscation, which is defined for all sufficiently large $\kap$ (\cref{def:io}), both notions are defined for each value of $\kap$, and when we do not specify $\kap$, we mean that they hold for all $\kap$. Further, for a scheme or protocol $\mathsf{S}$, such as a measurement protocol $\MP$, we write $t_{\mathsf{S}}$ for a sufficiently large polynomial in the parameters of $\mathsf{S}$, including the security parameter, that upper bounds the size of a circuit that runs the honest algorithms of $\mathsf{S}$ once. We also use $t_{\mathsf{S}}$ to bound the overhead of our reductions, that is, the size of all their computations other than running the adversary. Finally, we will mostly consider primitives that are subexponentially secure, in the following sense.

\begin{definition}[Subexponential Security]\label{def:subexp}
    We say that a primitive is \emph{subexponentially secure} (respectively, that two distributions are \emph{subexponentially indistinguishable}) if there is a constant $\alpha > 0$ such that for every polynomial $p$ and all sufficiently large $\kap$, the primitive is $(p(\kap), 2^{-\kap^\alpha})$-secure (respectively, the distributions are $(p(\kap), 2^{-\kap^\alpha})$-indistinguishable).
\end{definition}
Note that the adversaries in this definition have polynomial size, and that the constant $\alpha$ does not depend on the polynomial $p$, whereas the threshold on $\kap$ may depend on $p$ and, for indistinguishability obfuscation, also on the bound on the size of the obfuscated circuits. Further, the subexponential hardness of learning with errors (LWE) means that the two distributions of the LWE problem are subexponentially indistinguishable (\cref{sec:lwe}). Finally, observe that decreasing the constant $\alpha$ only weakens this notion. Hence, when we assume several subexponentially secure primitives, we can take a common constant $\alpha$ for which $1/\alpha$ is a positive integer.

\paragraph{Uniform Sampling.} Some of our algorithms sample uniformly from a set such as $\GL_n(\Ftwo)$, and some of our identities, such as affine covariance (\cref{def:hcm-properties}), hold only when these samples are exactly uniform. Thus, we prove these identities for exactly uniform samples, and we account for the sampling error separately. Observe that an efficient algorithm can sample from $\GL_n(\Ftwo)$ by rejection sampling, that is, by sampling uniformly random $n \times n$ matrices until one is invertible, where each attempt succeeds with probability $\prod_{i=1}^{n}(1 - 2^{-i}) > 1/4$. Hence, for every positive integer $b$, if we stop after $3b$ attempts and output the identity matrix when all of them fail, we obtain an efficient sampler that always outputs an invertible matrix and fails with probability at most $(3/4)^{3b} \leq 2^{-b}$. We call this procedure \emph{truncated rejection sampling}, and we say explicitly where we use it. Note that a truncated sample can be coupled with an exactly uniform one such that the two differ only upon failure. Hence, replacing $q$ independent uniform samples by truncated ones changes the output distribution of any experiment by at most $q \cdot 2^{-b}$ in statistical distance.

\paragraph{Product Bases and Pauli Operators.} A \emph{product basis} on $m$ qubits is specified by a string $\theta \in \zo^m$, where $\theta_i = 0$ means that the $i$-th qubit is measured in the standard basis (the $Z$ basis) and $\theta_i = 1$ means that it is measured in the Hadamard basis (the $X$ basis). For $y \in \zo^m$, we write
\begin{equation*}
    \Pi^\theta_y = \bigotimes_{i=1}^{m} H^{\theta_i}\ketbra{y_i}H^{\theta_i}
\end{equation*}
for the projector onto the outcome $y$ in the basis $\theta$. Similarly, for $a, b \in \Ftwo^m$, we write $X^a Z^b = \bigotimes_{i=1}^m X^{a_i}Z^{b_i}$ for the corresponding Pauli operator, and when such an operator is applied to a state, we ignore its global phase.

\paragraph{Phase Polynomials.} As discussed in \cref{sec:overview-hcm}, our measurement protocol encodes the basis $\theta$ in a phase given by a polynomial over $\Ftwo$. To work with such phases, we identify a Boolean function $f : \Ftwo^N \to \Ftwo$ with its unique multilinear polynomial over $\Ftwo$. We write $U_f$ for the \emph{phase operator} of $f$, that is, the diagonal unitary with $U_f\ket{w} = (-1)^{f(w)}\ket{w}$ for all $w \in \Ftwo^N$. For a \emph{direction} $d \in \Ftwo^N$, the \emph{derivative} of $f$ in the direction $d$ is the function
\begin{equation*}
    (\Delta_d f)(w) = f(w + d) + f(w).
\end{equation*}
We say that $f$ is \emph{cubic} if its degree is at most $3$ and $f(0) = 0$. Note that $\Delta_d f$ is invariant under the translation by $d$, that is, $(\Delta_d f)(w + d) = (\Delta_d f)(w)$, and that it has degree at most $2$ if $f$ is cubic. However, the constant term of $\Delta_d f$ may be nonzero, and we always keep it, since it contributes a sign to the expectations of parities (\cref{rem:honest-fourier}). Finally, since $X^d U_f X^d = U_{f(\cdot + d)}$, we have the identity
\begin{equation}\label{eq:shift-phase}
    U_f X^d U_f = X^d U_{\Delta_d f},
\end{equation}
which we will use repeatedly.

\subsection{Explicit Vectors and Matrices}\label{sec:explicit}
In this section, we define the class of explicit vectors and matrices, which are those with a short description, and we show that this class is closed under transposition, products and integer linear combinations (\cref{lem:closure}). Our soundness proofs work with this class because, as discussed in \cref{sec:overview-pos}, our measurement protocol guarantees approximate positivity only on explicit vectors (\emph{restricted positivity}, \cref{def:restricted}). Note that an entry of such a vector may be a sum over exponentially many \emph{paths}, and so we measure the complexity of the vector by the cost of computing the value of a single path. This is similar to the path-sum representations of quantum circuits (\cite{DHHMNO05,Mon17}), where an amplitude is written as a signed sum over computation paths.

\begin{definition}[Explicit Vectors and Matrices]\label{def:explicit}
    Let $R$ be a real vector whose entries $R(z)$ are indexed by $z = u \in \zo^m$, or a real matrix whose entries $R(z)$ are indexed by $z = (j, u) \in \zo^m \times \zo^m$. We say that $R$ is \emph{$L$-explicit} if there are integers $0 \leq e, \ell \leq L$ and a Boolean circuit with at most $L$ gates that, on input $z$ and a string $\omega \in \zo^\ell$, outputs two bits $\nu(z, \omega)$ and $\sigma(z, \omega)$ such that for all $z$,
    \begin{equation*}
        R(z) = 2^{-e}\sum_{\omega \in \zo^\ell}\nu(z, \omega)\cdot(-1)^{\sigma(z, \omega)}.
    \end{equation*}
    Here, the gates of the circuit are $\mathsf{AND}$, $\mathsf{XOR}$ and $\mathsf{NOT}$ gates of fan-in at most two, and the circuit may use the constants $0$ and $1$. We call $\omega$ a \emph{path}, $\nu(z, \omega)\cdot(-1)^{\sigma(z, \omega)}$ its \emph{value}, and $e$ the \emph{normalization exponent}.
\end{definition}
Observe that an $L$-explicit vector or matrix is also $L'$-explicit for every $L' \geq L$, and that if we fix the row index $j$ of an $L$-explicit matrix, we obtain an $L$-explicit vector, since the circuit may use constants. To show that the matrices in our soundness proofs are explicit, we will use the following closure properties.

\begin{lemma}[Closure Properties]\label{lem:closure}
    There is an absolute constant $c_0$ such that the following hold for all real matrices of order $2^m$ with $m \geq 1$.
    \begin{enumerate}
        \item\label{item:closure-transpose} \textbf{Transpose.} If $R$ is $L$-explicit, then so is $R^\transp$.
        \item\label{item:closure-product} \textbf{Product.} If $R_1$ is $L_1$-explicit and $R_2$ is $L_2$-explicit, then $R_1R_2$ is $(L_1 + L_2 + m + c_0)$-explicit.
        \item\label{item:closure-combination} \textbf{Linear combination.} Let $R_1, \dots, R_c$ be $L'$-explicit, let $a_0, b \geq 0$ be integers, and let $a_1, \dots, a_c$ be integers with $|a_i| \leq 2^b$. Then $2^{-a_0}\sum_{i=1}^{c}a_iR_i$ is $(c_0\cdot c\cdot(L' + b + m) + a_0)$-explicit.
        \item\label{item:closure-diagonal} \textbf{Diagonal matrix.} If $R$ is a diagonal matrix with entries in $\zo$ whose diagonal is computed by a circuit with at most $L$ gates as in \cref{def:explicit}, then $R$ is $(L + c_0 m)$-explicit.
    \end{enumerate}
\end{lemma}
\begin{proof}
    We prove the four items in order, for a single sufficiently large constant $c_0$. In each case, we describe a circuit for the new matrix, and we bound its number of gates, the length of its paths and its normalization exponent.

    \paragraph{Transpose.} We use the circuit of $R$ with its two index inputs swapped, which does not change these parameters.

    \paragraph{Product.} Let $e$ and $\ell$ be the normalization exponent and the path length of $R_1$, and let $(\nu, \sigma)$ be the outputs of its circuit. Similarly, let $e', \ell'$ and $(\nu', \sigma')$ be those of $R_2$. Then, we have
    \begin{align*}
        (R_1R_2)(j, u) &= \sum_{v \in \zo^m}R_1(j, v)R_2(v, u) \\
        &= 2^{-(e + e')}\sum_{v, \omega, \omega'}\nu(j, v, \omega)\,\nu'(v, u, \omega')\cdot(-1)^{\sigma(j, v, \omega) + \sigma'(v, u, \omega')}.
    \end{align*}
    Thus, we take $(v, \omega, \omega')$ as the path, which has length $m + \ell + \ell'$, and we take $e + e'$ as the normalization exponent. The new circuit runs both circuits and outputs the $\mathsf{AND}$ of $\nu, \nu'$ and the $\mathsf{XOR}$ of $\sigma, \sigma'$, which takes two additional gates. Since the three parameters of $R_1$ and $R_2$ are at most $L_1$ and $L_2$, respectively, those of $R_1R_2$ are at most $L_1 + L_2 + m + 2$.

    \paragraph{Linear Combination.} Let $e^{(i)}$ be the normalization exponent of $R_i$ and let $e_* = \max_i e^{(i)}$. If we use the normalization exponent $e_* + a_0$, then every path of $R_i$ has to be counted with the multiplicity
    \begin{equation*}
        k_i = |a_i| \cdot 2^{e_* - e^{(i)}} \leq 2^{b + L'}
    \end{equation*}
    and with an additional sign if $a_i < 0$. To this end, the new path consists of the following three parts.
    \begin{itemize}
        \item A \emph{selector} of $\ceil{\log c}$ bits, which chooses an index $i$.
        \item A path of $R_i$, padded with zeros to the length $L'$.
        \item A \emph{counter} of $b + L' + 1$ bits, which is read as an integer.
    \end{itemize}
    The new circuit outputs $\nu = 0$ unless the selector is a valid index $i$, the padding bits are zero, and the counter is smaller than $k_i$. Otherwise, it outputs the two bits $\nu$ and $\sigma$ of the path of $R_i$, with $\sigma$ flipped if $a_i < 0$.

    It remains to bound the parameters of this representation. Running the circuits of $R_1, \dots, R_c$ takes at most $c \cdot L'$ gates, and for each index $i$, comparing the counter with the fixed integer $k_i$ and checking the padding takes $O(L' + b + 1)$ gates. Further, the $c$ indicators of whether the selector equals $i$ can be computed with $O(c)$ gates in total by a binary tree, and combining the outputs for the $c$ indices also takes $O(c)$ gates. Hence, the new circuit has $O(c \cdot (L' + b + 1))$ gates, and since $m \geq 1$, this is at most $c_0 \cdot c \cdot (L' + b + m)$ if $c_0$ is sufficiently large. The path has length $\ceil{\log c} + 2L' + b + 1$, which satisfies the same bound, and the normalization exponent is at most $L' + a_0$.

    \paragraph{Diagonal Matrix.} We use no path bits and the normalization exponent $0$. The circuit outputs $\sigma = 0$ and sets $\nu$ to the $\mathsf{AND}$ of the diagonal entry at $u$ and the indicator of $j = u$, which takes $O(m)$ additional gates.
\end{proof}

%% file: sections/verification-defs.tex
\section{Non-Interactive Classical Verification}\label{sec:verification-defs}
In this section, we define non-interactive classical verification for $\QMA$ (\cref{sec:defs}) and for $\SampBQP$ (\cref{sec:sample-defs}), and we then give two general tools for our protocols. The first one, which we use in all of our protocols, is a lemma for proving completeness simultaneously for all statements and witnesses (\cref{sec:simultaneous}). The second one, which we use in our two protocols for $\QMA$, is the amplification of $\QMA$ verifiers (\cref{sec:amplify}), whose proof we give in \cref{sec:amplify-proof}. Recall that our adversaries are non-uniform and that $\SD$ denotes the statistical distance (\cref{sec:notation}).

\subsection{Verification of $\QMA$}\label{sec:defs}
In this section, we define $\QMA$ verifiers and non-interactive classical verification protocols for them, with several copies or a single copy of the witness.

\begin{definition}[$\QMA$ Verifier]\label{def:qma}
    Let $\Lang = (\Lyes, \Lno)$ be a promise problem. A \emph{$\QMA$ verifier} for $\Lang$ is a uniform family $V = (V_x)_{x}$ of polynomial-size quantum circuits with the following form. The circuit $V_x$ applies a unitary $U_x$ to a witness register and a workspace register that is initialized to zeros, and then measures one output qubit in the standard basis and accepts if the outcome is $1$. Let $\Pi_{\mathsf{acc}}$ be the projector onto the accepting outcome. Then, we define the \emph{acceptance operator} of $V_x$ on the witness register and the acceptance probability of a \emph{witness} $\ket{\xi}$, which can be any unit vector on the witness register, as
    \begin{equation*}
        A_x = (I \otimes \bra{0\cdots0})\,U_x^\herm\,\Pi_{\mathsf{acc}}\,U_x\,(I \otimes \ket{0\cdots0}) \qquad\text{and}\qquad p_x(\xi) = \bra{\xi}A_x\ket{\xi}.
    \end{equation*}
    We require that the largest eigenvalue of $A_x$ is at least $2/3$ for all $x \in \Lyes$ and at most $1/3$ for all $x \in \Lno$. Further, we require that the gates of $V_x$ come from a fixed finite gate set that is closed under inverses and whose gates have matrix entries that can be computed to $b$ bits of precision in time $\poly(b)$.
\end{definition}

\paragraph{The Classes $\QMA$, $\BQP$ and $\QCMA$.} The class $\QMA$ consists of the promise problems that have a $\QMA$ verifier. We will also consider the following two special cases.
\begin{itemize}
    \item The class $\BQP$ corresponds to the case where the witness register is empty.
    \item The class $\QCMA$ corresponds to the case where every $x \in \Lyes$ has a standard basis state as a witness that is accepted with probability at least $2/3$. In this case, we assume without loss of generality that $V_x$ starts by copying the witness, with $\CNOT$ gates, into a register that it never uses again. Then, since the copies of distinct standard basis states are orthogonal, the standard basis states are eigenvectors of the acceptance operator $A_x$, and hence soundness against classical witnesses implies the requirement of \cref{def:qma} on the largest eigenvalue.
\end{itemize}

\paragraph{Verification Protocols.} We now define non-interactive classical verification, where the verifier runs a classical setup and publishes a public key before the statement is known, and the prover then sends a single classical proof that the verifier checks using its secret key.

\begin{definition}[Non-Interactive Classical Verification for $\QMA$]\label{def:nicv}
    Let $V$ be a $\QMA$ verifier for a promise problem $\Lang = (\Lyes, \Lno)$. A \emph{non-interactive classical verification protocol} for $V$ with $t = t(\lambda, n)$ witness copies, where $t$ is a polynomial, consists of the following algorithms.
    \begin{itemize}
        \item $\Setup(1^\lambda, 1^n)$: A classical probabilistic polynomial-time algorithm that takes the security parameter $\lambda$ and a bound $n$ on the length of the statements, and outputs a public key $\pk$ and a secret key $\sk$.
        \item $\Prove(\pk, x, \ket{\xi}^{\otimes t})$: A quantum polynomial-time algorithm that takes the public key $\pk$, a statement $x$ and $t$ copies of a witness $\ket{\xi}$, and outputs a classical proof $\pi$.
        \item $\Ver(\sk, x, \pi)$: A classical deterministic polynomial-time algorithm that takes the secret key $\sk$, a statement $x$ and a proof $\pi$, and outputs $1$ (accept) or $0$ (reject). It rejects if $\size{x} > n$ or if the proof is malformed.
    \end{itemize}
    We require the following for every polynomial $n = n(\lambda)$.

    \paragraph{Completeness.} There is a negligible function $\negl$ such that for all $\lambda$, all $x \in \Lyes$ with $\size{x} \leq n$ and all witnesses $\ket{\xi}$ with $p_x(\xi) \geq 2/3$,
    \begin{equation*}
        \Pr\left[\Ver(\sk, x, \pi) = 1 : \begin{array}{c}
            (\pk, \sk) \samp \Setup(1^\lambda, 1^n) \\
            \pi \samp \Prove(\pk, x, \ket{\xi}^{\otimes t})
        \end{array}\right] \geq 1 - \negl(\lambda).
    \end{equation*}

    \paragraph{Adaptive Soundness.} Consider the following experiment for an adversary $P^*$.
    \begin{algobox}{$\mathsf{SOUND}_{P^*}(1^\lambda)$}
    \begin{enumerate}[leftmargin=*,itemsep=2pt]
        \item The challenger samples $(\pk, \sk) \samp \Setup(1^\lambda, 1^n)$ and sends $\pk$ to the adversary $P^*$.
        \item The adversary $P^*$ outputs a statement $x$ and a proof $\pi$.
        \item The experiment outputs $1$ if $x \in \Lno$ and $\Ver(\sk, x, \pi) = 1$. Otherwise, it outputs $0$.
    \end{enumerate}
    \end{algobox}
    We require that for every QPT adversary $P^*$, there is a negligible function $\negl$ such that for all $\lambda$,
    \begin{equation*}
        \Pr[\mathsf{SOUND}_{P^*}(1^\lambda) = 1] \leq \negl(\lambda).
    \end{equation*}
\end{definition}
When the honest prover has only a single copy of the witness, we use the following variant of completeness, which gives a guarantee for every witness $\ket{\xi}$ in terms of its acceptance probability $p_x(\xi)$.

\begin{definition}[Single-Copy Verification]\label{def:single-copy}
    Let $V$ be a $\QMA$ verifier for a promise problem $\Lang = (\Lyes, \Lno)$. A \emph{single-copy non-interactive classical verification protocol} for $V$ consists of algorithms $(\Setup, \Prove, \Ver)$ with the same syntax as in \cref{def:nicv} for $t = 1$ witness copy. We require adaptive soundness as in \cref{def:nicv}, and we require the following in place of completeness.

    \paragraph{Single-Copy Completeness.} For every polynomial $n = n(\lambda)$, there is a negligible function $\negl$ such that for all $\lambda$, all $x \in \Lyes$ with $\size{x} \leq n$ and \emph{all} witnesses $\ket{\xi}$,
    \begin{equation*}
        \Pr\left[\Ver(\sk, x, \pi) = 1 : \begin{array}{c}
            (\pk, \sk) \samp \Setup(1^\lambda, 1^n) \\
            \pi \samp \Prove(\pk, x, \ket{\xi})
        \end{array}\right] \geq 2p_x(\xi) - 1 - \negl(\lambda).
    \end{equation*}
\end{definition}
Observe that this bound is close to $1$ whenever $V_x$ accepts the witness $\ket{\xi}$ with probability close to $1$. Further, for every witness with $p_x(\xi) \geq 2/3$, the bound is at least $1/3 - \negl(\lambda)$, whereas the soundness error is negligible.

Note also that the adaptive soundness experiment $\mathsf{SOUND}_{P^*}$ concerns a single proof, and we refer to \cref{sec:reuse} for provers that submit several proofs under the same key and learn the verdict of the verifier on each of them.

\subsection{The Circuit Model and Verification of $\SampBQP$}\label{sec:sample-defs}
In this section, we fix the circuit model that all of our protocols work with, and we define non-interactive classical verification for $\SampBQP$, where the goal of the verifier is to obtain a sample from the output distribution of a quantum circuit.

\begin{definition}[Circuit Model]\label{def:circuit}\label{par:circuit-model}
    A \emph{size-$n$ circuit} $C$ has $n$ wires and $n$ gates from the gate set $\{H, \Tof, I\}$, where the identity gate $I$ is used for padding. The canonical encoding of $C$ specifies its gates and the following.
    \begin{itemize}
        \item A \emph{witness register}, which consists of the first wires of $C$ and may be empty.
        \item Fixed input bits $\anc_C$ for all other wires.
        \item An \emph{output register}, which consists of the last wires of $C$.
    \end{itemize}
    For a state $\ket{\xi}$ of the witness register, we write $C\ket{\xi}$ for the final state of the circuit, and the probability that $C$ \emph{accepts} $\ket{\xi}$ is the probability that a standard basis measurement of the last wire of $C\ket{\xi}$ gives $1$. Further, if the witness register is empty, we write $\dist_C$ for the \emph{output distribution} of $C$, that is, the distribution of the outcome of a standard basis measurement of the output register.
\end{definition}
We note that real gates suffice for our purposes. Indeed, any quantum circuit can be simulated by a circuit with real gates that keeps the real and imaginary parts of the state on two branches of one additional qubit, and the gates $H$ and $\Tof$ are universal for real circuits (\cite{BV97,Shi03,Aha03}).

\paragraph{Sampling Problems.} Recall that $\SampBQP$ is the class of families $(\dist_x)_x$ of distributions for which there is a quantum polynomial-time algorithm that, given $x$ and $1^{\ceil{1/\varepsilon}}$, samples from a distribution within statistical distance $\varepsilon$ of $\dist_x$. Observe that once $x$ and $\varepsilon$ are fixed, this computation is given by a circuit $C$ with an empty witness register whose output distribution $\dist_C$ is within statistical distance $2\varepsilon$ of $\dist_x$, where the additional error $\varepsilon$ accounts for the compilation into our gate set. Therefore, in the following definition the statement is the circuit $C$ itself, and the distance between $\dist_C$ and the target distribution $\dist_x$ adds to the error of the protocol.

\begin{definition}[Non-Interactive Classical Verification for $\SampBQP$]\label{def:nicv-samp}
    A \emph{non-interactive classical verification protocol for $\SampBQP$} consists of the following algorithms.
    \begin{itemize}
        \item $\Setup(1^\lambda, 1^n, 1^{\ceil{1/\delta}})$: A classical probabilistic polynomial-time algorithm that takes the security parameter $\lambda$, the size $n$ of the circuits and an error parameter $\delta$, and outputs a public key $\pk$ and a secret key $\sk$.
        \item $\Prove(\pk, C)$: A quantum polynomial-time algorithm that takes the public key $\pk$ and a size-$n$ circuit $C$ with an empty witness register, and outputs a classical proof $\pi$.
        \item $\Ver(\sk, C, \pi)$: A classical deterministic polynomial-time algorithm that takes the secret key $\sk$, a circuit $C$ and a proof $\pi$, and outputs a pair $(v, o)$, where $v \in \zo$ is the \emph{verdict}. If $v = 1$, then $o$ is a string of the same length as the output register of $C$, and if $v = 0$, then $o = \bot$. It outputs $(0, \bot)$ if $C$ is not a size-$n$ circuit with an empty witness register or if the proof is malformed.
    \end{itemize}
    We require the following for every polynomial $n = n(\lambda)$ and every $\delta = \delta(\lambda) \in (0, 1]$ such that $1/\delta$ is bounded by a polynomial.

    \paragraph{Completeness.} There is a negligible function $\negl$ such that for all $\lambda$ and all size-$n$ circuits $C$ with an empty witness register,
    \begin{equation*}
        \Pr\left[v = 1 : \begin{array}{c}
            (\pk, \sk) \samp \Setup(1^\lambda, 1^n, 1^{\ceil{1/\delta}}) \\
            \pi \samp \Prove(\pk, C) \\
            (v, o) = \Ver(\sk, C, \pi)
        \end{array}\right] \geq 1 - \negl(\lambda).
    \end{equation*}

    \paragraph{Adaptive Soundness.} Consider the following two experiments for an adversary $P^*$.
    \begin{algobox}{$\mathsf{REAL}_{P^*}(1^\lambda)$}
    \begin{enumerate}[leftmargin=*,itemsep=2pt]
        \item The challenger samples $(\pk, \sk) \samp \Setup(1^\lambda, 1^n, 1^{\ceil{1/\delta}})$ and sends $\pk$ to the adversary $P^*$.
        \item The adversary $P^*$ outputs a circuit $C$ and a proof $\pi$.
        \item The challenger computes $(v, o) = \Ver(\sk, C, \pi)$. The experiment outputs $(C, v, o)$.
    \end{enumerate}
    \end{algobox}
    \begin{algobox}{$\mathsf{IDEAL}_{P^*}(1^\lambda)$}
    \begin{enumerate}[leftmargin=*,itemsep=2pt]
        \item The challenger samples $(\pk, \sk) \samp \Setup(1^\lambda, 1^n, 1^{\ceil{1/\delta}})$ and sends $\pk$ to the adversary $P^*$.
        \item The adversary $P^*$ outputs a circuit $C$ and a proof $\pi$.
        \item The challenger computes $(v, o) = \Ver(\sk, C, \pi)$. If $v = 1$, it samples $o^* \samp \dist_C$, and if $v = 0$, it sets $o^* = \bot$. The experiment outputs $(C, v, o^*)$.
    \end{enumerate}
    \end{algobox}
    We require that for every QPT adversary $P^*$, there is a negligible function $\negl$ such that for all $\lambda$,
    \begin{equation*}
        \SD\left(\mathsf{REAL}_{P^*}(1^\lambda),\, \mathsf{IDEAL}_{P^*}(1^\lambda)\right) \leq \delta + \negl(\lambda).
    \end{equation*}
\end{definition}
\cref{def:nicv-samp} follows the simulation-based definition of \cite{EC:CLLW22} for interactive protocols, and extends it to circuits that the prover chooses after it sees the public key. Observe that adaptive soundness, applied to the honest prover $\Prove$, also bounds the error in the output $o$ of the verifier for honestly generated proofs. However, the definition does not directly bound the distance between $o$ and $\dist_C$ conditioned on the event that the adversary $P^*$ outputs a given circuit $C$ and the verdict is $v = 1$. Indeed, this conditioning may increase the error by a factor of $1/a_C$, where $a_C$ is the probability of this event. Nevertheless, our protocol for $\SampBQP$ satisfies a stronger bound that avoids this loss in the leading term $\delta$ (see \cref{thm:samp}).

\subsection{Simultaneous Completeness}\label{sec:simultaneous}
In this section, we define a strong form of completeness, which all of our protocols satisfy, and we give a general lemma that we use to prove it. More precisely, simultaneous completeness requires that with overwhelming probability over the setup, the completeness bound holds for all admissible statements and witnesses at the same time. This is useful since the statement and the witness may depend on the published key $\pk$, whereas completeness only concerns statements and witnesses that are fixed independently of the setup.

\begin{definition}[Simultaneous Completeness]\label{def:simultaneous}
    We say that a non-interactive classical verification protocol for a $\QMA$ verifier $V$ (\cref{def:nicv}) satisfies \emph{simultaneous completeness} if for every polynomial $n = n(\lambda)$, there is a negligible function $\negl$ such that, except with probability $\negl(\lambda)$ over $(\pk, \sk) \samp \Setup(1^\lambda, 1^n)$, we have
    \begin{equation*}
        \Pr\left[\Ver(\sk, x, \pi) = 1 : \pi \samp \Prove(\pk, x, \ket{\xi}^{\otimes t})\right] \geq 1 - \negl(\lambda)
    \end{equation*}
    simultaneously for all $x \in \Lyes$ with $\size{x} \leq n$ and all witnesses $\ket{\xi}$ with $p_x(\xi) \geq 2/3$. We define the notion in the same way for the other two types of protocols, with the following changes.
    \begin{itemize}
        \item For a single-copy protocol (\cref{def:single-copy}), the lower bound is $2p_x(\xi) - 1 - \negl(\lambda)$, and it is required for all witnesses $\ket{\xi}$.
        \item For a protocol for $\SampBQP$, we require for all $n$ and $\delta$ as in \cref{def:nicv-samp} that the verdict for $\pi \samp \Prove(\pk, C)$ is $v = 1$ with probability at least $1 - \negl(\lambda)$, simultaneously for all size-$n$ circuits $C$ with an empty witness register.
    \end{itemize}
\end{definition}
Observe that simultaneous completeness implies completeness, since the exceptional setups increase the completeness error by at most a negligible amount. However, it does not follow from completeness by a union bound, since the completeness error is only negligible, while there are exponentially many statements and infinitely many quantum witnesses. Instead, we will compare the honest execution of a protocol with an ideal experiment (see \cref{def:ideal-exp}), using the following lemma.

\begin{lemma}[Simultaneous Closeness]\label{lem:simultaneous}
    Consider two experiments that start with the same setup and are then run on an input $z$ from a set of admissible inputs, such as a statement together with the description of a quantum witness. Let $K$ denote all the values sampled by the setup, and for a value $k$ of $K$ and an input $z$, let $D(k, z)$ be the trace distance between the outputs of the two experiments on the input $z$, conditioned on $K = k$. Let $\varepsilon > 0$, and suppose that for every function $z(\cdot)$, which need not be efficiently computable, the joint states of $K$ and the output in the two experiments are within trace distance $\varepsilon$ when the input is chosen as $z = z(K)$. Then,
    \begin{equation*}
        \E_{K}\left[\sup_{z} D(K, z)\right] \leq \varepsilon \qquad\text{and}\qquad \Pr_{K}\left[\sup_{z} D(K, z) > \sqrt{\varepsilon}\right] \leq \sqrt{\varepsilon}.
    \end{equation*}
\end{lemma}
\begin{proof}
    Fix any $\varepsilon' > 0$, and for every value $k$ let $z(k)$ be an input with $D(k, z(k)) \geq \sup_z D(k, z) - \varepsilon'$. Since the marginal distribution of $K$ is the same in both experiments and $K$ is classical, the trace distance between the joint states of $K$ and the output, when the input is $z(K)$, is exactly $\E_K[D(K, z(K))]$. By our assumption, this is at most $\varepsilon$, and hence $\E_K[\sup_z D(K, z)] \leq \varepsilon + \varepsilon'$. Since $\varepsilon'$ was arbitrary, the first bound follows, and the second bound then follows from Markov's inequality.
\end{proof}
When we apply this lemma, $K$ may contain values that are not part of $(\pk, \sk)$. This makes no difference for \cref{def:simultaneous}, since the acceptance probability of an honest proof depends on $K$ only through $(\pk, \sk)$.

\subsection{Amplification of $\QMA$ Verifiers}\label{sec:amplify}
In this section, we recall how to amplify a $\QMA$ verifier and how to bring it into our circuit model (\cref{def:circuit}).

The classical verifiers of our $\QMA$ protocols reject as soon as a single history test (\cref{sec:history}) fails, and so we need verification circuits that accept the witness states of the honest prover with overwhelming probability. We obtain such circuits from a $\QMA$ verifier $V$ in two ways, depending on how many copies of the witness $\ket{\xi}$ the prover has.
\begin{itemize}
    \item \emph{Parallel amplification.} When the prover has many copies of $\ket{\xi}$, we use a majority vote over $r$ independent runs of $V_x$, each of which uses a fresh copy of $\ket{\xi}$. We write $\Vpar_{x, \lambda}$ for the resulting circuit.
    \item \emph{Witness-preserving amplification.} When the prover instead has a single copy of $\ket{\xi}$, we use the amplification of Marriott and Watrous (\cite{MW05}), which runs $V_x$ and its inverse sequentially many times on the same copy. We write $\Vseq_{x, \lambda}$ for the resulting circuit.
\end{itemize}
To state the guarantee of the witness-preserving amplification, we define the \emph{spectral subspace} of the acceptance operator $A_x$ of $V_x$ (\cref{def:qma}) for an interval as the span of the eigenvectors of $A_x$ with eigenvalues in this interval. Further, since our circuits have only real gates, the amplified circuits expect, next to each copy of the witness, one additional qubit in the state
\begin{equation*}
    \ket{\varphi} = \frac{1}{\sqrt{2}}(\ket{0} - i\ket{1}),
\end{equation*}
which is used to simulate complex gates by real ones.

\begin{lemma}[Amplification]\label{lem:amplification}
    Let $V$ be a $\QMA$ verifier for a promise problem $\Lang = (\Lyes, \Lno)$. There is an algorithm that, given $x$ and $1^\lambda$, constructs in time $\poly(\size{x}, \lambda)$ two circuits $\Vpar_{x, \lambda}$ and $\Vseq_{x, \lambda}$ in the circuit model of \cref{def:circuit} with the following properties. If $x \in \Lno$, both circuits accept every state of their witness register with probability at most $1/2$. Further, for every $x$,
    \begin{enumerate}
        \item\label{item:amp-par} $\Vpar_{x, \lambda}$ accepts the state $(\ket{\xi}\ket{\varphi})^{\otimes r}$ with probability at least $1 - 2^{-\lambda}$ for every witness $\ket{\xi}$ with $p_x(\xi) \geq 2/3$, where $r = O(\lambda)$ is an odd number that depends only on $\lambda$, and
        \item\label{item:amp-seq} $\Vseq_{x, \lambda}$ accepts the state $\ket{\xi}\ket{\varphi}$ with probability at least $1 - 2^{-\lambda}$ for every witness $\ket{\xi}$ in the spectral subspace of $A_x$ for the interval $[1/2, 1]$.
    \end{enumerate}
\end{lemma}
The lemma follows from standard techniques (\cite{KSV02,MW05,BV97,Shi03,Aha03}), and we give its proof in \cref{sec:amplify-proof}. We will use the circuit $\Vpar_{x, \lambda}$ in \cref{sec:qma} and the circuit $\Vseq_{x, \lambda}$ in \cref{sec:single}.

\begin{remark}[Other Cutoffs]\label{rem:amp-cutoff}
    The cutoff $1/2$ in \cref{item:amp-seq} of \cref{lem:amplification} can be replaced by any $\zeta \in (1/3, 1]$. In more detail, given $x$, $1^\lambda$ and $\zeta$, we can construct in time $\poly(\size{x}, \lambda, (\zeta - 1/3)^{-1})$ a circuit $\Vseq_{x, \lambda, \zeta}$ that has the same properties as $\Vseq_{x, \lambda}$, with the interval $[\zeta, 1]$ in place of $[1/2, 1]$ (see \cref{sec:amplify-main}). We use this circuit only in \cref{rem:threshold}.
\end{remark}

%% file: sections/crypto-defs.tex
\section{Cryptographic Primitives}\label{sec:crypto-defs}
In this section, we define the cryptographic primitives that we use. Our measurement protocol (\cref{part:measurement}), and hence our protocols for $\QMA$ with many copies of the witness and for $\SampBQP$ (\cref{part:protocols}), only use two-round oblivious state preparation, which we define in \cref{sec:osp}. Our single-copy protocol (\cref{part:single}) additionally uses dual-mode classical commitments to qubits, which we define in \cref{sec:qcm}, and indistinguishability obfuscation and puncturable pseudorandom functions, which we recall in \cref{sec:prelim-crypto}. We note that oblivious state preparation and the commitments can both be instantiated from the subexponential hardness of learning with errors (LWE) with a polynomial modulus (\cref{thm:poly-lwe}). Throughout, all security requirements are stated with concrete bounds $(s, \varepsilon)$ as in \cref{def:concrete-security}, that is, every adversary of size at most $s(\kap)$ has advantage at most $\varepsilon(\kap)$.

\subsection{Oblivious State Preparation}\label{sec:osp}
In this section, we recall two-round oblivious state preparation, which was introduced by \cite{C:BarKhu25}. This primitive allows a classical sender to make a quantum receiver prepare a qubit in the standard basis or in the Hadamard basis, using one message in each direction and without revealing which basis is used.

\begin{definition}[Two-Round Oblivious State Preparation]\label{def:osp}
    A \emph{two-round oblivious state preparation (OSP)} scheme consists of the following algorithms, where the sender runs $\OSPSen$ and $\OSPDec$, and the receiver runs $\OSPRec$.
    \begin{itemize}
        \item $\OSPSen(1^\kap, b)$: A classical probabilistic polynomial-time algorithm that takes the security parameter and a basis bit $b \in \zo$, and outputs a sender message $\msgS$ and a secret state $\stS$.
        \item $\OSPRec(\msgS)$: A quantum polynomial-time algorithm that takes the sender message, and outputs a qubit register $\rg{O}$ and a classical reply $\msgR$.
        \item $\OSPDec(\stS, \msgR)$: A classical deterministic polynomial-time algorithm that takes the secret state and a reply, and outputs a bit $s \in \zo$.\footnote{This bit should not be confused with the bound $s(\kap)$ on the size of an adversary.} Note that it outputs a bit on \emph{every} reply.
    \end{itemize}
    We require the following.

    \paragraph{Correctness.} We say that the scheme has \emph{correctness error} $\epscorr$ if for each $b \in \zo$,
    \begin{equation*}
        \E\left[\bra{s}H^b\rho H^b\ket{s} : \begin{array}{c}
            (\msgS, \stS) \samp \OSPSen(1^\kap, b) \\
            (\rg{O}, \msgR) \samp \OSPRec(\msgS) \\
            s = \OSPDec(\stS, \msgR)
        \end{array}\right] \geq 1 - \epscorr(\kap),
    \end{equation*}
    where $\rho$ denotes the state of the register $\rg{O}$ conditioned on the classical values $\msgS$, $\stS$ and $\msgR$. Equivalently, a measurement of $\rg{O}$ in the basis $b$ gives the decoded bit $s$ with probability at least $1 - \epscorr(\kap)$.

    \paragraph{Basis Hiding.} Consider the following experiment for an adversary $\adve$ and a bit $b \in \zo$.
    \begin{algobox}{$\mathsf{BASIS\text{-}HIDE}_{\adve}(1^\kap, b)$}
    \begin{enumerate}[leftmargin=*,itemsep=2pt]
        \item The challenger samples $(\msgS, \stS) \samp \OSPSen(1^\kap, b)$ and sends $\msgS$ to the adversary $\adve$.
        \item The adversary $\adve$ outputs a bit $b'$, which is the output of the experiment.
    \end{enumerate}
    \end{algobox}
    We say that the scheme is \emph{$(s, \epsosp)$-basis hiding} if for every adversary $\adve$ of size at most $s(\kap)$,
    \begin{equation*}
        \left|\Pr[\mathsf{BASIS\text{-}HIDE}_{\adve}(1^\kap, 0) = 1] - \Pr[\mathsf{BASIS\text{-}HIDE}_{\adve}(1^\kap, 1) = 1]\right| \leq \epsosp(\kap).
    \end{equation*}
\end{definition}
Note that the definition requires nothing about the state of a dishonest receiver, or about the bit that is decoded from its reply.

Our formulation differs from that of \cite{C:BarKhu25} in two minor ways. First, they state correctness as $\E[\sqrt{p}] \geq 1 - \negl(\kap)$ for a negligible function $\negl$, where $p = \bra{s}H^b\rho H^b\ket{s}$. This implies our formulation with a negligible correctness error, since we have $p \geq 2\sqrt{p} - 1$ and hence $\E[p] \geq 2\E[\sqrt{p}] - 1 \geq 1 - 2\negl(\kap)$. Second, they allow the decoding algorithm to be probabilistic, but we can assume without loss of generality that $\OSPDec$ is deterministic, since its randomness can be included in the secret state $\stS$.

\subsection{Dual-Mode Classical Commitments to Qubits}\label{sec:qcm}
In this section, we define dual-mode classical commitments to qubits, which we use in our single-copy protocol (\cref{part:single}), and we prove a simple lemma about their openings (\cref{lem:bell-open}). Such commitments are a variant of the commitments that underlie the measurement protocol of \cite{FOCS:Mahadev18a}, which are called weak commitments to quantum states by \cite{STOC:GKNV25}. Here, a verifier publishes a commitment key, and a committer with a qubit sends a classical commitment string, which it can later open in the standard basis ($Z$) or in the Hadamard basis ($X$) with a classical opening. In our variant, a $Z$ opening can be read publicly, while reading an $X$ opening may need a secret trapdoor. Further, the commitment key is generated in one of two computationally indistinguishable modes, which we use as follows.
\begin{itemize}
    \item We use the \emph{hiding} mode for completeness. Intuitively, in this mode, the commitment string reveals almost nothing about the standard basis value of the committed qubit, since otherwise the $X$ openings could not be read correctly. Thus, an honest prover can commit to the content of a register in superposition, and up to a small error, this changes the state of the register only by a phase that the verifier can compute from the $X$ openings (\cref{sec:te-construction}).
    \item We use the \emph{binding} mode for soundness. In this mode, the commitment string determines the value of any accepted $Z$ opening.
\end{itemize}
Note that we do not require that the two openings of a cheating committer come from a single state.

\begin{definition}[Dual-Mode Classical Commitments to Qubits]\label{def:qcm}
    A \emph{dual-mode classical commitment scheme for qubits} $\Com$ consists of the following algorithms, where the verifier runs $\ComGen$ and $\ReadX$, the committer runs $\ComCommit$, $\OpenZ$ and $\OpenX$, and anyone can run $\ReadZ$, which uses only the public commitment key.
    \begin{itemize}
        \item $\ComGen(1^\kap, b)$: A classical probabilistic polynomial-time algorithm that takes the security parameter and a mode $b \in \zo$, where $b = 0$ is the \emph{binding} mode and $b = 1$ is the \emph{hiding} mode. It outputs a public commitment key $\ck$ and a secret trapdoor $\td$, where $\td$ contains $b$.
        \item $\ComCommit(\ck, \rg{A})$: A quantum polynomial-time algorithm that takes the commitment key and a qubit register $\rg{A}$, and outputs a classical commitment string $\cm$ of length $\ell_{\cm}(\kap)$ and a residual register $\rg{R}$.
        \item $\OpenZ(\ck, \cm, \rg{R})$: A quantum polynomial-time algorithm that outputs a classical $Z$ opening $\opz$.
        \item $\OpenX(\ck, \cm, \rg{R})$: A quantum polynomial-time algorithm that outputs a classical $X$ opening $\opx$.
        \item $\ReadZ(\ck, \cm, \opz)$: A classical deterministic polynomial-time algorithm that outputs a value in $\{0, 1, \bot\}$, where $\bot$ means that the opening is rejected.
        \item $\ReadX(\td, \cm, \opx)$: A classical deterministic polynomial-time algorithm that outputs a bit. By convention, it outputs $0$ in the binding mode.
    \end{itemize}
    We require the following.

    \paragraph{Correctness.} We say that the scheme has \emph{correctness error} $\epscorr$ if the following two bounds hold for each $a \in \zo$. First, in either mode, a $Z$ opening of a commitment to $\ket{a}$ is read as $a$, that is, for each $b \in \zo$,
    \begin{equation*}
        \Pr\left[\ReadZ(\ck, \cm, \opz) = a : \begin{array}{c}
            (\ck, \td) \samp \ComGen(1^\kap, b) \\
            (\cm, \rg{R}) \samp \ComCommit(\ck, \ket{a}) \\
            \opz \samp \OpenZ(\ck, \cm, \rg{R})
        \end{array}\right] \geq 1 - \epscorr(\kap).
    \end{equation*}
    Second, in the hiding mode, an $X$ opening of a commitment to $H\ket{a}$ is read as $a$, that is,
    \begin{equation*}
        \Pr\left[\ReadX(\td, \cm, \opx) = a : \begin{array}{c}
            (\ck, \td) \samp \ComGen(1^\kap, 1) \\
            (\cm, \rg{R}) \samp \ComCommit(\ck, H\ket{a}) \\
            \opx \samp \OpenX(\ck, \cm, \rg{R})
        \end{array}\right] \geq 1 - \epscorr(\kap).
    \end{equation*}

    \paragraph{Perfect Extraction.} There is a classical deterministic polynomial-time algorithm $\ComExt$ that takes the trapdoor and a commitment string, and outputs a value $\ComExt(\td, \cm) \in \{0, 1, \bot\}$, such that for every key pair $(\ck, \td)$ of the binding mode, that is, in the support of $\ComGen(1^\kap, 0)$, and all strings $\cm$ and $\opz$,
    \begin{equation*}
        \ReadZ(\ck, \cm, \opz) \neq \bot \quad\implies\quad \ReadZ(\ck, \cm, \opz) = \ComExt(\td, \cm).
    \end{equation*}

    \paragraph{Mode Hiding.} Consider the following experiment for an adversary $\adve$ and a bit $b \in \zo$.
    \begin{algobox}{$\mathsf{MODE\text{-}HIDE}_{\adve}(1^\kap, b)$}
    \begin{enumerate}[leftmargin=*,itemsep=2pt]
        \item The challenger samples $(\ck, \td) \samp \ComGen(1^\kap, b)$ and sends $\ck$ to the adversary $\adve$.
        \item The adversary $\adve$ outputs a bit $b'$, which is the output of the experiment.
    \end{enumerate}
    \end{algobox}
    We say that the scheme is \emph{$(s, \epscom)$-mode hiding} if for every adversary $\adve$ of size at most $s(\kap)$,
    \begin{equation*}
        \left|\Pr[\mathsf{MODE\text{-}HIDE}_{\adve}(1^\kap, 0) = 1] - \Pr[\mathsf{MODE\text{-}HIDE}_{\adve}(1^\kap, 1) = 1]\right| \leq \epscom(\kap).
    \end{equation*}
\end{definition}

\paragraph{Committing to Half of a Bell Pair.} In our constructions (\cref{sec:te-construction,sec:osp-com}), the commitments are always applied to one half of a Bell pair, using the following algorithm.
\begin{algobox}{$\ComBell(\ck)$}
\begin{enumerate}[leftmargin=*,itemsep=2pt]
    \item Prepare the state $\frac{1}{\sqrt{2}}(\ket{00} + \ket{11})$ on two qubit registers $\rg{Q}$ and $\rg{A}$.
    \item Run $(\cm, \rg{R}) \samp \ComCommit(\ck, \rg{A})$ and output $(\cm, \rg{Q}, \rg{R})$.
\end{enumerate}
\end{algobox}
We call the output of this algorithm a \emph{Bell commitment}. For a key pair $(\ck, \td)$, consider the following two experiments for the $Z$ basis.
\begin{enumerate}
    \item Sample $(\cm, \rg{Q}, \rg{R}) \samp \ComBell(\ck)$ and $\opz \samp \OpenZ(\ck, \cm, \rg{R})$, and measure $\rg{Q}$ in the standard basis to obtain $q$. The experiment \emph{fails} if $\ReadZ(\ck, \cm, \opz) \neq q$.
    \item Sample $a \samp \zo$, $(\cm, \rg{R}) \samp \ComCommit(\ck, \ket{a})$ and $\opz \samp \OpenZ(\ck, \cm, \rg{R})$. The experiment \emph{fails} if $\ReadZ(\ck, \cm, \opz) \neq a$.
\end{enumerate}
In the two experiments for the $X$ basis, we instead measure $\rg{Q}$ in the Hadamard basis, commit to $H\ket{a}$, and read an opening $\opx \samp \OpenX(\ck, \cm, \rg{R})$ with $\ReadX(\td, \cm, \opx)$. The following lemma says that the opening of a Bell commitment agrees with a measurement of the untouched half $\rg{Q}$ exactly as often as a commitment to a uniformly random bit is read correctly.

\begin{lemma}[Opening a Bell Commitment]\label{lem:bell-open}
    For every fixed key pair $(\ck, \td)$ and each of the two bases, the first and the second experiment fail with the same probability. Further, if the scheme has correctness error $\epscorr$ and the key pair is sampled by $\ComGen(1^\kap, b)$ for a mode $b \in \zo$, then the two experiments for the $Z$ basis fail with probability at most $\epscorr(\kap)$, and if $b = 1$, so do the two experiments for the $X$ basis.
\end{lemma}
\begin{proof}
    Observe that the measurement of the register $\rg{Q}$ commutes with the commitment algorithm $\ComCommit$ and with the opening algorithms $\OpenZ$ and $\OpenX$, since these algorithms do not act on $\rg{Q}$. Thus, we can measure $\rg{Q}$ first. Now, recall that the Bell state satisfies
    \begin{equation*}
        \frac{1}{\sqrt{2}}\sum_{a \in \zo}\ket{a}\otimes\ket{a} = \frac{1}{\sqrt{2}}\sum_{a \in \zo}H\ket{a}\otimes H\ket{a}.
    \end{equation*}
    Therefore, in both bases, the outcome of the measurement is a uniformly random bit $a$, and it leaves the register $\rg{A}$ in the state $\ket{a}$ for the standard basis and in the state $H\ket{a}$ for the Hadamard basis. Hence, for every fixed key pair, the first experiment is identical to the second one, which proves the first statement. Finally, suppose that the key pair is sampled by $\ComGen(1^\kap, b)$, where $b = 1$ for the $X$ basis. Then the correctness of the scheme bounds the failure probability of the second experiment by $\epscorr(\kap)$ for each value of the bit $a$, and by averaging the first statement over the key pair, the same bound holds for the first experiment.
\end{proof}

\subsection{Indistinguishability Obfuscation and Puncturable Pseudorandom Functions}\label{sec:prelim-crypto}
In this section, we recall indistinguishability obfuscation (\cite{C:BGIRSV01,FOCS:GGHRSW13}) and puncturable pseudorandom functions (\cite{AC:BonWat13,PKC:BoyGolIva14,CCS:KPTZ13}). In our single-copy protocol, the verifier publishes an obfuscated program that evaluates a pseudorandom function, and in the security proof (\cref{sec:te-simulation,sec:te-step}), we change this program at one input of the function at a time, by puncturing the key at this input and hardwiring the value of the function there.

\begin{definition}[Indistinguishability Obfuscation]\label{def:io}
    An \emph{indistinguishability obfuscation} scheme for classical circuits is a classical probabilistic polynomial-time algorithm $\io(1^\kap, P)$ that takes the security parameter and a classical circuit $P$, and outputs a classical circuit that computes the same function as $P$.

    \paragraph{Security.} Consider the following experiment for an adversary $\adve$, two classical circuits $P_0, P_1$ and a bit $b \in \zo$.
    \begin{algobox}{$\mathsf{IO}_{\adve}(1^\kap, P_0, P_1, b)$}
    \begin{enumerate}[leftmargin=*,itemsep=2pt]
        \item The challenger samples $\widetilde{P} \samp \io(1^\kap, P_b)$ and sends $\widetilde{P}$ to the adversary $\adve$.
        \item The adversary $\adve$ outputs a bit $b'$, which is the output of the experiment.
    \end{enumerate}
    \end{algobox}
    We say that $\io$ is \emph{$(s, \epsio)$-secure} if for every polynomial $\ell$, all sufficiently large $\kap$, all pairs of circuits $P_0, P_1$ of the same size at most $\ell(\kap)$ that compute the same function, and every adversary $\adve$ of size at most $s(\kap)$,
    \begin{equation*}
        \left|\Pr[\mathsf{IO}_{\adve}(1^\kap, P_0, P_1, 0) = 1] - \Pr[\mathsf{IO}_{\adve}(1^\kap, P_0, P_1, 1) = 1]\right| \leq \epsio(\kap).
    \end{equation*}
\end{definition}
Note that we assume perfect correctness, that is, that the obfuscated circuit computes exactly the same function as $P$, and our honest prover relies on this when it evaluates an obfuscated program coherently (\cref{sec:te}). Further, unlike the other security notions of this section, which are defined for each value of $\kap$, the security of $\io$ is only required for all sufficiently large $\kap$, where the threshold on $\kap$ may depend on the polynomial $\ell$, but not on the circuits $P_0$ and $P_1$. The latter is important since we will use the scheme $\io$ for exponentially many pairs of circuits. Accordingly, $\io$ is subexponentially secure (\cref{def:subexp}) if there is a constant $\alpha > 0$ such that $\io$ is $(p, 2^{-\kap^\alpha})$-secure for every polynomial $p$, and so $\alpha$ depends neither on $p$ nor on $\ell$.

Next, we recall puncturable pseudorandom functions, whose keys can be punctured at an input such that the function can still be evaluated at all other inputs, while its value at the punctured point remains pseudorandom.

\begin{definition}[Puncturable Pseudorandom Functions]\label{def:pprf}
    A \emph{puncturable pseudorandom function} (PRF) $F$ with input length $D = D(\kap)$ and output length $\lout = \lout(\kap)$ consists of the following classical polynomial-time algorithms.
    \begin{itemize}
        \item $\PRFGen(1^\kap)$: A probabilistic algorithm that outputs a key $K$.
        \item $F(K, a)$: A deterministic algorithm that takes a key and an input $a \in \zo^D$, and outputs a value in $\zo^{\lout}$.
        \item $\PRFPunc(K, a^*)$: A deterministic algorithm that takes a key and an input $a^* \in \zo^D$, and outputs a punctured key $K\{a^*\}$. The algorithm $F$ can also be run with a punctured key.
    \end{itemize}
    We require the following.

    \paragraph{Functionality Preservation.} For all keys $K$ in the support of $\PRFGen(1^\kap)$ and all inputs $a, a^* \in \zo^D$ with $a \neq a^*$, the punctured key $K\{a^*\} = \PRFPunc(K, a^*)$ satisfies $F(K\{a^*\}, a) = F(K, a)$.

    \paragraph{Pseudorandomness at the Punctured Point.} Consider the following experiment for an adversary $\adve$, an input $a^* \in \zo^D$ and a bit $b \in \zo$.
    \begin{algobox}{$\mathsf{PUNCTURE}_{\adve}(1^\kap, a^*, b)$}
    \begin{enumerate}[leftmargin=*,itemsep=2pt]
        \item The challenger samples $K \samp \PRFGen(1^\kap)$ and computes $K\{a^*\} = \PRFPunc(K, a^*)$.
        \item If $b = 0$, the challenger sets $z = F(K, a^*)$. If $b = 1$, it samples $z \samp \zo^{\lout}$.
        \item The adversary $\adve$ receives $(K\{a^*\}, z)$ and outputs a bit $b'$, which is the output of the experiment.
    \end{enumerate}
    \end{algobox}
    We say that the scheme is \emph{$(s, \epsprf)$-secure} if for every adversary $\adve$ of size at most $s(\kap)$ and every $a^* \in \zo^D$,
    \begin{equation*}
        \left|\Pr[\mathsf{PUNCTURE}_{\adve}(1^\kap, a^*, 0) = 1] - \Pr[\mathsf{PUNCTURE}_{\adve}(1^\kap, a^*, 1) = 1]\right| \leq \epsprf(\kap).
    \end{equation*}
\end{definition}
Note that the punctured point $a^*$ is fixed before the key is generated, which suffices for our security proof, since it goes over the inputs of $F$ one at a time in a fixed order. We will also use that the input length $D$ and the output length $\lout$ can be decreased without any loss in security, by padding all inputs, including the punctured point, with zeros and by truncating the outputs.

Finally, we note that puncturable pseudorandom functions are not an additional assumption for our single-copy protocol, which assumes dual-mode classical commitments to qubits with negligible correctness error. Indeed, such commitments imply a two-round OSP scheme with the same correctness error and the same security (\cref{lem:osp-com}), from which we construct puncturable pseudorandom functions in \cref{sec:prf} such that subexponential security is preserved (\cref{thm:osp-prg}).

%% file: sections/mp-defs.tex
\section{Definitions for the Measurement Protocol}\label{sec:mp-defs}
In this section, we define the three objects that we construct in this part: encrypted $\CCZ$ protocols (\cref{sec:eccz-def}), hidden cubic measurements (\cref{sec:hcm-def}), and reversible measurement protocols together with the notion of restricted positivity (\cref{sec:mp-def}). We then construct encrypted $\CCZ$ protocols from oblivious state preparation in \cref{sec:eccz}, hidden cubic measurements from encrypted $\CCZ$ protocols in \cref{sec:hcm}, and our measurement protocol from hidden cubic measurements in \cref{sec:mp}, and we prove the main lemma for its soundness in \cref{sec:correlation}.

\subsection{Encrypted $\CCZ$}\label{sec:eccz-def}
In this section, we define encrypted $\CCZ$ protocols, which let a prover evaluate an \emph{encrypted $\CCZ$ gate}, that is, apply the gate $\CCZ^c$ to three qubits of its choice, where the control bit $c \in \zo$ is hidden from the prover. As for the encrypted $\mathsf{CNOT}$ gate of \cite{FOCS:Mahadev18b,C:BarKhu25}, the gate is applied only up to a Pauli correction that the verifier can compute from the response of the prover. The important difference is that we require the correction to be \emph{diagonal}. Since diagonal operators commute, a prover can then apply many encrypted gates before it sends a single reply, and the verifier can combine all the corrections at the end.

\begin{definition}[Encrypted $\CCZ$]\label{def:eccz}
    An \emph{encrypted $\CCZ$ protocol} $\ECCZ$ consists of the following algorithms, where the verifier runs $\ECCZGen$ and $\ECCZDec$, and the prover runs $\ECCZApply$.
    \begin{itemize}
        \item $\ECCZGen(1^\kap, c)$: A classical probabilistic polynomial-time algorithm that takes the security parameter and a control bit $c \in \zo$, and outputs an evaluation key $\ek$ and a decoding key $\dk$, where $\dk$ contains $c$.
        \item $\ECCZApply(\ek, \rg{X})$: A quantum polynomial-time algorithm that takes the evaluation key, acts on a three-qubit register $\rg{X}$, and outputs a classical response $\resp$.
        \item $\ECCZDec(\dk, \resp)$: A classical deterministic polynomial-time algorithm that takes the decoding key and a response, and outputs a correction $e \in \Ftwo^3$. Note that it outputs a correction on \emph{every} response.
    \end{itemize}
    We define the following properties.

    \paragraph{Hiding.} Consider the following experiment for an adversary $\adve$ and a bit $c \in \zo$.
    \begin{algobox}{$\mathsf{CONTROL\text{-}HIDE}_{\adve}(1^\kap, c)$}
    \begin{enumerate}[leftmargin=*,itemsep=2pt]
        \item The challenger samples $(\ek, \dk) \samp \ECCZGen(1^\kap, c)$ and sends $\ek$ to the adversary $\adve$.
        \item The adversary $\adve$ outputs a bit $c'$, which is the output of the experiment.
    \end{enumerate}
    \end{algobox}
    We say that $\ECCZ$ is \emph{$(s, \epsgate)$-hiding} if for every adversary $\adve$ of size at most $s(\kap)$,
    \begin{equation*}
        \left|\Pr[\mathsf{CONTROL\text{-}HIDE}_{\adve}(1^\kap, 0) = 1] - \Pr[\mathsf{CONTROL\text{-}HIDE}_{\adve}(1^\kap, 1) = 1]\right| \leq \epsgate(\kap).
    \end{equation*}

    \paragraph{Correctness.} Correctness is defined relative to a family $\{\respdist_{\ek, \dk}\}$ of distributions on responses, one for each key pair, which we call the \emph{response distributions}. For a key pair $(\ek, \dk)$ with control bit $c$, the \emph{ideal evaluation} with respect to this family is the following process.
    \begin{algobox}{Ideal evaluation on a three-qubit register $\rg{X}$ under the key pair $(\ek, \dk)$}
    \begin{enumerate}[leftmargin=*,itemsep=2pt]
        \item Sample a fresh response $\resp \samp \respdist_{\ek, \dk}$, and compute the correction $e = \ECCZDec(\dk, \resp)$.
        \item Apply the unitary $Z^e\,\CCZ^c$ to the register $\rg{X}$, and output $\resp$.
    \end{enumerate}
    \end{algobox}
    Now, fix a family of response distributions, and consider the following experiment for a control bit $c \in \zo$, a bit $b \in \zo$ and an algorithm $\adve$, which may be computationally unbounded.
    \begin{algobox}{$\mathsf{GATE\text{-}EVAL}_{\adve}(1^\kap, c, b)$}
    \begin{enumerate}[leftmargin=*,itemsep=2pt]
        \item The challenger samples $(\ek, \dk) \samp \ECCZGen(1^\kap, c)$ and sends both keys to the algorithm $\adve$.
        \item The algorithm $\adve$ adaptively submits three-qubit registers $\rg{X}$ of its choice. For each of them, if $b = 0$, the challenger runs $\resp \samp \ECCZApply(\ek, \rg{X})$, and if $b = 1$, it performs the ideal evaluation on $\rg{X}$ under the key pair $(\ek, \dk)$ to obtain $\resp$. It then returns $\rg{X}$ and $\resp$ to $\adve$.
        \item The experiment outputs the keys $(\ek, \dk)$ and the output of $\adve$, which may be a quantum state.
    \end{enumerate}
    \end{algobox}
    We say that $\ECCZ$ has \emph{correctness error} $\epsgcorr$ if there is a family of response distributions with respect to which, for each $c \in \zo$, every positive integer $Q$ and every algorithm $\adve$ that submits at most $Q$ registers,
    \begin{equation*}
        \TD\left(\mathsf{GATE\text{-}EVAL}_{\adve}(1^\kap, c, 0),\, \mathsf{GATE\text{-}EVAL}_{\adve}(1^\kap, c, 1)\right) \leq Q \cdot \epsgcorr(\kap).
    \end{equation*}
\end{definition}
Note that in the correctness requirement, the inputs to the gate may depend on both keys, and the bound is on average over the key generation. Moreover, since the response distributions do not depend on the input state, the response of an ideal evaluation reveals nothing about this state, which we will need for reversibility (\cref{def:mp-properties}). To analyze honest provers, we will use correctness to replace every honest evaluation of a gate by the ideal evaluation, which leads to the following definition.

\begin{definition}[Ideal Experiment]\label{def:ideal-exp}
    Let $\ECCZ$ be an encrypted $\CCZ$ protocol. We say that another protocol \emph{evaluates encrypted $\CCZ$ gates} if its key generation samples key pairs $(\ek_j, \dk_j)$ of $\ECCZ$, and its honest quantum algorithms use each evaluation key $\ek_j$ only to run $\ECCZApply(\ek_j, \cdot)$. Now, consider an experiment that runs the honest algorithms of such a protocol, and let $\{\respdist_{\ek, \dk}\}$ be a family of response distributions. The corresponding \emph{ideal experiment} with respect to this family is the same experiment, except that every invocation of $\ECCZApply(\ek_j, \cdot)$ by the honest algorithms of the protocol is replaced by the ideal evaluation (\cref{def:eccz}) under the key pair $(\ek_j, \dk_j)$.
\end{definition}
In the ideal experiment, the correctness of hidden cubic measurements (\cref{sec:hcm}) and the correctness and reversibility of our measurement protocol (\cref{sec:mp}) will hold exactly, for every fixed key pair and every family of response distributions. Hence, the choice of the family only matters when we compare the ideal experiment with the real one, and there we always use the family from the correctness of $\ECCZ$.

\subsection{Hidden Cubic Measurements}\label{sec:hcm-def}
In this section, we define hidden cubic measurements, which let a prover apply the phase operator $U_f$ of a cubic polynomial $f$ that is chosen by the verifier and hidden from the prover, and then measure its qubits in the Hadamard basis, so that the verifier can decode the outcome from a single classical reply. We first describe the ideal measurement that such a protocol implements for the honest prover, together with two of its properties. We then define the protocols (\cref{def:hcm}) and the analogues of these two properties for cheating provers (\cref{def:hcm-properties}).

Recall from \cref{sec:notation} that a polynomial $f$ on $\Ftwo^N$ is \emph{cubic} if its degree is at most $3$ and $f(0) = 0$, that $U_f$ is the diagonal unitary with $U_f\ket{w} = (-1)^{f(w)}\ket{w}$, and that $(\Delta_d f)(w) = f(w + d) + f(w)$ is the derivative of $f$ in the direction $d \in \Ftwo^N$.

\paragraph{The Ideal Cubic Measurement.} Let $N \geq m$, and let $f$ be a cubic polynomial on $\Ftwo^N$. We call the first $m$ variables the \emph{data} variables and the remaining $N - m$ variables the \emph{auxiliary} variables. Now, let $\ket{\psi}$ be a state on $m$ data qubits, which may be entangled with a reference system. The \emph{ideal cubic measurement} of $f$ on $\ket{\psi}$ is the following process.
\begin{algobox}{Ideal cubic measurement of $f$ on $\ket{\psi}$}
\begin{enumerate}[leftmargin=*,itemsep=2pt]
    \item Adjoin $N - m$ auxiliary qubits to the data qubits to obtain the state
    \begin{equation}\label{eq:ideal-pm}
        \ket{\Psi} = \ket{\psi}\otimes\ket{+}^{\otimes (N - m)}.
    \end{equation}
    \item Apply the phase operator $U_f$, and measure all $N$ qubits in the Hadamard basis to obtain the outcome $\hat{w} \in \Ftwo^N$.
\end{enumerate}
\end{algobox}

\begin{remark}[Parities and Derivatives]\label{rem:honest-fourier}
    For a direction $d \in \Ftwo^N$, the sign $(-1)^{d \cdot \hat{w}}$ is the eigenvalue of $X^d$ that corresponds to the outcome $\hat{w}$. Hence, by \cref{eq:shift-phase}, the outcome of the ideal cubic measurement satisfies
    \begin{equation*}
        \E\left[(-1)^{d \cdot \hat{w}}\right] = \bra{\Psi}U_f X^d U_f\ket{\Psi} = \bra{\Psi}X^d U_{\Delta_d f}\ket{\Psi}.
    \end{equation*}
    In particular, the left hand side depends on $f$ only through the derivative $\Delta_d f$. The approximate analogue of this fact for efficient provers will be called \emph{derivative comparison}.
\end{remark}

\paragraph{Affine Changes of Variables.} We write the variables as $w = (u, v) \in \Ftwo^m \times \Ftwo^{N - m}$, and we let $\grp$ be the group of affine maps $w \mapsto Dw + t$ on $\Ftwo^N$ of the form
\begin{equation}\label{eq:group}
    D = \begin{pmatrix} I_m & 0 \\ C & B \end{pmatrix}, \qquad t = \begin{pmatrix} 0 \\ t_v \end{pmatrix}, \qquad\text{where } B \in \GL_{N - m}(\Ftwo),\; C \in \Ftwo^{(N - m)\times m},\; t_v \in \Ftwo^{N - m}.
\end{equation}
We denote such a map by $(D, t)$, and we note that these are exactly the invertible affine maps that fix the data variables $u$. Now, for each fixed $u$, such a map permutes the standard basis states of the auxiliary qubits, and hence the unitary $P\ket{w} = \ket{Dw + t}$ fixes the state $\ket{\Psi}$ of \cref{eq:ideal-pm}. Thus, for every $a' \in \Ftwo^N$ and the cubic polynomial $f'(w) = f(Dw + t) + a' \cdot w + f(t)$, we have, up to a sign,
\begin{equation*}
    U_{f'}\ket{\Psi} = Z^{a'}P^\herm U_f P\ket{\Psi} = Z^{a'}P^\herm U_f\ket{\Psi}.
\end{equation*}
Moreover, the unitary $Z^{a'}P^\herm$ maps each Hadamard basis state $H^{\otimes N}\ket{\hat{w}}$ to $H^{\otimes N}\ket{D^\transp\hat{w} + a'}$ up to the sign $(-1)^{t\cdot\hat{w}}$, since $P^\herm\ket{Dw + t} = \ket{w}$. Hence, replacing $f$ by $f'$ only relabels the outcome of the ideal cubic measurement by the map $\hat{w} \mapsto D^\transp\hat{w} + a'$. The analogue of this fact for arbitrary provers will be called \emph{affine covariance}.

\begin{definition}[Hidden Cubic Measurements]\label{def:hcm}
    Let $N \geq m$ be bounded by a polynomial in $\kap$. A \emph{hidden cubic measurement protocol} $\HCM$ for $N$ variables, of which $m$ are data variables, consists of the following algorithms, where the verifier runs $\HCMGen$ and $\HCMOpen$, and the prover runs $\HCMPhase$.
    \begin{itemize}
        \item $\HCMGen(1^\kap, f)$: A classical probabilistic polynomial-time algorithm that takes the security parameter and a cubic polynomial $f$ on $\Ftwo^N$, and outputs a query key $\qk$ and a decoding key $\dk$, where $\dk$ specifies a map $(\Phi, b)$ in the group $\grp$ of \cref{eq:group}.
        \item $\HCMPhase(\qk, \rg{W})$: A quantum polynomial-time algorithm, called the \emph{phase evaluation}, that takes the query key, acts on an $N$-qubit register $\rg{W}$, and outputs a classical string $\resp$, called the \emph{phase response}.
        \item $\HCMOpen(\dk, \resp)$: A classical deterministic polynomial-time algorithm that takes the decoding key and a phase response, and outputs a \emph{phase correction} $o \in \Ftwo^N$.
    \end{itemize}
    From these, we derive the following two algorithms, where the prover runs $\HCMMeas$ and the verifier runs $\HCMDec$.
    \begin{algobox}{$\HCMMeas(\qk, \rg{X})$}
    \begin{enumerate}[leftmargin=*,itemsep=2pt]
        \item Extend the register $\rg{X}$ of $m$ data qubits to an $N$-qubit register $\rg{W}$ by adjoining $N - m$ auxiliary qubits in the state $\ket{+}$.
        \item Run the phase evaluation $\resp \samp \HCMPhase(\qk, \rg{W})$.
        \item Measure $\rg{W}$ in the Hadamard basis to obtain $h \in \Ftwo^N$, and output the reply $(h, \resp)$.
    \end{enumerate}
    \end{algobox}
    \begin{algobox}{$\HCMDec(\dk, (h, \resp))$}
    \begin{enumerate}[leftmargin=*,itemsep=2pt]
        \item Compute the phase correction $o = \HCMOpen(\dk, \resp)$.
        \item Output the \emph{decoded outcome}
        \begin{equation}\label{eq:hcm-decode}
            \hat{w} = \Phi^{\invtransp}(h + o).
        \end{equation}
    \end{enumerate}
    \end{algobox}
\end{definition}
We separate the phase evaluation $\HCMPhase$ from the Hadamard basis measurement because the backward operation $\MPBwd$ of our measurement protocol (\cref{def:mp}) will run the phase evaluation a second time.

\paragraph{Provers with Flags.} We consider provers that output a bit $\flag \in \zo$, called a \emph{flag}, together with their reply, and we say that the flag is \emph{raised} if $\flag = 1$. The flag is not part of the protocol, and we use it only in the analysis to keep track of an event, for example, that the prover has chosen a particular statement and has passed the earlier tests (\cref{sec:qma}). We assume that all outputs have fixed public formats, and we treat a malformed output as the flag $\flag = 0$ with an all-zero reply. Now, for a prover $P^*$ and a cubic polynomial $f$, we consider the following experiment.
\begin{algobox}{$\mathsf{HCM\text{-}EXP}_{P^*}(1^\kap, f)$}
\begin{enumerate}[leftmargin=*,itemsep=2pt]
    \item The challenger samples $(\qk, \dk) \samp \HCMGen(1^\kap, f)$ and sends $\qk$ to the prover $P^*$.
    \item The prover $P^*$ outputs a flag $\flag$ and a reply $(h, \resp)$.
    \item The challenger computes $\hat{w} = \HCMDec(\dk, (h, \resp))$. The experiment outputs $(\flag, \hat{w})$.
\end{enumerate}
\end{algobox}
We write $(\flag, \hat{w})_f$ for the output of this experiment, and similarly $(\flag, D^\transp\hat{w} + a')_f$ when an affine map is applied to the decoded outcome. Further, for a direction $d \in \Ftwo^N$, we define the coefficient
\begin{equation}\label{eq:T-def}
    T_f^{P^*}(d) = \E\left[\flag\cdot(-1)^{d \cdot \hat{w}} : (\flag, \hat{w}) \samp \mathsf{HCM\text{-}EXP}_{P^*}(1^\kap, f)\right].
\end{equation}
We omit the superscript $P^*$ when the prover is clear from the context, and we always omit the security parameter $\kap$. Note that these coefficients are not normalized by the probability that the flag is raised, since this probability may be very small.

\begin{definition}[Properties of Hidden Cubic Measurements]\label{def:hcm-properties}
    Let $\HCM$ be a hidden cubic measurement protocol that evaluates encrypted $\CCZ$ gates (\cref{def:ideal-exp}) in its phase evaluation $\HCMPhase$, and whose keys $(\qk, \dk)$ contain the key pairs of these gates, so that the ideal experiment is defined for every fixed $(\qk, \dk)$. We define the following properties.

    \paragraph{Correctness.} We say that $\HCM$ satisfies \emph{correctness} if in the ideal experiment for a single run of $\HCMPhase$ or $\HCMMeas$, with respect to every family of response distributions, the following hold for every cubic polynomial $f$ and every key pair $(\qk, \dk)$ in the support of $\HCMGen(1^\kap, f)$.
    \begin{itemize}
        \item \emph{Phase evaluation.} The distribution of the phase response $\resp$ of $\HCMPhase(\qk, \rg{W})$ does not depend on the state of $\rg{W}$, and conditioned on $\resp$, the operator applied to $\rg{W}$ is, up to a sign,
        \begin{equation}\label{eq:phase-ideal}
            Z^{o}\,U_{f\circ(\Phi, b)}, \qquad\text{where } o = \HCMOpen(\dk, \resp)
        \end{equation}
        and $f\circ(\Phi, b)$ denotes the function $w \mapsto f(\Phi w + b)$.
        \item \emph{Decoded outcome.} For every input state of $\HCMMeas(\qk, \rg{X})$, which may be entangled with a reference system, and conditioned on any value of $\resp$, the joint state of the decoded outcome $\hat{w}$ and the reference system is the same as in the ideal cubic measurement of $f$.
    \end{itemize}

    \paragraph{Derivative Comparison.} We say that $\HCM$ satisfies \emph{$(s, \varepsilon)$-derivative comparison} if for every prover $P^*$ of size at most $s(\kap)$ with a flag, all cubic polynomials $f, f'$ and every direction $d \in \Ftwo^N$,
    \begin{equation*}
        \Delta_d f = \Delta_d f' \quad\implies\quad \left|T_f(d) - T_{f'}(d)\right| \leq \varepsilon(\kap).
    \end{equation*}

    \paragraph{Affine Covariance.} We say that $\HCM$ satisfies \emph{affine covariance} if the following holds for every prover $P^*$ with a flag, which may be computationally unbounded. For every cubic polynomial $f$, every map $(D, t) \in \grp$ and every $a' \in \Ftwo^N$, let $f'(w) = f(Dw + t) + a' \cdot w + f(t)$. Then,
    \begin{equation*}
        (\flag, \hat{w})_{f'} \eqd (\flag, D^\transp\hat{w} + a')_{f}, \qquad\text{and hence}\qquad T_{f'}(d) = (-1)^{a' \cdot d}\, T_f(Dd) \;\text{ for all } d \in \Ftwo^N.
    \end{equation*}
\end{definition}
Note that the second item of correctness follows from the first one (see \cref{sec:hcm-correctness}), and we state it separately since the correctness of our measurement protocol uses this form, whereas its reversibility uses the first item. Further, since $\Delta_0 f = 0$ for every $f$ and $T_f(0) = \Pr[\flag = 1]$, derivative comparison for the direction $d = 0$ says that the query key $\qk$ hides the polynomial $f$ from every prover of size at most $s(\kap)$, up to advantage $\varepsilon(\kap)$. Finally, affine covariance is an exact identity, and so we will prove it for exactly uniform samples (\cref{sec:notation}), where we count the sampling of a uniformly random invertible matrix as a single step of $\HCMGen$. We will account for the error of truncated rejection sampling separately in \cref{sec:corr-matrix}.

\subsection{Measurement Protocols and Restricted Positivity}\label{sec:mp-def}
In this section, we define non-interactive measurement protocols, which we simply call measurement protocols, together with their reversible variant and their soundness. In such a protocol, the prover measures its $m$-qubit state in a product basis $\theta \in \zo^m$ that is chosen by the verifier, and the verifier decodes the outcome from a single classical response. Recall from \cref{sec:notation} that the $i$-th qubit is measured in the standard basis if $\theta_i = 0$ and in the Hadamard basis if $\theta_i = 1$. Further, in a \emph{reversible} protocol, the prover can also recover its state, up to a Pauli correction, instead of measuring it. We first define the algorithms (\cref{def:mp}) and the distribution of the decoded outcome, then restricted positivity (\cref{def:restricted}), which we use to state soundness, and finally the properties of measurement protocols (\cref{def:mp-properties}).

\begin{definition}[Measurement Protocol]\label{def:mp}
    Let $N \geq m$ be bounded by a polynomial in $\kap$. A \emph{measurement protocol} $\MP$ on $m$ qubits, with a register $\rg{W}$ of $N$ qubits, consists of the following algorithms, where the verifier runs $\MPGen$ and $\MPDec$, and the prover runs $\MPFwd$ and $\MPMeas$.
    \begin{itemize}
        \item $\MPGen(1^\kap, \theta)$: A classical probabilistic polynomial-time algorithm that takes the security parameter and a product basis $\theta \in \zo^m$, and outputs a query key $\qk$ and a decoding key $\dk$.
        \item $\MPFwd(\qk, \rg{X})$: A quantum polynomial-time algorithm, called the \emph{forward operation}, that takes the query key and a register $\rg{X}$ of $m$ qubits, and outputs the $N$-qubit register $\rg{W}$ and a classical string $\fw$, called the \emph{forward string}.
        \item $\MPMeas(\qk, \rg{X})$: A quantum polynomial-time algorithm that runs $(\rg{W}, \fw) \samp \MPFwd(\qk, \rg{X})$, measures $\rg{W}$ in the standard basis to obtain $h \in \zo^N$, and outputs the response $\resp = (h, \fw)$.
        \item $\MPDec(\dk, \resp)$: A classical deterministic polynomial-time algorithm that takes the decoding key and a response, and outputs an outcome $y \in \zo^m$ or $\bot$.
    \end{itemize}
    The protocol is \emph{reversible} if it additionally has the following two algorithms, where the prover runs $\MPBwd$ and the verifier runs $\MPFrame$.
    \begin{itemize}
        \item $\MPBwd(\qk, \rg{W})$: A quantum polynomial-time algorithm, called the \emph{backward operation}, that takes the query key and the register $\rg{W}$ (in place of measuring it), and outputs a register $\rg{X}$ of $m$ qubits and two classical strings $(\bw, z)$, called the \emph{backward strings}.
        \item $\MPFrame(\dk, \fw, \bw, \phi, z)$: A classical deterministic polynomial-time algorithm that takes the decoding key, the forward and backward strings and a string $\phi \in \Ftwo^N$, which describes a phase error $Z^\phi$ on $\rg{W}$ between the forward and the backward operation, and outputs an $m$-qubit Pauli operator, called the \emph{Pauli correction}.
    \end{itemize}
\end{definition}
We note that in our protocol (\cref{sec:mp-construction}), the forward string $\fw$ is the phase response of $\HCMPhase$, and the forward operation $\MPFwd$ ends with a Hadamard gate on each qubit of $\rg{W}$. Hence, $\MPMeas$ coincides with $\HCMMeas$ (\cref{def:hcm}), which measures in the Hadamard basis, and a response $(h, \fw)$ of $\MP$ is a reply of $\HCM$.

\paragraph{The Decoded Distribution.} For a prover $P^*$ with a flag $\flag \in \zo$ (\cref{sec:hcm-def}) and a basis $\theta$, we consider the following experiment, where a malformed output is again treated as the flag $\flag = 0$ with an all-zero response.
\begin{algobox}{$\mathsf{MP\text{-}EXP}_{P^*}(1^\kap, \theta)$}
\begin{enumerate}[leftmargin=*,itemsep=2pt]
    \item The challenger samples $(\qk, \dk) \samp \MPGen(1^\kap, \theta)$ and sends $\qk$ to the prover $P^*$.
    \item The prover $P^*$ outputs a flag $\flag$ and a response $\resp$.
    \item The challenger computes $y = \MPDec(\dk, \resp)$. The experiment outputs $(\flag, y)$.
\end{enumerate}
\end{algobox}
We define the \emph{decoded distribution} $p_\theta$ of the prover $P^*$ in the basis $\theta$ by setting, for each $y \in \zo^m$,
\begin{equation}\label{eq:mp-prob}
    p_\theta(y) = \Pr\left[\flag = 1 \wedge y' = y : (\flag, y') \samp \mathsf{MP\text{-}EXP}_{P^*}(1^\kap, \theta)\right].
\end{equation}
Here, we omit $P^*$ and $\kap$ from the notation. Note that $p_\theta$ is not normalized, since its total mass is the probability that the flag is raised and the decoding algorithm $\MPDec$ does not output $\bot$.

\paragraph{Restricted Positivity.} If the honest prover holds a state $\rho$ on $m$ qubits and measures it in the product basis $\theta$, the outcome is $y$ with probability $\tr(\rho\,\Pi^\theta_y)$, where $\Pi^\theta_y$ is the projector onto the outcome $y$ in the basis $\theta$ (\cref{sec:notation}). For a cheating prover, we will require that the decoded distribution $p_\theta$ approximately has this form for all bases $\theta$ at once, with a single real symmetric matrix $W$ in place of $\rho$. However, we do not require that $W$ is a density matrix, but only that it is approximately positive on the $L$-explicit vectors of \cref{def:explicit}. Recall that each entry of such a vector is a normalized signed sum over paths, where the value of a single path is computed by a circuit with at most $L$ gates. We require positivity only for these vectors because for every such vector $r$, our soundness proof relates $r^\transp W r$ to the probability of an event, which is nonnegative (\cref{sec:mp-soundness}). In addition, we bound the sum of the absolute values of the entries of $W$, so that replacing a matrix $F$ by an explicit approximation of $F$ changes the trace $\tr(WF)$ only slightly.

\begin{definition}[Restricted Positivity]\label{def:restricted}
    We say that a real symmetric $2^m \times 2^m$ matrix $W$, with rows and columns indexed by $\zo^m$, has \emph{$(L, \varepsilon)$-restricted positivity} if
    \begin{equation*}
        \sum_{u, u' \in \zo^m}|W_{u, u'}| \leq 2^m \qquad\text{and}\qquad r^\transp W r \geq -\varepsilon \;\text{ for every $L$-explicit vector } r.
    \end{equation*}
\end{definition}
Note that every real positive semidefinite matrix $W$ of trace at most $1$ has $(L, 0)$-restricted positivity for all $L$. Indeed, the second condition is immediate, and by the Cauchy--Schwarz inequality,
\begin{equation*}
    \sum_{u, u' \in \zo^m}|W_{u, u'}| \leq 2^m\Big(\sum_{u, u' \in \zo^m}W_{u, u'}^2\Big)^{1/2} \leq 2^m\cdot\tr(W) \leq 2^m,
\end{equation*}
where the second inequality holds because the Frobenius norm of a positive semidefinite matrix is at most its trace. Note also that a real matrix suffices for the honest prover with an arbitrary state $\rho$. Indeed, since the projectors $\Pi^\theta_y$ are real and symmetric, we have $\tr(\rho\,\Pi^\theta_y) = \tr(W\,\Pi^\theta_y)$ for the entrywise real part $W = (\rho + \rho^\transp)/2$ of $\rho$, which is also positive semidefinite and has trace $1$.

\begin{definition}[Properties of Measurement Protocols]\label{def:mp-properties}
    Let $\MP$ be a reversible measurement protocol on $m$ qubits that evaluates encrypted $\CCZ$ gates (\cref{def:ideal-exp}) in its forward and backward operations, and whose keys $(\qk, \dk)$ contain the key pairs of these gates. We define the following properties.

    \paragraph{Correctness.} We say that $\MP$ satisfies \emph{correctness} if in the ideal experiment for a single run of $\MPMeas$, with respect to every family of response distributions, the following holds for every basis $\theta$, every key pair $(\qk, \dk)$ in the support of $\MPGen(1^\kap, \theta)$ and every input state $\ket{\psi}$ of $\rg{X}$, which may be entangled with a reference system. For $\resp \samp \MPMeas(\qk, \rg{X})$, the outcome $\MPDec(\dk, \resp)$ is never $\bot$, and conditioned on any value of the forward string $\fw$, the joint state of this outcome and the reference system is the same as when $\ket{\psi}$ is measured in the basis $\theta$.

    \paragraph{Soundness.} We say that $\MP$ is \emph{$(s, L, \varepsilon, \eta)$-sound} if for every prover $P^*$ of size at most $s(\kap)$ with a flag, there exists a real symmetric matrix $W$ with $(L, \varepsilon(\kap))$-restricted positivity such that
    \begin{equation}\label{eq:consistency}
        \left|p_\theta(y) - \tr(W\,\Pi^\theta_y)\right| \leq \eta(\kap) \qquad\text{for all } \theta, y \in \zo^m.
    \end{equation}
    Here, $L$ may also depend on $\kap$.

    \paragraph{Reversibility.} For a query key $\qk$, a string $\phi \in \Ftwo^N$ and a register $\rg{X}$ of $m$ qubits, consider the following process with the phase error $Z^\phi$.
    \begin{algobox}{$\mathsf{MP\text{-}REVERSE}(\qk, \phi, \rg{X})$}
    \begin{enumerate}[leftmargin=*,itemsep=2pt]
        \item Run the forward operation $(\rg{W}, \fw) \samp \MPFwd(\qk, \rg{X})$.
        \item Apply $Z^\phi$ to the register $\rg{W}$.
        \item Run the backward operation $(\rg{X}, \bw, z) \samp \MPBwd(\qk, \rg{W})$, and output the register $\rg{X}$ and the strings $(\fw, \bw, z)$.
    \end{enumerate}
    \end{algobox}
    We say that $\MP$ satisfies \emph{reversibility} if in the ideal experiment for this process, with respect to every family of response distributions, the following holds for every basis $\theta$, every key pair $(\qk, \dk)$ in the support of $\MPGen(1^\kap, \theta)$, every $\phi \in \Ftwo^N$ and every input state $\ket{\psi}$ of $\rg{X}$, which may be entangled with a reference system. The distribution of the strings $(\fw, \bw, z)$ does not depend on $\ket{\psi}$, and conditioned on these strings, the final state is, up to a global phase,
    \begin{equation*}
        (P \otimes I)\ket{\psi}, \qquad\text{where } P = \MPFrame(\dk, \fw, \bw, \phi, z).
    \end{equation*}
\end{definition}
We emphasize that the matrix $W$ in the soundness property may depend on the prover $P^*$ and on $\kap$, but not on the basis $\theta$. Further, we need the phase error $Z^\phi$ in the reversibility property for our single-copy protocol (\cref{sec:single}), where a tagged evaluation (\cref{sec:te-def}) of the register $\rg{W}$ between the two operations introduces such an error.

%% file: sections/eccz.tex
\section{Encrypted $\CCZ$ from Oblivious State Preparation}\label{sec:eccz}
In this section, we construct an encrypted $\CCZ$ protocol (\cref{def:eccz}) from any two-round oblivious state preparation (OSP) scheme (\cref{def:osp}). This protocol is the building block of our hidden cubic measurements in \cref{sec:hcm}.

\begin{theorem}[Encrypted $\CCZ$ from OSP]\label{thm:eccz}
    Suppose that there is a two-round OSP scheme with correctness error $\epscorr$ that is $(s, \epsosp)$-basis hiding. Then the protocol $\ECCZ$ that we construct from it in \cref{sec:eccz-construction} is an encrypted $\CCZ$ protocol that is $(s - 6t_{\OSP},\, 6\epsosp)$-hiding and that has correctness error $6\sqrt{\epscorr}$ with respect to the response distributions $\respdist_{\ek, \dk}$ of \cref{sec:eccz-correctness}.
\end{theorem}
Here, $t_{\OSP}$ is a polynomial that upper bounds the size of a circuit that runs the honest algorithms of the OSP scheme once (\cref{sec:notation}). Note that the theorem holds for each fixed $\kap$ separately, and so we can also apply it when its hypotheses hold only for all sufficiently large $\kap$.

Recall from \cref{def:eccz} that correctness compares the honest evaluation $\ECCZApply(\ek, \cdot)$ with the \emph{ideal evaluation}, which samples a response $\resp \samp \respdist_{\ek, \dk}$, applies the unitary $Z^e\,\CCZ^c$ for the correction $e = \ECCZDec(\dk, \resp)$, and outputs $\resp$. For our protocol $\ECCZ$, such a response consists of the replies of six honest OSP receivers and twelve uniformly random bits. We will also use the following extension to several key pairs, which says that the correctness errors simply add up.

\begin{lemma}[Correctness with Several Keys]\label{lem:eccz-many}
    Let $\ECCZ$ be the protocol of \cref{thm:eccz}, and let $Q_1, \dots, Q_J$ be positive integers. Sample control bits $c_1, \dots, c_J \in \zo$, together with any classical side information, from any joint distribution, and then sample $(\ek_j, \dk_j) \samp \ECCZGen(1^\kap, c_j)$ with independent randomness for each $j \in [J]$. Consider any computationally unbounded algorithm that is given the side information and all the keys and that invokes $\ECCZApply(\ek_j, \cdot)$ adaptively at most $Q_j$ times for each $j$. Then, replacing every invocation by the ideal evaluation under the corresponding key pair, with the response distributions $\respdist_{\ek_j, \dk_j}$ of \cref{sec:eccz-correctness}, changes the joint state of the keys and the output of the algorithm by at most $6\sqrt{\epscorr(\kap)}\cdot\sum_{j}Q_j$ in trace distance.
\end{lemma}
Finally, by instantiating the OSP scheme with \cref{thm:poly-lwe}, we obtain the following corollary.

\begin{corollary}[Encrypted $\CCZ$ from LWE]\label{cor:eccz-lwe}
    Assume the subexponential hardness of LWE with a polynomial modulus (with the parameters of \cref{thm:poly-lwe}). Then there are a constant $\alpha > 0$ and an encrypted $\CCZ$ protocol with correctness error at most $6\cdot 2^{-\kap}$ that is $(p(\kap),\, 2^{-\kap^\alpha})$-hiding for every polynomial $p$ and all sufficiently large $\kap$.
\end{corollary}

The section is organized as follows. In \cref{sec:eccz-construction}, we give our construction, which measures six qubits in hidden bases with the help of the OSP scheme. In \cref{sec:hidden-basis}, we show that each of these measurements is exactly a measurement in the hidden basis. Finally, in \cref{sec:eccz-correctness}, we prove \cref{thm:eccz,lem:eccz-many}, and we deduce \cref{cor:eccz-lwe}.

\subsection{Construction}\label{sec:eccz-construction}
In this section, we give our construction of the encrypted $\CCZ$ protocol $\ECCZ$.

\paragraph{Measuring with an OSP Qubit.} The basic step of our construction is to measure a qubit in a hidden basis with the help of an \emph{OSP qubit}, that is, the qubit that the receiver of an OSP scheme prepares. Recall that for the honest receiver, this qubit is close to the state $H^b\ket{s}$, where $b$ is the hidden basis and $s$ is the bit that $\OSPDec$ outputs (\cref{def:osp}). We say that the OSP qubit is \emph{ideal} if it is exactly in this state. Now, let $\rg{A}$ be a qubit register, which may be entangled with a reference system, and let $\rg{O}$ be an ideal OSP qubit in the state $H^b\ket{s}$ for some bits $b, s \in \zo$. Suppose that we perform a Bell measurement on $(\rg{A}, \rg{O})$, that is, we measure the commuting observables $Z \otimes Z$ and $X \otimes X$ and obtain the eigenvalues $(-1)^p$ and $(-1)^q$ for two bits $p, q \in \zo$, which we call the \emph{Bell outcomes}. We then define the \emph{decoded outcome} as
\begin{equation}\label{eq:hb-decode}
    \hat{a} = \begin{cases} s + p & \text{if } b = 0, \\ s + q & \text{if } b = 1. \end{cases}
\end{equation}
We show in \cref{lem:hidden-basis} that obtaining $\hat{a}$ in this way is equivalent to measuring $\rg{A}$ in the basis $b$, and that the other Bell outcome, which we call the \emph{unused} Bell outcome, is a uniformly random bit.

\paragraph{Applying the Gate with Hidden-Basis Measurements.} Recall that the goal is to apply $\CCZ^c$ to three qubits for a hidden control bit $c$, up to a correction $Z^e$ that can be computed with the decoding key. On a standard basis input $\ket{v}$ with $v \in \Ftwo^3$, the prover prepares two three-qubit registers $\rg{B}$ and $\rg{C}$ in a superposition of the pairs $(y, y + v)$ over all $y \in \Ftwo^3$. Then, the register $\rg{B}$ is measured in the basis $c$ and the register $\rg{C}$ in the basis $1 - c$, and we let $t$ be the outcome of the register that is measured in the standard basis. Now, observe the following.
\begin{itemize}
    \item If $c = 0$, then $t$ is the outcome of $\rg{B}$, and thus $y = t$ and the other register $\rg{C}$ holds $t + v$.
    \item If $c = 1$, then $t$ is the outcome of $\rg{C}$, and thus $y = t + v$ and the other register $\rg{B}$ holds $t + v$.
\end{itemize}
Hence, in both cases, the register that is measured in the Hadamard basis holds $t + v$, and so its outcome $z$ only contributes the phase $(-1)^{z \cdot (t + v)}$, which is linear in $v$ up to the sign $(-1)^{z \cdot t}$.

\paragraph{Choosing the Initial Phase.} We therefore choose an initial phase that is linear in $v$ when $y = t$ (for $c = 0$) and that picks up the additional phase $(-1)^{v_1v_2v_3}$ of $\CCZ$ when $y = t + v$ (for $c = 1$). This is achieved by the phase $(-1)^{v \cdot \chi(y)}$ for the map
\begin{equation*}
    \chi(y) = (y_2y_3,\; y_1y_3,\; y_1y_2),
\end{equation*}
which satisfies, for all $t, v \in \Ftwo^3$,
\begin{equation}\label{eq:chi-identity}
    v \cdot \chi(t + v) + v \cdot \chi(t) = v_1v_2v_3.
\end{equation}
Indeed, when we expand $v \cdot \chi(t + v)$, the terms with one factor from $v$ add up to $v \cdot \chi(t)$, the terms with two factors from $v$ cancel in pairs, and the term $v_1v_2v_3$ appears three times.

\paragraph{The Algorithms.} Let $(\OSPSen, \OSPRec, \OSPDec)$ be a two-round OSP scheme. In our protocol $\ECCZ$, the verifier runs the key generation $\ECCZGen$ and the decoding $\ECCZDec$, and the prover runs the evaluation $\ECCZApply$. We number the three qubits of $\rg{B}$ by the \emph{positions} $1, 2, 3$ and the three qubits of $\rg{C}$ by the positions $4, 5, 6$, and the key generation $\ECCZGen$ assigns to each position $i$ the \emph{basis} $b_i$ in which the qubit at this position is measured.

\begin{algobox}{$\ECCZGen(1^\kap, c)$}
\begin{enumerate}[leftmargin=*,itemsep=2pt]
    \item For each position $i \in [6]$, let $b_i = c$ if $i \leq 3$ and $b_i = 1 - c$ if $i \geq 4$, and sample $(\msgS^i, \stS^i) \samp \OSPSen(1^\kap, b_i)$.
    \item Output the evaluation key $\ek = (\msgS^i)_{i \in [6]}$ and the decoding key $\dk = (c, (\stS^i)_{i \in [6]})$.
\end{enumerate}
\end{algobox}

\begin{algobox}{$\ECCZApply(\ek, \rg{X})$}
\begin{enumerate}[leftmargin=*,itemsep=2pt]
    \item Apply to $\rg{X}$ the isometry
    \begin{equation}\label{eq:gadget-isometry}
        \ket{v}_{\rg{X}} \;\mapsto\; \frac{1}{\sqrt{8}}\sum_{y \in \Ftwo^3}(-1)^{v \cdot \chi(y)}\ket{v}_{\rg{X}}\ket{y}_{\rg{B}}\ket{y + v}_{\rg{C}}.
    \end{equation}
    \item For each position $i \in [6]$, run $(\rg{O}_i, \msgR^i) \samp \OSPRec(\msgS^i)$, and perform a Bell measurement on the qubit at the position $i$ and the qubit $\rg{O}_i$ to obtain the Bell outcomes $(p_i, q_i)$.
    \item Output the response $\resp = (\msgR^i, p_i, q_i)_{i \in [6]}$.
\end{enumerate}
\end{algobox}

\begin{algobox}{$\ECCZDec(\dk, \resp)$}
\begin{enumerate}[leftmargin=*,itemsep=2pt]
    \item For each position $i \in [6]$, compute $s_i = \OSPDec(\stS^i, \msgR^i)$ and the decoded outcome $\hat{a}_i$ as in \cref{eq:hb-decode}, that is, $\hat{a}_i = s_i + p_i$ if $b_i = 0$ and $\hat{a}_i = s_i + q_i$ if $b_i = 1$.
    \item If $c = 0$, let $t = (\hat{a}_1, \hat{a}_2, \hat{a}_3)$ and $z = (\hat{a}_4, \hat{a}_5, \hat{a}_6)$, and if $c = 1$, let $t = (\hat{a}_4, \hat{a}_5, \hat{a}_6)$ and $z = (\hat{a}_1, \hat{a}_2, \hat{a}_3)$, so that $t$ and $z$ are the outcomes for the bases $0$ and $1$, respectively.
    \item Output the correction $e = z + \chi(t)$.
\end{enumerate}
\end{algobox}
Observe that the isometry in \cref{eq:gadget-isometry} can be implemented efficiently, by preparing the uniform superposition in $\rg{B}$, applying three $\CCZ$ gates for the phase $(-1)^{v \cdot \chi(y)}$, and applying $\CNOT$ gates from $\rg{B}$ and $\rg{X}$ into $\rg{C}$. Note also that $\ECCZDec$, which we let output $e = 0$ on malformed responses, is deterministic and outputs a correction on every response, as required by \cref{def:eccz}, since $\OSPDec$ is deterministic and outputs a bit on every reply.

\subsection{Measuring a Qubit in a Hidden Basis}\label{sec:hidden-basis}
In this section, we show that a Bell measurement with an ideal OSP qubit, followed by the decoding in \cref{eq:hb-decode}, is exactly a measurement in the hidden basis. As in \cref{sec:eccz-construction}, we measure the qubit register $\rg{A}$ with the help of the OSP qubit $\rg{O}$, and we write $p$ and $q$ for the Bell outcomes and $\hat{a}$ for the decoded outcome.

\begin{lemma}[Hidden-Basis Measurement]\label{lem:hidden-basis}
    For every joint state of $\rg{A}$ and a reference system, if $\rg{O}$ is in the state $H^b\ket{s}$, then the joint state of the decoded outcome $\hat{a}$ and the reference system is the same as when $\rg{A}$ is measured in the basis $b$ (the standard basis if $b = 0$ and the Hadamard basis if $b = 1$) with outcome $\hat{a}$. Moreover, the unused Bell outcome, that is, $q$ if $b = 0$ and $p$ if $b = 1$, is a uniformly random bit that is independent of $\hat{a}$ and the reference system.
\end{lemma}
\begin{proof}
    The projector of the Bell measurement for the outcome $(p, q)$ is
    \begin{align*}
        &\frac{1}{4}\left(I + (-1)^p Z \otimes Z\right)\left(I + (-1)^q X \otimes X\right) \\
        &\qquad= \frac{1}{4}\left(I + (-1)^p Z \otimes Z + (-1)^q X \otimes X + (-1)^{p + q} ZX \otimes ZX\right).
    \end{align*}
    Since both registers are discarded after the measurement, the joint state of the outcome $(p, q)$ and the reference system is determined by the operator on $\rg{A}$ that we obtain by taking the expectation of this projector in the state $H^b\ket{s}$ of $\rg{O}$. Now, among the operators $Z$, $X$ and $ZX$, only $H^bZH^b$ has a nonzero expectation in the state $H^b\ket{s}$, and this expectation is $(-1)^s$. Thus, besides the identity, only the term $(-1)^p Z \otimes Z$ contributes if $b = 0$ and only the term $(-1)^q X \otimes X$ if $b = 1$, and hence, by \cref{eq:hb-decode}, the resulting operator on $\rg{A}$ is
    \begin{equation*}
        \frac{1}{4}\left(I + (-1)^{\hat{a}}H^bZH^b\right) = \frac{1}{2}H^b\ketbra{\hat{a}}H^b.
    \end{equation*}
    This operator is one half of the projector of the basis-$b$ measurement for the outcome $\hat{a}$, and it does not depend on the unused Bell outcome. Thus, the decoded outcome $\hat{a}$ and the reference system are distributed as in the basis-$b$ measurement of $\rg{A}$, and the unused Bell outcome is a uniformly random bit that is independent of both.
\end{proof}

\subsection{Proofs of Correctness and Hiding}\label{sec:eccz-correctness}
In this section, we define the response distributions of our protocol $\ECCZ$, we prove \cref{thm:eccz,lem:eccz-many}, and we deduce \cref{cor:eccz-lwe}.

\paragraph{The Response Distribution.} For a key pair $(\ek, \dk)$ with the evaluation key $\ek = (\msgS^i)_{i \in [6]}$, the response distribution $\respdist_{\ek, \dk}$ is the distribution of the output of the following procedure.
\begin{enumerate}
    \item For each position $i \in [6]$, run the honest receiver $(\rg{O}_i, \msgR^i) \samp \OSPRec(\msgS^i)$ with independent randomness, discard the qubit $\rg{O}_i$, and sample two uniformly random bits $p_i, q_i \samp \zo$.
    \item Output $\resp = (\msgR^i, p_i, q_i)_{i \in [6]}$.
\end{enumerate}
As we now show, this is exactly how the response of $\ECCZApply$ is distributed when all OSP qubits are ideal, and the evaluation then applies the gate $\CCZ^c$ up to the correction that the verifier computes.

\begin{claim}[Evaluation with Ideal OSP Qubits]\label{claim:eccz-branch}
    Fix a key pair $(\ek, \dk)$ with control bit $c$ and the six replies $(\msgR^i)_{i \in [6]}$, and suppose that each OSP qubit $\rg{O}_i$ is ideal, that is, exactly in the state $H^{b_i}\ket{s_i}$ for $s_i = \OSPDec(\stS^i, \msgR^i)$. Then, for every input state of $\rg{X}$, which may be entangled with a reference system, the twelve Bell outcomes are uniformly random, and conditioned on their values, the operation applied to $\rg{X}$ is $Z^e\,\CCZ^c$ up to a sign, where $e = \ECCZDec(\dk, \resp)$ for the response $\resp = (\msgR^i, p_i, q_i)_{i \in [6]}$.
\end{claim}
\begin{proof}
    Since each OSP qubit $\rg{O}_i$ is in a pure state, we can apply \cref{lem:hidden-basis} to the six positions one after the other, where in each application all the other registers, including $\rg{X}$, its reference system and the outcomes obtained so far, play the role of the reference system. Hence, we can equivalently consider the experiment in which each position $i$ is measured directly in its basis $b_i$ to obtain the decoded outcome $\hat{a}_i$, and in which the six unused Bell outcomes are independent and uniformly random bits. Let $t$ and $z$ be the outcomes in the standard basis and in the Hadamard basis, respectively, as in the decoding algorithm $\ECCZDec$. We now consider the two values of $c$.
    \begin{itemize}
        \item If $c = 0$, the outcome $t$ of $\rg{B}$ selects the term $y = t$ of \cref{eq:gadget-isometry}, and the outcome $z$ of $\rg{C}$ contributes the amplitude $8^{-1/2}(-1)^{z \cdot (t + v)}$.
        \item If $c = 1$, the outcome $t$ of $\rg{C}$ selects the term $y = t + v$, and the outcome $z$ of $\rg{B}$ contributes the amplitude $8^{-1/2}(-1)^{z \cdot (t + v)}$.
    \end{itemize}
    Thus, in both cases, the operator applied to $\rg{X}$ for the outcome $(t, z)$ is
    \begin{equation*}
        \ket{v} \;\mapsto\; \frac{1}{8}(-1)^{v \cdot \chi(t + cv) + z \cdot (t + v)}\ket{v} = \frac{1}{8}(-1)^{z \cdot t}\,Z^{z + \chi(t)}\,\CCZ^c\ket{v},
    \end{equation*}
    where the equality uses \cref{eq:chi-identity} when $c = 1$. Since this operator is $1/8$ times a unitary, each outcome $(t, z)$ has probability $1/64$ for every input state, and conditioned on this outcome, the operation applied to $\rg{X}$ is $Z^{z + \chi(t)}\,\CCZ^c$ up to a sign, where $z + \chi(t)$ is the correction $e$ that $\ECCZDec$ outputs. Finally, for fixed keys and replies, the map from the twelve Bell outcomes to $(t, z)$ and the six unused Bell outcomes is a bijection, and thus the twelve Bell outcomes are uniformly random.
\end{proof}

We now use \cref{claim:eccz-branch} to prove \cref{thm:eccz}.
\begin{proof}[Proof of \cref{thm:eccz}]
    We prove correctness by preparing all OSP qubits in advance and replacing each of them by an ideal one, after which every evaluation is ideal by \cref{claim:eccz-branch}, and we prove hiding by switching the bases of the six sender messages one at a time.

    \paragraph{Correctness.} Fix a control bit $c$ and a positive integer $Q$, and let $\adve$ be an algorithm that submits at most $Q$ registers in the experiment $\mathsf{GATE\text{-}EVAL}_{\adve}$ of \cref{def:eccz}. Observe that in $\mathsf{GATE\text{-}EVAL}_{\adve}(1^\kap, c, 0)$, where every evaluation is honest, the OSP receivers depend only on the evaluation key $\ek$ and act only on fresh registers. Therefore, we can assume that the OSP qubits and the replies of all $Q$ evaluations, which are $6Q$ pairs in total, are prepared right after the keys are generated. The rest of the experiment, including the adaptive choices of $\adve$, is then a fixed quantum channel that is applied to the keys and these pairs.

    Now, suppose that we replace each of the $6Q$ OSP qubits by the ideal one for the same position and reply. Observe that given the keys, the six pairs of each evaluation are independent of everything that happens before this evaluation, and so we can again prepare them during the evaluation. Hence, by \cref{claim:eccz-branch}, every evaluation is now exactly an ideal evaluation with respect to the response distribution $\respdist_{\ek, \dk}$, that is, we obtain the experiment $\mathsf{GATE\text{-}EVAL}_{\adve}(1^\kap, c, 1)$. Thus, it suffices to bound the change in the joint state of the keys and the $6Q$ pairs.

    To this end, consider one of the $6Q$ receiver executions, with position $i$, OSP qubit $\rg{O}$ and reply $\msgR$. Let $\rho$ be the state of $\rg{O}$ conditioned on the classical values $\msgS^i$, $\stS^i$ and $\msgR$, and let $\ket{\omega} = H^{b_i}\ket{\OSPDec(\stS^i, \msgR)}$ be the ideal state that replaces it. By the correctness of the OSP scheme (\cref{def:osp}), the expectation of $\bra{\omega}\rho\ket{\omega}$ over the key generation and the reply is at least $1 - \epscorr(\kap)$. Hence, since the trace distance between $\rho$ and the pure state $\ketbra{\omega}$ is at most $\sqrt{1 - \bra{\omega}\rho\ket{\omega}}$, its expectation is at most
    \begin{equation*}
        \E\left[\sqrt{1 - \bra{\omega}\rho\ket{\omega}}\right] \leq \sqrt{1 - \E\left[\bra{\omega}\rho\ket{\omega}\right]} \leq \sqrt{\epscorr(\kap)}
    \end{equation*}
    by the concavity of the square root. Further, conditioned on the keys and all the replies, the $6Q$ OSP qubits are in a product state, since the receivers use independent randomness, and the replacement does not affect the keys and the replies. Hence, when we replace the qubits one at a time, each step changes the joint state of the keys and the $6Q$ pairs by this expected trace distance, and so the total change is at most $6Q\sqrt{\epscorr(\kap)}$. Finally, the rest of the experiment is a fixed channel, which does not increase the trace distance, and therefore
    \begin{equation*}
        \TD\left(\mathsf{GATE\text{-}EVAL}_{\adve}(1^\kap, c, 0),\, \mathsf{GATE\text{-}EVAL}_{\adve}(1^\kap, c, 1)\right) \leq Q \cdot 6\sqrt{\epscorr(\kap)}.
    \end{equation*}

    \paragraph{Hiding.} Let $\adve$ be an adversary of size at most $s - 6t_{\OSP}$. Observe that the evaluation key $\ek$ consists of six independent OSP sender messages $\msgS^i$, and that switching the control bit $c$ switches the basis $b_i$ at all six positions. So, for $i \in \{0, \dots, 6\}$, let $\hyb_i$ be the experiment $\mathsf{CONTROL\text{-}HIDE}_{\adve}(1^\kap, 0)$ of \cref{def:eccz}, except that the sender messages at the first $i$ positions are sampled with the bases that these positions have for the control bit $c = 1$. Then, $\hyb_0$ is $\mathsf{CONTROL\text{-}HIDE}_{\adve}(1^\kap, 0)$ and $\hyb_6$ is $\mathsf{CONTROL\text{-}HIDE}_{\adve}(1^\kap, 1)$.

    Now, for each $i \in [6]$, the hybrids $\hyb_{i - 1}$ and $\hyb_i$ differ only in the basis of the sender message $\msgS^i$. Thus, from $\adve$ we obtain an adversary against the basis hiding of the OSP scheme that uses its challenge message as $\msgS^i$, samples the other five sender messages on its own, and runs $\adve$ on the resulting evaluation key. Since this adversary runs $\OSPSen$ five times in addition to $\adve$, its size is at most $\size{\adve} + 5t_{\OSP} \leq s$. Further, its two experiments $\mathsf{BASIS\text{-}HIDE}$, for the two bases of the position $i$, are exactly $\hyb_{i - 1}$ and $\hyb_i$. Therefore, by the basis hiding of the OSP scheme (\cref{def:osp}),
    \begin{equation*}
        \left|\Pr[\hyb_{i - 1} = 1] - \Pr[\hyb_i = 1]\right| \leq \epsosp(\kap) \qquad\text{for all } i \in [6].
    \end{equation*}
    Summing over $i$ shows that the protocol $\ECCZ$ is $(s - 6t_{\OSP},\, 6\epsosp)$-hiding.
\end{proof}

Next, we prove \cref{lem:eccz-many} by a hybrid argument over the key pairs.
\begin{proof}[Proof of \cref{lem:eccz-many}]
    By the convexity of the trace distance, it suffices to prove the bound for fixed values of the control bits $c_1, \dots, c_J$ and of the side information, which we can then hardwire into the algorithm. For $j \in \{0, \dots, J\}$, let $\hyb_j$ be the experiment in which the invocations under the first $j$ key pairs are replaced by ideal evaluations, so that $\hyb_0$ is the real experiment and every evaluation in $\hyb_J$ is ideal. We claim that for each $j \in [J]$, the joint states of the keys and the output in $\hyb_{j - 1}$ and $\hyb_j$ are within trace distance $6Q_j\sqrt{\epscorr(\kap)}$. Summing this bound over all $j \in [J]$ then proves the lemma.

    To prove the claim, we consider the following algorithm $\mathcal{B}$ in the experiment $\mathsf{GATE\text{-}EVAL}_{\mathcal{B}}$ of \cref{def:eccz} for the single key pair $(\ek_j, \dk_j)$.
    \begin{itemize}
        \item It samples all other key pairs on its own and simulates the given algorithm, where it performs ideal evaluations under the first $j - 1$ key pairs and honest evaluations under the last $J - j$ key pairs.
        \item For each invocation under the $j$-th key pair, it submits the input register in its own experiment.
        \item Finally, it outputs all the other key pairs together with the output of the simulated algorithm.
    \end{itemize}
    Then $\mathcal{B}$ submits at most $Q_j$ registers. Further, the output of $\mathsf{GATE\text{-}EVAL}_{\mathcal{B}}(1^\kap, c_j, b)$ consists of all the keys and the output of the simulated algorithm, distributed exactly as in $\hyb_{j - 1}$ if $b = 0$ and as in $\hyb_j$ if $b = 1$. Thus, the claim follows from the correctness of the protocol $\ECCZ$ with respect to the response distributions $\respdist_{\ek, \dk}$ (\cref{thm:eccz}).
\end{proof}

Finally, we deduce \cref{cor:eccz-lwe} by instantiating the OSP scheme.
\begin{proof}[Proof of \cref{cor:eccz-lwe}]
    By \cref{thm:poly-lwe}, there are a two-round OSP scheme with correctness error at most $4^{-\kap}$ and a constant $\alpha' > 0$ such that for every polynomial $p'$ and all sufficiently large $\kap$, the scheme is $(p'(\kap),\, 2^{-\kap^{\alpha'}})$-basis hiding. Let $\ECCZ$ be the protocol of \cref{thm:eccz} for this scheme, which has correctness error at most $6\sqrt{4^{-\kap}} = 6\cdot 2^{-\kap}$, and let $\alpha = \alpha'/2$. Now, fix a polynomial $p$. For all sufficiently large $\kap$, the OSP scheme is $(p + 6t_{\OSP},\, 2^{-\kap^{\alpha'}})$-basis hiding, and hence, by \cref{thm:eccz}, the protocol $\ECCZ$ is $(p,\, 6\cdot 2^{-\kap^{\alpha'}})$-hiding. Since $6\cdot 2^{-\kap^{\alpha'}} \leq 2^{-\kap^{\alpha}}$ for all sufficiently large $\kap$, the corollary follows.
\end{proof}

%% file: sections/hcm.tex
\section{Hidden Cubic Measurements from Encrypted $\CCZ$}\label{sec:hcm}
In this section, we construct a hidden cubic measurement protocol (\cref{def:hcm}) from any encrypted $\CCZ$ protocol (\cref{def:eccz}), and we prove its correctness, derivative comparison and affine covariance (\cref{def:hcm-properties}). We will build our measurement protocol from it in \cref{sec:mp}.

\begin{theorem}[Hidden Cubic Measurements]\label{thm:hcm}
    Let $\ECCZ$ be an encrypted $\CCZ$ protocol that is $(s, \epsgate)$-hiding, let $N \geq m \geq 1$, and let $S = \left(N + \binom{N}{2}\right)^3$. Then the protocol $\HCM$ that we construct from $\ECCZ$ in \cref{sec:hcm-construction} is a hidden cubic measurement protocol for $N$ variables, of which $m$ are data variables, that satisfies correctness, $(s - t_{\HCM},\, 2S\epsgate)$-derivative comparison, and, when $\HCMGen$ samples exactly uniformly (\cref{sec:notation}), affine covariance. Its query key consists of $S$ evaluation keys of $\ECCZ$, and each phase evaluation uses $\CNOT$ gates and evaluates each of these $S$ encrypted gates once.
\end{theorem}
Here, $N$ and $m$ may depend on $\kap$ as long as they are bounded by a polynomial in $\kap$, and $t_{\HCM}$ is a polynomial that upper bounds the size of a circuit that runs the honest algorithms of $\HCM$ once (\cref{sec:notation}). Note that the theorem holds for each fixed $\kap$ separately, and so we can also apply it when its hypothesis holds only for all sufficiently large $\kap$. In the analysis of our measurement protocol, we will use the following facts about the key generation $\HCMGen$.

\begin{remark}[Sampling in the Key Generation]\label{rem:hcm-keygen}
    Apart from the randomness of $\ECCZGen$, the algorithm $\HCMGen$ (\cref{sec:hcm-construction}) makes all of its random choices, and in particular samples the control bits of all $S$ encrypted gates, before it generates any key of $\ECCZ$. Moreover, it samples a map $(\Phi, b)$ from the group $\grp$ of \cref{eq:group}, and only affine covariance needs this map to be exactly uniform. Indeed, our proof of correctness works for every fixed $(\Phi, b) \in \grp$, and our proof of derivative comparison works for every distribution on $\grp$ that does not depend on $f$. Hence, these two properties also hold with truncated rejection sampling (\cref{sec:notation}), which always gives a map in $\grp$ and does not depend on $f$.
\end{remark}

Combining \cref{thm:hcm} with \cref{cor:eccz-lwe}, we obtain the following instantiation from LWE.

\begin{corollary}[Hidden Cubic Measurements from LWE]\label{cor:hcm-lwe}
    Assume the subexponential hardness of LWE with a polynomial modulus (with the parameters of \cref{thm:poly-lwe}), and let $N \geq m \geq 1$ be bounded by polynomials in $\kap$. Then there are a constant $\alpha > 0$ and a hidden cubic measurement protocol $\HCM$ for $N$ variables, of which $m$ are data variables, that evaluates the gates of an encrypted $\CCZ$ protocol with correctness error at most $6\cdot 2^{-\kap}$ and that satisfies correctness, affine covariance when $\HCMGen$ samples exactly uniformly, and $(p(\kap),\, 2^{-\kap^\alpha})$-derivative comparison for every polynomial $p$ and all sufficiently large $\kap$.
\end{corollary}
\begin{proof}
    By \cref{cor:eccz-lwe}, there are a constant $\alpha' > 0$ and an encrypted $\CCZ$ protocol $\ECCZ$ with correctness error at most $6\cdot 2^{-\kap}$ that is $(p'(\kap),\, 2^{-\kap^{\alpha'}})$-hiding for every polynomial $p'$ and all sufficiently large $\kap$. Let $\HCM$ be the protocol of \cref{thm:hcm} for $\ECCZ$, and let $\alpha = \alpha'/2$. Then, for every polynomial $p$ and all sufficiently large $\kap$, we can apply \cref{thm:hcm} with $s = p + t_{\HCM}$, and so $\HCM$ satisfies correctness, affine covariance for exactly uniform samples, and $(p,\, 2S\cdot 2^{-\kap^{\alpha'}})$-derivative comparison. Finally, since $S$ is bounded by a polynomial in $\kap$, we have $2S\cdot 2^{-\kap^{\alpha'}} \leq 2^{-\kap^{\alpha}}$ for all sufficiently large $\kap$.
\end{proof}

The rest of this section proves \cref{thm:hcm} and is organized as follows. In \cref{sec:hcm-construction}, we give the construction. We then prove correctness in \cref{sec:hcm-correctness}, derivative comparison, which is the main part of the proof, in \cref{sec:hcm-derivative}, and affine covariance in \cref{sec:hcm-covariance}.

\subsection{Construction}\label{sec:hcm-construction}
In this section, we construct the hidden cubic measurement protocol $\HCM$.

\paragraph{The Choice of Gates.} A natural approach is to use one encrypted $\CCZ$ gate for each monomial of the hidden polynomial $f$. However, to prove derivative comparison in \cref{sec:hcm-derivative}, our gates must express every cubic polynomial that is invariant under a translation as a sum of products of three linear forms that are all invariant under this translation. This fails with one gate per monomial. For example, the translation that flips $w_i$ and $w_k$ fixes the polynomial $w_i + w_k$, but it fixes neither $w_i$ nor $w_k$. Therefore, our gates are indexed by triples of linear forms of weight at most two.

\paragraph{Linear Forms and Decompositions.} Formally, we let
\begin{equation*}
    \forms = \{w_i : i \in [N]\} \cup \{w_i + w_k : 1 \leq i < k \leq N\}
\end{equation*}
be the set of linear forms of weight one and two in the variables $w \in \Ftwo^N$, and we note that $S = \size{\forms}^3$. For a triple $j \in \forms^3$, let $A_j \in \Ftwo^{3 \times N}$ be the matrix whose rows are the coefficient vectors of the three forms of $j$, so that $A_j w \in \Ftwo^3$ consists of the values of these forms at $w$, and let
\begin{equation*}
    p_j(w) = \prod_{i=1}^{3}(A_j w)_i
\end{equation*}
be the product of the three forms. A \emph{decomposition} of a cubic polynomial $g$ is a vector $c \in \Ftwo^{\forms^3}$ with $g = \sum_{j}c_j\,p_j$ as functions on $\Ftwo^N$. Observe that every cubic polynomial has a decomposition. Indeed, a cubic polynomial has no constant term by definition (\cref{sec:notation}), and every nonconstant monomial of degree at most three is the product of three of the forms $w_i$, possibly with repetitions. Further, the decompositions of $g$ form an affine subspace of $\Ftwo^{\forms^3}$, and hence a uniformly random decomposition can be sampled efficiently by Gaussian elimination.

\paragraph{The Algorithms.} Let $\ECCZ = (\ECCZGen, \ECCZApply, \ECCZDec)$ be an encrypted $\CCZ$ protocol, from which we now construct $\HCM$. Before the decomposition, the key generation $\HCMGen$ applies to $f$ a uniformly random change of variables $(\Phi, b)$ from the group $\grp$ of \cref{eq:group}, which consists of the invertible affine maps that fix the data variables, and it adds a uniformly random linear mask $a \cdot w$. We will use both of these to prove affine covariance. We call the resulting polynomial $\widetilde{f}$ the \emph{masked polynomial} of $f$, and we note that the constant $f(b)$ ensures that $\widetilde{f}(0) = 0$, so that $\widetilde{f}$ is again cubic. The key generation then encrypts a uniformly random decomposition of $\widetilde{f}$, whose randomness we will use to prove derivative comparison.

\begin{algobox}{$\HCMGen(1^\kap, f)$}
\begin{enumerate}[leftmargin=*,itemsep=2pt]
    \item Sample a uniformly random map $(\Phi, b) \samp \grp$ and a uniformly random mask $a \samp \Ftwo^N$, and compute the masked polynomial
    \begin{equation*}
        \widetilde{f}(w) = f(\Phi w + b) + f(b) + a \cdot w.
    \end{equation*}
    \item Sample a uniformly random decomposition $c \in \Ftwo^{\forms^3}$ of the masked polynomial $\widetilde{f}$.
    \item For each triple $j \in \forms^3$, sample $(\ek_j, \dk_j) \samp \ECCZGen(1^\kap, c_j)$.
    \item Output the query key $\qk = (\ek_j)_{j}$ and the decoding key $\dk = (\Phi, b, a, (\dk_j)_{j})$.
\end{enumerate}
\end{algobox}

\begin{algobox}{$\HCMPhase(\qk, \rg{W})$}
\begin{enumerate}[leftmargin=*,itemsep=2pt]
    \item For each triple $j \in \forms^3$, in a fixed order:
    \begin{enumerate}
        \item Compute the three bits $A_j w$ of the standard basis value $w$ of $\rg{W}$ into three fresh qubits, using $\CNOT$ gates.
        \item Run $\resp_j \samp \ECCZApply(\ek_j, \cdot)$ on the three fresh qubits.
        \item Uncompute the three qubits with the same $\CNOT$ gates.
    \end{enumerate}
    \item Output the phase response $\resp = (\resp_j)_{j}$.
\end{enumerate}
\end{algobox}

\begin{algobox}{$\HCMOpen(\dk, \resp)$}
\begin{enumerate}[leftmargin=*,itemsep=2pt]
    \item For each triple $j \in \forms^3$, compute the correction $e_j = \ECCZDec(\dk_j, \resp_j)$.
    \item Output the phase correction
    \begin{equation}\label{eq:hcm-open}
        o = a + \sum_{j \in \forms^3}A_j^\transp e_j.
    \end{equation}
\end{enumerate}
\end{algobox}
The remaining algorithms $\HCMMeas$ and $\HCMDec$ are derived from these as in \cref{def:hcm}, so that a reply $(h, \resp)$ is decoded as $\hat{w} = \Phi^{\invtransp}(h + o)$. Note that $\HCM$ evaluates encrypted $\CCZ$ gates in the sense of \cref{def:ideal-exp}, as required in \cref{def:hcm-properties}, since its keys contain the key pairs $(\ek_j, \dk_j)$ and the phase evaluation $\HCMPhase$ uses each key $\ek_j$ only to run $\ECCZApply(\ek_j, \cdot)$ once. Further, since $S$ is bounded by a polynomial in $\kap$, all algorithms of $\HCM$ run in polynomial time, and the last statement of \cref{thm:hcm} holds by construction.

\subsection{Proof of Correctness}\label{sec:hcm-correctness}
In this section, we prove that our construction satisfies correctness (\cref{def:hcm-properties}). We work in the ideal experiment (\cref{def:ideal-exp}) with respect to an arbitrary family of response distributions, and we fix a cubic polynomial $f$ and a key pair $(\qk, \dk)$ in the support of $\HCMGen(1^\kap, f)$. We write $\dk = (\Phi, b, a, (\dk_j)_j)$, and we let $c$ be the vector of the control bits $c_j$ that the decoding keys $\dk_j$ contain (\cref{def:eccz}), which is a decomposition of the masked polynomial $\widetilde{f}$. Following the two requirements of correctness, we first show that the phase evaluation applies $Z^o\,U_{f\circ(\Phi, b)}$ up to a sign, where $o = \HCMOpen(\dk, \resp)$ is the phase correction, and we then show that the decoding undoes both $o$ and the change of variables $(\Phi, b)$.

\paragraph{The Phase Evaluation.} In the ideal experiment, each response $\resp_j$ of $\HCMPhase(\qk, \rg{W})$ is a fresh sample from the response distribution $\respdist_{\ek_j, \dk_j}$ of its key pair $(\ek_j, \dk_j)$, and hence the distribution of $\resp$ does not depend on the state of $\rg{W}$. Now condition on $\resp$, and consider a standard basis state $\ket{w}$. For each triple $j$, the ideal evaluation applies $Z^{e_j}\,\CCZ^{c_j}$ to three qubits that hold $A_j w$, where $e_j$ is the correction computed by $\HCMOpen$. Since this operator is diagonal, the uncomputation returns the three qubits to their initial state, and hence the gate for the triple $j$ only multiplies the state by the sign $(-1)^{c_j p_j(w) + (A_j^\transp e_j)\cdot w}$. Since $c$ is a decomposition of the masked polynomial $\widetilde{f}$, by \cref{eq:hcm-open} the exponents of these signs add up to
\begin{equation*}
    \sum_{j}c_j\,p_j(w) + \Big(\sum_{j}A_j^\transp e_j\Big)\cdot w = \widetilde{f}(w) + (o + a)\cdot w = f(\Phi w + b) + f(b) + o \cdot w.
\end{equation*}
Thus, the operator applied to $\rg{W}$ is $Z^o\,U_{f\circ(\Phi, b)}$ up to the sign $(-1)^{f(b)}$, as required by \cref{eq:phase-ideal}.

\paragraph{The Decoded Outcome.} We now analyze the decoded outcome $\hat{w}$ of $\HCMMeas(\qk, \rg{X})$, again conditioned on $\resp$. Let $P$ be the permutation unitary $P\ket{w} = \ket{\Phi w + b}$. Recall from \cref{sec:hcm-def} that, since $(\Phi, b) \in \grp$, the unitary $P$ fixes the state $\ket{\Psi}$ of \cref{eq:ideal-pm}, to which the phase evaluation is applied. Further, we have $U_{f\circ(\Phi, b)} = P^\herm U_f P$, since both operators multiply $\ket{w}$ by the sign $(-1)^{f(\Phi w + b)}$. Hence, by \cref{eq:phase-ideal}, the state that $\HCMMeas$ measures in the Hadamard basis is $Z^o P^\herm U_f\ket{\Psi}$, up to a sign. Now, for every outcome $h \in \Ftwo^N$ with the decoded outcome $\hat{w} = \Phi^{\invtransp}(h + o)$, and for every $w \in \Ftwo^N$, we have
\begin{equation*}
    \bra{h}H^{\otimes N}Z^o P^\herm\ket{w} = 2^{-N/2}(-1)^{(h + o)\cdot\Phi^{-1}(w + b)} = 2^{-N/2}(-1)^{\hat{w}\cdot(w + b)} = (-1)^{\hat{w}\cdot b}\,\bra{\hat{w}}H^{\otimes N}\ket{w},
\end{equation*}
where we used that $P^\herm\ket{w} = \ket{\Phi^{-1}(w + b)}$ and that $x\cdot\Phi^{-1}y = (\Phi^{\invtransp}x)\cdot y$ for all $x, y \in \Ftwo^N$. Since the sign $(-1)^{\hat{w}\cdot b}$ does not depend on $w$, it follows by linearity that the outcome $h$ of $\HCMMeas$ leaves the reference system in the same subnormalized state, up to a sign, as the outcome $\hat{w}$ of the ideal cubic measurement of $f$. Since $h \mapsto \hat{w}$ is a bijection, we conclude that, conditioned on $\resp$, the joint state of the decoded outcome and the reference system is the same as in the ideal cubic measurement of $f$.

\subsection{Proof of Derivative Comparison}\label{sec:hcm-derivative}
In this section, we prove that our construction satisfies $(s - t_{\HCM}, 2S\epsgate)$-derivative comparison (\cref{def:hcm-properties}). Fix a prover $P^*$ of size at most $s - t_{\HCM}$ with a flag, a direction $d \in \Ftwo^N$, and two cubic polynomials $f, f'$ with $\Delta_d f = \Delta_d f'$. We need to show that $|T_f(d) - T_{f'}(d)| \leq 2S\epsgate$ for the coefficients $T_f(d) = \E[\flag\cdot(-1)^{d\cdot\hat{w}}]$ of \cref{eq:T-def}, where the expectation is over the experiment $\mathsf{HCM\text{-}EXP}_{P^*}(1^\kap, f)$.

\paragraph{Overview of the Proof.} The query key depends on the polynomial only through the hidden control bits of the gates. Thus, we would like to move from a decomposition of the masked polynomial of $f$ to one of the masked polynomial of $f'$ by changing one control bit at a time, where each change is hidden from the prover by the encrypted $\CCZ$ protocol $\ECCZ$. The obstacle is that, when we change the control bit of a gate $j$, the reduction to the hiding of $\ECCZ$ is given the evaluation key $\ek_j$ of this gate but not its decoding key $\dk_j$, which in general is needed to compute the parity $d \cdot \hat{w}$ of the decoded outcome. Therefore, we only change the control bits of gates whose corrections do not contribute to this parity. The proof has the following three steps.
\begin{enumerate}
    \item We identify a set $J$ of gates whose corrections do not contribute to the parity $d \cdot \hat{w}$ (\cref{eq:parity-sites}), namely the gates whose three linear forms are all invariant under the translation by $\tilde{d} = \Phi^{-1}d$.
    \item We show that every cubic polynomial that is invariant under the translation by $\tilde{d}$ has a decomposition that only uses the gates in $J$ (\cref{lem:invariant-sites}). As a consequence, the masked polynomials of $f$ and $f'$ have decompositions that differ only on $J$.
    \item We show that changing the control bit of a single gate in $J$ changes the expectation of $\flag\cdot(-1)^{d\cdot\hat{w}}$ by at most $2\epsgate$ (\cref{claim:hcm-hybrid}).
\end{enumerate}
We next state the lemma and the claim and deduce derivative comparison from them, and we give their proofs at the end of this section.

\paragraph{Gates That Do Not Contribute to the Parity.} In the rest of this section, except in the final averaging step of the proof of derivative comparison, we fix values $(\Phi, b, a)$ in the support of the key generation $\HCMGen$, and we write $\widetilde{f}$ and $\widetilde{f'}$ for the masked polynomials of $f$ and $f'$ for these values. Let $\tilde{d} = \Phi^{-1}d$, and let
\begin{equation*}
    J = \{j \in \forms^3 : A_j\tilde{d} = 0\}.
\end{equation*}
Then, for every reply $(h, \resp)$ and the corrections $e_j = \ECCZDec(\dk_j, \resp_j)$ of its responses, \cref{eq:hcm-decode,eq:hcm-open} give
\begin{equation}\label{eq:parity-sites}
    d\cdot\hat{w} = \tilde{d}\cdot(h + o) = \tilde{d}\cdot(h + a) + \sum_{j \notin J}(A_j\tilde{d})\cdot e_j,
\end{equation}
where we used that $d\cdot\Phi^{\invtransp}x = \tilde{d}\cdot x$ for all $x$ and that $\tilde{d}\cdot A_j^\transp e_j = (A_j\tilde{d})\cdot e_j$, which vanishes for $j \in J$. Hence, the parity $d \cdot \hat{w}$ can be computed from the reply, the values $(\Phi, b, a)$ and the decoding keys $\dk_j$ of the gates $j \notin J$ alone.

\paragraph{Decomposing Invariant Polynomials.} The following lemma shows that the gates in $J$ suffice to move between the masked polynomials of $f$ and $f'$.
\begin{lemma}[Invariant Polynomials]\label{lem:invariant-sites}
    Let $g$ be a cubic polynomial on $\Ftwo^N$ and let $\tilde{d} \in \Ftwo^N$ be such that $g(w + \tilde{d}) = g(w)$ for all $w$. Then $g$ has a decomposition that is supported on the set $J = \{j \in \forms^3 : A_j\tilde{d} = 0\}$.
\end{lemma}

\paragraph{The Hybrid Experiments.} For a vector $c \in \Ftwo^{\forms^3}$, which need not be a decomposition of any particular polynomial, we consider the following experiment, in which the values $(\Phi, b, a)$ are fixed as above and the gate keys are generated for the control bits $c$.
\begin{algobox}{$\hyb_c(1^\kap)$}
\begin{enumerate}[leftmargin=*,itemsep=2pt]
    \item The challenger samples $(\ek_j, \dk_j) \samp \ECCZGen(1^\kap, c_j)$ for each triple $j \in \forms^3$, and sends the query key $\qk = (\ek_j)_j$ to the prover $P^*$.
    \item The prover $P^*$ outputs a flag $\flag$ and a reply $(h, \resp)$.
    \item The challenger computes the decoded outcome $\hat{w} = \HCMDec(\dk, (h, \resp))$, where $\dk = (\Phi, b, a, (\dk_j)_j)$. The experiment outputs $\flag\cdot(-1)^{d\cdot\hat{w}}$.
\end{enumerate}
\end{algobox}
We write $E_c$ for the expectation of the output of $\hyb_c(1^\kap)$. Note that if $c$ is a decomposition of $\widetilde{f}$, then $E_c$ is the expectation of $\flag\cdot(-1)^{d\cdot\hat{w}}$ in the experiment $\mathsf{HCM\text{-}EXP}_{P^*}(1^\kap, f)$ conditioned on the event that $\HCMGen$ samples the values $(\Phi, b, a)$ and the decomposition $c$, and the same holds for $\widetilde{f'}$ and $f'$. The following claim is the third step of our proof.
\begin{claim}[Changing One Control Bit]\label{claim:hcm-hybrid}
    If $c, c' \in \Ftwo^{\forms^3}$ differ in exactly one triple $j^* \in J$, then $|E_c - E_{c'}| \leq 2\epsgate$.
\end{claim}

\paragraph{Completing the Proof.} We now combine \cref{lem:invariant-sites} and \cref{claim:hcm-hybrid}.
\begin{proof}[Proof of derivative comparison]
    We first relate the decompositions of the two masked polynomials. Since the masks $a \cdot w$ cancel in their sum, the polynomial $g = \widetilde{f} + \widetilde{f'}$ is given by
    \begin{equation*}
        g(w) = (f + f')(\Phi w + b) + (f + f')(b).
    \end{equation*}
    Note that $g$ is cubic, since it has degree at most three and $g(0) = 0$. Further, since $\Phi(w + \tilde{d}) + b = (\Phi w + b) + d$ and $\Delta_d(f + f') = \Delta_d f + \Delta_d f' = 0$, we have $g(w + \tilde{d}) = g(w)$ for all $w$. Hence, by \cref{lem:invariant-sites}, the polynomial $g$ has a decomposition $c^g$ that is supported on $J$. Consequently, since $\sum_j c^g_j\,p_j = g = \widetilde{f} + \widetilde{f'}$, the map $c \mapsto c + c^g$ is a bijection between the decompositions of $\widetilde{f}$ and the decompositions of $\widetilde{f'}$.

    Now let $c$ be any decomposition of $\widetilde{f}$. The vectors $c$ and $c + c^g$ differ in at most $S$ triples, all of which are in $J$. Hence, by applying \cref{claim:hcm-hybrid} to these triples one at a time, we get
    \begin{equation}\label{eq:hcm-hybrid-sum}
        \left|E_c - E_{c + c^g}\right| \leq 2S\epsgate.
    \end{equation}
    It remains to average over the key generation. In the experiment $\mathsf{HCM\text{-}EXP}_{P^*}(1^\kap, f)$, the values $(\Phi, b, a)$ are sampled as in $\HCMGen$ and $c$ is a uniformly random decomposition of $\widetilde{f}$, and in the experiment for $f'$, the values $(\Phi, b, a)$ have the same distribution. Further, since we can fix one choice of $c^g$ for each value of $(\Phi, b, a)$, independently of $c$, the bijection above shows that $c + c^g$ is a uniformly random decomposition of $\widetilde{f'}$. Therefore, averaging over these samples, we have
    \begin{equation*}
        T_f(d) = \E\left[E_c\right] \qquad\text{and}\qquad T_{f'}(d) = \E\left[E_{c + c^g}\right],
    \end{equation*}
    where both expectations are over $(\Phi, b, a)$ and $c$ as above. Since \cref{eq:hcm-hybrid-sum} holds for all values of $(\Phi, b, a)$ and $c$, we conclude that $|T_f(d) - T_{f'}(d)| \leq 2S\epsgate$.
\end{proof}

It remains to prove \cref{lem:invariant-sites} and \cref{claim:hcm-hybrid}, and we begin with the lemma.
\begin{proof}[Proof of \cref{lem:invariant-sites}]
    If $\tilde{d} = 0$, then $J = \forms^3$, and the lemma holds since every cubic polynomial has a decomposition. Otherwise, fix an index $i$ with $\tilde{d}_i = 1$. By the invariance of $g$, for all $w$ we have $g(w) = g(w + w_i\tilde{d})$. Now, the $i$-th coordinate of $w + w_i\tilde{d}$ is $0$, and for $k \neq i$ its $k$-th coordinate is the linear form $w_k + \tilde{d}_k w_i$. Each of these forms with $k \neq i$ is in $\forms$, and it vanishes at $\tilde{d}$, since $\tilde{d}_k + \tilde{d}_k\tilde{d}_i = 0$. Thus, when we substitute these coordinates into the monomials of $g$, every monomial that contains $w_i$ becomes $0$, and every other monomial becomes a product of at most three forms from $\forms$ that vanish at $\tilde{d}$. Since $g$ has no constant term, each of these products has at least one factor, and by repeating a factor where needed, we obtain a decomposition of $g$ that is supported on $J$.
\end{proof}

Finally, we prove \cref{claim:hcm-hybrid} by a reduction to the hiding of the encrypted $\CCZ$ protocol $\ECCZ$.
\begin{proof}[Proof of \cref{claim:hcm-hybrid}]
    We construct an adversary $\adve$ for the experiment $\mathsf{CONTROL\text{-}HIDE}$ of $\ECCZ$ (\cref{def:eccz}). It has the mask $a$, the vectors $\tilde{d}$ and $A_j\tilde{d}$ for all triples $j$, the triple $j^*$ and the common bits $c_j = c'_j$ for $j \neq j^*$ hardwired.
    \begin{algobox}{$\adve(\ek^*)$}
    \begin{enumerate}[leftmargin=*,itemsep=2pt]
        \item Set $\ek_{j^*} = \ek^*$, and sample $(\ek_j, \dk_j) \samp \ECCZGen(1^\kap, c_j)$ for each triple $j \neq j^*$.
        \item Run the prover $P^*$ on the query key $\qk = (\ek_j)_j$ to obtain a flag $\flag$ and a reply $(h, \resp)$.
        \item Compute the corrections $e_j = \ECCZDec(\dk_j, \resp_j)$ for $j \notin J$, and compute the parity $d\cdot\hat{w}$ by \cref{eq:parity-sites}.
        \item Let $\mathsf{val} = \flag\cdot(-1)^{d\cdot\hat{w}} \in \{-1, 0, 1\}$, and output $1$ with probability $(1 + \mathsf{val})/2$.
    \end{enumerate}
    \end{algobox}
    Note that the third step does not need the decoding key of the gate $j^*$, since $j^* \in J$. Now, when the challenge key $\ek^*$ is generated for the control bit $c_{j^*}$, all the gate keys are distributed as in $\hyb_c(1^\kap)$, so that $\mathsf{val}$ is distributed as the output of $\hyb_c(1^\kap)$, and hence $\adve$ outputs $1$ with probability $(1 + E_c)/2$. Similarly, for the control bit $c'_{j^*}$, the adversary $\adve$ outputs $1$ with probability $(1 + E_{c'})/2$. Further, besides running $P^*$ once, the adversary $\adve$ samples at most $S$ gate keys, decodes at most $S$ responses, computes one parity and samples its output bit, which costs at most as much as running the honest algorithms of $\HCM$ once. Hence, $\adve$ has size at most $(s - t_{\HCM}) + t_{\HCM} = s$. Since $\{c_{j^*}, c'_{j^*}\} = \zo$, the $(s, \epsgate)$-hiding of $\ECCZ$ gives $|E_c - E_{c'}|/2 \leq \epsgate$, which proves the claim.
\end{proof}

\subsection{Proof of Affine Covariance}\label{sec:hcm-covariance}
In this section, we prove that our construction satisfies affine covariance (\cref{def:hcm-properties}) when $\HCMGen$ samples exactly uniformly. Fix a prover $P^*$ with a flag, which may be computationally unbounded, a cubic polynomial $f$, a map $(D, t) \in \grp$ and a vector $a' \in \Ftwo^N$, and let $f'(w) = f(Dw + t) + a'\cdot w + f(t)$. Note that $f'$ is again cubic, since $f'(0) = f(t) + f(t) = 0$. Our goal is to show that the outputs of the experiment $\mathsf{HCM\text{-}EXP}_{P^*}$ for the polynomials $f'$ and $f$ satisfy $(\flag, \hat{w})_{f'} \eqd (\flag, D^\transp\hat{w} + a')_f$. Since the map $(D, t)$ and the linear term $a'\cdot w$ can be absorbed into the random values $(\Phi, b, a)$ of the key generation, we first couple the two experiments so that the prover $P^*$ receives the same query key $\qk$ in both, and we then compare how its reply is decoded.

\paragraph{Coupling the Two Experiments.} If the key generation for $f'$ samples the values $(\Phi, b, a)$, then for $f$ we use the values
\begin{equation*}
    \Phi_2 = D\Phi, \qquad b_2 = Db + t, \qquad a_2 = a + \Phi^\transp a'.
\end{equation*}
Since $\grp$ is a group and $(\Phi_2, b_2)$ is the composition of the fixed map $(D, t)$ with the uniformly random map $(\Phi, b)$, the map $(\Phi_2, b_2)$ is uniformly random in $\grp$. Further, conditioned on $(\Phi, b)$, the mask $a_2$ is the uniformly random mask $a$ plus a fixed vector, and hence it is uniformly random and independent of $(\Phi_2, b_2)$. Thus, the values $(\Phi_2, b_2, a_2)$ are distributed exactly as in the key generation for $f$. Next, the masked polynomials of $f'$ and $f$ for the respective values coincide. Indeed, in the masked polynomial of $f'$, the constants $f(t)$ and $a'\cdot b$ both appear twice and cancel, and since $a'\cdot\Phi w = (\Phi^\transp a')\cdot w$, we get
\begin{align*}
    f'(\Phi w + b) + f'(b) + a\cdot w &= f(D\Phi w + Db + t) + f(Db + t) + (a + \Phi^\transp a')\cdot w \\
    &= f(\Phi_2 w + b_2) + f(b_2) + a_2\cdot w.
\end{align*}
Therefore, we can use the same decomposition $c$ and the same gate keys $(\ek_j, \dk_j)_j$ in both experiments. Since the prover $P^*$ is only given the query key $\qk$, we can then also couple its two runs so that it outputs the same flag $\flag$ and the same reply $(h, \resp)$.

\paragraph{Comparing the Decoded Outcomes.} Now, let $\bar{o} = \sum_j A_j^\transp e_j$ be the contribution of the gates to the phase correction in \cref{eq:hcm-open}, which is the same in both experiments. Then, by \cref{eq:hcm-decode}, the decoded outcomes $\hat{w}_{f'}$ and $\hat{w}_f$ of the two experiments are
\begin{equation*}
    \hat{w}_{f'} = \Phi^{\invtransp}(h + \bar{o} + a) \qquad\text{and}\qquad \hat{w}_f = (D\Phi)^{\invtransp}(h + \bar{o} + a + \Phi^\transp a') = D^{\invtransp}(\hat{w}_{f'} + a').
\end{equation*}
Hence, $\hat{w}_{f'} = D^\transp\hat{w}_f + a'$, which proves that $(\flag, \hat{w})_{f'} \eqd (\flag, D^\transp\hat{w} + a')_f$. Finally, since $d\cdot(D^\transp\hat{w} + a') = (Dd)\cdot\hat{w} + a'\cdot d$, taking the expectation of $\flag\cdot(-1)^{d\cdot\hat{w}}$ gives $T_{f'}(d) = (-1)^{a'\cdot d}\,T_f(Dd)$ for all $d \in \Ftwo^N$. This completes the proof of affine covariance, and thus of \cref{thm:hcm}.

%% file: sections/mp.tex
\section{The Measurement Protocol from Hidden Cubic Measurements}\label{sec:mp}
In this section, we construct our measurement protocol $\MP$ (\cref{def:mp}), which is non-interactive and reversible, from hidden cubic measurements, and we prove its correctness, reversibility and soundness (\cref{def:mp-properties}).

Our protocol has the following parameters: the number $m$ of qubits, the bound $L$ on the explicitness (\cref{def:explicit}) of the vectors on which positivity is guaranteed, and the number $k \geq 4$ of \emph{calibration variables}, with which the verifier checks the response of the prover. We write $N$ for the number of variables of the underlying hidden cubic measurement, $S = \left(N + \binom{N}{2}\right)^3$ for the number of encrypted gates in one phase evaluation, and $\epsgate$ for the hiding advantage of one encrypted gate. The errors in our soundness guarantee are given in terms of
\begin{equation}\label{eq:eta-def}
    \eta = 2^{k+1}S\,\epsgate + 11\cdot 2^{-k}.
\end{equation}

\begin{theorem}[Measurement Protocol from Encrypted $\CCZ$]\label{thm:mp}
    Let $\ECCZ$ be an encrypted $\CCZ$ protocol that is $(s, \epsgate)$-hiding, and let $m, L \geq 1$ and $k \geq 4$. Then the protocol $\MP$ that we construct from $\ECCZ$ in \cref{sec:mp-construction} is a reversible measurement protocol on $m$ qubits that satisfies correctness, reversibility, and $(s - t_{\MP},\, L,\, 2^{4L + m}\eta,\, \eta)$-soundness for $\eta$ as in \cref{eq:eta-def}. Its register $\rg{W}$ has $N = \poly(m, L, k)$ qubits, and each forward or backward operation evaluates each of the $S$ encrypted $\CCZ$ gates of its query key once.
\end{theorem}
Here, $m$, $L$ and $k$ may depend on $\kap$ as long as they are bounded by a polynomial in $\kap$, so that \cref{thm:hcm} applies, and $t_{\MP}$ is a polynomial that upper bounds the size of a circuit that runs the honest algorithms of $\MP$ once (\cref{sec:notation}). Recall that soundness with these parameters means that for every prover $P^*$ of size at most $s - t_{\MP}$ with a flag (\cref{sec:hcm-def}), a single real symmetric matrix $W$ with $(L, 2^{4L + m}\eta)$-restricted positivity (\cref{def:restricted}) describes the decoded distribution $p_\theta$ of $P^*$ (\cref{eq:mp-prob}) in all bases at once, in the sense that $|p_\theta(y) - \tr(W\,\Pi^\theta_y)| \leq \eta$ for all $\theta, y \in \zo^m$.

By choosing $k$ and $\kap$ appropriately (\cref{sec:mp-inst}), we obtain \cref{cor:mp} below, which gives our measurement protocol from any subexponentially secure two-round oblivious state preparation (OSP) scheme (\cref{def:osp}) and which we use in the rest of the paper. Since the honest prover of our verification protocols uses many key pairs of $\MP$, we compare the real and the ideal execution (\cref{def:ideal-exp}) in the following experiment, for bases $\theta_1, \dots, \theta_J \in \zo^m$, positive integers $Q_1, \dots, Q_J$ and an algorithm $\adve$, which may be computationally unbounded.
\begin{algobox}{$\mathsf{MP\text{-}HONEST}_{\adve}(1^\kap, (\theta_j, Q_j)_{j \in [J]})$}
\begin{enumerate}[leftmargin=*,itemsep=2pt]
    \item For each $j \in [J]$, the challenger samples $(\qk_j, \dk_j) \samp \MPGen(1^\kap, \theta_j)$ with independent randomness, and it sends all the keys to the algorithm $\adve$.
    \item The algorithm $\adve$ adaptively requests at most $Q_j$ operations under the key pair $j$, for each $j \in [J]$. For a forward operation on a register $\rg{X}$ of its choice, the challenger runs $\MPFwd(\qk_j, \rg{X})$, and for a backward operation on a register $\rg{W}$ of its choice, it runs $\MPBwd(\qk_j, \rg{W})$. In both cases, it returns the outputs to $\adve$.
    \item The experiment outputs all the keys and the output of $\adve$.
\end{enumerate}
\end{algobox}

\begin{corollary}[Measurement Protocol from OSP]\label{cor:mp}
    Let $m(\lambda), L(\lambda)$ be positive integers and $E(\lambda) > 0$, all bounded by polynomials. Assume that there is a subexponentially secure two-round OSP scheme with negligible correctness error. Then there are a function $\kap(\lambda) \geq \lambda$ that is bounded by a polynomial and a reversible measurement protocol $\MP$ on $m$ qubits, run with the security parameter $\kap(\lambda)$, with the following properties.
    \begin{enumerate}
        \item\label{item:mp-honest} \textbf{Honest operations.} $\MP$ satisfies correctness and reversibility. Further, there is a family of response distributions (\cref{def:eccz}) for the encrypted $\CCZ$ gates of $\MP$ such that for every polynomial $q$, there is a negligible function $\varepsilon$ with the following property. For all bases $\theta_1, \dots, \theta_J$, all positive integers $Q_1, \dots, Q_J$ with $\sum_{j}Q_j \leq q(\lambda)$ and every algorithm $\adve$, the outputs of the experiment $\mathsf{MP\text{-}HONEST}_{\adve}$ with the security parameter $\kap(\lambda)$ and of the corresponding ideal experiment with respect to this family are within trace distance $\varepsilon(\lambda)$. The same holds if the bases, together with any classical side information that is given to $\adve$ and included in the output, are sampled from any joint distribution.
        \item\label{item:mp-sound} \textbf{Soundness.} For every polynomial $p$ and all sufficiently large $\lambda$, $\MP$ is $(p(\lambda), L, 2^{-E}, 2^{-E})$-sound. That is, for every prover $P^*$ of size at most $p(\lambda)$ with a flag, there is a real symmetric matrix $W$ with $(L, 2^{-E})$-restricted positivity such that
        \begin{equation}\label{eq:consistency-cor}
            \left|p_\theta(y) - \tr(W\,\Pi^\theta_y)\right| \leq 2^{-E} \qquad\text{for all } \theta, y \in \zo^m.
        \end{equation}
    \end{enumerate}
\end{corollary}

\begin{corollary}[Measurement Protocol from LWE]\label{cor:mp-lwe}
    Let $m(\lambda)$, $L(\lambda)$ and $E(\lambda)$ be as in \cref{cor:mp}, and assume the subexponential hardness of LWE with a polynomial modulus (with the parameters of \cref{thm:poly-lwe}). Then there are a function $\kap(\lambda) \geq \lambda$ that is bounded by a polynomial and a reversible measurement protocol $\MP$ on $m$ qubits, run with the security parameter $\kap(\lambda)$, that satisfies \cref{item:mp-honest,item:mp-sound} of \cref{cor:mp}.
\end{corollary}
From now on, when the measurement protocol of \cref{cor:mp} is used inside a protocol with security parameter $\lambda$, we write $\MPGen(1^\lambda, \theta)$ to mean $\MPGen(1^{\kap(\lambda)}, \theta)$.

The rest of this section is organized as follows. In \cref{sec:mp-construction}, we give the construction of $\MP$, and in \cref{sec:mp-correctness}, we prove its correctness and reversibility. Then, in \cref{sec:mp-soundness}, we state our main lemma, the \emph{correlation lemma} (\cref{lem:correlation}), and we show that it implies soundness, which completes the proof of \cref{thm:mp}. We prove the correlation lemma in \cref{sec:correlation}, and we prove the second lemma of the soundness proof, which writes explicit vectors as cubic phases (\cref{lem:explicit-cubic}), in \cref{sec:mp-explicit}. Finally, in \cref{sec:mp-inst}, we choose the parameters and prove \cref{cor:mp,cor:mp-lwe}.

\subsection{Construction}\label{sec:mp-construction}
In this section, we give the construction of our measurement protocol $\MP$. We first describe how the basis $\theta$ is encoded into a cubic polynomial and how the verifier checks the response of the prover, and we then give the algorithms of $\MP$.

\paragraph{Encoding the Basis.} Recall that a hidden cubic measurement (\cref{def:hcm}) ends with a Hadamard basis measurement of all qubits. Thus, for a position $i$ with $\theta_i = 1$, we can simply use the decoded outcome $\hat{u}_i$ of the $i$-th data qubit. For a position $i$ with $\theta_i = 0$, on the other hand, we couple the data variable $u_i$ to an auxiliary variable $x_i$ by the phase $(-1)^{u_ix_i}$. Since $HZ^{u_i}\ket{+} = \ket{u_i}$, the Hadamard basis outcome of the auxiliary qubit is then the standard basis value $u_i$. Therefore, the basis $\theta$ is encoded by the \emph{measurement polynomial}
\begin{equation*}
    f_\theta(u, x) = \sum_{i\,:\,\theta_i = 0}u_ix_i.
\end{equation*}

\paragraph{Variables and Labels.} Let $m' = \max\{m, 3L + 1\}$, where the bound $3L + 1$ will be needed in \cref{lem:explicit-cubic}. Besides the $m$ data variables $u$, the protocol uses a vector $x$ of $m'$ auxiliary variables, which contains the variables $x_i$ above, and a vector $\varrho$ of $k$ calibration variables. We write
\begin{equation*}
    V = (u, x, \varrho) \in \Ftwo^{n_0}, \qquad\text{where } n_0 = m + m' + k,
\end{equation*}
and we split the index set $\indset = [n_0]$ into the three blocks $\indset_U, \indset_X, \indset_R$ of the variables $u$, $x$ and $\varrho$. Now, let
\begin{equation*}
    \mon(V) = \left((V_i)_{i \in \indset},\, (V_iV_j)_{i < j \in \indset}\right)
\end{equation*}
be the vector of all monomials of degree one and two. We index its entries by the set $\labels$ of \emph{labels}, where a label is an index $i \in \indset$ or a pair $ij$ with $i < j \in \indset$, and for every label there is one \emph{label variable} $\ell_i$ or $\ell_{ij}$. We write $\ell \in \Ftwo^{\labels}$ for the vector of all label variables. Further, we say that a label is \emph{supported} on a set $\indset' \subseteq \indset$ if all of its indices are in $\indset'$, and that a vector in $\Ftwo^{\labels}$ is supported on $\indset'$ if it is zero at all labels that are not supported on $\indset'$.

Finally, there is one \emph{spare} variable $x_0$. Thus, in total, the hidden cubic measurement has $N = n_0 + 1 + \size{\labels}$ variables, of which the $m$ variables $u$ are the data variables and all others are auxiliary, and we write the variables and the decoded outcome as
\begin{equation*}
    w = (u, x_0, x, \varrho, \ell) \qquad\text{and}\qquad \hat{w} = (\hat{u}, \hat{x}_0, \hat{x}, \hat{\varrho}, \hat{\ell}).
\end{equation*}

\paragraph{The Calibration Check.} The verifier adds to the measurement polynomial $f_\theta$ the \emph{calibration polynomial}
\begin{equation*}
    \Cal(\varrho, \ell) = \sum_{i \in \indset_R}\ell_i\,V_i + \sum_{i < j \in \indset_R}\ell_{ij}\,V_iV_j,
\end{equation*}
where we recall that the variables $V_i$ with $i \in \indset_R$ are the calibration variables, which we also denote by $\varrho_i$. As we show in \cref{sec:mp-correctness}, for the honest prover, the decoded labels $\hat{\ell}_i$ and $\hat{\ell}_{ij}$ with $i < j \in \indset_R$ are then the values $\varrho_i$ and $\varrho_i\varrho_j$ of these monomials at a single point $\varrho$. Accordingly, the \emph{calibration check} $\Pass$ on a decoded outcome $\hat{w}$ is the condition
\begin{equation*}
    \hat{\ell}_{ij} = \hat{\ell}_i\,\hat{\ell}_j \qquad\text{for all } i < j \in \indset_R.
\end{equation*}

We need this check because our soundness proof considers queries that the verifier never sends, for which the decoded labels form a table of all monomials of degree one and two of $V$, and a cheating prover may return an inconsistent table. Since the verifier never sees such a table, it checks the small table of the calibration variables instead, and in \cref{sec:correlation}, we show that this check transfers to the queries of the soundness proof, where the calibration variables behave like random linear combinations of all the variables. Note also that the polynomial $f_\theta + \Cal$ of the verifier involves neither the spare variable $x_0$ nor the label variables that are not supported on $\indset_R$, and these variables are used only by the polynomials of the soundness proof, where $x_0$ serves to shift the data variables $u$ by a direction $\gamma$ (\cref{sec:corr-table}).

\paragraph{The Algorithms.} We now give the algorithms of $\MP$, where, as in \cref{def:mp}, the verifier runs $\MPGen$, $\MPDec$ and $\MPFrame$, and the prover runs $\MPFwd$, $\MPMeas$ and $\MPBwd$. Let $\ECCZ$ be an encrypted $\CCZ$ protocol, and let $\HCM$ be the hidden cubic measurement protocol of \cref{thm:hcm} for $\ECCZ$ and for the $N$ variables above, of which the $m$ variables $u$ are the data variables. In $\MPGen$, the key generation $\HCMGen$ samples the invertible block of the matrix $\Phi$ (\cref{def:hcm,eq:group}) by truncated rejection sampling (\cref{sec:notation}) with failure probability at most $2^{-k-2}$. Since this sampler always outputs an invertible matrix, we have $(\Phi, b) \in \grp$ for every key pair.

\begin{algobox}{$\MPGen(1^\kap, \theta)$}
\begin{enumerate}[leftmargin=*,itemsep=2pt]
    \item Let $F = f_\theta + \Cal$, and sample $(\qk, \dk') \samp \HCMGen(1^\kap, F)$, with truncated rejection sampling as described above.
    \item Output the query key $\qk$ and the decoding key $\dk = (\dk', \theta)$.
\end{enumerate}
\end{algobox}

\begin{algobox}{$\MPFwd(\qk, \rg{X})$}
\begin{enumerate}[leftmargin=*,itemsep=2pt]
    \item Adjoin $N - m$ qubits in the state $\ket{+}$ to $\rg{X}$ to obtain the register $\rg{W}$.
    \item Run $\fw \samp \HCMPhase(\qk, \rg{W})$ and apply $H^{\otimes N}$ to $\rg{W}$.
    \item Output $(\rg{W}, \fw)$.
\end{enumerate}
\end{algobox}
Recall that $\MPMeas(\qk, \rg{X})$ runs the forward operation $\MPFwd(\qk, \rg{X})$, measures $\rg{W}$ in the standard basis to obtain $h$, and outputs the response $\resp = (h, \fw)$. Note that this is exactly the algorithm $\HCMMeas(\qk, \rg{X})$, since a standard basis measurement after the gates $H^{\otimes N}$ is a Hadamard basis measurement.

\begin{algobox}{$\MPDec(\dk, (h, \fw))$}
\begin{enumerate}[leftmargin=*,itemsep=2pt]
    \item Compute the decoded outcome $\hat{w} = \HCMDec(\dk', (h, \fw))$.
    \item If the calibration check $\Pass$ fails on $\hat{w}$, output $\bot$.
    \item Otherwise, output $y \in \zo^m$, where $y_i = \hat{x}_i$ if $\theta_i = 0$ and $y_i = \hat{u}_i$ if $\theta_i = 1$.
\end{enumerate}
\end{algobox}

\paragraph{The Backward Operation.} Finally, we give the backward operation $\MPBwd$, which the prover can run on the register $\rg{W}$ in place of measuring it, and the algorithm $\MPFrame$, with which the verifier computes the resulting Pauli correction. The idea is that a phase operator is its own inverse, and so running the phase evaluation a second time removes the hidden phase, up to the phase corrections of the two phase evaluations and, if a phase error $Z^\phi$ occurred in between, the derivative of the hidden polynomial in the direction $\phi$. We show in \cref{sec:mp-correctness} that, once the auxiliary qubits are measured, all of these act on the data qubits as the Pauli correction $P$ of \cref{eq:frame}.

\begin{algobox}{$\MPBwd(\qk, \rg{W})$}
\begin{enumerate}[leftmargin=*,itemsep=2pt]
    \item Apply $H^{\otimes N}$ to $\rg{W}$ and run $\bw \samp \HCMPhase(\qk, \rg{W})$.
    \item Measure the $N - m$ auxiliary qubits of $\rg{W}$ in the Hadamard basis to obtain $z \in \Ftwo^{N - m}$.
    \item Output the data register $\rg{X}$ and the strings $(\bw, z)$.
\end{enumerate}
\end{algobox}

\begin{algobox}{$\MPFrame(\dk, \fw, \bw, \phi, z)$}
\begin{enumerate}[leftmargin=*,itemsep=2pt]
    \item Write $\phi = (\phi_u, \phi_v) \in \Ftwo^m \times \Ftwo^{N - m}$, and let $\Phi_{vu}$ and $\Phi_{vv}$ be the blocks of the matrix $\Phi$ from $\dk'$ that correspond to the blocks $C$ and $B$ in \cref{eq:group}.
    \item Compute $(o_u, o_v) = \HCMOpen(\dk', \fw) + \HCMOpen(\dk', \bw)$.
    \item Let $\varpi \in \Ftwo^m$ be defined by $\varpi_i = (1 - \theta_i)\cdot(\Phi\phi)_{x_i}$, where $(\Phi\phi)_{x_i}$ is the coordinate of $\Phi\phi$ at the variable $x_i$.
    \item Output the Pauli correction
    \begin{equation}\label{eq:frame}
        P = X^{\phi_u}\,Z^{\,o_u + \varpi + \Phi_{vu}^\transp\Phi_{vv}^{\invtransp}(z + o_v)}.
    \end{equation}
\end{enumerate}
\end{algobox}

\subsection{Proof of Correctness and Reversibility}\label{sec:mp-correctness}
In this section, we prove that our protocol $\MP$ satisfies correctness and reversibility (\cref{def:mp-properties}). Note first that $\MP$ evaluates encrypted $\CCZ$ gates (\cref{def:ideal-exp}), as these properties require, since its keys contain those of $\HCM$ and its forward and backward operations use the query key only to run the phase evaluation $\HCMPhase$, which evaluates the encrypted gates of $\HCM$.

We work in the ideal experiment with respect to an arbitrary family of response distributions, and we fix a basis $\theta$, a key pair in the support of $\MPGen(1^\kap, \theta)$, and an input state $\ket{\psi}$, which may be entangled with a reference system. Since the map $(\Phi, b)$ of this key pair is in the group $\grp$, the correctness of $\HCM$ (\cref{thm:hcm}) applies to it also with truncated sampling, by \cref{rem:hcm-keygen}. Let $F = f_\theta + \Cal$, write $v = (x_0, x, \varrho, \ell)$ for the auxiliary variables, and let $\ket{\Psi} = \ket{\psi}\ket{+}^{\otimes(N - m)}$.

\paragraph{Correctness.} Since $\MPMeas$ coincides with $\HCMMeas$ for the polynomial $F$, by the correctness of $\HCM$, conditioned on any value of $\fw$, the decoded outcome $\hat{w}$ and the reference system are distributed as in the ideal cubic measurement of $F$. Thus, it suffices to analyze the ideal cubic measurement of $F$, that is, the Hadamard basis measurement of $U_F\ket{\Psi}$. Since the Hadamard basis measurements of different qubits commute, we can consider the following groups of qubits one at a time.
\begin{itemize}
    \item \emph{The calibration check.} We first measure the label qubits whose labels are supported on $\indset_R$. The phase $\Cal$ turns the label qubit $\ell_i$ into the state $Z^{\varrho_i}\ket{+}$ and the label qubit $\ell_{ij}$ into the state $Z^{\varrho_i\varrho_j}\ket{+}$, and so in each branch of the superposition over $\varrho$, the outcomes are $\hat{\ell}_i = \varrho_i$ and $\hat{\ell}_{ij} = \varrho_i\varrho_j$. Hence, the calibration check passes with certainty, and $\MPDec$ never outputs $\bot$.
    \item \emph{Positions with $\theta_i = 0$.} The phase $(-1)^{u_ix_i}$ turns the auxiliary qubit $x_i$ into the state $Z^{u_i}\ket{+}$, and so its outcome $\hat{x}_i$ is the standard basis value of the $i$-th data qubit. After this measurement, the data qubit is in the state $\ket{\hat{x}_i}$, in tensor product with all other registers, and hence its own Hadamard basis outcome, which $\MPDec$ discards, is independent of everything else.
    \item \emph{Positions with $\theta_i = 1$.} The polynomial $F$ does not involve $u_i$, and so the outcome $\hat{u}_i$ is a Hadamard basis measurement of the $i$-th data qubit.
\end{itemize}
Therefore, the output $y$ of $\MPDec$ and the reference system are distributed exactly as when $\ket{\psi}$ is measured in the basis $\theta$.

\paragraph{Reversibility.} Fix $\phi = (\phi_u, \phi_v) \in \Ftwo^m \times \Ftwo^{N - m}$, and consider the process $\mathsf{MP\text{-}REVERSE}(\qk, \phi, \rg{X})$ of \cref{def:mp-properties}, which runs the forward operation, applies $Z^\phi$ and runs the backward operation. We condition on the forward string $\fw$ and the backward string $\bw$, whose distribution does not depend on the input by the correctness of $\HCM$. Let $(o_u, o_v)$, $\varpi$, $\Phi_{vu}$ and $\Phi_{vv}$ be as in the algorithm $\MPFrame$, and let $b_v$ be the auxiliary part of $b$. We first compute the state before the measurement of the backward operation (\cref{claim:mp-phase}), and we then show that measuring the auxiliary qubits in this state leaves a Pauli operator on the data qubits (\cref{claim:mp-aux}).

\begin{claim}[The State Before the Measurement]\label{claim:mp-phase}
    There is a function $\tilde{g} : \Ftwo^{N - m} \to \Ftwo$ such that the state before the measurement of the backward operation is, up to a sign,
    \begin{equation*}
        X^\phi\,Z^{(o_u, o_v)}\,U_g\ket{\Psi}, \qquad\text{where } g(u, v) = \varpi\cdot u + \tilde{g}(\Phi_{vu}u + \Phi_{vv}v + b_v).
    \end{equation*}
\end{claim}

\begin{claim}[Measuring the Auxiliary Qubits]\label{claim:mp-aux}
    Suppose that the $N - m$ auxiliary qubits of the state of \cref{claim:mp-phase} are measured in the Hadamard basis, with outcome $z$. Then the probability of $z$ does not depend on $\ket{\psi}$, and conditioned on $z$, the data register and the reference system are in the state $(X^{\phi_u}Z^{\,o_u + \varpi + \Phi_{vu}^\transp z'} \otimes I)\ket{\psi}$ up to a global phase, where $z' = \Phi_{vv}^{\invtransp}(z + o_v)$.
\end{claim}
Observe that, by \cref{eq:frame}, the operator $X^{\phi_u}Z^{\,o_u + \varpi + \Phi_{vu}^\transp z'}$ of \cref{claim:mp-aux} is exactly the Pauli correction $P = \MPFrame(\dk, \fw, \bw, \phi, z)$. Thus, by the two claims, the distribution of the strings $(\fw, \bw, z)$ does not depend on $\ket{\psi}$, and conditioned on these strings, the final state is $(P \otimes I)\ket{\psi}$ up to a global phase, which proves reversibility. It remains to prove the two claims.

\begin{proof}[Proof of \cref{claim:mp-phase}]
    Let $o_1 = \HCMOpen(\dk', \fw)$ and $o_2 = \HCMOpen(\dk', \bw)$, so that $o_1 + o_2 = (o_u, o_v)$, and let $F' = F\circ(\Phi, b)$. By the correctness of $\HCM$ (\cref{eq:phase-ideal}), the forward operation applies $H^{\otimes N}Z^{o_1}U_{F'}$ to the state $\ket{\Psi}$, and the backward operation applies $Z^{o_2}U_{F'}H^{\otimes N}$ before its measurement, both up to a sign. The two layers of Hadamard gates turn the phase error $Z^\phi$ into $X^\phi$, and hence, by \cref{eq:shift-phase}, the state before the measurement is, up to a sign,
    \begin{equation*}
        Z^{o_2}\,U_{F'}\,X^\phi\,Z^{o_1}\,U_{F'}\ket{\Psi} = X^\phi\,Z^{(o_u, o_v)}\,U_{\Delta_\phi F'}\ket{\Psi}.
    \end{equation*}
    It remains to compute the derivative $\Delta_\phi F'$. We have $(\Delta_\phi F')(w) = (\Delta_{\Phi\phi}F)(\Phi w + b)$. Now, the calibration polynomial $\Cal$ does not involve the data variables, and the derivative of a term $u_ix_i$ of $f_\theta$ in the direction $\Phi\phi$ is $(\Phi\phi)_{x_i}\cdot u_i$ plus a function of $x_i$. Hence, by the definition of $\varpi$ in $\MPFrame$, there is a function $\tilde{g}$ of the auxiliary variables such that $(\Delta_{\Phi\phi}F)(u, v) = \varpi\cdot u + \tilde{g}(v)$. Finally, since the map $(\Phi, b)$ fixes the data variables and maps $v$ to $\Phi_{vu}u + \Phi_{vv}v + b_v$ (\cref{eq:group}), we obtain $\Delta_\phi F' = g$.
\end{proof}

\begin{proof}[Proof of \cref{claim:mp-aux}]
    Write $\ket{\psi} = \sum_{u}\ket{u}\ket{\psi_u}$, where the states $\ket{\psi_u}$ of the reference system are not normalized. By \cref{claim:mp-phase}, the state before the measurement is, up to a sign,
    \begin{equation*}
        2^{-(N - m)/2}\sum_{u, v}(-1)^{(o_u + \varpi)\cdot u + o_v\cdot v + \tilde{g}(\Phi_{vu}u + \Phi_{vv}v + b_v)}\ket{u + \phi_u}\ket{v + \phi_v}\ket{\psi_u}.
    \end{equation*}
    Since $\bra{z}H^{\otimes(N - m)}\ket{v + \phi_v} = 2^{-(N - m)/2}(-1)^{z\cdot(v + \phi_v)}$, the outcome $z$ leaves the data register and the reference system in the unnormalized state
    \begin{equation*}
        (-1)^{z\cdot\phi_v}\sum_{u}c_u\,(-1)^{(o_u + \varpi)\cdot u}\ket{u + \phi_u}\ket{\psi_u}, \quad\text{where } c_u = 2^{-(N - m)}\sum_{v}(-1)^{(z + o_v)\cdot v + \tilde{g}(\Phi_{vu}u + \Phi_{vv}v + b_v)},
    \end{equation*}
    whose squared norm is the probability of $z$. Now, for each fixed $u$, we substitute $v' = \Phi_{vu}u + \Phi_{vv}v + b_v$, which is a bijection since $\Phi_{vv}$ is invertible, and we note that $(z + o_v)\cdot v = z'\cdot(v' + \Phi_{vu}u + b_v)$. This gives
    \begin{equation*}
        c_u = (-1)^{z'\cdot(\Phi_{vu}u + b_v)}\cdot c, \qquad\text{where } c = 2^{-(N - m)}\sum_{v'}(-1)^{z'\cdot v' + \tilde{g}(v')}
    \end{equation*}
    does not depend on $u$. Therefore, the unnormalized state above is $(X^{\phi_u}Z^{\,o_u + \varpi + \Phi_{vu}^\transp z'} \otimes I)\ket{\psi}$ multiplied by the factor $c\cdot(-1)^{z\cdot\phi_v + z'\cdot b_v}$, which does not depend on $u$. In particular, the probability of $z$ is $c^2$, which does not depend on $\ket{\psi}$, and the claim follows.
\end{proof}

\subsection{Soundness from the Correlation Lemma}\label{sec:mp-soundness}
In this section, we state the correlation lemma, and we show that it implies the soundness of our protocol $\MP$, which completes the proof of \cref{thm:mp}. Throughout the section, we fix a prover $P^*$ of size at most $s - t_{\MP}$ with a flag.

\paragraph{Queries for All Cubic Polynomials.} The key idea is to consider queries that the verifier never sends. Let $\polyfam$ be the family of all cubic polynomials in the variables $(u, x)$. For $f \in \polyfam$, we consider the experiment $\mathsf{HCM\text{-}EXP}_{P^*}(1^\kap, f + \Cal)$ of \cref{sec:hcm-def}, with the same truncated sampling as in $\MPGen$. Recall that in this experiment, the prover receives a query key for the polynomial $f + \Cal$ and outputs a flag $\flag \in \zo$ and a reply, and the challenger computes the decoded outcome $\hat{w}$ of the reply. Note that $P^*$ is a prover for this experiment, since the query keys of $\MP$ are those of $\HCM$, and a response $(h, \fw)$ of $\MP$ is a reply for $\HCM$.

We write $\Pr_f$ and $\E_f$ for probabilities and expectations in this experiment, and we note that for $f = f_\theta$, it is exactly the experiment $\mathsf{MP\text{-}EXP}_{P^*}(1^\kap, \theta)$ up to the last two steps of $\MPDec$. Now, for $\gamma \in \Ftwo^m$ and $\gamma' \in \Ftwo^{m'}$, we define the \emph{correlation}
\begin{equation}\label{eq:corr-def}
    C_f(\gamma, \gamma') = \E_f\left[\flag\cdot\ind{\Pass}\cdot(-1)^{\gamma\cdot\hat{u} + \gamma'\cdot\hat{x}}\right].
\end{equation}
To motivate the next lemma, consider, in the ideal experiment, the honest prover with a real state $\rho$ on the data qubits and with the flag $\flag = 1$. As in \cref{sec:mp-correctness}, the calibration check then passes with certainty, and so by \cref{rem:honest-fourier} for the direction $(\gamma, 0, \gamma', 0, 0)$, in which the derivative of $f + \Cal$ is $\Delta_{(\gamma, \gamma')}f$, its correlation is
\begin{equation*}
    C_f(\gamma, \gamma') = \sum_{u \in \Ftwo^m}\rho_{u, u + \gamma}\,\E_{x}\left[(-1)^{(\Delta_{(\gamma, \gamma')}f)(u, x)}\right],
\end{equation*}
where the expectation is over a uniformly random $x \in \Ftwo^{m'}$. The correlation lemma says that the same formula holds, up to the error $\eta$, for every prover of size at most $s - t_{\MP}$, with a matrix $W$ in place of $\rho$.

\begin{lemma}[Correlation Lemma]\label{lem:correlation}
    For every prover $P^*$ of size at most $s - t_{\MP}$ with a flag, there is a real symmetric $2^m \times 2^m$ matrix $W$ with $\sum_{u, u'}|W_{u, u'}| \leq 2^m$ such that for all $f \in \polyfam$, all $\gamma \in \Ftwo^m$ and all $\gamma' \in \Ftwo^{m'}$, the correlation of $P^*$ satisfies
    \begin{equation}\label{eq:corr-formula}
        \left|C_f(\gamma, \gamma') - \sum_{u \in \Ftwo^m}W_{u, u + \gamma}\,\E_{x}\left[(-1)^{(\Delta_{(\gamma, \gamma')}f)(u, x)}\right]\right| \leq \eta.
    \end{equation}
\end{lemma}
We prove the correlation lemma in \cref{sec:correlation}.

\paragraph{Overview of the Soundness Proof.} In the rest of this section, we fix the matrix $W$ of the correlation lemma for the prover $P^*$, and we show that it satisfies the two requirements of soundness. Consistency (\cref{claim:mp-consistency}) follows from the correlation lemma for the polynomials $f_\theta$ of the verifier by Fourier inversion. For restricted positivity (\cref{claim:mp-positivity}), we average the correlation lemma over all directions, which gives a lower bound on $v_f^\transp W v_f$ for all $f \in \polyfam$, where $v_f \in \R^{2^m}$ is the vector
\begin{equation*}
    v_f(u) = \E_{x}\left[(-1)^{f(u, x)}\right]
\end{equation*}
for a uniformly random $x \in \Ftwo^{m'}$. This suffices because, by the following lemma, which we prove in \cref{sec:mp-explicit}, these vectors include all $L$-explicit vectors (\cref{def:explicit}), up to scaling.

\begin{lemma}[Explicit Vectors as Cubic Phases]\label{lem:explicit-cubic}
    Let $r \in \R^{2^m}$ be an $L$-explicit vector with normalization exponent $e$. Then there are a polynomial $f \in \polyfam$ and an integer $0 \leq e' \leq 2L$ such that $r = 2^{e' - e}\cdot v_f$ or $r = -2^{e' - e}\cdot v_f$.
\end{lemma}

\begin{claim}[Consistency of $W$]\label{claim:mp-consistency}
    For all $\theta, y \in \zo^m$, we have $\left|p_\theta(y) - \tr(W\,\Pi^\theta_y)\right| \leq \eta$, where $p_\theta$ is the decoded distribution of $P^*$ (\cref{eq:mp-prob}).
\end{claim}

\begin{claim}[Restricted Positivity of $W$]\label{claim:mp-positivity}
    The matrix $W$ has $(L, 2^{4L + m}\eta)$-restricted positivity (\cref{def:restricted}).
\end{claim}
We first use the two claims to complete the proof of \cref{thm:mp}, and we then prove them.

\begin{proof}[Proof of \cref{thm:mp}]
    We have shown correctness and reversibility in \cref{sec:mp-correctness}. For soundness, recall that the prover $P^*$ of size at most $s - t_{\MP}$ with a flag is arbitrary, and let $W$ be the matrix of the correlation lemma (\cref{lem:correlation}) for $P^*$. By \cref{claim:mp-positivity}, the matrix $W$ has $(L, 2^{4L + m}\eta)$-restricted positivity, and by \cref{claim:mp-consistency}, it satisfies \cref{eq:consistency} with the error $\eta$. Hence, $\MP$ is $(s - t_{\MP}, L, 2^{4L + m}\eta, \eta)$-sound. It remains to verify the last statement of the theorem. The register $\rg{W}$ has $N = n_0 + 1 + \size{\labels}$ qubits, which is polynomial in $m$, $L$ and $k$, since $n_0 = m + m' + k$ and $\size{\labels} = n_0 + \binom{n_0}{2}$, and each forward or backward operation runs the phase evaluation $\HCMPhase$ once, which by \cref{thm:hcm} evaluates each of the $S$ encrypted $\CCZ$ gates of the query key once.
\end{proof}

\begin{proof}[Proof of \cref{claim:mp-consistency}]
    Fix a basis $\theta$ and a vector $\delta \in \Ftwo^m$, which describes the parity $\delta\cdot y$ of an outcome $y$. Define $\gamma, \bar{\gamma} \in \Ftwo^m$ by $\gamma_i = \delta_i\theta_i$ and $\bar{\gamma}_i = \delta_i(1 - \theta_i)$, and let $\gamma' = (\bar{\gamma}, 0^{m' - m})$. Since the output $y$ of $\MPDec$ consists of the bits $\hat{u}_i$ for $\theta_i = 1$ and $\hat{x}_i$ for $\theta_i = 0$, and since the decoding outputs $\bot$ exactly when the calibration check fails, we have
    \begin{equation}\label{eq:cons-1}
        \sum_{y \in \zo^m}(-1)^{\delta\cdot y}\,p_\theta(y) = C_{f_\theta}(\gamma, \gamma').
    \end{equation}
    Further, since $\gamma_i = 0$ whenever $\theta_i = 0$, we have $\Delta_{(\gamma, \gamma')}f_\theta = \bar{\gamma}\cdot u$. Thus, by the correlation lemma, the correlation $C_{f_\theta}(\gamma, \gamma')$ is $\eta$-close to
    \begin{equation}\label{eq:cons-2}
        \sum_{u}(-1)^{\bar{\gamma}\cdot u}\,W_{u, u + \gamma} = \tr(W X^\gamma Z^{\bar{\gamma}}) = \sum_{y \in \zo^m}(-1)^{\delta\cdot y}\,\tr(W\,\Pi^\theta_y),
    \end{equation}
    where the last equality holds because $X^\gamma Z^{\bar{\gamma}}$ is the product of the operators $X$ at the positions with $\delta_i = 1$ and $\theta_i = 1$ and the operators $Z$ at the positions with $\delta_i = 1$ and $\theta_i = 0$, and hence it is equal to $\sum_{y}(-1)^{\delta\cdot y}\,\Pi^\theta_y$. Thus, for every $\delta$, the sums in \cref{eq:cons-1,eq:cons-2} are $\eta$-close. Since $p_\theta(y)$ and $\tr(W\,\Pi^\theta_y)$ are the averages over $\delta$ of these sums multiplied by $(-1)^{\delta\cdot y}$, Fourier inversion gives $|p_\theta(y) - \tr(W\,\Pi^\theta_y)| \leq \eta$ for all $y$.
\end{proof}

\begin{proof}[Proof of \cref{claim:mp-positivity}]
    By the correlation lemma, we have $\sum_{u, u'}|W_{u, u'}| \leq 2^m$, and so it remains to bound $r^\transp W r$ from below for every $L$-explicit vector $r$. We first bound $v_f^\transp W v_f$ from below for a fixed $f \in \polyfam$, and for this, we average \cref{eq:corr-formula} over uniformly random $\gamma$ and $\gamma'$. On the left hand side, the average of the sign $(-1)^{\gamma\cdot\hat{u} + \gamma'\cdot\hat{x}}$ is the indicator of the event $\hat{u} = 0 \wedge \hat{x} = 0$. On the right hand side, for fixed $u$ and $\gamma$, the average over $\gamma'$ of the expectation over $x$ factorizes as $v_f(u)\cdot v_f(u + \gamma)$, since $x + \gamma'$ is uniformly random and independent of $x$, and so the average of the sum over $u$ is $2^{-m}v_f^\transp W v_f$. Hence,
    \begin{equation}\label{eq:positivity-bf}
        0 \leq \Pr_f\left[\flag = 1 \wedge \Pass \wedge \hat{u} = 0 \wedge \hat{x} = 0\right] = \E_{\gamma, \gamma'}\left[C_f(\gamma, \gamma')\right] \leq 2^{-m}\,v_f^\transp W v_f + \eta,
    \end{equation}
    and thus $v_f^\transp W v_f \geq -2^m\eta$ for every $f \in \polyfam$.

    Now, let $r$ be an $L$-explicit vector with normalization exponent $e$, and let $f \in \polyfam$ and $e'$ be as in \cref{lem:explicit-cubic}. Then, since $e \geq 0$ and $e' \leq 2L$, we get
    \begin{equation*}
        r^\transp W r = 2^{2(e' - e)}\cdot v_f^\transp W v_f \geq -2^{4L + m}\eta.
    \end{equation*}
\end{proof}

\subsection{Explicit Vectors as Cubic Phases}\label{sec:mp-explicit}
In this section, we prove \cref{lem:explicit-cubic}, which says that every $L$-explicit vector is, up to scaling, the vector $v_f(u) = \E_x[(-1)^{f(u, x)}]$ of a cubic polynomial $f \in \polyfam$.

\begin{proof}[Proof of \cref{lem:explicit-cubic}]
    The idea is to let a cubic phase enforce the computation of the circuit of $r$, as in the path-sum representations of quantum circuits (\cite{DHHMNO05,Mon17}). By \cref{def:explicit}, we can write
    \begin{equation*}
        r(u) = 2^{-e}\sum_{\omega \in \zo^{n_\omega}}\nu(u, \omega)\cdot(-1)^{\sigma(u, \omega)},
    \end{equation*}
    where $n_\omega \leq L$ is the length of the paths, and $\nu$ and $\sigma$ are computed by a circuit with $G \leq L$ gates. We use the following variables of $x$.
    \begin{itemize}
        \item \emph{Path variables.} The $n_\omega$ bits of the path $\omega$.
        \item \emph{Gate variables.} One variable $\mathsf{p}_i$ for each gate $i \in [G]$, which stands for a proposed value of the output of the gate.
        \item \emph{Enforcement variables.} One variable $\mathsf{q}_i$ for each gate $i \in [G]$, and one more variable $\mathsf{q}_0$.
    \end{itemize}
    These are $n_\omega + 2G + 1 \leq 3L + 1 \leq m'$ variables, and the remaining variables of $x$ are not used. For each gate $i$, let $g_i$ be the polynomial of degree at most two that expresses the correct output of the gate in terms of its inputs, where each input is a variable of $u$ or $\omega$, a constant, or a variable $\mathsf{p}_{i'}$ of an earlier gate. Let $\mathsf{p}_\nu$ and $\mathsf{p}_\sigma$ be the expressions (variables or constants) at the two output wires of the circuit, and define
    \begin{equation*}
        f_0 = \mathsf{p}_\sigma + \sum_{i=1}^{G}\mathsf{q}_i\cdot(\mathsf{p}_i + g_i) + \mathsf{q}_0\cdot(1 + \mathsf{p}_\nu).
    \end{equation*}
    Note that $f_0$ has degree at most three, since each $g_i$ has degree at most two. Now, when we average $(-1)^{f_0}$ over the enforcement variables, each $\mathsf{q}_i$ with $i \in [G]$ contributes the indicator of $\mathsf{p}_i = g_i$ and $\mathsf{q}_0$ contributes the indicator of $\mathsf{p}_\nu = 1$, so that
    \begin{equation*}
        \E_{\mathsf{q}_0, \dots, \mathsf{q}_G}\left[(-1)^{f_0}\right] = (-1)^{\mathsf{p}_\sigma}\cdot\ind{\mathsf{p}_\nu = 1}\cdot\prod_{i=1}^{G}\ind{\mathsf{p}_i = g_i}.
    \end{equation*}
    For each $u$ and $\omega$, exactly one assignment of the gate variables satisfies all the constraints $\mathsf{p}_i = g_i$, namely the actual values in the computation of the circuit, and for this assignment we have $\mathsf{p}_\nu = \nu(u, \omega)$ and $\mathsf{p}_\sigma = \sigma(u, \omega)$. Hence, averaging also over the gate variables and the path $\omega$, and noting that the unused variables of $x$ do not affect the average, we get
    \begin{equation*}
        \E_{x}\left[(-1)^{f_0(u, x)}\right] = 2^{-G - n_\omega}\sum_{\omega \in \zo^{n_\omega}}\nu(u, \omega)\cdot(-1)^{\sigma(u, \omega)} = 2^{e - G - n_\omega}\,r(u).
    \end{equation*}
    Finally, we let $f = f_0 + f_0(0)$, so that $f(0) = 0$, and hence $f$ is cubic and $f \in \polyfam$. Then $v_f(u) = (-1)^{f_0(0)}\cdot 2^{e - e'}\,r(u)$ for all $u$, where $e' = G + n_\omega \leq 2L$, which proves the lemma.
\end{proof}

\subsection{Parameters and Proofs of the Corollaries}\label{sec:mp-inst}
In this section, we choose the parameters of our measurement protocol $\MP$, and we prove \cref{cor:mp,cor:mp-lwe}.

We first summarize how the hiding advantage $\epsgate$ of a single encrypted gate enters our bounds. One application of derivative comparison (\cref{thm:hcm}) costs $2S\epsgate$, the calibration check multiplies this by up to $2^k$, and passing to explicit vectors multiplies the total error $\eta$ by up to $2^{4L + m}$. Accordingly, we first choose $k$ so that the term $2^{4L + m}\cdot 11\cdot 2^{-k}$ is small, and we then choose the security parameter $\kap$ so that the term $2^{4L + m}\cdot 2^{k+1}S\epsgate$ is small. We also note that these exponential factors enter only the advantage and not the size of our reductions. Indeed, each of our reductions is a circuit that runs the prover once, with one polynomial, one direction and the other values that it fixes hardwired as non-uniform advice. In particular, no reduction computes an explicit vector.

\begin{proof}[Proof of \cref{cor:mp}]
    We first fix the parameters, then we prove soundness from \cref{thm:eccz,thm:mp}, and finally we compare the honest operations with the ideal experiment by \cref{lem:eccz-many}. Let $\alpha$ be the constant of the subexponential security of the OSP scheme (\cref{def:subexp}), where we may assume that $1/\alpha$ is a positive integer, since decreasing $\alpha$ only weakens this notion. Let $\ECCZ$ be the encrypted $\CCZ$ protocol of \cref{thm:eccz} for the OSP scheme, and let $\MP$ be the protocol of \cref{thm:mp} for $\ECCZ$ with the parameters
    \begin{equation*}
        k = 4L + m + \ceil{E} + 5 \qquad\text{and}\qquad \kap = \left(2k + \ceil{\log S} + \lambda + 4\right)^{1/\alpha}.
    \end{equation*}
    Note that $k \geq 4$ and that $N$ and $S$ are determined by $m$, $L$ and $k$, where $N = O(k^2)$ and $S = O(k^{12})$ since $n_0 \leq 3k$. Hence, $\kap = O\big((k + \lambda)^{1/\alpha}\big)$ is bounded by a polynomial in $\lambda$, and further, $\kap \geq \lambda$, since $1/\alpha \geq 1$.

    \paragraph{Soundness.} We now prove \cref{item:mp-sound}. Fix a polynomial $p$. Since $m$, $L$ and $k$ are bounded by polynomials in $\lambda$ and $\lambda \leq \kap$, the size $p(\lambda) + t_{\MP} + 6t_{\OSP}$, where $t_{\OSP}$ bounds the size of the honest OSP algorithms (\cref{sec:notation}), is bounded by a polynomial in $\kap$. Thus, by the subexponential security of the OSP scheme, for all sufficiently large $\lambda$, the scheme is $(p(\lambda) + t_{\MP} + 6t_{\OSP},\, 2^{-\kap^\alpha})$-basis hiding, and so by \cref{thm:eccz}, the protocol $\ECCZ$ is $(p(\lambda) + t_{\MP},\, \epsgate)$-hiding with $\epsgate \leq 6\cdot 2^{-\kap^\alpha}$. By our choice of $\kap$ and $k$, and since $S \leq 2^{\ceil{\log S}}$, we get
    \begin{align*}
        2^{k+1}S\,\epsgate &\leq 6\cdot 2^{-k - \lambda - 3} \leq 2^{-k - \lambda}, \\
        \eta = 2^{k+1}S\,\epsgate + 11\cdot 2^{-k} &\leq 12\cdot 2^{-k}, \\
        2^{4L + m}\eta &\leq 12\cdot 2^{-\ceil{E} - 5} \leq 2^{-E}.
    \end{align*}
    Therefore, since also $\eta \leq 2^{4L + m}\eta$, \cref{thm:mp} shows that $\MP$ is $(p(\lambda), L, 2^{-E}, 2^{-E})$-sound.

    \paragraph{Honest Operations.} It remains to prove \cref{item:mp-honest}. Correctness and reversibility are shown in \cref{sec:mp-correctness} for every key pair in the support of $\MPGen$. For the comparison with the ideal experiment, we use the response distributions of $\ECCZ$ from \cref{sec:eccz-correctness}. Fix a polynomial $q$, bases $\theta_1, \dots, \theta_J$, positive integers $Q_1, \dots, Q_J$ with $\sum_{j}Q_j \leq q(\lambda)$, and an algorithm $\adve$. By \cref{thm:hcm,rem:hcm-keygen}, each forward or backward operation evaluates each of the $S$ encrypted gates of its key pair once, and $\HCMGen$ samples the control bits of all these gates, together with the other parts of the keys of $\MP$, before it generates any key of $\ECCZ$.

    Hence, we can apply the correctness of $\ECCZ$ with several keys (\cref{lem:eccz-many}) to the $SJ$ encrypted gates of all key pairs, where each gate of the $j$-th key pair is invoked at most $Q_j$ times, and where the bases and the other parts of the keys serve as side information. This lemma shows that the outputs of $\mathsf{MP\text{-}HONEST}_{\adve}$ and of the ideal experiment are within trace distance
    \begin{equation*}
        \varepsilon(\lambda) = 6\,q(\lambda)\,S\sqrt{\epscorr(\kap)},
    \end{equation*}
    which does not depend on the bases, the numbers $Q_j$ or the algorithm $\adve$. Since $S$ is bounded by a polynomial in $\lambda$, $\kap \geq \lambda$ and the correctness error $\epscorr$ of the OSP scheme is negligible, $\varepsilon$ is negligible. Finally, if the bases and the side information are sampled from a joint distribution, the same bound follows by the convexity of the trace distance, since it holds for each fixed value of them.
\end{proof}

\begin{proof}[Proof of \cref{cor:mp-lwe}]
    By \cref{thm:poly-lwe}, the subexponential hardness of LWE with a polynomial modulus implies a subexponentially secure two-round OSP scheme with correctness error at most $4^{-\kap}$, which is negligible. Hence, the corollary follows from \cref{cor:mp}.
\end{proof}

%% file: sections/correlation.tex
\section{Proof of the Correlation Lemma}\label{sec:correlation}
In this section, we prove the correlation lemma (\cref{lem:correlation}), which completes the proof of \cref{thm:mp}.

\paragraph{Notation.} We first recall the notation of \cref{sec:mp-construction}. We write $V = (u, x, \varrho) \in \Ftwo^{n_0}$ for the vector of the $m$ data variables $u$, the $m'$ auxiliary variables $x$ and the $k$ calibration variables $\varrho$, and we split its index set $\indset = [n_0]$ into the corresponding blocks $\indset_U$, $\indset_X$ and $\indset_R$. The entries of the vector $\mon(V) \in \Ftwo^{\labels}$ of all monomials $V_i$ and $V_iV_j$ with $i < j$ are indexed by the labels $i$ and $ij$, and besides the variables of $V$, the hidden cubic measurement of our measurement protocol $\MP$ has one label variable for each label and one spare variable $x_0$. Thus, its variables are
\begin{equation*}
    w = (u, x_0, x, \varrho, \ell) \in \Ftwo^N,
\end{equation*}
and we write directions $d \in \Ftwo^N$ and decoded outcomes $\hat{w} = (\hat{u}, \hat{x}_0, \hat{x}, \hat{\varrho}, \hat{\ell})$ in the same order. Finally, recall that the calibration polynomial $\Cal(\varrho, \ell)$ is the sum of the products $\ell_iV_i$ and $\ell_{ij}V_iV_j$ over the labels $i$ and $ij$ that are supported on $\indset_R$, that is, whose indices are in $\indset_R$, and that the calibration check $\Pass$ is the condition that $\hat{\ell}_{ij} = \hat{\ell}_i\,\hat{\ell}_j$ for all $i < j \in \indset_R$.

\paragraph{The Correlation Lemma.} Throughout the section, we fix an encrypted $\CCZ$ protocol $\ECCZ$ that is $(s, \epsgate)$-hiding, as in \cref{thm:mp}, and a prover $P^*$ of size at most $s - t_{\MP}$ with a flag. Recall that $\polyfam$ is the family of all cubic polynomials in the variables $(u, x)$, and that for $f \in \polyfam$, $\gamma \in \Ftwo^m$ and $\gamma' \in \Ftwo^{m'}$, the correlation (\cref{eq:corr-def}) is
\begin{equation*}
    C_f(\gamma, \gamma') = \E_f\left[\flag\cdot\ind{\Pass}\cdot(-1)^{\gamma\cdot\hat{u} + \gamma'\cdot\hat{x}}\right],
\end{equation*}
where $\E_f$ denotes the expectation in the experiment $\mathsf{HCM\text{-}EXP}_{P^*}(1^\kap, f + \Cal)$ with the truncated sampling of $\MPGen$ (\cref{sec:mp-soundness}). We need to construct a real symmetric $2^m \times 2^m$ matrix $W$ with $\sum_{u, u'}|W_{u, u'}| \leq 2^m$ such that for all $f \in \polyfam$, $\gamma \in \Ftwo^m$ and $\gamma' \in \Ftwo^{m'}$, \cref{eq:corr-formula} holds, that is,
\begin{equation*}
    \left|C_f(\gamma, \gamma') - \sum_{u \in \Ftwo^m}W_{u, u + \gamma}\,\E_{x}\left[(-1)^{(\Delta_{(\gamma, \gamma')}f)(u, x)}\right]\right| \leq \eta,
\end{equation*}
where the expectation is over a uniformly random $x \in \Ftwo^{m'}$ and $\eta = 2^{k+1}S\,\epsgate + 11\cdot 2^{-k}$ is the error of \cref{eq:eta-def}, in which $S$ is the number of encrypted gates in one phase evaluation.

\paragraph{Two Properties of Hidden Cubic Measurements.} Our proof relies only on two properties of the hidden cubic measurement protocol $\HCM$ (\cref{def:hcm-properties}), which hold by \cref{thm:hcm}. For a cubic polynomial $g$ on $\Ftwo^N$ and a direction $d \in \Ftwo^N$, recall that $T_g(d) = \E[\flag\cdot(-1)^{d\cdot\hat{w}}]$ is the coefficient of $P^*$ in the experiment $\mathsf{HCM\text{-}EXP}_{P^*}(1^\kap, g)$ (\cref{eq:T-def}).
\begin{itemize}
    \item \emph{Derivative comparison.} For all cubic polynomials $g, g'$ and every direction $d$ with $\Delta_d g = \Delta_d g'$, we have $|T_g(d) - T_{g'}(d)| \leq 2S\epsgate$.
    \item \emph{Affine covariance.} Let $(D, t) \in \grp$, that is, let $w \mapsto Dw + t$ be an invertible affine map that fixes the data variables $u$ (\cref{eq:group}). Then, for every cubic polynomial $g$ and every $a' \in \Ftwo^N$, the polynomial $g'(w) = g(Dw + t) + a'\cdot w + g(t)$ satisfies $(\flag, \hat{w})_{g'} \eqd (\flag, D^\transp\hat{w} + a')_g$, and hence $T_{g'}(d) = (-1)^{a'\cdot d}\,T_g(Dd)$ for all $d \in \Ftwo^N$.
\end{itemize}
Here, \cref{thm:hcm} gives derivative comparison for all provers of size at most $s - t_{\HCM}$, also when the key generation $\HCMGen$ samples its map $(\Phi, b)$ exactly uniformly (\cref{rem:hcm-keygen}). This applies to the prover $P^*$, since the honest algorithms of $\MP$ run those of $\HCM$, and so we may assume that $t_{\HCM} \leq t_{\MP}$. On the other hand, \cref{thm:hcm} gives affine covariance only for exactly uniform samples, whereas $\MPGen$ uses truncated sampling. Therefore, in the rest of this section, all experiments, including the ones that define the correlations $C_f(\gamma, \gamma')$, use exactly uniform sampling, except at the end of the proof of \cref{lem:correlation} in \cref{sec:corr-matrix}, where we account for the truncated sampling.

\paragraph{Overview of the Proof.} Fix $\gamma \in \Ftwo^m$, and for $f \in \polyfam$ and $\gamma' \in \Ftwo^{m'}$, let $q = \Delta_{(\gamma, \gamma')}f$, which is a polynomial of degree at most two. For the honest prover with a real state $\rho$, the correlation $C_f(\gamma, \gamma')$ is the sum of the averages $\E_x[(-1)^{q(u, x)}]$ weighted by the entries $\rho_{u, u + \gamma}$ (\cref{sec:mp-soundness}). Thus, for the prover $P^*$, we look for a single experiment that depends on $\gamma$ but not on $f$ or $\gamma'$, and that outputs a point $(u, x)$ together with a sign, such that every correlation $C_f(\gamma, \gamma')$ is approximately the expectation of this sign times $(-1)^{q(u, x)}$. This is the \emph{table experiment}, in which the prover receives a query for a cubic polynomial $\Tab_\gamma$ and the decoded labels $\hat{\ell}$ are supposed to form the table $\mon(V)$ of all monomials at a single point $V$. The proof has three steps.
\begin{enumerate}
    \item \emph{Transferring the correlation.} We write $q = q_0 + \mu\cdot\mon(V)$, and we show that $C_f(\gamma, \gamma')$ is close to the expectation of $\flag\cdot\ind{\Pass}\cdot(-1)^{\varsigma + q_0 + \mu\cdot\hat{\ell}}$ in the table experiment, where $\varsigma$ is a sign bit of the outcome (\cref{claim:step3}). For this, we expand the indicator of $\Pass$ into parities, and we transfer each parity by derivative comparison and affine covariance.
    \item \emph{Symmetry.} Using affine covariance again, we show that the table experiment is invariant under the invertible affine maps of the point $V$ that fix its data part $u$ or add $\gamma$ to it (\cref{claim:symmetry}).
    \item \emph{Detecting inconsistent tables.} By this symmetry, the calibration variables behave like random linear combinations of all the variables. We use this to show that the probability that the flag is raised on a decoded table that passes the check $\Pass$ but is not the table of a single point is at most $10\cdot 2^{-k}$ (\cref{claim:defect}).
\end{enumerate}
On a decoded table $\hat{\ell} = \mon(V)$, the parity $q_0 + \mu\cdot\hat{\ell}$ is the value of $q$ at the point $V$. Hence, we define the entry $W_{u, u + \gamma}$ as the expectation of $\flag\cdot(-1)^{\varsigma}$ times the indicator of the event that the decoded table is the table of a point with data part $u$, and the lemma follows from the three steps.

The section is organized as follows. In \cref{sec:corr-table}, we define the table experiment and we state one lemma for each of the three steps. In \cref{sec:corr-matrix}, we define the matrix $W$ and we prove the correlation lemma, assuming these three lemmas. We then prove the three lemmas in \cref{sec:corr-check}, \cref{sec:corr-symmetry} and \cref{sec:corr-defect}, respectively.

\subsection{The Table Experiment and the Three Lemmas}\label{sec:corr-table}
In this section, we define the table experiment for a direction $\gamma \in \Ftwo^m$, and we state the three lemmas on which the proof is based.

\paragraph{The Table Experiment.} We define the \emph{table polynomial}
\begin{equation*}
    \Tab_\gamma(w) = \ell\cdot\mon(V_\gamma), \qquad\text{where } V_\gamma = (u + x_0\gamma,\; x,\; \varrho).
\end{equation*}
Note that $\Tab_\gamma$ is cubic, and that in the ideal cubic measurement of $\Tab_\gamma$, the outcome on the label qubits is the table $\mon(V_\gamma)$ of all monomials at the point $V_\gamma$. The role of the spare variable $x_0$ is that the translation $u \mapsto u + \gamma$, $x_0 \mapsto x_0 + 1$ leaves the point $V_\gamma$ unchanged, and hence for every $\mu \in \Ftwo^{\labels}$,
\begin{equation}\label{eq:tab-derivative}
    \Delta_{(\gamma, 1, 0, 0, \mu)}\Tab_\gamma = \mu\cdot\mon(V_\gamma).
\end{equation}
The \emph{table experiment} is the experiment $\mathsf{HCM\text{-}EXP}_{P^*}(1^\kap, \Tab_\gamma)$ of \cref{sec:hcm-def}, in which we also record the \emph{sign bit} $\varsigma = \gamma\cdot\hat{u} + \hat{x}_0$, that is, the parity of the decoded outcome in the direction $(\gamma, 1, 0, 0, 0)$. Thus, it proceeds as follows.
\begin{algobox}{The table experiment for $\gamma$}
\begin{enumerate}[leftmargin=*,itemsep=2pt]
    \item The challenger samples $(\qk, \dk) \samp \HCMGen(1^\kap, \Tab_\gamma)$, where the map $(\Phi, b)$ is sampled exactly uniformly, and sends $\qk$ to the prover $P^*$.
    \item The prover $P^*$ outputs a flag $\flag$ and a reply $(h, \resp)$.
    \item The challenger computes the decoded outcome $\hat{w} = \HCMDec(\dk, (h, \resp))$ and the sign bit $\varsigma = \gamma\cdot\hat{u} + \hat{x}_0$. The experiment outputs $(\flag, \hat{w}, \varsigma)$.
\end{enumerate}
\end{algobox}
We write $\Pr_{\Tab_\gamma}$ and $\E_{\Tab_\gamma}$ for probabilities and expectations in this experiment, and we call $\hat{\ell} \in \Ftwo^{\labels}$ the \emph{decoded table}. We stress that the table experiment, and the matrix $W$ that we define from it, are used only in the analysis, since the verifier never sends a query for $\Tab_\gamma$.

\paragraph{Consistent Tables.} The reply of a cheating prover may decode to a table that is not the table $\mon(V)$ of any point $V$, and we now introduce notation to measure this. For a table $y \in \Ftwo^{\labels}$, let $\lin(y) = (y_i)_{i \in \indset} \in \Ftwo^{n_0}$ be its vector of linear labels, and for the decoded table $\hat{\ell}$, write $\lin(\hat{\ell}) = (\hat{\ell}_U, \hat{\ell}_X, \hat{\ell}_R)$ according to the three blocks of $\indset$. The \emph{defect matrix} $\Theta(y)$ of a table $y$ is the symmetric $n_0 \times n_0$ matrix over $\Ftwo$ with
\begin{equation}\label{eq:defect}
    \Theta(y)_{ii} = 0 \qquad\text{and}\qquad \Theta(y)_{ij} = y_{ij} + y_iy_j \quad\text{for } i < j.
\end{equation}
We say that a table $y$ is \emph{consistent} if $\Theta(y) = 0$, or equivalently, if $y = \mon(\lin(y))$. Observe that the calibration check $\Pass$ holds exactly when the block of $\Theta(\hat{\ell})$ with rows and columns in $\indset_R$ vanishes, and so every consistent decoded table passes the check.

\paragraph{The Three Lemmas.} Let $f \in \polyfam$ and $\gamma' \in \Ftwo^{m'}$. Since the derivative $q = \Delta_{(\gamma, \gamma')}f$ is a polynomial of degree at most two in $(u, x)$, we can write it as
\begin{equation}\label{eq:q-coefficients}
    q = q_0 + \mu\cdot\mon(u, x, \varrho),
\end{equation}
where $q_0 \in \Ftwo$ is its constant term and $\mu \in \Ftwo^{\labels}$ is supported on $\indset_U \cup \indset_X$. In particular, if the decoded table $\hat{\ell}$ is consistent, then $q_0 + \mu\cdot\hat{\ell} = q(\hat{\ell}_U, \hat{\ell}_X)$. The first lemma says that the correlation $C_f(\gamma, \gamma')$ can be computed in the table experiment, up to a small error.
\begin{lemma}[Transferring the Correlation]\label{claim:step3}
    Let $\gamma \in \Ftwo^m$, $f \in \polyfam$ and $\gamma' \in \Ftwo^{m'}$, let $C_f(\gamma, \gamma')$ be the correlation with exactly uniform sampling, and let $q_0$ and $\mu$ be the coefficients of $q = \Delta_{(\gamma, \gamma')}f$ as in \cref{eq:q-coefficients}. Then,
    \begin{equation*}
        \left|C_f(\gamma, \gamma') - \E_{\Tab_\gamma}\left[\flag\cdot\ind{\Pass}\cdot(-1)^{\varsigma + q_0 + \mu\cdot\hat{\ell}}\right]\right| \leq 2^{k+1}S\epsgate + 2^{1 - \binom{k}{2}}.
    \end{equation*}
\end{lemma}
The second lemma says that the table experiment is symmetric under the invertible affine maps of the point that fix its data part or add $\gamma$ to it.
\begin{lemma}[Symmetry of the Table Experiment]\label{claim:symmetry}
    Let $\gamma \in \Ftwo^m$, and let $A(V) = \hat{D}V + \hat{b}$ be an invertible affine map on $\Ftwo^{n_0}$ of the form
    \begin{equation*}
        \hat{D} = \begin{pmatrix} I_m & 0 \\ \hat{C} & \hat{B} \end{pmatrix}, \qquad \hat{b} = \begin{pmatrix} b_0\gamma \\ \hat{b}' \end{pmatrix},
    \end{equation*}
    with respect to the blocks $\indset_U$ and $\indset_X \cup \indset_R$, where $b_0 \in \zo$. Then, in the table experiment,
    \begin{equation*}
        \left(\flag,\, \varsigma,\, \lin(\hat{\ell}),\, \Theta(\hat{\ell})\right) \eqd \left(\flag,\, \varsigma,\, A(\lin(\hat{\ell})),\, \hat{D}\,\Theta(\hat{\ell})\,\hat{D}^\transp\right).
    \end{equation*}
\end{lemma}
Finally, the third lemma says that the flag is rarely raised on a decoded table that passes the calibration check but is inconsistent.
\begin{lemma}[Inconsistent Tables]\label{claim:defect}
    For every $\gamma \in \Ftwo^m$,
    \begin{equation*}
        \Pr_{\Tab_\gamma}\left[\flag = 1 \wedge \Pass \wedge \Theta(\hat{\ell}) \neq 0\right] \leq 10\cdot 2^{-k}.
    \end{equation*}
\end{lemma}

\subsection{The Matrix \texorpdfstring{$W$}{W} and the Proof of the Correlation Lemma}\label{sec:corr-matrix}
In this section, we define the matrix $W$ and we prove the correlation lemma (\cref{lem:correlation}), assuming the three lemmas of \cref{sec:corr-table}.

\paragraph{The Matrix $W$.} For $\gamma, u \in \Ftwo^m$, we define
\begin{equation}\label{eq:nu-def}
    W_{u, u + \gamma} = \E_{\Tab_\gamma}\left[\flag\cdot\ind{\Theta(\hat{\ell}) = 0}\cdot\ind{\hat{\ell}_U = u}\cdot(-1)^{\varsigma}\right].
\end{equation}
This defines every entry $W_{u, u'}$ exactly once, namely for $\gamma = u + u'$. To motivate the definition, consider the honest prover with a state $\rho$ in the ideal experiment. Once its decoded table is the table of a point with data part $u$, its data and spare qubits are in a superposition of $(u, 0)$ and $(u + \gamma, 1)$, and $(-1)^{\varsigma}$ measures the coherence between the two, so that $W_{u, u + \gamma}$ is the real part of $\rho_{u, u + \gamma}$.

The following claim collects the properties of $W$ and of the decoded table that we need, and we prove it by applying the symmetry of the table experiment (\cref{claim:symmetry}) to translations of the point, for which $\hat{D}$ is the identity matrix and hence the defect matrix does not change.
\begin{claim}[Properties of $W$ and of the Decoded Table]\label{claim:W}
    The matrix $W$ is real and symmetric, and $\sum_{u, u'}|W_{u, u'}| \leq 2^m$. Further, for every $\gamma \in \Ftwo^m$, in the table experiment, $\hat{\ell}_X$ is uniformly random and independent of $(\flag, \varsigma, \hat{\ell}_U, \Theta(\hat{\ell}))$.
\end{claim}
\begin{proof}
    The matrix $W$ is real by definition. Further, for each $\gamma$, we have $\sum_{u}|W_{u, u + \gamma}| \leq \E_{\Tab_\gamma}[\flag] \leq 1$, since the events $\hat{\ell}_U = u$ are disjoint, and summing over $\gamma$ gives $\sum_{u, u'}|W_{u, u'}| \leq 2^m$. Now, fix $\gamma$, and consider the following two kinds of translations.
    \begin{itemize}
        \item \emph{$W$ is symmetric.} For the translation $A(V) = V + (\gamma, 0, 0)$, \cref{claim:symmetry} gives
        \begin{equation*}
            \left(\flag,\, \varsigma,\, \hat{\ell}_U,\, \Theta(\hat{\ell})\right) \eqd \left(\flag,\, \varsigma,\, \hat{\ell}_U + \gamma,\, \Theta(\hat{\ell})\right),
        \end{equation*}
        and thus $W_{u, u + \gamma} = W_{u + \gamma, u}$ for all $u$.
        \item \emph{$\hat{\ell}_X$ is uniform and independent.} For the translation $A(V) = V + (0, x', 0)$ with $x' \in \Ftwo^{m'}$, \cref{claim:symmetry} gives
        \begin{equation*}
            \left(\flag,\, \varsigma,\, \hat{\ell}_U,\, \hat{\ell}_X,\, \Theta(\hat{\ell})\right) \eqd \left(\flag,\, \varsigma,\, \hat{\ell}_U,\, \hat{\ell}_X + x',\, \Theta(\hat{\ell})\right).
        \end{equation*}
        Since this holds for every $x'$, it also holds for a uniformly random $x'$ that is independent of the table experiment. On the right hand side, $\hat{\ell}_X + x'$ is then uniformly random and independent of $(\flag, \varsigma, \hat{\ell}_U, \Theta(\hat{\ell}))$, and hence the same holds for $\hat{\ell}_X$ on the left hand side. \qedhere
    \end{itemize}
\end{proof}

\paragraph{Completing the Proof.} We can now prove the correlation lemma.
\begin{proof}[Proof of \cref{lem:correlation}]
    Let $W$ be the matrix of \cref{eq:nu-def}. By \cref{claim:W}, it is real and symmetric with $\sum_{u, u'}|W_{u, u'}| \leq 2^m$, and it remains to prove \cref{eq:corr-formula}. We first do so for exactly uniform sampling, and then we account for the truncated sampling of $\MPGen$.

    \emph{Exactly uniform sampling.} Fix $f \in \polyfam$, $\gamma \in \Ftwo^m$ and $\gamma' \in \Ftwo^{m'}$, and let $q = \Delta_{(\gamma, \gamma')}f$ with the coefficients $q_0, \mu$ of \cref{eq:q-coefficients}. We pass from the correlation $C_f(\gamma, \gamma')$ to the matrix $W$ in three steps.
    \begin{enumerate}
        \item By \cref{claim:step3}, the correlation $C_f(\gamma, \gamma')$ is equal to
        \begin{equation*}
            \E_{\Tab_\gamma}\left[\flag\cdot\ind{\Pass}\cdot(-1)^{\varsigma + q_0 + \mu\cdot\hat{\ell}}\right]
        \end{equation*}
        up to an error of $2^{k+1}S\epsgate + 2^{1 - \binom{k}{2}}$.
        \item Since every consistent table passes the calibration check, we have $\ind{\Pass} = \ind{\Theta(\hat{\ell}) = 0} + \ind{\Pass \wedge \Theta(\hat{\ell}) \neq 0}$. Further, recall that $q_0 + \mu\cdot\hat{\ell} = q(\hat{\ell}_U, \hat{\ell}_X)$ on consistent tables. Hence, the expectation above differs from
        \begin{equation*}
            \E_{\Tab_\gamma}\left[\flag\cdot\ind{\Theta(\hat{\ell}) = 0}\cdot(-1)^{\varsigma + q(\hat{\ell}_U, \hat{\ell}_X)}\right]
        \end{equation*}
        by at most $\Pr_{\Tab_\gamma}[\flag = 1 \wedge \Pass \wedge \Theta(\hat{\ell}) \neq 0]$, which is at most $10\cdot 2^{-k}$ by \cref{claim:defect}.
        \item Since $\hat{\ell}_X$ is uniformly random and independent of $(\flag, \varsigma, \hat{\ell}_U, \Theta(\hat{\ell}))$ by \cref{claim:W}, the last expectation is exactly
        \begin{equation*}
            \sum_{u \in \Ftwo^m}W_{u, u + \gamma}\,\E_{x}\left[(-1)^{q(u, x)}\right].
        \end{equation*}
    \end{enumerate}
    Therefore, \cref{eq:corr-formula} holds with the error
    \begin{equation*}
        2^{k+1}S\epsgate + 2^{1 - \binom{k}{2}} + 10\cdot 2^{-k} \leq \eta - 2^{-k-1},
    \end{equation*}
    where we used that $2^{1 - \binom{k}{2}} \leq 2^{-k-1}$, which holds since $\binom{k}{2} \geq k + 2$ for the number $k \geq 4$ of calibration variables.

    \emph{Truncated sampling.} Finally, recall that $\MPGen$ samples the invertible block of the matrix $\Phi$ by truncated rejection sampling, which fails with probability at most $2^{-k-2}$. For each correlation, we couple the experiments with truncated and with exactly uniform sampling so that they differ only when the sampling fails. Thus, each correlation $C_f(\gamma, \gamma')$ changes by at most $2\cdot 2^{-k-2} = 2^{-k-1}$, while the matrix $W$ does not change, since it is defined with exactly uniform sampling. Hence, \cref{eq:corr-formula} holds with the error $\eta$ for the protocol as defined in \cref{sec:mp-construction}, which proves \cref{lem:correlation}.
\end{proof}

\subsection{Transferring the Correlation to the Table Experiment}\label{sec:corr-check}
In this section, we prove \cref{claim:step3}, which transfers the correlation $C_f(\gamma, \gamma')$ to the table experiment. We first transfer a single parity of the decoded outcome, and we then expand the calibration check into such parities. Let $\gamma$, $f$, $\gamma'$, $q$, $q_0$ and $\mu$ be as in the lemma.

\paragraph{Transferring a Single Parity.} The correlation $C_f(\gamma, \gamma')$ involves the parity of the decoded outcome in the direction $(\gamma, 0, \gamma', 0, 0)$, to which the expansion of the calibration check below adds a vector $\zeta$ of labels that is supported on $\indset_R$. The following claim transfers each of the resulting parities.
\begin{claim}[Transfer of a Single Parity]\label{claim:table}
    Let $\zeta \in \Ftwo^{\labels}$ be supported on $\indset_R$. If $(\gamma, \gamma', \zeta) \neq 0$, then
    \begin{equation*}
        \left|T_{f + \Cal}\big((\gamma, 0, \gamma', 0, \zeta)\big) - (-1)^{q_0}\,T_{\Tab_\gamma}\big((\gamma, 1, 0, 0, \zeta + \mu)\big)\right| \leq 2S\epsgate.
    \end{equation*}
\end{claim}
\begin{proof}
    Let $d = (\gamma, 0, \gamma', 0, \zeta)$ and $d' = (\gamma, 1, \gamma', 0, \zeta)$. We first use affine covariance to replace the direction $d$ by $d'$, we then use derivative comparison to replace the polynomial $f + \Cal$ by a polynomial $g$, and finally we use affine covariance again to relate $g$ to $\Tab_\gamma$.

    \emph{Step 1: Adding the spare variable to the direction.} Since $(\gamma, \gamma', \zeta) \neq 0$, the direction $d$ is $1$ at some coordinate other than $x_0$. Let $D$ be the linear map that adds this coordinate of $w$ to $x_0$ and fixes all other coordinates. Then $(D, 0) \in \grp$ and $Dd = d'$. Further, since $f + \Cal$ does not involve $x_0$, we have $(f + \Cal)\circ D = f + \Cal$. Hence, affine covariance, applied to the polynomial $f + \Cal$ with the map $(D, 0)$ and $a' = 0$, gives $T_{f + \Cal}(d) = T_{f + \Cal}(d')$.

    \emph{Step 2: Changing the polynomial.} Let $D'$ be the linear map
    \begin{equation*}
        D'(u, x_0, x, \varrho, \ell) = (u,\; x_0,\; x + x_0\gamma',\; \varrho,\; \ell + x_0\mu),
    \end{equation*}
    and let $g(w) = \Tab_\gamma(D'w) + q_0x_0$, which is again a cubic polynomial since $D'$ is linear. We show that $\Delta_{d'}g = \Delta_{d'}(f + \Cal)$. We have $D'd' = (\gamma, 1, 0, 0, \zeta + \mu)$, and hence \cref{eq:tab-derivative} gives
    \begin{equation*}
        (\Delta_{d'}g)(w) = (\Delta_{D'd'}\Tab_\gamma)(D'w) + q_0 = (\zeta + \mu)\cdot\mon(u + x_0\gamma,\, x + x_0\gamma',\, \varrho) + q_0.
    \end{equation*}
    Now, since $\zeta$ is supported on $\indset_R$, we have $\zeta\cdot\mon(u + x_0\gamma, x + x_0\gamma', \varrho) = \zeta\cdot\mon(u, x, \varrho)$, and since $\mu$ is supported on $\indset_U \cup \indset_X$, \cref{eq:q-coefficients} gives $\mu\cdot\mon(u + x_0\gamma, x + x_0\gamma', \varrho) + q_0 = q(u + x_0\gamma, x + x_0\gamma')$. Further, the derivative $q = \Delta_{(\gamma, \gamma')}f$ is invariant under the translation by $(\gamma, \gamma')$, and thus
    \begin{equation*}
        (\Delta_{d'}g)(w) = \zeta\cdot\mon(u, x, \varrho) + q(u, x).
    \end{equation*}
    On the other hand, we have $\Delta_{d'}f = \Delta_{(\gamma, \gamma')}f = q$, and also $\Delta_{d'}\Cal = \zeta\cdot\mon(u, x, \varrho)$, since $\Cal(\varrho, \ell)$ is the sum of the products of the label variables supported on $\indset_R$ with their monomials. Thus, the two derivatives are equal, and derivative comparison gives $|T_{f + \Cal}(d') - T_g(d')| \leq 2S\epsgate$.

    \emph{Step 3: Removing the change of variables.} We have $(D', 0) \in \grp$, and $g(w) = \Tab_\gamma(D'w) + a'\cdot w$ for the vector $a'$ that is $q_0$ at the coordinate $x_0$ and zero elsewhere. Since $D'd' = (\gamma, 1, 0, 0, \zeta + \mu)$ and $a'\cdot d' = q_0$, affine covariance, applied to the polynomial $\Tab_\gamma$ with the map $(D', 0)$ and the vector $a'$, gives $T_g(d') = (-1)^{q_0}\,T_{\Tab_\gamma}((\gamma, 1, 0, 0, \zeta + \mu))$. Combining the three steps proves the claim.
\end{proof}

\paragraph{Expanding the Calibration Check.} The calibration check $\Pass$ depends only on the $k + \binom{k}{2}$ decoded labels that are supported on $\indset_R$. Hence, its indicator has the Fourier expansion
\begin{equation}\label{eq:pass-fourier}
    \ind{\Pass} = \sum_{\zeta}c_\zeta\cdot(-1)^{\zeta\cdot\hat{\ell}}, \qquad\text{where } c_\zeta = 2^{-k - \binom{k}{2}}\sum_{y}(-1)^{\zeta\cdot y},
\end{equation}
where $\zeta$ ranges over the vectors in $\Ftwo^{\labels}$ that are supported on $\indset_R$, and $y$ ranges over the assignments of these $k + \binom{k}{2}$ labels that pass the check. Since there are exactly $2^k$ such assignments, namely those with $y_{ij} = y_iy_j$ for all $i < j$, we have $|c_\zeta| \leq 2^{-\binom{k}{2}}$ for all $\zeta$, and summing over the $2^{k + \binom{k}{2}}$ vectors $\zeta$ gives
\begin{equation}\label{eq:fourier-mass}
    \sum_{\zeta}|c_\zeta| \leq 2^k.
\end{equation}
We can now prove the lemma.
\begin{proof}[Proof of \cref{claim:step3}]
    By the definition of the correlation (\cref{eq:corr-def}) and by \cref{eq:pass-fourier}, we have
    \begin{equation*}
        C_f(\gamma, \gamma') = \sum_{\zeta}c_\zeta\cdot T_{f + \Cal}\big((\gamma, 0, \gamma', 0, \zeta)\big).
    \end{equation*}
    Similarly, since $\varsigma + \mu\cdot\hat{\ell} + \zeta\cdot\hat{\ell}$ is the parity of the outcome in the direction $(\gamma, 1, 0, 0, \zeta + \mu)$, we have
    \begin{equation*}
        \E_{\Tab_\gamma}\left[\flag\cdot\ind{\Pass}\cdot(-1)^{\varsigma + q_0 + \mu\cdot\hat{\ell}}\right] = \sum_{\zeta}c_\zeta\cdot(-1)^{q_0}\,T_{\Tab_\gamma}\big((\gamma, 1, 0, 0, \zeta + \mu)\big).
    \end{equation*}
    We now compare the two sums term by term. For every $\zeta$ with $(\gamma, \gamma', \zeta) \neq 0$, \cref{claim:table} bounds the difference of the two terms by $|c_\zeta|\cdot 2S\epsgate$, and by \cref{eq:fourier-mass} these differences sum to at most $2^{k+1}S\epsgate$. The only remaining term is $\zeta = 0$ in the case $(\gamma, \gamma') = 0$, where each of the two terms is at most $|c_0| \leq 2^{-\binom{k}{2}}$ in absolute value, and so their difference is at most $2^{1 - \binom{k}{2}}$.
\end{proof}

\subsection{Symmetry of the Table Experiment}\label{sec:corr-symmetry}
In this section, we prove \cref{claim:symmetry}, which says that the table experiment is symmetric under the invertible affine maps of the point that fix its data part or add $\gamma$ to it. We first show that every invertible affine map $A$ of the point gives an action $y \mapsto A\bullet y$ on all tables, including the inconsistent ones, and we then prove the lemma.

\paragraph{The Action on Tables.} The action extends the change $\mon(V) \mapsto \mon(A(V))$ from consistent tables to all tables.
\begin{claim}[Affine Maps Acting on Tables]\label{claim:table-action}
    Let $A(V) = \hat{D}V + \hat{b}$ be an invertible affine map on $\Ftwo^{n_0}$. There are a unique matrix $M$ and a unique vector $\bar{c}$ such that
    \begin{equation}\label{eq:table-action}
        \mon(A(V)) = M\mon(V) + \bar{c} \qquad\text{for all } V \in \Ftwo^{n_0}.
    \end{equation}
    Further, the matrix $M$ is invertible, and the map $A\bullet y = My + \bar{c}$ on tables $y \in \Ftwo^{\labels}$ satisfies
    \begin{equation*}
        A^{-1}\bullet(A\bullet y) = y, \qquad \lin(A\bullet y) = A(\lin(y)) \qquad\text{and}\qquad \Theta(A\bullet y) = \hat{D}\,\Theta(y)\,\hat{D}^\transp.
    \end{equation*}
\end{claim}
\begin{proof}
    The entries of $\mon(A(V))$ are polynomials of degree at most two in $V$, and the constant $1$ and the monomials of $V$ are linearly independent as functions of $V$. Hence, there are a unique $M$ and a unique $\bar{c}$ as in \cref{eq:table-action}.

    To prove the properties of the action, we view a table $y$ as the linear functional $\mathsf{ev}_y$ on the multilinear polynomials of degree at most two in $V$ that is defined by $\mathsf{ev}_y(1) = 1$, $\mathsf{ev}_y(V_i) = y_i$ and $\mathsf{ev}_y(V_iV_j) = y_{ij}$ for $i < j$, where products of polynomials are always reduced to their multilinear form. Then \cref{eq:table-action} says that
    \begin{equation}\label{eq:functional-action}
        \mathsf{ev}_{A\bullet y}(p) = \mathsf{ev}_y(p\circ A)
    \end{equation}
    for every monomial $p$, and by linearity, it holds for every polynomial $p$ of degree at most two. We now show the three properties.
    \begin{itemize}
        \item \emph{Inverse.} Applying \cref{eq:functional-action} twice, we get $\mathsf{ev}_{A^{-1}\bullet(A\bullet y)}(p) = \mathsf{ev}_y(p\circ A^{-1}\circ A) = \mathsf{ev}_y(p)$ for all $p$, and hence $A^{-1}\bullet(A\bullet y) = y$. In particular, the map $y \mapsto My + \bar{c}$ is a bijection, and so $M$ is invertible.
        \item \emph{Linear labels.} Applying \cref{eq:functional-action} to the polynomials $V_i$ gives $\lin(A\bullet y) = \hat{D}\lin(y) + \hat{b} = A(\lin(y))$.
        \item \emph{Defect matrix.} For polynomials $p, p'$ of degree at most one, let
        \begin{equation*}
            \langle p, p'\rangle_y = \mathsf{ev}_y(pp') + \mathsf{ev}_y(p)\,\mathsf{ev}_y(p').
        \end{equation*}
        This form is bilinear, it vanishes when $p$ or $p'$ is a constant, and $\langle V_i, V_j\rangle_y = \Theta(y)_{ij}$ for all $i, j \in \indset$, including $i = j$. By \cref{eq:functional-action}, the entry $\Theta(A\bullet y)_{ij} = \langle V_i, V_j\rangle_{A\bullet y}$ is equal to $\langle A(V)_i, A(V)_j\rangle_y$, where $A(V)_i = \hat{D}_iV + \hat{b}_i$ is the $i$-th coordinate of $A(V)$ and $\hat{D}_i$ is the $i$-th row of $\hat{D}$. Since the form is bilinear and vanishes on constants, this is $\hat{D}_i\,\Theta(y)\,\hat{D}_j^\transp$, and so $\Theta(A\bullet y) = \hat{D}\,\Theta(y)\,\hat{D}^\transp$. \qedhere
    \end{itemize}
\end{proof}

\paragraph{Invariance of the Table Experiment.} We now use affine covariance to show that the table experiment is invariant under this action.
\begin{proof}[Proof of \cref{claim:symmetry}]
    Let $A$ be as in the lemma, and let $M$ and $\bar{c}$ be as in \cref{claim:table-action}. We first lift $A$ to a change of all the variables $w$ that maps $\Tab_\gamma$ to itself up to a linear term, and we then apply affine covariance.

    \emph{Lifting the map.} Let $(D, t)$ be the affine map on $\Ftwo^N$ given by
    \begin{equation*}
        \big(u,\; x_0,\; (x, \varrho),\; \ell\big) \;\mapsto\; \big(u,\;\; x_0 + b_0,\;\; \hat{C}(u + x_0\gamma) + \hat{B}(x, \varrho) + \hat{b}',\;\; M^{\invtransp}\ell\big).
    \end{equation*}
    This map fixes $u$ and is invertible, and thus $(D, t) \in \grp$. Writing $V_\gamma(w) = (u + x_0\gamma, x, \varrho)$ for the point of the table polynomial, we claim that $V_\gamma(Dw + t) = A(V_\gamma(w))$ for all $w$. Indeed, the data part of $V_\gamma(Dw + t)$ is $u + (x_0 + b_0)\gamma$, which is also the data part of $A(V_\gamma(w))$, and this is where we use the spare variable, while the remaining coordinates agree by the definition of $(D, t)$. Hence, by \cref{eq:table-action},
    \begin{equation*}
        \Tab_\gamma(Dw + t) = (M^{\invtransp}\ell)\cdot\big(M\mon(V_\gamma) + \bar{c}\big) = \Tab_\gamma(w) + (M^{-1}\bar{c})\cdot\ell.
    \end{equation*}

    \emph{Applying affine covariance.} Let $a' \in \Ftwo^N$ be the vector that is $M^{-1}\bar{c}$ on the label coordinates and zero elsewhere. Since the label part of $t$ is zero, we have $\Tab_\gamma(t) = 0$, and so the polynomial $\Tab_\gamma(Dw + t) + a'\cdot w + \Tab_\gamma(t)$ is again $\Tab_\gamma(w)$. Therefore, affine covariance shows that in the table experiment,
    \begin{equation*}
        (\flag,\, \hat{w}) \eqd (\flag,\, D^\transp\hat{w} + a').
    \end{equation*}
    We now compute the table and the sign bit of the outcome $D^\transp\hat{w} + a'$.
    \begin{itemize}
        \item \emph{The table.} Since the label part of $Dw + t$ is $M^{\invtransp}\ell$ and its other coordinates do not involve $\ell$, the label part of $D^\transp\hat{w} + a'$ is $M^{-1}\hat{\ell} + M^{-1}\bar{c}$. This is the table $A^{-1}\bullet\hat{\ell}$, since $A\bullet(M^{-1}\hat{\ell} + M^{-1}\bar{c}) = \hat{\ell}$.
        \item \emph{The sign bit.} The sign bit is the parity $\varsigma = d_0\cdot\hat{w}$ in the direction $d_0 = (\gamma, 1, 0, 0, 0)$, and $Dd_0 = d_0$, since $\hat{C}(u + x_0\gamma) = \hat{C}(\gamma + \gamma) = 0$ for $(u, x_0) = (\gamma, 1)$. Since also $a'\cdot d_0 = 0$, we get $d_0\cdot(D^\transp\hat{w} + a') = (Dd_0)\cdot\hat{w} = \varsigma$, and so the sign bit does not change.
    \end{itemize}
    We conclude that $(\flag, \varsigma, \hat{\ell}) \eqd (\flag, \varsigma, A^{-1}\bullet\hat{\ell})$. Since the inverse $A^{-1}(V) = \hat{D}^{-1}V + \hat{D}^{-1}\hat{b}$ has the same form as $A$, where the data part of $\hat{D}^{-1}\hat{b}$ is again $b_0\gamma$, the same holds with $A$ in place of $A^{-1}$, and the lemma now follows from the formulas for $\lin(A\bullet\hat{\ell})$ and $\Theta(A\bullet\hat{\ell})$ in \cref{claim:table-action}.
\end{proof}

\subsection{Detecting Inconsistent Tables}\label{sec:corr-defect}
In this section, we prove \cref{claim:defect}, which bounds the probability that the flag is raised on an inconsistent table that passes the calibration check. We first prove a bound for a fixed nonzero defect matrix and the rows of a random matrix $\hat{D}$, and we then combine it with the symmetry of the table experiment.
\begin{claim}[Random Rows]\label{claim:random-rows}
    Let $\hat{C}$ be a uniformly random $(m' + k) \times m$ matrix and $\hat{B}$ an independent uniformly random invertible $(m' + k) \times (m' + k)$ matrix over $\Ftwo$, let $\hat{D}$ be as in \cref{claim:symmetry}, and let $z_1, \dots, z_k \in \Ftwo^{n_0}$ be the $k$ rows of $\hat{D}$ with indices in $\indset_R$, written as column vectors. Then, for every nonzero symmetric $n_0 \times n_0$ matrix $\Theta_0$ over $\Ftwo$ with zero diagonal,
    \begin{equation}\label{eq:isotropic}
        \Pr_{\hat{D}}\left[z_i^\transp\,\Theta_0\,z_j = 0 \;\text{ for all } i < j \leq k\right] \leq 10\cdot 2^{-k}.
    \end{equation}
\end{claim}
\begin{proof}
    We first prove a stronger bound for independent rows, and we then compare the rows of $\hat{D}$ with independent ones.

    \emph{Independent rows.} Suppose that $z_1, \dots, z_k$ are independent and uniformly random. A nonzero symmetric matrix with zero diagonal over $\Ftwo$ has rank at least two, since a symmetric matrix of rank one is of the form $vv^\transp$ with $v \neq 0$, and its diagonal is $v$. Thus, $\Pr[\Theta_0 z_i = 0] \leq 1/4$ for each $i$. Let $i^*$ be the first index with $\Theta_0 z_{i^*} \neq 0$, if there is one. The probability that there is no such index is at most $4^{-k}$. Further, for each $i \in [k]$, the event $i^* = i$ requires that $\Theta_0 z_1 = \dots = \Theta_0 z_{i - 1} = 0$, and so it has probability at most $4^{-(i - 1)}$. Conditioned on $i^* = i$, each of the $k - i$ later rows $z_j$ satisfies $z_i^\transp\,\Theta_0\,z_j = 0$ with probability $1/2$, independently. Hence, the probability of the event in \cref{eq:isotropic} is at most
    \begin{equation*}
        4^{-k} + \sum_{i=1}^{k}4^{-(i - 1)}\cdot 2^{-(k - i)} = 4^{-k} + 2^{-k}\sum_{i=1}^{k}2^{2 - i} \leq 5\cdot 2^{-k}.
    \end{equation*}

    \emph{The rows of $\hat{D}$.} The parts of the actual rows $z_1, \dots, z_k$ in $\indset_U$ are rows of the uniformly random matrix $\hat{C}$, and their parts in $\indset_X \cup \indset_R$ are rows of $\hat{B}$. Since every linearly independent $k$-tuple of vectors extends to the same number of invertible matrices, the rows $z_1, \dots, z_k$ are thus distributed as independent uniformly random vectors conditioned on the event that their parts in $\indset_X \cup \indset_R$ are linearly independent. Without the conditioning, these parts are $k$ independent uniformly random vectors in $\Ftwo^{m' + k}$, and by a union bound over their nonzero linear combinations, they are linearly dependent with probability at most $2^k\cdot 2^{-(m' + k)} = 2^{-m'} \leq 1/2$. Hence, the conditioning at most doubles the probability, which proves \cref{eq:isotropic}.
\end{proof}
We can now prove the lemma.
\begin{proof}[Proof of \cref{claim:defect}]
    Let $\hat{D}$ be a random matrix as in \cref{claim:random-rows} that is independent of the table experiment, with the rows $z_1, \dots, z_k$ defined there. We apply \cref{claim:symmetry} to the linear map $A(V) = \hat{D}V$ for each fixed value of $\hat{D}$. Recall that $\Pass$ holds exactly when the block of the defect matrix with rows and columns in $\indset_R$ vanishes, and note that the entries of this block of $\hat{D}\,\Theta(\hat{\ell})\,\hat{D}^\transp$ are $z_i^\transp\,\Theta(\hat{\ell})\,z_j$. Further, since $\hat{D}$ is invertible, $\hat{D}\,\Theta(\hat{\ell})\,\hat{D}^\transp$ is nonzero if and only if $\Theta(\hat{\ell})$ is nonzero. Hence,
    \begin{equation*}
        \Pr_{\Tab_\gamma}\left[\flag = 1 \wedge \Pass \wedge \Theta(\hat{\ell}) \neq 0\right] = \Pr\left[\flag = 1 \wedge \Theta(\hat{\ell}) \neq 0 \wedge z_i^\transp\,\Theta(\hat{\ell})\,z_j = 0 \text{ for all } i < j \leq k\right].
    \end{equation*}
    Since $\hat{D}$ is independent of the flag $\flag$ and the decoded table $\hat{\ell}$, we can apply \cref{claim:random-rows} with $\Theta_0 = \Theta(\hat{\ell})$ for each fixed value of $(\flag, \hat{\ell})$ with $\Theta(\hat{\ell}) \neq 0$, and so this probability is at most $10\cdot 2^{-k}$.
\end{proof}

%% file: sections/history.tex
\section{History Tests with Circuit-Independent Bases}\label{sec:history}
In this section, we construct the \emph{history tests}, which are the tests that our verification protocols apply to the state of the prover. As in previous works, we test a Feynman--Kitaev history state (\cite{Fey86,KSV02}) of the computation with measurements in product bases (\cite{BL08,MNS16,FHM18}). However, our setting has the additional requirement that these bases do not depend on the circuit $C$, since the verifier has to fix them before it knows $C$. We first define the type of test that we consider.

\begin{definition}[Product-Basis Test]\label{def:pbt}
    A \emph{product-basis test} on $m$ qubits consists of $T + 1$ pairs $(\theta_j, \Rej_j)$ for $j \in \{0, \dots, T\}$, where $\theta_j \in \zo^m$ is a product basis (\cref{sec:notation}) and $\Rej_j \subseteq \zo^m$ is a set of outcomes. The test samples a uniformly random \emph{check} $j \samp \{0, \dots, T\}$, measures the state in the basis $\theta_j$, and rejects if and only if the outcome is in $\Rej_j$. We call
    \begin{equation*}
        \Pi_j = \sum_{y \in \Rej_j}\Pi^{\theta_j}_y \qquad\text{and}\qquad A = \frac{1}{T + 1}\sum_{j=0}^{T}\Pi_j
    \end{equation*}
    the \emph{rejection projector} of the check $j$ and the \emph{Hamiltonian} of the test, respectively, where $\Pi^{\theta_j}_y$ is the projector onto the outcome $y$ in the basis $\theta_j$. For a matrix $W$, we call $\tr(WA)$ the \emph{energy} of $W$.
\end{definition}
Here, recall that the basis $\theta_j$ measures the $i$-th qubit in the standard basis if the $i$-th entry of $\theta_j$ is $0$, and in the Hadamard basis if this entry is $1$. Note that the energy of a density matrix is the probability that the test rejects it. We define the energy for all matrices $W$, since our measurement protocol describes the state of a cheating prover by a matrix with restricted positivity (\cref{def:restricted}), which need not be a density matrix.

Now, recall from \cref{def:circuit} that a size-$n$ circuit $C$ has $n$ wires and $n$ gates from the gate set $\{H, \Tof, I\}$, where the first wires form the witness register, which may be empty, all other wires have fixed input bits $\anc_C$, and the last wires form the output register. The circuit accepts if a measurement of its last wire gives $1$, and if the witness register is empty, we write $\dist_C$ for its output distribution.

We construct two versions of the history test of a circuit $C$, which both check that the state is a history state of $C$, use the same bases and differ only in the check $j = 0$. The \emph{decision test} additionally checks that the circuit accepts, whereas the \emph{sampling test} does not check the output. We denote the rejection sets, the rejection projectors and the Hamiltonian by $\Rej_{C, j}$, $\Pi_{C, j}$ and $A_C$ for the decision test, and by $\Rej^{\samptag}_{C, j}$, $\Pi^{\samptag}_{C, j}$ and $A^{\samptag}_C$ for the sampling test.

\begin{theorem}[History Tests]\label{thm:history}
    There are polynomials $T_n$, $q_n$ and $L_0 = L_0(n, B)$ such that the following holds for every $n$ and every power of two $B = 2^\tau > T_n$, where $T = B - 1$ and $m = \tau + q_n$. There are $B$ product bases $\theta_0 = 0^m, \theta_1, \dots, \theta_T \in \zo^m$ such that every size-$n$ circuit $C$ has a decision test and a sampling test on $m$ qubits that both use these bases and satisfy the following.
    \begin{enumerate}
        \item\label{item:hist-eff} \textbf{Efficiency.} Each basis $\theta_j$ can be computed in time $\poly(n, \tau)$, and membership of an outcome $y$ in $\Rej_{C, j}$ or $\Rej^{\samptag}_{C, j}$ can be decided in time $\poly(n, \tau)$ given $C$.
        \item\label{item:hist-complete} \textbf{Completeness.} For every state $\ket{\xi}$ of the witness register of $C$, there is a \emph{history state} $\ket{h_C(\xi)}$ on $m$ qubits, which can be prepared from $C$ and $\ket{\xi}$ in time $\poly(n, B)$, such that
        \begin{gather*}
            A^{\samptag}_C\ket{h_C(\xi)} = 0, \qquad \Pi_{C, j}\ket{h_C(\xi)} = 0 \;\text{ for } j \geq 1, \\
            \bra{h_C(\xi)}\Pi_{C, 0}\ket{h_C(\xi)} = \frac{1}{B}\Pr[C \text{ rejects } \ket{\xi}].
        \end{gather*}
        If the witness register of $C$ is empty, we write $\ket{h_C}$ for this state and $P_C = \ketbra{h_C}$.
        \item\label{item:hist-decision} \textbf{Decision gap.} If $C$ accepts every state of its witness register with probability at most $1/2$, then $A_C \succeq \frac{1}{32B^3}\cdot I$.
        \item\label{item:hist-sampling} \textbf{Sampling gap.} If the witness register of $C$ is empty, then $A^{\samptag}_C \succeq \frac{1}{2B^3}\cdot(I - P_C)$.
        \item\label{item:hist-output} \textbf{Output distribution.} If the witness register of $C$ is empty, then there is an \emph{output function} $\outf_C$, computable in time $\poly(n, \tau)$ given $C$, such that if $y$ is the outcome of a standard basis measurement of $\ket{h_C}$, then the distribution of $\outf_C(y)$ is within statistical distance $T_n/B$ of $\dist_C$.
        \item\label{item:hist-explicit} \textbf{Explicitness.} The Hamiltonians $A_C$ and $A^{\samptag}_C$ are $L_0$-explicit (\cref{def:explicit}), and if the witness register of $C$ is empty, then so is the projector $P_C$.
    \end{enumerate}
\end{theorem}
Note that the bases $\theta_j$ depend only on $n$, $\tau$ and $j$, and so the verifier can indeed fix them before it knows $C$. Note also that there are at most $2^{q_n}$ size-$n$ circuits, since we will encode each circuit $C$ injectively as a string $\desc(C)$ of length at most $q_n$ (\cref{lem:universal}). Finally, our soundness proofs need explicitness (\cref{item:hist-explicit}), since the restricted positivity of a matrix $W$ bounds $r^\transp W r$ from below only for explicit vectors $r$ (\cref{def:restricted}).

The section is organized as follows. In \cref{sec:history-construction}, we define the history state, the two tests and the output function $\outf_C$, and we prove efficiency (\cref{item:hist-eff}). The definition of the history state uses a universal circuit, which we construct in \cref{sec:universal}. In \cref{sec:history-cost}, we compute the rejection probability of each check, and we prove completeness (\cref{item:hist-complete}) and the bound on the output distribution (\cref{item:hist-output}). Finally, in \cref{sec:history-proof}, we prove the two gaps (\cref{item:hist-decision,item:hist-sampling}), and in \cref{sec:history-explicit}, we prove that the two Hamiltonians and the projector $P_C$ are explicit (\cref{item:hist-explicit}).

\subsection{The History State and the Tests}\label{sec:history-construction}
In this section, we define the history state, the two history tests and the output function $\outf_C$, and we prove \cref{item:hist-eff} of \cref{thm:history}.

\paragraph{Main Idea.} Recall that the history state of a computation with gates $G_1, \dots, G_T$ is a uniform superposition over the times $t \in \{0, \dots, T\}$, where the term for the time $t$ consists of a \emph{clock value} that encodes $t$ and of the state of the data after the first $t$ gates. The test of a single computation step is based on the following observation. Suppose that the gate $G_t$ of step $t$ is an involution, and that the clock values of the times $t - 1$ and $t$ differ in exactly one bit. Then the operation that flips this clock bit and applies $G_t$ to the data swaps the two terms of the history state for the times $t - 1$ and $t$, and so their sum is a $+1$ eigenvector of this operation. If, moreover, $G_t$ is diagonal in a product basis, then this can be tested by measuring the clock bit in the Hadamard basis and the data in the eigenbasis of $G_t$.

Observe, however, that the basis of this measurement depends on the gate $G_t$, and so if we tested the history state of $C$ itself, as in the standard tests, then the bases would depend on $C$. To avoid this, we test the history state of one fixed \emph{universal circuit}, which takes a description of $C$ as a part of its input. Then, only the check of the initial state depends on $C$, and this check uses the standard basis for every circuit $C$.

\paragraph{The Gate Set.} To apply the observation above, we need gates that are involutions and that are diagonal in a product basis. Hence, we use the gate set
\begin{equation*}
    \gateset = \{I,\; \CNOT,\; \Tof,\; \CZ,\; \CZx\}, \qquad\text{where } \CZx = (H \otimes H)\,\CZ\,(H \otimes H).
\end{equation*}
Indeed, all gates in $\gateset$ are real symmetric involutions, and each of them is diagonal in a product basis, which we call its \emph{eigenbasis}: the standard basis on all wires, except for the Hadamard basis on the target wire of $\CNOT$ and $\Tof$ and on both wires of $\CZx$. For a gate $G \in \gateset$ and an outcome $y$ of a measurement in the eigenbasis of $G$, the corresponding eigenvalue of $G$ is $(-1)^{\mathsf{sgn}_G(y)}$, where $\mathsf{sgn}_G(y)$ is the product of the bits of $y$ at the wires of $G$, and $\mathsf{sgn}_I = 0$.

\paragraph{The Universal Circuit.} The following lemma, which we prove in \cref{sec:universal}, gives the fixed circuit whose history we test.
\begin{lemma}[Universal Circuit]\label{lem:universal}
    There are polynomials $T_n$ and $q_n$ such that for every $n$, there are gates $G_1, \dots, G_{T_n} \in \gateset$ on $q_n$ qubits, which can be constructed in polynomial time, and an injective encoding $\desc$ of size-$n$ circuits as strings of a common length, computable in polynomial time, with the following property. The $q_n$ qubits are divided into a description register $\rg{D}$, a register $\rg{Q}$ of $n$ qubits and a workspace register $\rg{Z}$, and for every size-$n$ circuit $C$ with unitary $U_C$ and every $n$-qubit state $\ket{\phi}$,
    \begin{equation*}
        G_{T_n}\cdots G_1\,\ket{\desc(C)}_{\rg{D}}\ket{\phi}_{\rg{Q}}\ket{0\cdots0}_{\rg{Z}} = \ket{\desc(C)}_{\rg{D}}\,(U_C\ket{\phi})_{\rg{Q}}\,\ket{\zeta_C}_{\rg{Z}},
    \end{equation*}
    where $\ket{\zeta_C}$ is a state that does not depend on $\ket{\phi}$.
\end{lemma}

\paragraph{The Clock.} Since we need consecutive clock values to differ in exactly one bit, we encode the time with the binary reflected Gray code $\gray$ on $\tau$ bits. Thus, $\gray(0), \dots, \gray(T)$ are all the strings in $\zo^\tau$, and $\gray(t - 1)$ and $\gray(t)$ differ in exactly one bit for each $t \in [T]$. We write $\iota_t$ for the position of this bit, and $\bar{\gray}_t \in \zo^{\tau - 1}$ for the common value of the other bits of $\gray(t - 1)$ and $\gray(t)$.

\paragraph{The History State.} We extend the sequence of \cref{lem:universal} by identity gates $G_t = I$ for $T_n < t \leq T$, and we write $U_t = G_t\cdots G_1$ for $t \in \{0, \dots, T\}$, so that $U_0 = I$. For a size-$n$ circuit $C$ and a state $\ket{\xi}$ of its witness register, the \emph{legal input} is
\begin{equation*}
    \ket{\init_C(\xi)} = \ket{\desc(C)}_{\rg{D}}\,\big(\ket{\xi}\ket{\anc_C}\big)_{\rg{Q}}\,\ket{0\cdots0}_{\rg{Z}},
\end{equation*}
and we write $P^{\init}_C$ for the projector onto the span of the legal inputs of $C$. Then, the \emph{history state} is the state on a clock register of $\tau$ qubits and the $q_n$ qubits of the universal circuit given by
\begin{equation}\label{eq:history}
    \ket{h_C(\xi)} = \frac{1}{\sqrt{B}}\sum_{t=0}^{T}\ket{\gray(t)}\otimes U_t\ket{\init_C(\xi)}.
\end{equation}
When the witness register is empty, we simply write $\ket{\init_C}$ and $\ket{h_C}$. The history state $\ket{h_C(\xi)}$ can be prepared from $C$ and $\ket{\xi}$ in time $\poly(n, B)$ as follows.
\begin{algobox}{Preparation of the history state $\ket{h_C(\xi)}$}
\begin{enumerate}[leftmargin=*,itemsep=2pt]
    \item Prepare the uniform superposition over all clock values and the legal input $\ket{\init_C(\xi)}$.
    \item For $t = 1, \dots, T$ in order, apply $G_t$ controlled on the event that the clock value is $\gray(t')$ for some $t' \geq t$.
\end{enumerate}
\end{algobox}
Indeed, on the term with the clock value $\gray(t')$, the second step applies exactly the gates $G_1, \dots, G_{t'}$, that is, the unitary $U_{t'}$. Further, this step consists of $T < B$ controlled gates, each of which takes time $\poly(n, \tau)$, and so the total time is $\poly(n, B)$.

\paragraph{The Tests.} We now define the two history tests, where $\Rej_{C, j}$ and $\Rej^{\samptag}_{C, j}$ are the sets of outcomes $y \in \zo^m$ for which the check $j$ rejects in the decision test and in the sampling test, respectively.
\begin{algobox}{History test for a size-$n$ circuit $C$}
Sample a uniformly random check $j \samp \{0, \dots, T\}$.
\begin{itemize}[leftmargin=*,itemsep=2pt]
    \item \emph{Endpoint check ($j = 0$).} Measure all qubits in the standard basis, and reject in the following cases.
    \begin{itemize}[itemsep=2pt]
        \item \emph{Initialization.} The clock value is $\gray(0)$ and the outcome on the remaining qubits is not consistent with a legal input, that is, the outcome on $\rg{D}$ is not $\desc(C)$, or the outcome on the wires of $\rg{Q}$ outside the witness register is not $\anc_C$, or the outcome on $\rg{Z}$ is not $0\cdots0$.
        \item \emph{Output (only in the decision test).} The clock value is $\gray(T)$ and the outcome on the last wire of $\rg{Q}$ is $0$.
    \end{itemize}
    \item \emph{Propagation check ($j = t \geq 1$).} Measure the clock bit $\iota_t$ in the Hadamard basis, the other clock bits in the standard basis, and all remaining qubits in the eigenbasis of $G_t$. Let $y$ be the outcome. Reject if the other clock bits are equal to $\bar{\gray}_t$ and $y_{\iota_t} + \mathsf{sgn}_{G_t}(y) = 1$.
\end{itemize}
\end{algobox}
Observe that the basis $\theta_j$ of each check depends only on $n$, $\tau$ and $j$. Further, since $G_t = I$ for $t > T_n$, the position $\iota_t$, the string $\bar{\gray}_t$ and the gate $G_t$ can be computed from $t$ in time $\poly(n, \tau)$, and by \cref{lem:universal}, the string $\desc(C)$ of the endpoint check can be computed from $C$ in polynomial time. Hence, each basis $\theta_j$ can be computed and membership in the rejection sets can be decided in time $\poly(n, \tau)$, which proves \cref{item:hist-eff} of \cref{thm:history}.

\paragraph{The Output Function.} Finally, for a circuit $C$ with an empty witness register, we define the output function $\outf_C$, which reads a sample from the outcome $y \in \zo^m$ of a standard basis measurement of the history state $\ket{h_C}$ and which is computable in time $\poly(n, \tau)$ given $C$.
\begin{algobox}{$\outf_C(y)$}
\begin{enumerate}[leftmargin=*,itemsep=2pt]
    \item Decode the time $t$ with $\gray(t)$ equal to the clock part of $y$.
    \item If $t \geq T_n$, output the part of $y$ on the output register of $C$ inside $\rg{Q}$. If $t < T_n$, output $0\cdots0$.
\end{enumerate}
\end{algobox}

\subsection{Construction of the Universal Circuit}\label{sec:universal}
In this section, we construct the universal circuit and prove \cref{lem:universal}. We first implement Hadamard gates with gates from $\gateset$, then we describe the encoding $\desc(C)$ and the simulation of a single gate of $C$, and finally we prove the lemma.

\paragraph{Hadamard Gates.} Recall that the circuits in our model use the gates $H$ and $\Tof$. However, the gate set $\gateset$ does not contain $H$, since $H$ is not diagonal in the standard basis or in the Hadamard basis. Instead, the following lemma shows how to obtain Hadamard gates in pairs.

\begin{lemma}[Pairs of Hadamard Gates]\label{lem:hadamard}
    We have $H \otimes H = \SWAP\cdot\CZ\cdot\CZx\cdot\CZ$.
\end{lemma}
\begin{proof}
    Since $\CZ = \frac{1}{2}(I + Z_1 + Z_2 - Z_1Z_2)$, we have $\CZx = \frac{1}{2}(I + X_1 + X_2 - X_1X_2)$, and hence $\bra{d, c}\CZx\ket{a, b} = \frac{1}{2}(-1)^{(a + d)(b + c)}$ for all bits $a, b, c, d$. Therefore,
    \begin{equation*}
        \bra{d, c}\CZ\cdot\CZx\cdot\CZ\ket{a, b} = \frac{1}{2}(-1)^{ab + (a + d)(b + c) + cd} = \frac{1}{2}(-1)^{ac + bd},
    \end{equation*}
    which is the amplitude $\bra{c, d}H \otimes H\ket{a, b}$. Applying $\SWAP$ proves the lemma.
\end{proof}
Note that $\SWAP$ is a product of three $\CNOT$ gates, and hence \cref{lem:hadamard} implements $H \otimes H$ with gates from $\gateset$. To apply a single Hadamard gate, we let the second Hadamard gate act on a fresh qubit in the state $\ket{0}$, which then ends in the state $\ket{+}$.

\paragraph{The Encoding.} The description $\desc(C)$ consists of the following, padded to a common length.
\begin{itemize}
    \item For each of the $n$ gates of $C$, two \emph{type bits}, which indicate whether the gate is a Toffoli gate and whether it is a Hadamard gate, and three indicator vectors in $\zo^n$, one for each \emph{role} that a wire can have in the gate. For a Toffoli gate, the three roles are the two controls and the target, and for a Hadamard gate, only the first role is used. The indicator vector of a role marks the wire that has this role, and the vectors of unused roles are zero. In particular, for an identity gate everything is zero.
    \item The lengths of the witness and output registers and the fixed input bits $\anc_C$.
\end{itemize}

\paragraph{Simulating One Gate.} The universal circuit simulates the gates of $C$ one after the other. For each gate, it uses three work qubits of $\rg{Z}$, one for each role, which are in the state $\ket{0}$ before and after the simulation, and it performs the following steps.
\begin{algobox}{Simulation of one gate of $C$}
\begin{enumerate}[leftmargin=*,itemsep=2pt]
    \item \emph{Routing.} For each of the three roles and each of the $n$ wires, swap the work qubit of the role with the wire, controlled on the corresponding indicator bit.
    \item \emph{Toffoli.} Apply a Toffoli gate to the three work qubits, controlled on the first type bit. This is done by computing the conjunction of the type bit and the first work qubit into a clean qubit, applying a Toffoli gate to this qubit and the other two work qubits, and uncomputing the conjunction.
    \item \emph{Hadamard.} Swap the first work qubit with a fresh qubit in the state $\ket{0}$, controlled on the second type bit. Apply a Hadamard gate to the fresh qubit, using \cref{lem:hadamard} and one more fresh qubit. Then, apply the same controlled swap again.
    \item \emph{Unrouting.} Undo the routing step.
\end{enumerate}
\end{algobox}

\begin{proof}[Proof of \cref{lem:universal}]
    First, we show that the simulation of a gate of $C$ applies this gate to the register $\rg{Q}$. Since the indicator vector of each role marks at most one wire and different roles mark different wires, the routing step moves the state of each marked wire to the work qubit of its role and leaves the state $\ket{0}$ on this wire. The next two steps then apply the gate of $C$ to the work qubits. Indeed, the second step has an effect only if this gate is a Toffoli gate, and in this case it applies the gate to the three work qubits. Similarly, if the gate is a Hadamard gate, then the third step applies it to the state of the first work qubit, which is held by the fresh qubit between the two controlled swaps, and otherwise these swaps do nothing. Finally, the unrouting step moves the state of the work qubits back to the marked wires and returns the work qubits to the state $\ket{0}$.

    Next, we consider the fresh qubits of the third step. If the gate of $C$ is a Hadamard gate, then the first fresh qubit returns to the state $\ket{0}$, and otherwise it ends in the state $\ket{+}$, while the second fresh qubit always ends in the state $\ket{+}$. Hence, the final state $\ket{\zeta_C}$ of the workspace depends only on $C$, and not on $\ket{\phi}$.

    Finally, we consider the gate sequence and the encoding. Since a controlled swap is a product of three Toffoli gates, all steps use only gates from $\gateset$. Further, the sequence of these gates does not depend on $C$. Indeed, the simulation of the $i$-th gate of $C$ consists of the same gates from $\gateset$ whatever this gate is, and $C$ enters only through the type bits and the indicator bits in $\rg{D}$. These bits are used only as controls, and so the register $\rg{D}$ also stays in the state $\ket{\desc(C)}$. Moreover, each gate of $C$ is simulated with $O(n)$ gates and two fresh qubits, and $\desc(C)$ has $O(n^2)$ bits, so that both the number $T_n$ of gates and the number $q_n$ of qubits are $O(n^2)$. Lastly, $\desc$ is computable in polynomial time, and it is injective, since the description $\desc(C)$ determines all gates, registers and fixed input bits of $C$.
\end{proof}

\subsection{Rejection Probabilities, Completeness and Output Distribution}\label{sec:history-cost}
In this section, we compute the probability that each check rejects a given state (\cref{cl:history-cost}), and we prove completeness and the bound on the output distribution (\cref{item:hist-complete,item:hist-output} of \cref{thm:history}).

\paragraph{Rejection Probabilities.} Observe that every vector on the $m$ qubits can be written as $\ket{\phi} = \sum_{t=0}^{T}\ket{\gray(t)}\ket{\phi_t}$ for unnormalized vectors $\ket{\phi_t}$. Recall that $P^{\init}_C$ is the projector onto the span of the legal inputs of $C$, that is, of all standard basis states that are consistent with a legal input, and let $\Pi_{\mathsf{rej}}$ be the projector onto the value $0$ of the last wire of $\rg{Q}$, for which the circuit rejects.

\begin{claim}[Rejection Probabilities]\label{cl:history-cost}
    For every $\ket{\phi} = \sum_{t}\ket{\gray(t)}\ket{\phi_t}$ and every $t \in [T]$, the rejection projectors of the decision test satisfy
    \begin{equation*}
        \bra{\phi}\Pi_{C, 0}\ket{\phi} = \left\|(I - P^{\init}_C)\ket{\phi_0}\right\|^2 + \left\|\Pi_{\mathsf{rej}}\ket{\phi_T}\right\|^2 \qquad\text{and}\qquad \bra{\phi}\Pi_{C, t}\ket{\phi} = \frac{1}{2}\left\|\ket{\phi_t} - G_t\ket{\phi_{t-1}}\right\|^2.
    \end{equation*}
    The same holds for the rejection projectors $\Pi^{\samptag}_{C, 0}$ and $\Pi^{\samptag}_{C, t}$ of the sampling test, without the term $\|\Pi_{\mathsf{rej}}\ket{\phi_T}\|^2$.
\end{claim}
\begin{proof}
    By the definition of the endpoint check $j = 0$, and since $\gray(0) \neq \gray(T)$, we have $\Pi_{C, 0} = \ketbra{\gray(0)}\otimes(I - P^{\init}_C) + \ketbra{\gray(T)}\otimes\Pi_{\mathsf{rej}}$, which gives the first equation. For the sampling test, the second term is absent.

    Now, let $t \geq 1$, where the two tests are identical. By the choice of the measurement bases, the outcome $y$ of the propagation check $j = t$ determines the eigenvalue $(-1)^{y_{\iota_t} + \mathsf{sgn}_{G_t}(y)}$ of $X_{\iota_t}\otimes G_t$, and the check rejects if this eigenvalue is $-1$ and the other clock bits are $\bar{\gray}_t$. Hence,
    \begin{equation}\label{eq:prop-projector}
        \Pi_{C, t} = \ketbra{\bar{\gray}_t}\otimes\frac{1}{2}\left(I - X_{\iota_t}\otimes G_t\right),
    \end{equation}
    where the first factor acts on the clock bits other than $\iota_t$. Since $\gray(t - 1)$ and $\gray(t)$ are the only clock values whose other bits are $\bar{\gray}_t$, the part of $\ket{\phi}$ in which these bits are $\bar{\gray}_t$ is $\ket{v} = \ket{\gray(t - 1)}\ket{\phi_{t-1}} + \ket{\gray(t)}\ket{\phi_t}$. Further, $X_{\iota_t}$ exchanges the two clock values, and so
    \begin{equation*}
        (X_{\iota_t}\otimes G_t)\ket{v} = \ket{\gray(t)}G_t\ket{\phi_{t-1}} + \ket{\gray(t - 1)}G_t\ket{\phi_t}.
    \end{equation*}
    Therefore, since $G_t$ is a Hermitian unitary, we get
    \begin{equation*}
        \bra{\phi}\Pi_{C, t}\ket{\phi} = \frac{1}{2}\left(\left\|\ket{\phi_{t-1}}\right\|^2 + \left\|\ket{\phi_t}\right\|^2 - 2\,\mathrm{Re}\bra{\phi_t}G_t\ket{\phi_{t-1}}\right) = \frac{1}{2}\left\|\ket{\phi_t} - G_t\ket{\phi_{t-1}}\right\|^2. \qedhere
    \end{equation*}
\end{proof}

\paragraph{Completeness.} For the history state $\ket{h_C(\xi)}$, we have $\ket{\phi_t} = B^{-1/2}\,U_t\ket{\init_C(\xi)}$. Thus, $\ket{\phi_0}$ is a multiple of a legal input and $\ket{\phi_t} = G_t\ket{\phi_{t-1}}$ for all $t \geq 1$, and so by \cref{cl:history-cost}, no check of the sampling test and no check $j \geq 1$ of the decision test ever rejects $\ket{h_C(\xi)}$. Since a projector whose expectation on a state is zero maps this state to zero, it follows that $A^{\samptag}_C\ket{h_C(\xi)} = 0$ and that $\Pi_{C, j}\ket{h_C(\xi)} = 0$ for $j \geq 1$. Further, we have $U_T = U_{T_n}$, since $T \geq T_n$ and all gates after $G_{T_n}$ are identity gates. Thus, by \cref{lem:universal} the state of $\rg{Q}$ in $U_T\ket{\init_C(\xi)}$ is the final state $C\ket{\xi}$ of the circuit, and hence
\begin{equation}\label{eq:final-reject}
    \left\|\Pi_{\mathsf{rej}}\,U_T\ket{\init_C(\xi)}\right\|^2 = \Pr[C \text{ rejects } \ket{\xi}].
\end{equation}
Therefore, by \cref{cl:history-cost}, we have $\bra{h_C(\xi)}\Pi_{C, 0}\ket{h_C(\xi)} = \|\Pi_{\mathsf{rej}}\ket{\phi_T}\|^2 = B^{-1}\Pr[C \text{ rejects } \ket{\xi}]$. Together with the preparation of $\ket{h_C(\xi)}$ in \cref{sec:history-construction}, this proves \cref{item:hist-complete}.

\paragraph{The Output Distribution.} Suppose that the witness register is empty, and consider a standard basis measurement of $\ket{h_C}$ with the outcome $y$. Observe that the clock part of $y$ is $\gray(t)$ for a uniformly random $t \in \{0, \dots, T\}$, and that conditioned on $t$, the rest of $y$ is the outcome of a standard basis measurement of $U_t\ket{\init_C}$. If $t \geq T_n$, then $U_t = U_{T_n}$, and so again by \cref{lem:universal}, the register $\rg{Q}$ of this state holds the final state of the circuit and $\outf_C(y)$ is distributed according to $\dist_C$. On the other hand, the times $t < T_n$ have total probability $T_n/B$, and hence the distribution of $\outf_C(y)$ is within statistical distance $T_n/B$ of $\dist_C$, which proves \cref{item:hist-output}.

\subsection{Proof of the Decision Gap and the Sampling Gap}\label{sec:history-proof}
In this section, we prove the decision gap (\cref{item:hist-decision}) and the sampling gap (\cref{item:hist-sampling}) of \cref{thm:history}.

\paragraph{Overview of the Proof.} Both gaps follow from the same observation. Suppose that we undo the computation at each time, that is, we apply $U_t^\herm$ to the component $\ket{\phi_t}$ of a vector $\ket{\phi} = \sum_{t}\ket{\gray(t)}\ket{\phi_t}$ for each $t$. Then, if the energy of $\ketbra{\phi}$ in the sampling test is small, all the resulting vectors are close to one and the same multiple of a legal input (\cref{cl:history-path}), and hence $\ket{\phi}$ is close to a multiple of a history state. This gives the sampling gap, since the history state is unique if the witness register is empty. For the decision gap, observe that a small energy in the decision test implies a small energy in the sampling test, and that it also forces the component $\ket{\phi_T}$ at the final time to have only a small rejecting part $\Pi_{\mathsf{rej}}\ket{\phi_T}$. However, this is impossible if $\ket{\phi}$ is close to a history state of a circuit that rejects every state of its witness register with probability at least $1/2$.

\paragraph{Undoing the Computation.} We now fix a vector $\ket{\phi} = \sum_{t}\ket{\gray(t)}\ket{\phi_t}$, and we let
\begin{equation*}
    \ket{\psi_t} = U_t^\herm\ket{\phi_t} \;\text{ for } t \in \{0, \dots, T\}, \qquad \ket{\psi_{\mathsf{in}}} = P^{\init}_C\ket{\psi_0}, \qquad \mathcal{E}_0 = B\cdot\bra{\phi}A^{\samptag}_C\ket{\phi}.
\end{equation*}
Here, $\mathcal{E}_0$ is the energy of $\ketbra{\phi}$ in the sampling test, scaled by the number $B$ of checks. Since $U_0 = I$, we have $\|(I - P^{\init}_C)\ket{\phi_0}\| = \|\ket{\psi_0} - \ket{\psi_{\mathsf{in}}}\|$. Similarly, since $U_t^\herm G_t = U_{t-1}^\herm$ for every $t \geq 1$, we have $\|\ket{\phi_t} - G_t\ket{\phi_{t-1}}\| = \|\ket{\psi_t} - \ket{\psi_{t-1}}\|$. Hence, \cref{cl:history-cost} for the sampling test gives
\begin{equation}\label{eq:energies}
    \mathcal{E}_0 = \left\|\ket{\psi_0} - \ket{\psi_{\mathsf{in}}}\right\|^2 + \frac{1}{2}\sum_{t=1}^{T}\left\|\ket{\psi_t} - \ket{\psi_{t-1}}\right\|^2.
\end{equation}

\begin{claim}[Distance to a Legal Input]\label{cl:history-path}
    For every $t \in \{0, \dots, T\}$, we have $\left\|\ket{\psi_t} - \ket{\psi_{\mathsf{in}}}\right\| \leq \sqrt{2B\,\mathcal{E}_0}$.
\end{claim}
\begin{proof}
    By the triangle inequality, $\|\ket{\psi_t} - \ket{\psi_{\mathsf{in}}}\|$ is at most the sum of $\|\ket{\psi_0} - \ket{\psi_{\mathsf{in}}}\|$ and the $t$ distances $\|\ket{\psi_{t'}} - \ket{\psi_{t' - 1}}\|$ for $t' \leq t$. By \cref{eq:energies}, the sum of the squares of these at most $B$ terms is at most $2\mathcal{E}_0$, and hence the claim follows from the Cauchy--Schwarz inequality.
\end{proof}

\paragraph{The Sampling Gap.} Suppose that the witness register of $C$ is empty. Then the space of legal inputs is spanned by $\ket{\init_C}$, and hence the vector $\sum_{t}\ket{\gray(t)}\otimes U_t\ket{\psi_{\mathsf{in}}}$ is a multiple of the history state $\ket{h_C}$. Now, recall that $P_C = \ketbra{h_C}$, and so $\bra{\phi}(I - P_C)\ket{\phi}$ is the squared distance of $\ket{\phi}$ to the span of $\ket{h_C}$, which is at most the squared distance of $\ket{\phi}$ to this vector. Therefore, by \cref{cl:history-path},
\begin{equation*}
    \bra{\phi}(I - P_C)\ket{\phi} \leq \sum_{t=0}^{T}\left\|\ket{\phi_t} - U_t\ket{\psi_{\mathsf{in}}}\right\|^2 = \sum_{t=0}^{T}\left\|\ket{\psi_t} - \ket{\psi_{\mathsf{in}}}\right\|^2 \leq 2B^2\,\mathcal{E}_0 = 2B^3\cdot\bra{\phi}A^{\samptag}_C\ket{\phi}.
\end{equation*}
Since $\ket{\phi}$ was arbitrary, this proves $A^{\samptag}_C \succeq \frac{1}{2B^3}(I - P_C)$.

\paragraph{The Decision Gap.} Suppose that $C$ accepts every state of its witness register with probability at most $1/2$, and let $\ket{\phi}$ be a unit vector. We write $\mathcal{E} = B\cdot\bra{\phi}A_C\ket{\phi}$ for its scaled energy in the decision test, so that by \cref{cl:history-cost},
\begin{equation*}
    \mathcal{E} = \mathcal{E}_0 + \left\|\Pi_{\mathsf{rej}}\ket{\phi_T}\right\|^2.
\end{equation*}
In particular, $\mathcal{E}_0 \leq \mathcal{E}$, and so \cref{cl:history-path} gives $\|\ket{\psi_t} - \ket{\psi_{\mathsf{in}}}\| \leq \sqrt{2B\,\mathcal{E}}$ for all $t$. We now show that $\mathcal{E} \geq 1/(32B^2)$ in three steps.
\begin{itemize}
    \item \emph{Step 1: The vector $\ket{\psi_{\mathsf{in}}}$ has a large norm.} Since $\ket{\phi}$ is a unit vector, there is a time $t$ with $\|\ket{\psi_t}\| = \|\ket{\phi_t}\| \geq 1/\sqrt{B}$, and thus $\|\ket{\psi_{\mathsf{in}}}\| \geq 1/\sqrt{B} - \sqrt{2B\,\mathcal{E}}$.
    \item \emph{Step 2: The circuit rejects a large part of $\ket{\psi_{\mathsf{in}}}$.} The legal input $\ket{\init_C(\xi)}$ is linear in $\ket{\xi}$, and hence the vector $\ket{\psi_{\mathsf{in}}}$, which is in the span of the legal inputs, is a multiple of a single legal input $\ket{\init_C(\xi)}$ for some state $\ket{\xi}$. Since $C$ rejects $\ket{\xi}$ with probability at least $1/2$, scaling \cref{eq:final-reject} gives $\|\Pi_{\mathsf{rej}}\,U_T\ket{\psi_{\mathsf{in}}}\|^2 = \|\ket{\psi_{\mathsf{in}}}\|^2\cdot\Pr[C \text{ rejects } \ket{\xi}] \geq \|\ket{\psi_{\mathsf{in}}}\|^2/2$.
    \item \emph{Step 3: Comparison at the time $T$.} Since $\ket{\phi_T} = U_T\ket{\psi_T}$, the vector $\ket{\phi_T}$ is within distance $\sqrt{2B\,\mathcal{E}}$ of $U_T\ket{\psi_{\mathsf{in}}}$. Combining this with the first two steps and using $1 + 1/\sqrt{2} \leq 2$, we get
    \begin{equation*}
        \sqrt{\mathcal{E}} \;\geq\; \left\|\Pi_{\mathsf{rej}}\ket{\phi_T}\right\| \;\geq\; \frac{\|\ket{\psi_{\mathsf{in}}}\|}{\sqrt{2}} - \sqrt{2B\,\mathcal{E}} \;\geq\; \frac{1}{\sqrt{2B}} - 2\sqrt{2B\,\mathcal{E}}.
    \end{equation*}
\end{itemize}
Rearranging and using $1 + 2\sqrt{2B} \leq 4\sqrt{B}$ for $B \geq 1$, we obtain $\sqrt{\mathcal{E}} \geq 1/(4\sqrt{2}\,B)$, that is, $\mathcal{E} \geq 1/(32B^2)$. Since $\ket{\phi}$ was an arbitrary unit vector, this proves $A_C \succeq \frac{1}{32B^3}\cdot I$.

\subsection{Proof of Explicitness}\label{sec:history-explicit}
In this section, we prove that the Hamiltonians $A_C$ and $A^{\samptag}_C$ of the two tests and the projector $P_C$ onto the history state are explicit (\cref{item:hist-explicit} of \cref{thm:history}). Recall that a real matrix is $L$-explicit (\cref{def:explicit}) if each entry is a sum of the values in $\{-1, 0, 1\}$ of all \emph{paths} $\omega \in \zo^\ell$, normalized by a factor $2^{-e}$ with the \emph{normalization exponent} $e$, where $\ell, e \leq L$ and a single circuit with at most $L$ gates computes all the path values.

\paragraph{Overview of the Proof.} For the two Hamiltonians, we show that the entries of the rejection projectors are efficiently computable multiples of $1/4$, and we let a part of the path select the check $j$. For the projector $P_C$, observe that each entry is, up to the factor $1/B$, a product of two amplitudes of the form $\bra{u}U_t\ket{\init_C}$. Thus, we first write these amplitudes as sums over paths of the same length for all times $t$ (\cref{cl:history-amplitudes}), and we then use one path for each amplitude.

\paragraph{The Hamiltonians.} The rejection projector of the endpoint check $j = 0$ is a diagonal matrix with entries in $\zo$ that are computed by a circuit of size $\poly(n, \tau)$. For $t \geq 1$, by \cref{eq:prop-projector} every entry of $\Pi_{C, t}$ is either zero or half the difference of an entry of the identity matrix and an entry of $X_{\iota_t}\otimes G_t$. Now, the entries of the gates in $\gateset$ are in $\{-1, 0, 1\}$, except for those of $\CZx$, which are $\pm 1/2$. Hence, every entry of a rejection projector is of the form $a/4$ for an integer $a$ with $|a| \leq 4$. Moreover, $a$ can be computed from $j$ and the two indices by a circuit of size $\poly(n, \tau)$, since this holds for the gate $G_t$, the position $\iota_t$ and the string $\bar{\gray}_t$. Thus, we can represent $A_C$ and $A^{\samptag}_C$, which are averages over $B = 2^\tau$ checks, with the normalization exponent $\tau + 2$ and paths of $\tau + 2$ bits, where $\tau$ bits select the check $j$ and two bits write $a$ as a sum of four values in $\{-1, 0, 1\}$.

\paragraph{The History Projector.} Suppose that the witness register of $C$ is empty. We use the following claim, which we prove at the end of this section.
\begin{claim}[Amplitudes as Path Sums]\label{cl:history-amplitudes}
    There is an even integer $\ell \leq 2T_n$ such that for every size-$n$ circuit $C$ with an empty witness register, there is a Boolean circuit of size $\poly(n, B)$ that, on input $t \in \{0, \dots, T\}$, $u \in \zo^{q_n}$ and $\omega \in \zo^\ell$, outputs two bits $\nu(t, u, \omega)$ and $\sigma(t, u, \omega)$ with
    \begin{equation*}
        \bra{u}U_t\ket{\init_C} = 2^{-\ell/2}\sum_{\omega \in \zo^\ell}\nu(t, u, \omega)\cdot(-1)^{\sigma(t, u, \omega)} \qquad\text{for all } t \text{ and } u.
    \end{equation*}
\end{claim}
In particular, these amplitudes are real, and so by \cref{eq:history}, the entries of $P_C = \ketbra{h_C}$ are
\begin{equation*}
    \bra{\gray(t), u}P_C\ket{\gray(t'), u'} = \frac{1}{B}\cdot\bra{u}U_t\ket{\init_C}\cdot\bra{u'}U_{t'}\ket{\init_C}.
\end{equation*}
Therefore, we can represent $P_C$ with the normalization exponent $\tau + \ell$ and paths $(\omega, \omega')$ of $2\ell$ bits. Here, the circuit for $P_C$ decodes the times $t$ and $t'$ from the two indices, runs the circuit of \cref{cl:history-amplitudes} on $(t, u, \omega)$ and on $(t', u', \omega')$, and outputs the $\mathsf{AND}$ of the two bits $\nu$ and the $\mathsf{XOR}$ of the two bits $\sigma$. Since all of our bounds are polynomial in $n$ and $B$ and do not depend on $C$, we can choose a polynomial $L_0(n, B)$ such that $A_C$, $A^{\samptag}_C$ and, for an empty witness register, $P_C$ are $L_0$-explicit for all size-$n$ circuits $C$. This proves \cref{item:hist-explicit} of \cref{thm:history}.

\begin{proof}[Proof of \cref{cl:history-amplitudes}]
    Let $\ell_t$ be twice the number of gates $\CZx$ among $G_1, \dots, G_t$, and let $\ell = \ell_T$, which is at most $2T_n$ since $G_t = I$ for $t > T_n$. We first fix a time $t$. Observe that $\ket{\init_C}$ is a standard basis state, since the witness register is empty. Further, every gate in $\gateset$ other than $\CZx$ maps a standard basis state to a standard basis state up to a sign, and $\CZx$ maps a standard basis state to a superposition of four standard basis states with amplitudes $\pm 1/2$. Hence, $\bra{u}U_t\ket{\init_C}$ is $2^{-\ell_t/2}$ times a sum over paths of $\ell_t$ bits, where the path specifies the two output bits of each gate $\CZx$. The value of a path is zero if the computation along the path does not end in $u$, and otherwise it is the sign that this computation collects.

    Now, to obtain the same path length for all times $t$, we extend each path by $\ell - \ell_t$ additional bits, where the first half of these bits is free and $\nu(t, u, \omega) = 0$ unless the second half is zero. Thus, every path is counted $2^{(\ell - \ell_t)/2}$ times, which compensates for replacing the factor $2^{-\ell_t/2}$ by $2^{-\ell/2}$. Finally, both bits are computed by a single circuit of size $\poly(n, B)$, which follows the path for the first $t$ gates, compares the result with $u$, and checks the additional bits.
\end{proof}

%% file: sections/restricted.tex
\section{Consequences of Restricted Positivity}\label{sec:restricted}
In this section, we show that two basic properties of density matrices also hold, up to small errors, for every matrix $W$ with restricted positivity (\cref{def:restricted}). The first property says that a lower bound on the Hamiltonian $A$ of a test implies a lower bound on the energy $\tr(WA)$ (\cref{def:pbt}), and the second property says that if the weight of $W$ outside a pure state $\ket{h}$ is small, then the measurement statistics of $W$ are close to those of $\ket{h}$, up to the factor $\tr(W)$. Recall that for a cheating prover, our measurement protocol $\MP$ gives only such a matrix $W$, and not a density matrix (\cref{cor:mp}), and so we will rely on these two properties in the soundness proofs of \cref{sec:qma,sec:samp}.

More precisely, a real symmetric matrix $W$ on $m$ qubits has $(L, \varepsilon)$-restricted positivity if
\begin{equation*}
    \sum_{u, u' \in \zo^m}|W_{u, u'}| \leq 2^m \qquad\text{and}\qquad r^\transp W r \geq -\varepsilon \;\text{ for every $L$-explicit vector } r.
\end{equation*}
Here, a real vector or matrix is $L$-explicit (\cref{def:explicit}) if each of its entries is a sum of at most $2^L$ path values in $\{-1, 0, 1\}$, multiplied by a common factor in $\{1, 2^{-1}, \dots, 2^{-L}\}$, where all the path values are computed by a single circuit with at most $L$ gates.

\begin{theorem}[Consequences of Restricted Positivity]\label{thm:restricted}
    There is a polynomial $p_0$ such that the following holds. Let $W$ be a real symmetric matrix on $m \geq 1$ qubits with $(L, \varepsilon)$-restricted positivity, and let $\varepsilon' = 2^m\varepsilon$.
    \begin{enumerate}
        \item\label{item:restricted-energy} \textbf{Energy bound.} Let $\Gamma$ and $R$ be $L'$-explicit real matrices of order $2^m$, where $\Gamma$ is symmetric with $g\cdot I \preceq \Gamma \preceq I$ for some $g > 0$, and $R$ has operator norm $\opnorm{R} \leq 1$. Then for every positive integer $J$ with $L \geq p_0(L', m, J)$,
        \begin{equation}\label{eq:restricted-energy}
            \tr(W R^\transp\,\Gamma\,R) \geq -\varepsilon' - 2^{m+1}e^{-gJ}.
        \end{equation}
        \item\label{item:restricted-stat} \textbf{Measurement statistics.} Let $\ket{h}$ be a real unit vector, let $P = \ketbra{h}$ and $Q = I - P$, and let $\{\Pi_o\}_{o \in O}$ be a projective measurement that is diagonal in the standard basis, with outcome probabilities $p_h(o) = \bra{h}\Pi_o\ket{h}$. Suppose that $P$ and all $\Pi_o$ are $L'$-explicit. Then for every positive integer $\mu$ with $L \geq p_0(L', m, \log\mu)$,
        \begin{equation}\label{eq:restricted-stat}
            \sum_{o \in O}\left|\tr(W\Pi_o) - p_h(o)\cdot\tr(W)\right| \leq \frac{\tr(W)}{\mu} + (\mu + 2)\cdot\max\{\tr(WQ), 0\} + 3\size{O}\,\varepsilon'.
        \end{equation}
    \end{enumerate}
\end{theorem}
\paragraph{How We Use the Theorem.} Suppose that the Hamiltonian $A$ of a test satisfies $2g\cdot I \preceq A \preceq I$, that the matrices $\Gamma = A - g\cdot I$ and $I$ are $L'$-explicit, and that $L \geq p_0(L', m, J)$ for a positive integer $J$. Then, the energy bound (\cref{item:restricted-energy}) with $R = I$ gives the lower bound
\begin{equation*}
    \tr(WA) \geq g\cdot\tr(W) - \varepsilon' - 2^{m+1}e^{-gJ}
\end{equation*}
on the energy of $W$. We will apply the theorem to the two history tests of \cref{thm:history} as follows.
\begin{itemize}
    \item \emph{Decision test.} In \cref{sec:qma}, we apply the energy bound in this way to the Hamiltonian $A_C$ of the decision test, except that $R$ is a Pauli operator instead of $I$, since the state that enters the test may carry a Pauli error chosen by the prover.
    \item \emph{Sampling test.} The Hamiltonian $A^{\samptag}_C$ of the sampling test has the history state $\ket{h} = \ket{h_C}$ in its kernel, and it satisfies only the weaker lower bound $A^{\samptag}_C \succeq 2g\cdot Q$. Hence, in \cref{sec:samp}, we apply the energy bound to $\Gamma = A^{\samptag}_C + P - g\cdot I$ and $R = Q$, which shows that if the energy of $W$ is small, then its weight $\tr(WQ)$ outside the history state is also small. By \cref{item:restricted-stat}, the measurement statistics of $W$ are then close to those of $\ket{h_C}$. Note that the maximum appears in \cref{eq:restricted-stat} because $\tr(WQ)$ may be negative.
\end{itemize}

The section is organized as follows. In \cref{sec:restricted-basic}, we prove two bounds on traces of the form $\tr(WX)$, and this is the only place where we directly use the restricted positivity of $W$. In \cref{sec:transfer}, we prove the energy bound (\cref{item:restricted-energy}) using an explicit approximation of the square root $\sqrt{\Gamma}$, and in \cref{sec:closeness}, we prove the bound on the measurement statistics (\cref{item:restricted-stat}) by decomposing each projector $\Pi_o$ into blocks with respect to $P$ and $Q$.

\paragraph{The Polynomial $p_0$.} In both proofs, we need the lower bound on $L$ only to ensure that certain matrices are $L$-explicit. For this, it suffices that $L$ is at least a fixed polynomial in $(L', m, J)$ and in $(L', m, \log\mu)$, respectively, where both polynomials depend only on the absolute constant $c_0$ of \cref{lem:closure}. We may assume that they have nonnegative coefficients, and we let $p_0$ be their sum, which is at least each of them since all arguments, including $\log\mu$, are nonnegative.

\subsection{Two Basic Trace Bounds}\label{sec:restricted-basic}
In this section, we prove two bounds on traces of the form $\tr(WX)$. The first bound applies to $X = D^\transp D$ for an explicit matrix $D$, and we will use it for both items of \cref{thm:restricted}. The second bound applies to every real matrix $X$, explicit or not, and we will use it in \cref{sec:transfer} for an error term that is small in operator norm.

\begin{claim}[Basic Trace Bounds]\label{cl:matrix-test}
    Let $W$ be as in \cref{thm:restricted}. For every $L$-explicit matrix $D$ and every real matrix $F$ of order $2^m$,
    \begin{equation}\label{eq:pos-matrix}
        \tr(W D^\transp D) \geq -\varepsilon'
    \end{equation}
    and
    \begin{equation}\label{eq:bounded-matrix}
        \left|\tr(WF)\right| \leq 2^m\opnorm{F}.
    \end{equation}
\end{claim}
\begin{proof}
    Let $r_j$ be the $j$-th row of $D$, written as a column vector. Then, we have
    \begin{equation*}
        \tr(W D^\transp D) = \tr(D W D^\transp) = \sum_{j}r_j^\transp W r_j.
    \end{equation*}
    Since each row of an $L$-explicit matrix is an $L$-explicit vector, each of the $2^m$ terms is at least $-\varepsilon$ by the restricted positivity of $W$, which proves \cref{eq:pos-matrix}. For \cref{eq:bounded-matrix}, observe that every entry of $F$ is at most $\opnorm{F}$ in absolute value. Hence, $\left|\tr(WF)\right| \leq \opnorm{F}\cdot\sum_{u, u'}|W_{u, u'}|$, and this sum is at most $2^m$, again by the restricted positivity of $W$.
\end{proof}

\subsection{Proof of the Energy Bound}\label{sec:transfer}
In this section, we prove \cref{item:restricted-energy} of \cref{thm:restricted}. If $W$ were a density matrix, we could simply expand the positive semidefinite matrix $R^\transp\,\Gamma\,R$ in an eigenbasis to see that $\tr(W R^\transp\,\Gamma\,R) \geq 0$. However, this argument is not available for a matrix $W$ with restricted positivity, since the eigenvectors of $R^\transp\,\Gamma\,R$ need not be explicit. Instead, we will write $R^\transp\,\Gamma\,R$ as $D^\transp D$ for an \emph{explicit} matrix $D$, up to a small error, so that we can apply \cref{eq:pos-matrix}. Since $R^\transp\,\Gamma\,R = (\sqrt{\Gamma}R)^\transp(\sqrt{\Gamma}R)$, it suffices to find an explicit approximation of the square root $\sqrt{\Gamma}$.

\paragraph{Approximating the Square Root.} We use the binomial series of the square root, which for $0 \leq z < 1$ is
\begin{equation*}
    \sqrt{1 - z} = 1 - \sum_{j \geq 1}a_jz^j, \qquad\text{where } a_j = \frac{2^{1 - 2j}}{j}\binom{2j - 2}{j - 1},
\end{equation*}
and we let $s_J(z) = 1 - \sum_{j=1}^{J}a_jz^j$ be the truncation of the series after $J$ terms. To apply the closure properties of explicit matrices (\cref{lem:closure}) to the matrix $s_J(I - \Gamma)$, we need the coefficients of $s_J$ to be integers up to a common power of two. This is indeed the case, since $\frac{1}{j}\binom{2j - 2}{j - 1}$ is a Catalan number, which is a positive integer bounded by $2^{2j - 2}$, and therefore
\begin{equation}\label{eq:dyadic}
    2^{2J}a_j \text{ is an integer with } 0 < 2^{2J}a_j \leq 2^{2J} \qquad\text{for every } 1 \leq j \leq J.
\end{equation}
The following claim shows that the square of $s_J(I - \Gamma)$ is close to $\Gamma$ when $gJ$ is large.

\begin{claim}[Approximate Square Root]\label{cl:sqrt}
    Let $J$ be a positive integer, let $g > 0$, and let $\Gamma$ be a real symmetric matrix with $g\cdot I \preceq \Gamma \preceq I$. Then $Y = s_J(I - \Gamma)$ is symmetric and $\opnorm{Y^2 - \Gamma} \leq 2e^{-gJ}$.
\end{claim}
\begin{proof}
    Since the coefficients $a_j$ are positive, every partial sum of $\sum_{j \geq 1}a_jz^j$ is at most $1 - \sqrt{1 - z} \leq 1$ for all $0 \leq z < 1$. Letting $z \to 1$, we get $\sum_{j \geq 1}a_j \leq 1$. Hence, for $0 \leq z \leq 1 - g$,
    \begin{equation*}
        0 \leq s_J(z) - \sqrt{1 - z} = \sum_{j > J}a_jz^j \leq z^{J + 1} \leq (1 - g)^{J + 1} \leq e^{-gJ}.
    \end{equation*}
    Since $0 \leq \sqrt{1 - z} \leq s_J(z) \leq 1$, where the last inequality uses $a_j > 0$, we get $|s_J(z)^2 - (1 - z)| \leq 2e^{-gJ}$. The claim follows by applying this to the eigenvalues of the symmetric matrix $I - \Gamma$, which are in $[0, 1 - g]$.
\end{proof}

We now combine this claim with the two trace bounds of \cref{cl:matrix-test} to prove the energy bound.

\begin{proof}[Proof of \cref{item:restricted-energy} of \cref{thm:restricted}]
    Let $Y = s_J(I - \Gamma)$ and $D = YR$. We first show that $D$ is explicit, using the closure properties for diagonal matrices, linear combinations and products in \cref{lem:closure}. The identity matrix is explicit, since it is diagonal with entries in $\zo$, and hence the linear combination $I - \Gamma$ is also explicit. Further, the bound for a product of two explicit matrices is the sum of their bounds up to an additive term $O(m)$, and so the powers $(I - \Gamma)^j$ for $j \leq J$ are all explicit with a common bound that is polynomial in $(L', m, J)$. Now, we can write
    \begin{equation*}
        Y = 2^{-2J}\Big(2^{2J}\cdot I - \sum_{j=1}^{J}2^{2J}a_j\cdot(I - \Gamma)^j\Big),
    \end{equation*}
    which by \cref{eq:dyadic} is a linear combination of these matrices with integer coefficients of absolute value at most $2^{2J}$, normalized by $2^{-2J}$. Therefore, $Y$ is explicit, and hence so is the product $D = YR$, with a bound that is polynomial in $(L', m, J)$. By our choice of $p_0$, this bound is at most $p_0(L', m, J) \leq L$, and thus $D$ is $L$-explicit.

    Now let $F = R^\transp(Y^2 - \Gamma)R$ be the error that we make when we replace $\Gamma$ by $Y^2$. Since $Y$ is symmetric, we have $R^\transp\,\Gamma\,R = D^\transp D - F$, and $\opnorm{F} \leq 2e^{-gJ}$ by \cref{cl:sqrt} and $\opnorm{R} \leq 1$. Hence, applying \cref{eq:pos-matrix} to the explicit matrix $D$ and \cref{eq:bounded-matrix} to the error $F$, we get
    \begin{equation*}
        \tr(W R^\transp\,\Gamma\,R) = \tr(W D^\transp D) - \tr(WF) \geq -\varepsilon' - 2^{m+1}e^{-gJ}. \qedhere
    \end{equation*}
\end{proof}

\subsection{Proof of the Bound on the Measurement Statistics}\label{sec:closeness}
In this section, we prove \cref{item:restricted-stat} of \cref{thm:restricted}. Recall that $P = \ketbra{h}$ and $Q = I - P$. Since $P + Q = I$, we can decompose each projector $\Pi_o$ into blocks with respect to $P$ and $Q$, as
\begin{equation}\label{eq:close-blocks}
    \Pi_o = P\Pi_oP + \big(P\Pi_oQ + Q\Pi_oP\big) + Q\Pi_oQ.
\end{equation}
The diagonal blocks are easy to handle, since $P\Pi_oP = p_h(o)\cdot P$ and $\sum_{o}Q\Pi_oQ = Q$, and so the main task is to control the off-diagonal blocks $P\Pi_oQ$ and $Q\Pi_oP$. We use the notation
\begin{equation*}
    a = \tr(WP), \qquad b = \tr(WQ), \qquad b_o = \tr(W Q\Pi_oQ), \qquad x_o = \tr\big(W(P\Pi_oQ + Q\Pi_oP)\big).
\end{equation*}
Then, \cref{eq:close-blocks} gives $\tr(W\Pi_o) = p_h(o)\cdot a + x_o + b_o$, and since $\tr(W) = a + b$, we have for every $o \in O$,
\begin{equation}\label{eq:close-0}
    \tr(W\Pi_o) - p_h(o)\cdot\tr(W) = x_o + b_o - p_h(o)\cdot b.
\end{equation}
To bound the contribution $x_o$ of the off-diagonal blocks, we observe that the two matrices
\begin{equation}\label{eq:close-signs}
    (P \pm \mu Q)\,\Pi_o\,(P \pm \mu Q) = p_h(o)\cdot P \pm \mu\cdot\big(P\Pi_oQ + Q\Pi_oP\big) + \mu^2\cdot Q\Pi_oQ
\end{equation}
have the same diagonal blocks and opposite off-diagonal blocks, so that applying \cref{eq:pos-matrix} to both of them bounds $x_o$ from above and from below. This gives the following claim.

\begin{claim}[Bounds on the Blocks]\label{cl:blocks}
    Let $W$, $P$, $Q$, $\{\Pi_o\}_{o \in O}$ and $\mu$ be as in \cref{item:restricted-stat} of \cref{thm:restricted}, with $L \geq p_0(L', m, \log\mu)$. Then for every $o \in O$,
    \begin{equation}\label{eq:close-1}
        b_o \geq -\varepsilon' \qquad\text{and}\qquad |x_o| \leq \frac{p_h(o)\cdot a}{\mu} + \mu\,b_o + \frac{\varepsilon'}{\mu}.
    \end{equation}
\end{claim}
\begin{proof}
    We first show that the matrices $\Pi_oQ$ and $\Pi_o(P \pm \mu Q)$ are explicit. Observe that $Q = I - P$ and
    \begin{equation*}
        P \pm \mu Q = \pm\mu\cdot I + (1 \mp \mu)\cdot P
    \end{equation*}
    are linear combinations of the explicit matrices $I$ and $P$ with integer coefficients of absolute value at most $2\mu$. Hence, by the closure properties for linear combinations and products in \cref{lem:closure}, these matrices and their products with $\Pi_o$ are explicit with a bound that is polynomial in $(L', m, \log\mu)$. By our choice of $p_0$, this bound is at most $p_0(L', m, \log\mu) \leq L$, and thus we can apply \cref{eq:pos-matrix} to these products.

    Now, observe that $P$ and $Q$ are real symmetric matrices, since $\ket{h}$ is real, and that $\Pi_o$ is a real diagonal projector. Hence, applying \cref{eq:pos-matrix} with $D = \Pi_oQ$, for which $D^\transp D = Q\Pi_oQ$, gives $b_o \geq -\varepsilon'$. Similarly, applying it with $D = \Pi_o(P \pm \mu Q)$, for which $D^\transp D$ is the matrix in \cref{eq:close-signs}, gives
    \begin{equation*}
        -\varepsilon' \leq p_h(o)\cdot a \pm \mu\,x_o + \mu^2\,b_o
    \end{equation*}
    for both signs. Rearranging and dividing by $\mu$, we get the second bound of \cref{eq:close-1}.
\end{proof}

We now sum these bounds over all outcomes $o$ to complete the proof.

\begin{proof}[Proof of \cref{item:restricted-stat} of \cref{thm:restricted}]
    Since the projectors $\Pi_o$ sum to the identity, we have $\sum_{o}b_o = b$ and $\sum_{o}p_h(o) = 1$. Further, $|b_o| \leq b_o + 2\varepsilon'$ by the first bound of \cref{cl:blocks}. Hence, summing \cref{eq:close-1} over $o$ and using $\mu \geq 1$, we get
    \begin{equation*}
        \sum_{o}|x_o| \leq \frac{a}{\mu} + \mu\,b + \size{O}\,\varepsilon' \qquad\text{and}\qquad \sum_{o}|b_o| \leq b + 2\size{O}\,\varepsilon'.
    \end{equation*}
    Therefore, by \cref{eq:close-0} and the triangle inequality, the left hand side of \cref{eq:restricted-stat} is at most
    \begin{equation*}
        \frac{a}{\mu} + (\mu + 1)\,b + |b| + 3\size{O}\,\varepsilon' = \frac{\tr(W)}{\mu} + \Big(\mu + 1 - \frac{1}{\mu}\Big)\,b + |b| + 3\size{O}\,\varepsilon',
    \end{equation*}
    where we substituted $a = \tr(W) - b$. It remains to bound the two terms that contain $b = \tr(WQ)$. If $b \geq 0$, then their sum is at most $(\mu + 2)\,b$, and if $b < 0$, then their sum is $(\mu - 1/\mu)\,b \leq 0$, since $\mu \geq 1$. Thus, in both cases their sum is at most $(\mu + 2)\cdot\max\{b, 0\}$, which completes the proof.
\end{proof}

%% file: sections/qma.tex
\section{Non-Interactive Verification of $\QMA$}\label{sec:qma}
In this section, we give our non-interactive classical verification protocol for $\QMA$ in which the honest prover uses polynomially many copies of the witness and measures history states (\cref{sec:history}) with our measurement protocol (\cref{sec:mp}).

Throughout the section, $V$ is a $\QMA$ verifier for a promise problem $\Lang = (\Lyes, \Lno)$ (\cref{def:qma}) and $n = n(\lambda)$ is a polynomial that bounds the length of the statements. Recall that $p_x(\xi)$ is the probability that $V_x$ accepts the witness $\ket{\xi}$.

\begin{theorem}[Non-Interactive Classical Verification of $\QMA$]\label{thm:qma}
    Assume that there is a subexponentially secure two-round OSP scheme (\cref{def:osp,def:subexp}) with negligible correctness error. Then for every $\QMA$ verifier $V$, the protocol $(\Setup, \Prove, \Ver)$ of \cref{sec:qma-protocol} is a non-interactive classical verification protocol for $V$ (\cref{def:nicv}) in which the honest prover uses polynomially many copies of the witness. Moreover, for every polynomial $n = n(\lambda)$, the protocol satisfies the following.
    \begin{enumerate}
        \item\label{item:qma-complete} \textbf{Simultaneous completeness} (\cref{def:simultaneous})\textbf{.} There is a negligible function $\negl$ such that, except with probability $\negl(\lambda)$ over $(\pk, \sk) \samp \Setup(1^\lambda, 1^n)$, the honest proof is accepted with probability at least $1 - \negl(\lambda)$ simultaneously for all $x \in \Lyes$ with $\size{x} \leq n$ and all witnesses $\ket{\xi}$ with $p_x(\xi) \geq 2/3$.
        \item\label{item:qma-sound} \textbf{Adaptive soundness.} For every QPT adversary $P^*$ and all sufficiently large $\lambda$, we have $\Pr[\mathsf{SOUND}_{P^*}(1^\lambda) = 1] \leq 2^{1 - \lambda}$.
    \end{enumerate}
\end{theorem}

\begin{corollary}[$\QMA$ from LWE]\label{cor:qma-lwe}
    Assuming the subexponential hardness of LWE with a polynomial modulus (with the parameters of \cref{thm:poly-lwe}), the conclusion of \cref{thm:qma} holds. In particular, there are non-interactive classical verification protocols for $\QCMA$, where the honest prover uses a single classical witness, and for $\BQP$.
\end{corollary}
\begin{proof}
    By \cref{thm:poly-lwe}, the subexponential hardness of LWE with a polynomial modulus implies a subexponentially secure two-round OSP scheme with correctness error at most $4^{-\kap}$, and so the first statement follows from \cref{thm:qma}. For $\QCMA$, the verifier is a $\QMA$ verifier as discussed after \cref{def:qma}, and the honest prover can prepare any number of copies of its classical witness. Finally, for $\BQP$, the witness register is empty.
\end{proof}

The section is organized as follows. In \cref{sec:qma-protocol}, we give the protocol, and in \cref{sec:qma-completeness}, we prove simultaneous completeness. In \cref{sec:single-test}, we state the \emph{single-test bound} (\cref{lem:single-test}), which is our main lemma for soundness and which we use again for our single-copy protocol in \cref{sec:single}. Then, in \cref{sec:qma-proof}, we prove adaptive soundness assuming the single-test bound, and finally, in \cref{sec:single-test-proof}, we prove the single-test bound and summarize where our reductions lose in the advantage (\cref{rem:subexp}).

\subsection{The Protocol}\label{sec:qma-protocol}
In this section, we give our protocol. Since the decision tests of all circuits of a given size use the same product bases (\cref{thm:history}), after padding all circuits to a common size, the verifier can publish one query key of the measurement protocol for each of many independently chosen checks before it knows the statement $x$, and it needs $x$ only to decide whether the decoded outcomes are in the rejection sets of their checks.

\paragraph{The Circuit.} For a statement $x$ with $\size{x} \leq n$, let $C_x$ be the circuit $\Vpar_{x, \lambda}$ of \cref{lem:amplification}, padded to size $n'$ in the circuit model of \cref{def:circuit}, where $n' = \poly(n, \lambda)$ is a common bound on the size of $\Vpar_{x, \lambda}$ for all statements of length at most $n$. We pad with identity gates and with unused wires that carry fixed input bits and are placed between the witness register and the output register, and so padding does not change the probability that the circuit accepts a state of its witness register. Hence, by \cref{lem:amplification}, if $x \in \Lno$, then $C_x$ accepts every state of its witness register with probability at most $1/2$, and for every witness $\ket{\xi}$ with $p_x(\xi) \geq 2/3$, it accepts the state $(\ket{\xi}\ket{\varphi})^{\otimes r}$ with probability at least $1 - 2^{-\lambda}$. Here, $r = O(\lambda)$ is an odd number that depends only on $\lambda$, and $\ket{\varphi} = \frac{1}{\sqrt{2}}(\ket{0} - i\ket{1})$ is the fixed state that is used to simulate complex gates by real ones. We write $\ket{h_x}$ for the history state of $C_x$ on the state $(\ket{\xi}\ket{\varphi})^{\otimes r}$ (\cref{item:hist-complete} of \cref{thm:history}), and we note that the prover needs $r$ copies of $\ket{\xi}$ to prepare one copy of $\ket{h_x}$.

\paragraph{The Decision Test.} Let $B = 2^\tau$ be the least power of two with $B > T_{n'}$, and let $T = B - 1$ and $m = \tau + q_{n'}$, where $T_{n'}$ and $q_{n'}$ are the polynomials of \cref{thm:history} for the size $n'$. Recall from \cref{thm:history} that there are product bases $\theta_0, \dots, \theta_T \in \zo^m$ such that the decision test of every size-$n'$ circuit $C$ samples a uniformly random check $j \samp \{0, \dots, T\}$, measures $m$ qubits in the basis $\theta_j$, and rejects if the outcome is in the rejection set $\Rej_{C, j}$. Further, if $C$ accepts every state of its witness register with probability at most $1/2$, then the Hamiltonian $A_C$ of the decision test satisfies $A_C \succeq \frac{1}{32B^3}\cdot I$, that is, the test rejects every state with probability at least $1/(32B^3)$, and we refer to this bound as the \emph{decision gap}.

\paragraph{Parameters.} We set
\begin{equation*}
    g = \frac{1}{64B^3}, \qquad M = \frac{\lambda}{g} = 64\lambda B^3, \qquad E' = n + \lambda + 3\tau + 8.
\end{equation*}
Here, $g$ is half of the decision gap, the number $M$ of tests satisfies $(1 - g)^M \leq e^{-\lambda}$, and the precision $E'$ contains $n$ additional bits that allow us to sum over all statements.

\paragraph{The Measurement Protocol.} We use the measurement protocol $\MP$ of \cref{cor:mp} on $m$ qubits, with the parameters $L$ and $E$ given by \cref{lem:single-test} below for $(n', B, E')$. Recall from \cref{def:mp} that $\MPGen(1^\lambda, \theta)$, which stands for $\MPGen(1^{\kap(\lambda)}, \theta)$ as in \cref{sec:mp}, outputs a query key $\qk$ and a decoding key $\dk$ for a product basis $\theta$, that the honest prover measures an $m$-qubit register in the basis $\theta$ by running $\MPMeas(\qk, \cdot)$, which outputs a classical response $\resp$, and that $\MPDec(\dk, \resp)$ outputs the decoded outcome $y \in \zo^m$ or $\bot$.

\begin{algobox}{$\Setup(1^\lambda, 1^n)$}
\begin{enumerate}[leftmargin=*,itemsep=2pt]
    \item For each $i \in [M]$, sample a check $j_i \samp \{0, \dots, T\}$ and $(\qk_i, \dk_i) \samp \MPGen(1^\lambda, \theta_{j_i})$.
    \item Output the public key $\pk = (\qk_i)_{i \in [M]}$ and the secret key $\sk = (j_i, \dk_i)_{i \in [M]}$.
\end{enumerate}
\end{algobox}

\begin{algobox}{$\Prove(\pk, x, \ket{\xi}^{\otimes Mr})$}
\begin{enumerate}[leftmargin=*,itemsep=2pt]
    \item For each $i \in [M]$, prepare the history state $\ket{h_x}$ in a register $\rg{H}_i$, using $r$ fresh copies of $\ket{\xi}$, and run $\resp_i \samp \MPMeas(\qk_i, \rg{H}_i)$.
    \item Output the proof $\pi = (\resp_i)_{i \in [M]}$.
\end{enumerate}
\end{algobox}

\begin{algobox}{$\Ver(\sk, x, \pi)$}
\begin{enumerate}[leftmargin=*,itemsep=2pt]
    \item Reject if $\size{x} > n$ or if $\pi$ is malformed.
    \item For each $i \in [M]$, compute $y_i = \MPDec(\dk_i, \resp_i)$, and reject if $y_i = \bot$ or $y_i \in \Rej_{C_x, j_i}$.
    \item Accept if no test rejected.
\end{enumerate}
\end{algobox}
We say that the $i$-th \emph{test passes} if $y_i \neq \bot$ and $y_i \notin \Rej_{C_x, j_i}$, so that the verifier accepts exactly when $\size{x} \leq n$, the proof is well formed and all $M$ tests pass.

\paragraph{Efficiency.} The honest prover uses $t = Mr = \poly(n, \lambda)$ copies of the witness, where $M = 64\lambda B^3$ and $r$ depend only on $n$ and $\lambda$, and a proof consists of $M$ responses of $\MP$. Further, all three algorithms are efficient. Indeed, the circuit $C_x$ is computed in time $\poly(n, \lambda)$ by \cref{lem:amplification}, the bases $\theta_j$ and the membership of an outcome in $\Rej_{C_x, j}$ are computed in time $\poly(n', \tau)$ by \cref{item:hist-eff} of \cref{thm:history}, each history state is prepared in time $\poly(n', B)$ by \cref{item:hist-complete} of \cref{thm:history}, and all parameters are bounded by polynomials in $n$ and $\lambda$. In more detail, the parameters are computed from $n$ and $\lambda$ in the order
\begin{equation*}
    n' \;\to\; (B, \tau, m) \;\to\; (g, M, E') \;\to\; (E, J, L) \;\to\; (k, N, S) \;\to\; \kap,
\end{equation*}
where $E$, $J$ and $L$ are chosen in \cref{sec:single-test-proof}, and the number $k$ of calibration variables, the number $N$ of qubits of the register $\rg{W}$, the number $S$ of encrypted gates and the security parameter $\kap$ of $\MP$ are chosen in \cref{sec:mp-inst}. Thus, $(\Setup, \Prove, \Ver)$ has the syntax of \cref{def:nicv}, and since the two items of \cref{thm:qma} imply the completeness and the adaptive soundness of \cref{def:nicv}, it remains to prove these two items.

\subsection{Proof of Simultaneous Completeness}\label{sec:qma-completeness}
In this section, we prove \cref{item:qma-complete} of \cref{thm:qma}. We first bound the probability of rejection in the ideal experiment (\cref{def:ideal-exp}), where every decoded outcome is a true measurement of the history state, and then we compare the real experiment with the ideal one simultaneously for all statements and witnesses, using \cref{lem:simultaneous}.

\paragraph{The Ideal Experiment.} Fix the values sampled by the setup, a statement $x \in \Lyes$ with $\size{x} \leq n$ and a witness $\ket{\xi}$ with $p_x(\xi) \geq 2/3$. By the correctness of $\MP$ (\cref{item:mp-honest} of \cref{cor:mp}), in the ideal experiment with respect to the family of response distributions of this item, no decoding fails, and each decoded outcome $y_i$ is distributed as a measurement of $\ket{h_x}$ in the basis $\theta_{j_i}$. Hence, the $i$-th test fails with probability $\bra{h_x}\Pi_{C_x, j_i}\ket{h_x}$, where $\Pi_{C_x, j}$ is the rejection projector of the check $j$ (\cref{def:pbt}). Now, by \cref{item:hist-complete} of \cref{thm:history} and by our choice of the circuit $C_x$, we have
\begin{equation*}
    \bra{h_x}\Pi_{C_x, 0}\ket{h_x} = \frac{1}{B}\Pr\left[C_x \text{ rejects } (\ket{\xi}\ket{\varphi})^{\otimes r}\right] \leq \frac{2^{-\lambda}}{B} \qquad\text{and}\qquad \Pi_{C_x, j}\ket{h_x} = 0 \;\text{ for } j \geq 1.
\end{equation*}
Thus, by a union bound over the $M$ tests, the proof is rejected in the ideal experiment with probability at most $M\cdot 2^{-\lambda}/B$, which is negligible since $M = 64\lambda B^3$ and $B$ is bounded by a polynomial.

\paragraph{Comparison with the Real Experiment.} Now, consider the real and the ideal experiment in which the statement and the witness are chosen as a function $z(\cdot)$, which need not be efficiently computable, of all the values $K = (j_i, \qk_i, \dk_i)_{i \in [M]}$ sampled by the setup. We first observe that there is a negligible function $\varepsilon$ such that for \emph{every} function $z(\cdot)$, the joint states of $K$ and the proof in the two experiments are within trace distance $\varepsilon(\lambda)$. Indeed, computing $z(K)$, preparing the history states for this input and running $\MPMeas(\qk_i, \cdot)$ on the $i$-th of them is a computationally unbounded algorithm that is given the checks and all the keys and requests one forward operation under each of the $M$ key pairs. Thus, the bound follows from \cref{item:mp-honest} of \cref{cor:mp} for the bases $\theta_{j_1}, \dots, \theta_{j_M}$, the numbers $Q_i = 1$, a polynomial bound on $M$ and the checks as side information, since the negligible function of this item does not depend on the algorithm, and hence not on $z(\cdot)$.

Further, the verdict of $\Ver$ is a function of $K$, $z(K)$ and the proof, and so the same bound holds for the joint states of $K$ and the verdict. Hence, by \cref{lem:simultaneous}, except with probability $\sqrt{\varepsilon}$ over the setup, the acceptance probabilities in the two experiments differ by at most $\sqrt{\varepsilon}$ simultaneously for all statements and witnesses. Together with the bound for the ideal experiment, this shows that, except with probability $\sqrt{\varepsilon}$ over the setup, the honest proof is accepted with probability at least $1 - M\cdot 2^{-\lambda}/B - \sqrt{\varepsilon}$ simultaneously for all $x \in \Lyes$ with $\size{x} \leq n$ and all witnesses $\ket{\xi}$ with $p_x(\xi) \geq 2/3$, which proves simultaneous completeness.

\subsection{The Single-Test Bound}\label{sec:single-test}
In this section, we state the single-test bound, which bounds the probability that a prover passes a single test.

\paragraph{Flags Instead of Conditioning.} To prove soundness, we would like to argue that each test rejects a false statement with probability at least $g$, even conditioned on the event that the prover chose a particular statement $x^*$ and passed the earlier tests. However, this event may have a very small probability, and conditioning on it would blow up the additive errors of the measurement protocol. Instead, we use the fact that the soundness of the measurement protocol $\MP$ holds for provers that output a \emph{flag} $\flag \in \zo$ together with their response (\cref{def:mp-properties}). Indeed, a prover that receives only the $i$-th query key and generates all other key pairs on its own can raise the flag exactly when this event happens, and we bound the \emph{joint} probability that the flag is raised and the test passes in terms of the probability that the flag is raised.

\paragraph{Pauli Errors.} We prove the bound in a more general form that we will need for our single-copy protocol in \cref{sec:single}. There, the state that enters a test carries a Pauli error $P = X^aZ^b$ with $a, b \in \Ftwo^m$, which the prover may choose after it sees the query key. To undo the Pauli error $P$ on an outcome in the basis $\theta$, we add to the outcome the string $\frm_\theta(P) \in \Ftwo^m$ defined, for $\ell \in [m]$, by
\begin{equation}\label{eq:frame-shift}
    \frm_\theta(P)_\ell = \begin{cases} a_\ell & \text{if } \theta_\ell = 0, \\ b_\ell & \text{if } \theta_\ell = 1, \end{cases} \qquad\text{so that}\qquad P\,\Pi^\theta_y\,P^\herm = \Pi^\theta_{y + \frm_\theta(P)} \;\text{ for all } y,
\end{equation}
where we recall that $\Pi^\theta_y$ is the projector onto the outcome $y$ in the product basis $\theta$ (\cref{sec:notation}).

\paragraph{The Experiment.} Let $n'$ be a size parameter, let $B = 2^\tau > T_{n'}$ be a power of two, and let $T$, $m$, the bases $\theta_j$, the rejection sets $\Rej_{C, j}$ and $g = 1/(64B^3)$ be as in \cref{sec:qma-protocol}. For a size-$n'$ circuit $C$ and a prover $P^*$, we consider the following experiment, which applies the decision test of $C$ to the decoded outcome after undoing the Pauli error.
\begin{algobox}{$\mathsf{SINGLE\text{-}TEST}_{P^*}(1^\lambda, C)$}
\begin{enumerate}[leftmargin=*,itemsep=2pt]
    \item The challenger samples a check $j \samp \{0, \dots, T\}$ and $(\qk, \dk) \samp \MPGen(1^\lambda, \theta_j)$, and sends $\qk$ to the prover $P^*$.
    \item The prover $P^*$ outputs a response $\resp$, a flag $\flag$ and an $m$-qubit Pauli operator $P$.
    \item The challenger computes $y = \MPDec(\dk, \resp)$. We say that the \emph{test passes} if $y \neq \bot$ and $y + \frm_{\theta_j}(P) \notin \Rej_{C, j}$.
    \item The experiment outputs the flag $\flag$ and a bit that indicates whether the test passes.
\end{enumerate}
\end{algobox}

\begin{lemma}[Single-Test Bound]\label{lem:single-test}
    Let $n'(\lambda)$ and $E'(\lambda)$ be positive integers and let $B = 2^\tau > T_{n'}$ be a power of two, all bounded by polynomials, and let $g = 1/(64B^3)$. Assume that there is a subexponentially secure two-round OSP scheme (\cref{def:osp,def:subexp}) with negligible correctness error. Then there are $L$ and $E$, which are bounded by polynomials and depend only on $n'$, $B$ and $E'$, such that, for the measurement protocol $\MP$ of \cref{cor:mp} on $m = \tau + q_{n'}$ qubits with the parameters $L$ and $E$, the following holds. For every polynomial $p$, all sufficiently large $\lambda$, every size-$n'$ circuit $C$ that accepts every state of its witness register with probability at most $1/2$, and every prover $P^*$ of size at most $p(\lambda)$, in the experiment $\mathsf{SINGLE\text{-}TEST}_{P^*}(1^\lambda, C)$ we have
    \begin{equation*}
        \Pr\left[\flag = 1 \wedge \text{the test passes}\right] \leq (1 - g)\cdot\Pr[\flag = 1] + 2^{-E'}.
    \end{equation*}
\end{lemma}

\subsection{Proof of Adaptive Soundness}\label{sec:qma-proof}
In this section, we prove \cref{item:qma-sound} of \cref{thm:qma}, assuming the single-test bound (\cref{lem:single-test}), which we prove in \cref{sec:single-test-proof}.

\paragraph{Overview of the Proof.} We consider each false statement $x^*$ separately, and we bound the probability $q_i(x^*)$ that the adversary chooses $x^*$ and passes the first $i$ tests. By the single-test bound, applied to a prover that raises the flag if the adversary chose $x^*$ and passed the first $i - 1$ tests, each test multiplies this probability by a factor of at most $1 - g$, up to an additive error of $2^{-E'}$ (\cref{claim:qma-step}). Thus, after all $M$ tests the probability is at most $(1 - g)^M\,q_0(x^*) + 2^{-E'}/g$, and since the probabilities $q_0(x^*)$ sum to at most $1$, only the additive error is multiplied by the number of statements when we sum over all false statements, and our choice of the precision $E'$ makes this product small.

\paragraph{Passing the Tests One by One.} Fix a QPT adversary $P^*$. For a statement $x^* \in \Lno$ with $\size{x^*} \leq n$ and $i \in \{0, \dots, M\}$, let
\begin{equation*}
    q_i(x^*) = \Pr\left[x = x^* \;\wedge\; \pi \text{ is well formed} \;\wedge\; \text{the tests } 1, \dots, i \text{ pass}\right]
\end{equation*}
in the experiment $\mathsf{SOUND}_{P^*}(1^\lambda)$ of \cref{def:nicv}, where $(x, \pi)$ is the output of $P^*$. Note that the success probability $\Pr[\mathsf{SOUND}_{P^*}(1^\lambda) = 1]$ of the adversary is the sum of $q_M(x^*)$ over all $x^* \in \Lno$ with $\size{x^*} \leq n$.

\begin{claim}[Passing One More Test]\label{claim:qma-step}
    For all sufficiently large $\lambda$, all $x^* \in \Lno$ with $\size{x^*} \leq n$ and all $i \in [M]$, we have $q_i(x^*) \leq (1 - g)\cdot q_{i-1}(x^*) + 2^{-E'}$.
\end{claim}
We first complete the proof using \cref{claim:qma-step}, and then we prove the claim.

\begin{proof}[Proof of \cref{item:qma-sound} of \cref{thm:qma}]
    Iterating \cref{claim:qma-step}, we get $q_M(x^*) \leq (1 - g)^M\,q_0(x^*) + 2^{-E'}/g$ for every $x^*$. The events that the adversary chooses different statements are disjoint, so that $\sum_{x^*}q_0(x^*) \leq 1$, and there are fewer than $2^{n+1}$ statements of length at most $n$. Hence,
    \begin{equation}\label{eq:decision-sum}
        \sum_{x^*}q_M(x^*) \leq (1 - g)^M + \frac{2^{n+1}\cdot 2^{-E'}}{g} \leq e^{-\lambda} + 2^{-\lambda - 1} \leq 2^{1 - \lambda},
    \end{equation}
    by our choice of $M$ and $E'$, which completes the proof.
\end{proof}

\begin{proof}[Proof of \cref{claim:qma-step}]
    Fix $x^*$ and $i$. We consider the experiment $\mathsf{SINGLE\text{-}TEST}_{P^*_{x^*, i}}(1^\lambda, C_{x^*})$ with the following prover $P^*_{x^*, i}$.
    \begin{algobox}{$P^*_{x^*, i}(\qk)$}
    \begin{enumerate}[leftmargin=*,itemsep=2pt]
        \item Set $\qk_i = \qk$. For each $i' \neq i$, sample $j_{i'} \samp \{0, \dots, T\}$ and $(\qk_{i'}, \dk_{i'}) \samp \MPGen(1^\lambda, \theta_{j_{i'}})$.
        \item Run $P^*$ on $\pk = (\qk_{i'})_{i' \in [M]}$ to obtain $(x, \pi)$, where $\pi = (\resp_{i'})_{i' \in [M]}$.
        \item Set $\flag = 1$ if $x = x^*$, the proof $\pi$ is well formed and the tests $1, \dots, i - 1$ pass, which is checked using the keys $(j_{i'}, \dk_{i'})_{i' < i}$. Otherwise, set $\flag = 0$.
        \item Output the response $\resp_i$ (or a fixed response if $\pi$ is malformed), the flag $\flag$ and the Pauli operator $P = I$.
    \end{enumerate}
    \end{algobox}
    The joint distribution of the keys, the output of $P^*$ and the decoded outcomes in this experiment is the same as in $\mathsf{SOUND}_{P^*}(1^\lambda)$. Further, since $P = I$, we have $\frm_{\theta_j}(P) = 0$, and so the single test passes exactly when the $i$-th test of the protocol passes for the statement $x^*$. Hence, $\Pr[\flag = 1] = q_{i-1}(x^*)$ and $\Pr[\flag = 1 \wedge \text{the test passes}] = q_i(x^*)$.

    It remains to verify the hypotheses of \cref{lem:single-test}. First, since $x^* \in \Lno$, the circuit $C_{x^*}$ accepts every state of its witness register with probability at most $1/2$, as discussed in \cref{sec:qma-protocol}. Second, the prover $P^*_{x^*, i}$ runs $P^*$ once, runs $\MPGen$ $M - 1$ times, and decodes and checks at most $M$ outcomes, and so its size is bounded by a polynomial $p$ that depends neither on $x^*$ nor on $i$. Hence, the threshold on $\lambda$ in \cref{lem:single-test} is the same for all $x^*$ and $i$, and the claim follows from \cref{lem:single-test}.
\end{proof}

\subsection{Proof of the Single-Test Bound}\label{sec:single-test-proof}
In this section, we prove \cref{lem:single-test}, and we then summarize where our reductions lose in the advantage.

\paragraph{Overview of the Proof.} By the soundness of the measurement protocol $\MP$ (\cref{cor:mp}), the decoded outcomes of a prover with a flag are described, for all bases at once, by a single real symmetric matrix $W$ with restricted positivity (\cref{def:restricted}), and by the energy bound of \cref{thm:restricted}, the decision gap can be transferred to such a matrix. In our experiment, however, the prover also chooses the Pauli operator $P$, which shifts the outcome by $\frm_{\theta_j}(P)$. Therefore, we first fix a Pauli operator $P_0$, and we include the event that the prover chooses $P = P_0$ in the flag. This gives a matrix $W$ that depends on $P_0$ but is common to all checks $j$, and since the shift by $\frm_{\theta_j}(P_0)$ amounts to conjugating the Hamiltonian of the test by $P_0$ (\cref{eq:frame-shift}), we can still apply the energy bound. In this way, we obtain the bound of the lemma for this event (\cref{cl:single-fixed}), and we then sum over all $4^m$ Pauli operators.

\paragraph{Parameters.} We set
\begin{equation*}
    E = E' + 3m + 3, \qquad J = \frac{E}{g} = 64EB^3, \qquad \varepsilon_0 = 2^{m - E}.
\end{equation*}
The additional $3m + 3$ bits of precision account for the factor $2^m$, which arises both from the $2^m$ outcomes and in the energy bound, for the $4^m$ Pauli operators and for the constant $5$ in \cref{cl:single-fixed}, and $J$ is a positive integer with $e^{-gJ} = e^{-E} \leq 2^{-E}$.

\paragraph{Explicit Matrices.} For a circuit $C$ as in the lemma, let $A = A_C$ be the Hamiltonian of its decision test, that is, the average of the rejection projectors $\Pi_{C, j}$ (\cref{def:pbt}). To apply the energy bound of \cref{thm:restricted}, we need the following matrices to be explicit (\cref{def:explicit}).
\begin{itemize}
    \item \emph{The shifted Hamiltonian $\Gamma = A - g\cdot I$.} The projectors $\Pi_{C, j}$ are real symmetric, and hence $A$ is real symmetric with $A \preceq I$. Further, by \cref{item:hist-explicit,item:hist-decision} of \cref{thm:history}, $A$ is $L_0$-explicit and $A \succeq 2g\cdot I$. Hence, $\Gamma$ is real symmetric with $g\cdot I \preceq \Gamma \preceq I$, and since $\Gamma = 2^{-3\tau - 6}(2^{3\tau + 6}A - I)$, where $I$ is explicit by \cref{item:closure-diagonal} of \cref{lem:closure}, it is explicit by \cref{item:closure-combination} of \cref{lem:closure}.
    \item \emph{The Pauli operators.} Every Pauli operator $P_0 = X^aZ^b$ is a real unitary matrix, so that $\opnorm{P_0^\herm} = 1$, and its entries are in $\{0, 1, -1\}$ and are computed by a circuit of size $O(m)$. Hence, $P_0$ is explicit, and by \cref{item:closure-transpose} of \cref{lem:closure}, so is $P_0^\herm = P_0^\transp$.
\end{itemize}
Thus, there is a bound $L' = \poly(n', B)$, which can be computed from $n'$ and $B$, such that $\Gamma$ and $P_0^\herm$ are $L'$-explicit for all $C$ and $P_0$, and we let $L = p_0(L', m, J)$ for the polynomial $p_0$ of \cref{thm:restricted}. In particular, $L$ and $E$ are bounded by polynomials and depend only on $n'$, $B$ and $E'$.

\begin{claim}[Bound for a Fixed Pauli Operator]\label{cl:single-fixed}
    For every polynomial $p$, all sufficiently large $\lambda$, every circuit $C$ as in \cref{lem:single-test}, every prover $P^*$ of size at most $p(\lambda)$ and every Pauli operator $P_0$, let $\mathsf{F}$ be the event that $\flag = 1$ and $P = P_0$ in the experiment $\mathsf{SINGLE\text{-}TEST}_{P^*}(1^\lambda, C)$. Then,
    \begin{equation}\label{eq:single-fixed}
        \Pr\left[\mathsf{F} \wedge \text{the test passes}\right] \leq (1 - g)\cdot\Pr[\mathsf{F}] + 5\varepsilon_0.
    \end{equation}
\end{claim}
We first prove the lemma using \cref{cl:single-fixed}, and then we prove the claim.

\begin{proof}[Proof of \cref{lem:single-test}]
    Fix a polynomial $p$, and let $\lambda$ be large enough for \cref{cl:single-fixed}, where we note that by the order of the quantifiers in the claim, this threshold depends neither on $C$ nor on $P_0$. The events $\mathsf{F}$ of \cref{cl:single-fixed} for the $4^m$ Pauli operators $P_0$ partition the event $\flag = 1$. Thus, summing \cref{eq:single-fixed} over all $P_0$, we get the bound of the lemma with the additive error $5\cdot 4^m\cdot\varepsilon_0 = 5\cdot 2^{-E' - 3} \leq 2^{-E'}$.
\end{proof}

\begin{proof}[Proof of \cref{cl:single-fixed}]
    Fix $C$, $P^*$ and $P_0$ as in the claim, and let $P^*_{P_0}$ be the prover for the measurement protocol that runs $P^*$ and outputs its response $\resp$ with the flag $\ind{\mathsf{F}}$. Since $P^*_{P_0}$ only additionally compares $P$ with $P_0$, its size is at most $p'(\lambda)$ for a polynomial $p' = p + O(m)$ that depends neither on $P^*$ nor on $P_0$. Moreover, conditioned on the check $j$, the flag $\ind{\mathsf{F}}$ and the decoded outcome $y$ are distributed as the output of the experiment $\mathsf{MP\text{-}EXP}_{P^*_{P_0}}(1^\lambda, \theta_j)$ of \cref{sec:mp-def}, and so $\Pr[\mathsf{F} \wedge y = z \mid j]$ is the decoded distribution $p_{\theta_j}(z)$ of $P^*_{P_0}$ (\cref{eq:mp-prob}). Hence, for all sufficiently large $\lambda$, where the threshold depends only on $p'$ and hence neither on $C$ nor on $P_0$, \cref{item:mp-sound} of \cref{cor:mp} gives a real symmetric matrix $W$ with $(L, 2^{-E})$-restricted positivity such that for every check $j$ and every $z \in \zo^m$,
    \begin{equation}\label{eq:slot-consistency}
        \left|\Pr\left[\mathsf{F} \wedge y = z \mid j\right] - \tr(W\,\Pi^{\theta_j}_z)\right| \leq 2^{-E}.
    \end{equation}
    Now, let $\mathsf{D}$ be the event that $y \neq \bot$, and let $\mathsf{D}_0 \subseteq \mathsf{D}$ be the event that, in addition, $y + \frm_{\theta_j}(P_0) \in \Rej_{C, j}$. Then, on the event $\mathsf{F}$, the test passes exactly on $\mathsf{D} \setminus \mathsf{D}_0$.

    We first relate the probabilities of these events to $W$. By \cref{eq:frame-shift}, the sum of the projectors $\Pi^{\theta_j}_z$ over all $z$ with $z + \frm_{\theta_j}(P_0) \in \Rej_{C, j}$ is $P_0\,\Pi_{C, j}\,P_0^\herm$. Thus, summing \cref{eq:slot-consistency} over at most $2^m$ outcomes and averaging over the check $j$, we get
    \begin{equation*}
        \left|\Pr[\mathsf{F} \wedge \mathsf{D}_0] - \tr(W P_0\,A\,P_0^\herm)\right| \leq \varepsilon_0 \qquad\text{and}\qquad \left|\Pr[\mathsf{F} \wedge \mathsf{D}] - \tr(W)\right| \leq \varepsilon_0.
    \end{equation*}
    Next, we transfer the gap of $A$ to $W$. We apply \cref{item:restricted-energy} of \cref{thm:restricted} with $\Gamma = A - g\cdot I$ and $R = P_0^\herm$, which satisfy its hypotheses, including $\opnorm{R} \leq 1$, as shown above. Since $\varepsilon' = 2^m\cdot 2^{-E} = \varepsilon_0$ and $2^{m+1}e^{-gJ} \leq 2\varepsilon_0$, \cref{eq:restricted-energy} gives $\tr(W R^\transp\,\Gamma\,R) \geq -3\varepsilon_0$. Further, since $P_0$ is real, we have $R^\transp = P_0$ and hence $R^\transp\,\Gamma\,R = P_0\,A\,P_0^\herm - g\cdot I$, and so
    \begin{equation*}
        \tr(W P_0\,A\,P_0^\herm) - g\cdot\tr(W) \geq -3\varepsilon_0.
    \end{equation*}
    Combining the three bounds and using $g \leq 1$, we obtain $\Pr[\mathsf{F} \wedge \mathsf{D}_0] \geq g\cdot\Pr[\mathsf{F} \wedge \mathsf{D}] - 5\varepsilon_0$. Therefore,
    \begin{equation*}
        \Pr[\mathsf{F} \wedge \text{the test passes}] = \Pr[\mathsf{F} \wedge \mathsf{D}] - \Pr[\mathsf{F} \wedge \mathsf{D}_0] \leq (1 - g)\cdot\Pr[\mathsf{F} \wedge \mathsf{D}] + 5\varepsilon_0 \leq (1 - g)\cdot\Pr[\mathsf{F}] + 5\varepsilon_0. \qedhere
    \end{equation*}
\end{proof}

\begin{remark}[Where the Advantage Is Lost]\label{rem:subexp}
    Each of our reductions runs the prover once and exceeds the size of the prover only by a polynomial, and so our proof of \cref{thm:qma} loses exponential factors only in the advantage, at the following places.
    \begin{itemize}
        \item \emph{Measurement protocol.} Passing to explicit vectors costs a factor of $2^{4L + m}$, which is why we choose the number $k$ of calibration variables as $4L + m + \ceil{E} + 5$, and the calibration check multiplies the hiding advantage of a single encrypted $\CCZ$ gate by $2^{k+1}S$ (\cref{sec:mp-inst}).
        \item \emph{Single-test bound.} The precision $E$ accounts for the factor $2^m$, which arises both from the $2^m$ outcomes and in the energy bound of \cref{thm:restricted}, and for the $4^m$ Pauli operators.
        \item \emph{Statements.} The precision $E'$ accounts for the sum over fewer than $2^{n+1}$ statements (\cref{eq:decision-sum}).
    \end{itemize}
    All other losses, such as the factor $6$ in the reduction from an encrypted $\CCZ$ gate to the OSP scheme (\cref{thm:eccz}), are polynomial, and a polynomial security parameter $\kap$ absorbs all of these factors, since the OSP scheme is subexponentially secure (\cref{cor:mp}). Note that only the last of the three items comes from the adaptive choice of the statement, and so we use subexponential security even for a statement that is fixed before the setup.

    Our single-copy protocol additionally loses the factor $2^D$, the number of addresses, in the simulation security of tagged evaluation (\cref{thm:te}). Finally, our reductions are non-uniform, since they have values hardwired that the proof fixes, such as $x^*$ and $i$ in \cref{claim:qma-step}, $P_0$ in \cref{cl:single-fixed}, and all but one control bit of a hidden cubic measurement in \cref{claim:hcm-hybrid}, which is allowed since our adversaries are non-uniform (\cref{sec:notation}).
\end{remark}

%% file: sections/samp.tex
\section{Non-Interactive Verification of Sampling}\label{sec:samp}
In this section, we give our non-interactive classical verification protocol for $\SampBQP$. Compared to our protocol for $\QMA$ (\cref{sec:qma}), there is an additional issue: A cheating prover can correlate the verdict of the verifier with the sample, for example by causing a rejection whenever the sample is unfavorable to it. Therefore, for each circuit $C$, we bound the error in the output distribution relative to the probability that the prover chooses $C$ and the verifier accepts.

\begin{theorem}[Non-Interactive Classical Verification of $\SampBQP$]\label{thm:samp}
    Assume that there is a subexponentially secure two-round OSP scheme (\cref{def:osp,def:subexp}) with negligible correctness error. Then the protocol $(\Setup, \Prove, \Ver)$ of \cref{sec:samp-protocol} is a non-interactive classical verification protocol for $\SampBQP$ (\cref{def:nicv-samp}). Moreover, for every polynomial $n = n(\lambda)$ and every $\delta = \delta(\lambda) \in (0, 1]$ such that $1/\delta$ is bounded by a polynomial, the protocol satisfies the following.
    \begin{enumerate}
        \item\label{item:samp-complete} \textbf{Simultaneous completeness} (\cref{def:simultaneous})\textbf{.} There is a negligible function $\negl$ such that, except with probability $\negl(\lambda)$ over the setup, simultaneously for all size-$n$ circuits $C$ with an empty witness register, the honest proof is accepted with probability at least $1 - \negl(\lambda)$, and the output of the verifier conditioned on acceptance is within statistical distance $\delta/4 + \negl(\lambda)$ of $\dist_C$.
        \item\label{item:samp-sound} \textbf{Adaptive soundness.} For every QPT adversary $P^*$, let $a_C(o)$ be the probability that $P^*$ chooses the circuit $C$ and the verifier accepts with the output $o$, that is, the probability that the experiment $\mathsf{REAL}_{P^*}(1^\lambda)$ of \cref{def:nicv-samp} outputs $(C, 1, o)$, and let $a_C = \sum_{o}a_C(o)$. Then for all sufficiently large $\lambda$,
        \begin{equation}\label{eq:samp-excess}
            \sum_{C}\max\left\{0,\; \frac{1}{2}\sum_{o}\big|a_C(o) - a_C\cdot\dist_C(o)\big| - \delta\cdot a_C\right\} \leq 2^{-\lambda},
        \end{equation}
        where the sum is over all size-$n$ circuits $C$ with an empty witness register.
    \end{enumerate}
\end{theorem}
Let us explain the form of \cref{eq:samp-excess}. The experiments $\mathsf{REAL}_{P^*}$ and $\mathsf{IDEAL}_{P^*}$ of \cref{def:nicv-samp} differ only in the output $o$ of the accepted executions, and the verifier accepts only size-$n$ circuits with an empty witness register. Hence, for all sufficiently large $\lambda$, \cref{eq:samp-excess} gives
\begin{equation*}
    \SD\left(\mathsf{REAL}_{P^*}(1^\lambda),\, \mathsf{IDEAL}_{P^*}(1^\lambda)\right) = \sum_{C}\frac{1}{2}\sum_{o}\big|a_C(o) - a_C\cdot\dist_C(o)\big| \leq \sum_{C}\delta\cdot a_C + 2^{-\lambda} \leq \delta + 2^{-\lambda},
\end{equation*}
which is the adaptive soundness of \cref{def:nicv-samp}. However, \cref{eq:samp-excess} is stronger, since the bound remains valid when the sum is restricted to any set $\mathcal{S}$ of such circuits. Thus, if $a = \sum_{C \in \mathcal{S}}a_C > 0$ is the probability that $P^*$ chooses a circuit in $\mathcal{S}$ and the verifier accepts, then conditioned on this event, the real and the ideal distributions of the circuit and the output are within statistical distance $\delta + 2^{-\lambda}/a$.

\begin{corollary}[$\SampBQP$ from LWE]\label{cor:samp-lwe}
    Assuming the subexponential hardness of LWE with a polynomial modulus (with the parameters of \cref{thm:poly-lwe}), the conclusion of \cref{thm:samp} holds.
\end{corollary}
\begin{proof}
    By \cref{thm:poly-lwe}, this assumption implies a subexponentially secure two-round OSP scheme with correctness error at most $4^{-\kap}$, which is negligible, and so the corollary follows from \cref{thm:samp}.
\end{proof}

The section is organized as follows. In \cref{sec:samp-protocol}, we give the protocol, and in \cref{sec:samp-completeness}, we prove simultaneous completeness. In \cref{sec:samp-soundness}, we state a bound on the error for each fixed circuit $C$ (\cref{lem:samp-per-circuit}), and we prove adaptive soundness by summing this bound over all circuits. Then, in \cref{sec:samp-proof}, we describe both the output of the verifier and its tests by a single matrix $W$ (\cref{lem:samp-one-matrix}), and in \cref{sec:samp-error}, we use this matrix $W$ to prove the per-circuit bound.

\subsection{The Protocol}\label{sec:samp-protocol}
In this section, we give our protocol. The honest prover prepares $M$ copies of the history state $\ket{h_C}$ of the circuit $C$ (\cref{thm:history}), and it measures each copy with a separate query of our measurement protocol $\MP$ (\cref{cor:mp}). The verifier secretly reserves one of the $M$ positions as the \emph{output position}, where it asks for a measurement in the standard basis $\theta_0$ and uses the decoded outcome only to compute its output with the function $\outf_C$ of \cref{thm:history}. All other positions are \emph{test positions}, where it runs the sampling test of \cref{thm:history}, that is, it asks for a measurement in the basis $\theta_j$ of a uniformly random check $j$ and tests whether the decoded outcome is in the rejection set $\Rej^{\samptag}_{C, j}$.

\paragraph{Rejecting Each Violation with Probability $1/2$.} We say that a test position has a \emph{violation} if its decoded outcome is in the rejection set of its check. Our verifier rejects each violation only with probability $1/2$, using an independent coin for each test position. To see why, suppose instead that every violation caused a rejection, and consider a proof that would violate exactly one check if all $M$ positions were tested. Such a proof would be accepted exactly when the violating position is the output position, since this is the only position that is not checked. Hence, conditioned on acceptance, the verifier would always read its output from the violating position, even though all the tests passed. With the coins, on the other hand, omitting the check of one position increases the probability of acceptance by at most a factor of two. As we will show in \cref{cl:samp-violations}, the probability that the output position would violate a random check is then small compared to the probability of acceptance, up to a negligible additive error.

\paragraph{Parameters.} The setup receives the error parameter $\delta$ as $1^{r_\delta}$ for $r_\delta = \ceil{1/\delta}$, and it computes the following parameters.
\begin{itemize}
    \item \emph{The error.} We first round $\delta$ to a power of two by setting $\delta_0 = 2^{-\ceil{\log r_\delta}}$, so that $\delta/2 < \delta_0 \leq \delta$.
    \item \emph{The sampling test.} Let $T_n$ and $q_n$ be the polynomials of \cref{thm:history}, let $B = 2^\tau$ be the least power of two with $B \geq 4T_n/\delta_0$, so that $B > T_n$ as required in \cref{thm:history}, let $T = B - 1$ and $m = \tau + q_n$, and let $\theta_0, \dots, \theta_T$ be the bases of \cref{thm:history}. We set $g = 1/(4B^3)$, so that the Hamiltonian $A^{\samptag}_C$ of the sampling test has a gap of at least $2g$ above the history state (\cref{item:hist-sampling} of \cref{thm:history}). Further, by \cref{item:hist-output} of \cref{thm:history}, the function $\outf_C$, applied to the outcome of a standard basis measurement of $\ket{h_C}$, gives a sample within statistical distance $T_n/B \leq \delta_0/4$ of $\dist_C$.
    \item \emph{The number of positions.} We define the threshold $\vartheta = \delta_0^2\,g/256$ for the fraction of violations, which we use only to choose $M$ and in the analysis (\cref{cl:samp-violations}), and we let the number $M$ of positions be the least power of two (so that a uniformly random position can be sampled exactly) with
    \begin{equation*}
        \vartheta M \geq \lambda + \log\frac{128}{\delta_0\,g}.
    \end{equation*}
    \item \emph{The measurement protocol.} We use the measurement protocol $\MP$ of \cref{cor:mp} on $m$ qubits with
    \begin{equation*}
        E = 4m + \lambda + 3\tau + \log(1/\delta_0) + 12 \qquad\text{and}\qquad L = \max\big\{p_0(L', m, J),\, p_0(L', m, \log\mu)\big\},
    \end{equation*}
    where $J = \ceil{E/g}$, $\mu = 8/\delta_0$ and $p_0$ is the polynomial of \cref{thm:restricted}. Here, the term $4m$ in the precision $E$ allows us to sum the errors over all outcomes and over all circuits, and $L'$ is a fixed polynomial in $n$ and $B$ that bounds the explicitness of the matrices in our soundness proof, which we specify in \cref{sec:samp-error}.
\end{itemize}

\begin{algobox}{$\Setup(1^\lambda, 1^n, 1^{r_\delta})$}
\begin{enumerate}[leftmargin=*,itemsep=2pt]
    \item Sample the output position $i^* \samp [M]$ and set $j_{i^*} = 0$.
    \item For each $i \neq i^*$, sample a check $j_i \samp \{0, \dots, T\}$ and a uniformly random coin $c_i \samp \zo$.
    \item For each $i \in [M]$, sample $(\qk_i, \dk_i) \samp \MPGen(1^\lambda, \theta_{j_i})$.
    \item Output the public key $\pk = (\qk_i)_{i \in [M]}$ and the secret key $\sk = (i^*, (j_i, \dk_i)_{i \in [M]}, (c_i)_{i \neq i^*})$.
\end{enumerate}
\end{algobox}

\begin{algobox}{$\Prove(\pk, C)$}
\begin{enumerate}[leftmargin=*,itemsep=2pt]
    \item Prepare $M$ copies of the history state $\ket{h_C}$ in registers $\rg{H}_1, \dots, \rg{H}_M$.
    \item For each $i \in [M]$, run $\resp_i \samp \MPMeas(\qk_i, \rg{H}_i)$.
    \item Output the proof $\pi = (\resp_i)_{i \in [M]}$.
\end{enumerate}
\end{algobox}

\begin{algobox}{$\Ver(\sk, C, \pi)$}
\begin{enumerate}[leftmargin=*,itemsep=2pt]
    \item Output $(0, \bot)$ if $C$ is not a size-$n$ circuit with an empty witness register or if $\pi$ is malformed.
    \item For each $i \in [M]$, compute $y_i = \MPDec(\dk_i, \resp_i)$. Output $(0, \bot)$ if $y_i = \bot$ for some $i$.
    \item For each $i \neq i^*$ with $c_i = 1$, output $(0, \bot)$ if $y_i \in \Rej^{\samptag}_{C, j_i}$.
    \item Otherwise, output $(1, \outf_C(y_{i^*}))$.
\end{enumerate}
\end{algobox}

\paragraph{Efficiency.} Observe that $B < 8T_n/\delta_0 < 16\,T_n/\delta$ is bounded by a polynomial, since $1/\delta$ is. Hence, $m$, $1/g$, $M$, $E$ and $L$ are also bounded by polynomials, and so \cref{cor:mp} applies. Moreover, $\Setup$ can compute all of them from its input in polynomial time, and then also the security parameter $\kap(\lambda)$ and the remaining parameters of $\MP$ as in \cref{sec:mp-inst}. Similarly, by \cref{thm:history}, the bases $\theta_j$, membership in the rejection sets $\Rej^{\samptag}_{C, j}$ and the function $\outf_C$ can be computed in time $\poly(n, \tau)$, and each history state $\ket{h_C}$ can be prepared in time $\poly(n, B)$. Thus, $(\Setup, \Prove, \Ver)$ has the syntax of \cref{def:nicv-samp}. Since simultaneous completeness implies completeness and \cref{eq:samp-excess} implies the adaptive soundness of \cref{def:nicv-samp}, it remains to prove the two items of \cref{thm:samp}.

\subsection{Proof of Simultaneous Completeness}\label{sec:samp-completeness}
In this section, we prove simultaneous completeness (\cref{item:samp-complete} of \cref{thm:samp}). We first analyze the honest execution in the ideal experiment of \cref{def:ideal-exp}, and we then compare the ideal experiment with the real one.

\paragraph{The Ideal Experiment.} Consider the honest execution of the protocol on a size-$n$ circuit $C$ with an empty witness register in the ideal experiment. By the correctness of $\MP$ (\cref{def:mp-properties}), for every fixed setup, no decoding fails and each decoded outcome $y_i$ is distributed as a measurement of the history state $\ket{h_C}$ in the basis $\theta_{j_i}$. Now, since $A^{\samptag}_C\ket{h_C} = 0$ by \cref{item:hist-complete} of \cref{thm:history}, no check of the sampling test ever rejects the history state, and so the verifier always accepts. Further, by our choice of $B$, its output $\outf_C(y_{i^*})$ is within statistical distance $\delta_0/4 \leq \delta/4$ of $\dist_C$.

\paragraph{Comparison with the Real Experiment.} Now, consider the real and the ideal experiment in which the circuit $C$ is chosen as an arbitrary function, which need not be efficiently computable, of all the values sampled by $\Setup$. The algorithm that computes $C$ and runs $\Prove$ receives all the keys and, as side information, the output position, the checks and the coins, and it performs one forward operation under each of the $M$ key pairs. Further, the output $(v, o)$ of the verifier is a function of the values sampled by $\Setup$ and the output of this algorithm. Thus, by the guarantee of $\MP$ for honest operations (\cref{item:mp-honest} of \cref{cor:mp}), the joint states of these values and $(v, o)$ in the two experiments are within a negligible trace distance $\varepsilon$, which does not depend on how $C$ is chosen.

Therefore, by \cref{lem:simultaneous}, except with probability $\sqrt{\varepsilon}$ over the setup, the output $(v, o)$ in the real experiment is within statistical distance $\sqrt{\varepsilon}$ of the one in the ideal experiment, simultaneously for all circuits $C$. In particular, the verifier rejects the honest proof with probability at most $\sqrt{\varepsilon}$ in the real experiment. Finally, conditioning on acceptance changes the distribution of $(v, o)$ by at most this probability, and so, conditioned on acceptance, the output $o$ is within statistical distance $\delta/4 + 2\sqrt{\varepsilon}$ of $\dist_C$. This proves simultaneous completeness.

\subsection{Proof of Adaptive Soundness}\label{sec:samp-soundness}
In this section, we prove adaptive soundness (\cref{item:samp-sound} of \cref{thm:samp}), assuming a bound for each fixed circuit (\cref{lem:samp-per-circuit}) that we prove in the next two subsections. Fix a QPT adversary $P^*$, and let $a_C(o)$ and $a_C$ be as in \cref{thm:samp}.

\paragraph{Overview of the Proof.} We bound the error for each circuit $C$ separately in the following steps, and we then sum these bounds over all circuits.
\begin{enumerate}
    \item Using the soundness of $\MP$, we show that a single matrix $W$ with restricted positivity (\cref{def:restricted}) describes both the output of the verifier and the outcome of a random check at the same position (\cref{lem:samp-one-matrix}).
    \item Using the coins of the verifier, we show that the probability of a violation at this position is small compared to $a_C$ (\cref{cl:samp-violations}), which means that the energy $\tr(W A^{\samptag}_C)$ of $W$ is small.
    \item Using the gap of the sampling test, we conclude that $W$ has only a small weight outside the history state $\ket{h_C}$ (\cref{cl:samp-weight}).
    \item By \cref{thm:restricted}, the measurement statistics of $W$ are thus close to those of $\ket{h_C}$, up to the factor $\tr(W) \approx a_C$, and since $\outf_C$ maps the outcome of a standard basis measurement of $\ket{h_C}$ approximately to a sample from $\dist_C$, this gives the bound for the circuit $C$ (\cref{lem:samp-per-circuit}).
\end{enumerate}

\paragraph{The All-Tests Experiment.} To bound the probability of a violation, we will compare the experiment $\mathsf{REAL}_{P^*}(1^\lambda)$ with the following \emph{all-tests experiment}, where all $M$ positions are test positions.
\begin{algobox}{$\mathsf{ALL\text{-}TESTS}_{P^*}(1^\lambda)$}
\begin{enumerate}[leftmargin=*,itemsep=2pt]
    \item The challenger samples a check $j_i \samp \{0, \dots, T\}$ and keys $(\qk_i, \dk_i) \samp \MPGen(1^\lambda, \theta_{j_i})$ for each $i \in [M]$, and sends $\pk = (\qk_i)_{i \in [M]}$ to the adversary $P^*$.
    \item The adversary $P^*$ outputs a circuit $C$ and a proof $\pi = (\resp_i)_{i \in [M]}$.
    \item The challenger computes $y_i = \MPDec(\dk_i, \resp_i)$ for each $i \in [M]$.
\end{enumerate}
\end{algobox}
For a circuit $C$, let $t_C$ be the probability that $P^*$ chooses $C$ in the all-tests experiment. We can now state our bound for a fixed circuit.

\begin{lemma}[Per-Circuit Bound]\label{lem:samp-per-circuit}
    For all sufficiently large $\lambda$ and every size-$n$ circuit $C$ with an empty witness register,
    \begin{equation}\label{eq:samp-per-circuit}
        \frac{1}{2}\sum_{o}\left|a_C(o) - a_C\cdot\dist_C(o)\right| \leq \delta_0\cdot a_C + 2^{-\lambda - 1}\cdot t_C + 2^{-2m - \lambda - 1}.
    \end{equation}
\end{lemma}
Here, the last two terms are small enough to be summed over the exponentially many circuits $C$, and we first use this to show that the lemma implies adaptive soundness.

\begin{proof}[Proof of \cref{item:samp-sound} of \cref{thm:samp}]
    Let $\lambda$ be sufficiently large, so that \cref{lem:samp-per-circuit} applies to all circuits at once. Since $\delta_0 \leq \delta$, the term of each circuit $C$ in \cref{eq:samp-excess} is at most $2^{-\lambda - 1}\cdot t_C + 2^{-2m - \lambda - 1}$ by \cref{eq:samp-per-circuit}. Now, observe that the all-tests experiment does not depend on $C$, and hence $\sum_{C}t_C \leq 1$. Further, as noted after \cref{thm:history}, there are at most $2^{q_n} \leq 2^m$ size-$n$ circuits. Therefore, the left hand side of \cref{eq:samp-excess} is at most
    \begin{equation*}
        2^{-\lambda - 1} + 2^m\cdot 2^{-2m - \lambda - 1} \leq 2^{-\lambda}. \qedhere
    \end{equation*}
\end{proof}

\subsection{One Matrix for Reading the Output and for Testing}\label{sec:samp-proof}
In this section, we carry out the first step of the proof of \cref{lem:samp-per-circuit} and show that a single matrix $W$ describes both the output of the verifier and the outcome of a random check at the same position. Let $P^*$ be the adversary that we fixed in \cref{sec:samp-soundness}, and fix a size-$n$ circuit $C$ with an empty witness register.

The idea is to compare two experiments that differ only at one uniformly random position $i$, where the verifier either reads the output, as in $\mathsf{REAL}_{P^*}(1^\lambda)$, or requests a uniformly random check, as in the all-tests experiment. The difficulty is that changing the basis at one position may change the whole proof, and even the circuit that the adversary chooses. To deal with this, we use the same prover $P^*_C$ for a single measurement query in both experiments, so that the soundness of $\MP$ (\cref{item:mp-sound} of \cref{cor:mp}) gives a single matrix $W$ for both of them. The prover $P^*_C$ generates all other queries on its own, and it raises its flag $\flag$ if $P^*$ chooses the circuit $C$ and the verifier would not reject at any of the other positions.

\begin{algobox}{$P^*_C(\qk)$}
\begin{enumerate}[leftmargin=*,itemsep=2pt]
    \item Sample a position $i \samp [M]$ and set $\qk_i = \qk$.
    \item For each $i' \neq i$, sample a check $j_{i'} \samp \{0, \dots, T\}$, keys $(\qk_{i'}, \dk_{i'}) \samp \MPGen(1^\lambda, \theta_{j_{i'}})$ and a coin $c_{i'} \samp \zo$.
    \item Run $P^*$ on $\pk = (\qk_{i'})_{i' \in [M]}$ to obtain a circuit $C'$ and a proof $\pi = (\resp_{i'})_{i' \in [M]}$.
    \item Set $\flag = 1$ if $C' = C$, the proof $\pi$ is well formed, and for every $i' \neq i$ the decoded outcome $y_{i'} = \MPDec(\dk_{i'}, \resp_{i'})$ satisfies $y_{i'} \neq \bot$ and ($c_{i'} = 0$ or $y_{i'} \notin \Rej^{\samptag}_{C, j_{i'}}$). Otherwise, set $\flag = 0$.
    \item Output the response $\resp_i$ and the flag $\flag$.
\end{enumerate}
\end{algobox}
We write $y_i$ for the decoded outcome of the response $\resp_i$ in the experiment $\mathsf{MP\text{-}EXP}_{P^*_C}(1^\lambda, \theta)$ of \cref{sec:mp-def}. Now, consider this experiment for the basis $\theta = \theta_j$ of a uniformly random check $j \samp \{0, \dots, T\}$, and let
\begin{equation*}
    a'_C = \Pr\left[\flag = 1 \wedge y_i \neq \bot\right] \qquad\text{and}\qquad u_C = \Pr\left[\flag = 1 \wedge y_i \in \Rej^{\samptag}_{C, j}\right].
\end{equation*}
Thus, $a'_C$ is the analogue of the acceptance probability $a_C$ when the verifier measures the position $i$ for a random check but does not reject a violation at this position. Further, the \emph{violation probability} $u_C$ is the probability that, in addition, the position $i$ has a violation.

\begin{lemma}[One Matrix for Reading and Testing]\label{lem:samp-one-matrix}
    Let $\varepsilon_0 = 2^{m - E}$. For all sufficiently large $\lambda$ and every size-$n$ circuit $C$ with an empty witness register, there is a real symmetric matrix $W$ with $(L, 2^{-E})$-restricted positivity (\cref{def:restricted}) such that
    \begin{equation}\label{eq:samp-real}
        \sum_{o}\left|a_C(o) - \tr(W\,\Pi_o)\right| \leq \varepsilon_0 \qquad\text{and}\qquad \left|a_C - \tr(W)\right| \leq \varepsilon_0,
    \end{equation}
    where $\Pi_o$ is the projector onto the span of the standard basis states $\ket{y}$ with $\outf_C(y) = o$, and
    \begin{equation}\label{eq:samp-test}
        \left|a'_C - \tr(W)\right| \leq \varepsilon_0 \qquad\text{and}\qquad \left|u_C - \tr(W A^{\samptag}_C)\right| \leq \varepsilon_0.
    \end{equation}
    In particular, since \cref{eq:samp-real,eq:samp-test} hold for the same matrix $W$, we have $|a_C - a'_C| \leq 2\varepsilon_0$.
\end{lemma}
\begin{proof}
    To apply the soundness of $\MP$ to the prover $P^*_C$, observe that it runs $P^*$ once and, besides this, evaluates $\MPGen$, $\MPDec$ and the rejection predicates of the sampling test at most $M$ times each. Hence, there is a polynomial $p$, which depends on $P^*$ but not on $C$, such that $P^*_C$ has size at most $p(\lambda)$ for every $C$. Therefore, by \cref{item:mp-sound} of \cref{cor:mp}, for all sufficiently large $\lambda$ and every $C$, there is a real symmetric matrix $W$ with $(L, 2^{-E})$-restricted positivity such that for all bases $\theta$ and all $y \in \zo^m$,
    \begin{equation}\label{eq:samp-flagged}
        \left|\Pr\left[\flag = 1 \wedge y_i = y\right] - \tr(W\,\Pi^\theta_y)\right| \leq 2^{-E},
    \end{equation}
    where the probability is in the experiment $\mathsf{MP\text{-}EXP}_{P^*_C}(1^\lambda, \theta)$.

    \emph{Reading the output.} For the basis $\theta = \theta_0$, the experiment $\mathsf{MP\text{-}EXP}_{P^*_C}(1^\lambda, \theta_0)$ is exactly the experiment $\mathsf{REAL}_{P^*}(1^\lambda)$ with the output position $i$, and the event that $\flag = 1$ and $y_i \neq \bot$ is the event that the adversary chooses $C$ and the verifier accepts. In this case, the output of the verifier is $\outf_C(y_i)$. Thus, summing \cref{eq:samp-flagged} over at most $2^m$ outcomes $y$, we get \cref{eq:samp-real}.

    \emph{Testing the same position.} Now consider the basis $\theta = \theta_j$ for a uniformly random check $j$. Recall from \cref{def:pbt} that $A^{\samptag}_C$ is the average over $j$ of the rejection projectors $\sum_{y \in \Rej^{\samptag}_{C, j}}\Pi^{\theta_j}_y$. Thus, summing \cref{eq:samp-flagged} over all $y$ and over all $y \in \Rej^{\samptag}_{C, j}$, respectively, and averaging over the check $j$, we get \cref{eq:samp-test}.
\end{proof}

\subsection{Proof of the Per-Circuit Bound}\label{sec:samp-error}
In this section, we prove the per-circuit bound (\cref{lem:samp-per-circuit}), following the last three steps of the overview in \cref{sec:samp-soundness}. Let $\lambda$ be sufficiently large, fix a size-$n$ circuit $C$ with an empty witness register, and let $W$ be the matrix of \cref{lem:samp-one-matrix}, which describes the probabilities $a_C$, $a'_C$ and $u_C$ up to the error $\varepsilon_0 = 2^{m - E}$.

\paragraph{Counting the Violations.} We first bound the violation probability $u_C$ using the coins of the verifier. Recall the threshold $\vartheta = \delta_0^2\,g/256$ for the fraction of violations and the probability $t_C$ that $P^*$ chooses $C$ in the all-tests experiment.
\begin{claim}[Few Violations]\label{cl:samp-violations}
    We have
    \begin{equation}\label{eq:samp-energy}
        u_C \leq 2\vartheta\cdot(a_C + 2\varepsilon_0) + 2^{1 - \vartheta M}\cdot t_C.
    \end{equation}
\end{claim}
\begin{proof}
    We first write $a'_C$ and $u_C$ in terms of the number of violations in the all-tests experiment. Observe that the experiment that defines $a'_C$ and $u_C$ is the all-tests experiment, except that a position $i \samp [M]$ and the coins $c_{i'}$ for $i' \neq i$ are sampled in addition. Since the $M$ checks and key pairs are sampled independently from the same distribution and the adversary $P^*$ receives neither $i$ nor the coins, the position $i$ and the coins are independent of the execution of the all-tests experiment. Now, let $\mathsf{F}$ be the event that $P^*$ chooses the circuit $C$, the proof is well formed and all $M$ outcomes are decoded successfully. For a fixed execution in $\mathsf{F}$, let
    \begin{equation*}
        K_i = \ind{y_i \in \Rej^{\samptag}_{C, j_i}}, \qquad K = \sum_{i \in [M]}K_i, \qquad f_i = 2^{-(K - K_i)},
    \end{equation*}
    so that $K$ is the number of violations and $f_i$ is the probability, over the coins, that no violation outside the position $i$ causes a rejection. Then,
    \begin{equation}\label{eq:samp-counts}
        a'_C = \E\left[\frac{\ind{\mathsf{F}}}{M}\sum_{i \in [M]}f_i\right] \qquad\text{and}\qquad u_C = \E\left[\frac{\ind{\mathsf{F}}}{M}\sum_{i \in [M]}f_i\,K_i\right],
    \end{equation}
    where the expectations are in the all-tests experiment.

    We now compare the two sums for a fixed execution in $\mathsf{F}$. Since $f_i = 2^{1 - K}$ for the $K$ positions with a violation and $f_i = 2^{-K}$ for all other positions, we have
    \begin{equation*}
        \sum_{i \in [M]}f_i\,K_i = 2K\cdot 2^{-K} \qquad\text{and}\qquad \sum_{i \in [M]}f_i = (M + K)\cdot 2^{-K}.
    \end{equation*}
    If $K \leq \vartheta M$, then the first sum is at most $2\vartheta$ times the second sum, and if $K > \vartheta M$, then the first sum is at most $2M\cdot 2^{-\vartheta M}$. Hence, by \cref{eq:samp-counts}, we get $u_C \leq 2\vartheta\cdot a'_C + 2^{1 - \vartheta M}\cdot\Pr[\mathsf{F}]$. The claim now follows, since $a'_C \leq a_C + 2\varepsilon_0$ by \cref{lem:samp-one-matrix} and $\Pr[\mathsf{F}] \leq t_C$.
\end{proof}

\paragraph{The Weight Outside the History State.} Next, we show that the weight $\tr(WQ)$ of $W$ outside the history state $\ket{h_C}$ is small, where $P = P_C = \ketbra{h_C}$ is the projector of \cref{thm:history} and $Q = I - P$. By \cref{item:hist-complete,item:hist-sampling} of \cref{thm:history}, we have $A^{\samptag}_C P = 0$ and $2g\cdot Q \preceq A^{\samptag}_C$, and we also have $A^{\samptag}_C \preceq I$, since $A^{\samptag}_C$ is an average of projectors. Now, the energy bound of \cref{thm:restricted} requires a matrix with a positive lower bound. Therefore, we raise the zero eigenvalue of $A^{\samptag}_C$ and consider the matrix
\begin{equation*}
    \Gamma = A^{\samptag}_C + P - g\cdot I, \qquad\text{which satisfies}\qquad g\cdot I \preceq \Gamma \preceq I \quad\text{and}\quad Q\,\Gamma\,Q = A^{\samptag}_C - g\cdot Q.
\end{equation*}
Indeed, $\Gamma$ acts as $(1 - g)\cdot I$ on the image of $P$ and as $A^{\samptag}_C - g\cdot I$ on the image of $Q$.

\paragraph{Explicit Matrices.} To apply \cref{thm:restricted}, we need that the matrices $P$, $Q$, $\Gamma$ and the projectors $\Pi_o$ are explicit (\cref{def:explicit}). By \cref{item:hist-explicit} of \cref{thm:history}, this holds for $A^{\samptag}_C$ and $P$, and by \cref{item:closure-diagonal} of \cref{lem:closure}, it holds for the identity matrix $I$ and for the diagonal matrix $\Pi_o$, whose entries $\ind{\outf_C(y) = o}$ can be computed in time $\poly(n, \tau)$. Hence, by \cref{item:closure-combination} of \cref{lem:closure}, it also holds for $Q = I - P$ and for $\Gamma$, which is a combination of $A^{\samptag}_C$, $P$ and $I$ with integer coefficients up to the factor $g = 2^{-3\tau - 2}$. We let $L' = \poly(n, B)$ be a common bound on the explicitness of all these matrices, which can be computed from $n$ and $B$ and does not depend on $C$ or $o$. Then, our choice of $L$ in \cref{sec:samp-protocol} satisfies both lower bounds in \cref{thm:restricted}, where $\mu = 8/\delta_0$ is an integer since $\delta_0$ is a power of two.

\begin{claim}[Weight Outside the History State]\label{cl:samp-weight}
    We have $\max\{\tr(WQ), 0\} \leq (u_C + 4\varepsilon_0)/g$.
\end{claim}
\begin{proof}
    We apply the energy bound (\cref{item:restricted-energy} of \cref{thm:restricted}) to the matrix $\Gamma$ with $R = Q$, where $\opnorm{Q} \leq 1$. The two error terms in this bound are $\varepsilon' = 2^m\cdot 2^{-E} = \varepsilon_0$ and $2^{m+1}e^{-gJ} \leq 2^{m+1}\cdot 2^{-E} = 2\varepsilon_0$, since $gJ \geq E$. Moreover, we have $Q\,\Gamma\,Q = A^{\samptag}_C - g\cdot Q$, and hence $\tr(W A^{\samptag}_C) - g\cdot\tr(WQ) \geq -3\varepsilon_0$. Together with \cref{eq:samp-test}, we get $g\cdot\tr(WQ) \leq u_C + 4\varepsilon_0$, and the claim follows since the right hand side is nonnegative.
\end{proof}

\paragraph{The Accepted Output Distribution.} We now combine \cref{cl:samp-violations,cl:samp-weight} to bound the error in the output distribution.
\begin{proof}[Proof of \cref{lem:samp-per-circuit}]
    Let $p_C(o) = \bra{h_C}\Pi_o\ket{h_C}$, which is the probability of the output $o$ when $\outf_C$ is applied to the outcome of a standard basis measurement of the history state $\ket{h_C}$. We first compare $a_C(o)$ with $a_C\cdot p_C(o)$. For this, we apply \cref{item:restricted-stat} of \cref{thm:restricted}, which bounds the distance between the measurement statistics of $W$ and those of $\ket{h_C}$, to the measurement $\{\Pi_o\}_o$, which has at most $2^m$ outcomes, with $\mu = 8/\delta_0$. Here, we can take $\ket{h_C}$ to be a real vector, up to a global phase, since the explicit matrix $P = \ketbra{h_C}$ is real. Using \cref{eq:samp-real} to replace $\tr(W\,\Pi_o)$ by $a_C(o)$ and $\tr(W)$ by $a_C$, and using \cref{cl:samp-weight} to bound $\tr(WQ)$, we obtain
    \begin{equation*}
        \sum_{o}\left|a_C(o) - a_C\cdot p_C(o)\right| \leq 2\varepsilon_0 + \frac{a_C + \varepsilon_0}{\mu} + \frac{\mu + 2}{g}\cdot(u_C + 4\varepsilon_0) + 3\cdot 2^m\varepsilon_0.
    \end{equation*}
    We now substitute the value of $\mu$ and the bound on $u_C$ from \cref{eq:samp-energy}. Since $\mu + 2 \leq 10/\delta_0$, $4\vartheta + 4 \leq 5$ and $\delta_0\,g \leq 1$, the terms with $\varepsilon_0$ add up to at most $(2 + 1/\mu + 3\cdot 2^m + 50/(\delta_0\,g))\cdot\varepsilon_0 \leq 64\cdot 2^m\varepsilon_0/(\delta_0\,g)$, and hence
    \begin{equation*}
        \sum_{o}\left|a_C(o) - a_C\cdot p_C(o)\right| \leq \left(\frac{\delta_0}{8} + \frac{20\,\vartheta}{\delta_0\,g}\right)\cdot a_C + \frac{20\cdot 2^{-\vartheta M}}{\delta_0\,g}\cdot t_C + \frac{64\cdot 2^m}{\delta_0\,g}\cdot\varepsilon_0.
    \end{equation*}
    Next, recall from \cref{sec:samp-protocol} that the distribution $p_C$ is within statistical distance $\delta_0/4$ of $\dist_C$. Hence, replacing $p_C(o)$ by $\dist_C(o)$ changes the left hand side by at most $(\delta_0/2)\cdot a_C$. Finally, we substitute our parameters. By our choices of $\vartheta$, $M$ and $E$, respectively, we have
    \begin{equation*}
        \frac{20\,\vartheta}{\delta_0\,g} = \frac{20\,\delta_0}{256}, \qquad 2^{-\vartheta M} \leq 2^{-\lambda}\cdot\frac{\delta_0\,g}{128}, \qquad \frac{2^m\varepsilon_0}{\delta_0\,g} = 2^{-2m - \lambda - 10}.
    \end{equation*}
    Therefore, after dividing by two, the coefficient of $a_C$ is $(\delta_0/8 + 20\,\delta_0/256 + \delta_0/2)/2 \leq \delta_0$, the coefficient of $t_C$ is at most $(10/128)\cdot 2^{-\lambda} \leq 2^{-\lambda - 1}$, and the last term is at most $32\cdot 2^{-2m - \lambda - 10} \leq 2^{-2m - \lambda - 1}$. This proves \cref{eq:samp-per-circuit}.
\end{proof}

%% file: sections/te-def.tex
\section{Tagged Evaluation: Definition}\label{sec:te-def}
In this section, we define \emph{tagged evaluation}, which is the main new tool of our single-copy protocol (\cref{sec:single}). We first motivate the notion, then we define its syntax (\cref{def:te}), its correctness (\cref{def:te-correct}) and its simulation security (\cref{def:te-sim}), and we give a construction in \cref{sec:te}.

\paragraph{Motivation.} Recall that in our measurement protocol $\MP$ (\cref{def:mp}), the prover runs the forward operation $\MPFwd$ to obtain a register $\rg{W}$ and a forward string $\fw$, measures $\rg{W}$ in the standard basis, and sends the outcome $h$ together with $\fw$. For a check of the history test (\cref{thm:history}), however, the verifier only needs one bit, namely whether the decoded outcome passes the check. If this bit is $1$ with overwhelming probability, then computing it coherently and measuring only this bit hardly disturbs $\rg{W}$, and so the prover can afterwards run the backward operation $\MPBwd$ to recover its state up to a Pauli correction. The difficulty is that the check depends on the secret decoding key $\dk$. Thus, we would like to give the prover a program that outputs a secret string, called a \emph{tag}, on inputs $h$ that pass the check, so that the tag serves as a certificate.

However, such a program can be run on many inputs, even in superposition, whereas soundness requires that the tag is tied to a single value $h$. Therefore, the prover first \emph{commits} to the content of $\rg{W}$ without measuring it, and the tag depends on the resulting classical commitment $\com$. Then, in the soundness proof, a simulated verifier recovers $h$ from $\com$ and performs the check on its own. Finally, committing leaves a phase error $Z^\phi$ on $\rg{W}$, which the reversibility of $\MP$ allows if the verifier knows $\phi$ (\cref{def:mp-properties}), and so the prover also outputs a classical opening $\opn$ from which the verifier can compute $\phi$.

\paragraph{Predicates.} In a tagged evaluation scheme, the key generation takes as input a predicate
\begin{equation*}
    \pred : \zo^{D_1} \times \zo^N \to \zo,
\end{equation*}
given as a classical circuit of size at most $\lpred$. Here, the second input is the standard basis value $h$ of an $N$-qubit register $\rg{W}$, and the first input $\pre \in \zo^{D_1}$, called the \emph{prefix}, consists of all other inputs of the check that the prover provides, such as the statement, its earlier messages and the forward string $\fw$. The secrets of the verifier, such as the decoding key $\dk$, are instead hardwired into $\pred$. Further, we write $\Pi_{\pred, \pre}$ for the projector onto the span of all $\ket{h}$ with $\pred(\pre, h) = 1$.

\paragraph{Parameters.} The numbers $N$, $D_1$ and $\lpred$ and the tag length $\lout$ are public parameters and implicit inputs of all algorithms, and there can be further ones, such as a second security parameter. Correctness and simulation security are defined below for fixed values of these parameters and of the security parameter $\kap$, and polynomial time means polynomial in all of them.

\begin{definition}[Tagged Evaluation]\label{def:te}
    A \emph{tagged evaluation scheme} $\TE$ consists of the following polynomial-time algorithms, where the key generation algorithms $\TEGen$ and $\TESimGen$ are classical and probabilistic, the evaluation algorithm $\TEEval$ is quantum, and all others are classical and deterministic. The verifier runs $\TEGen$, $\TEVer$ and $\TEPhase$, and the prover runs $\TEEval$.
    \begin{itemize}
        \item $\TEGen(1^\kap, \pred)$: Takes the security parameter and a predicate, and outputs an evaluation key $\ok$ and a verification key $\vk$.
        \item $\TEEval(\ok, \pre, \rg{W})$: Takes the evaluation key and a prefix, acts on an $N$-qubit register $\rg{W}$, which remains with the prover, and outputs a classical commitment $\com$, a classical opening $\opn$ and a tag $\tagg \in \zo^{\lout} \cup \{\bot\}$.
        \item $\TEVer(\vk, \pre, \com, \tagg)$: Takes the verification key, a prefix, a commitment and a tag, and outputs $1$ (valid) or $0$ (invalid).
        \item $\TEPhase(\vk, \com, \opn)$: Takes the verification key, a commitment and an opening, and outputs a \emph{phase} $\phi \in \Ftwo^N$.
    \end{itemize}
    All commitments have the same length, and we call a pair $\addr = (\pre, \com)$ of a prefix $\pre$ and a string $\com$ of this length an \emph{address}. Then, we require that for every predicate $\pred$, every key pair $(\ok, \vk)$ in the support of $\TEGen(1^\kap, \pred)$ and every address $(\pre, \com)$, exactly one tag is valid, and that this tag, which we call the \emph{accepting tag} at the address $(\pre, \com)$, is not $\bot$.

    In addition, the scheme has the following algorithms, which are used only in security proofs.
    \begin{itemize}
        \item $\TESimGen(1^\kap)$: Takes the security parameter, but \emph{not} the predicate, and outputs an evaluation key $\ok$ and a simulated verification key $\vk^*$.
        \item $\TESimVer(\vk^*, \pre, \com, \tagg)$: Takes the simulated verification key, a prefix, a commitment and a tag, and outputs $1$ or $0$.
        \item $\TEExt(\vk^*, \com)$: Takes the simulated verification key and a commitment, and outputs a string $h \in \zo^N$ or $\bot$.
    \end{itemize}
\end{definition}

\paragraph{Correctness.} Intuitively, whenever most of the weight of the state of $\rg{W}$ is on values $h$ with $\pred(\pre, h) = 1$, an honest evaluation should return the accepting tag and leave the register $\rg{W}$ undisturbed, up to a phase $Z^\phi$ that the verifier can compute with $\TEPhase$. We formalize this by comparing the evaluation algorithm $\TEEval$ with the following ideal process, which is defined for a fixed key pair $(\ok, \vk)$ in the support of $\TEGen(1^\kap, \pred)$ and a distribution $\mathcal{D}_{\ok, \vk}$ on pairs $(\com, \opn)$ that depends only on the keys.
\begin{algobox}{Ideal tagged evaluation on a prefix $\pre$ and a register $\rg{W}$}
\begin{enumerate}[leftmargin=*,itemsep=2pt]
    \item Sample $(\com, \opn) \samp \mathcal{D}_{\ok, \vk}$.
    \item Apply $Z^\phi$ to $\rg{W}$, where $\phi = \TEPhase(\vk, \com, \opn)$.
    \item Output $(\com, \opn, \tagg)$, where $\tagg$ is the accepting tag at the address $(\pre, \com)$.
\end{enumerate}
\end{algobox}
We now require that $\TEEval$ is close to this process.

\begin{definition}[Correctness of Tagged Evaluation]\label{def:te-correct}
    Let $\delta$ be a function that maps key pairs to nonnegative real numbers. We say that a tagged evaluation scheme $\TE$ is \emph{$\delta$-correct} if for every predicate $\pred$ of size at most $\lpred$ and every key pair $(\ok, \vk)$ in the support of $\TEGen(1^\kap, \pred)$, there is a distribution $\mathcal{D}_{\ok, \vk}$ on pairs $(\com, \opn)$ such that for every prefix $\pre$ and every state $\ket{\psi}$ on $\rg{W}$ and a reference system $\rg{E}$,
    \begin{equation*}
        \TD\left(\rho, \rho^*\right) \leq 2\sqrt{1 - \left\|(\Pi_{\pred, \pre}\otimes I_{\rg{E}})\ket{\psi}\right\|^2} + \delta(\ok, \vk).
    \end{equation*}
    Here, $\TD$ denotes the trace distance, and $\rho$ and $\rho^*$ are the joint states of $(\com, \opn, \tagg, \rg{W}, \rg{E})$ after $\TEEval(\ok, \pre, \rg{W})$ and after the ideal tagged evaluation with the distribution $\mathcal{D}_{\ok, \vk}$, respectively, are applied to $\ket{\psi}$.
\end{definition}
The first term of this bound accounts for the weight of $\ket{\psi}$ on the values $h$ that do not satisfy the predicate, and the second term $\delta(\ok, \vk)$ accounts for the errors of the scheme itself, which in our construction come from the underlying commitments (\cref{thm:te}). Note also that the distribution $\mathcal{D}_{\ok, \vk}$ depends neither on the prefix $\pre$ nor on the state $\ket{\psi}$, and hence, for a fixed key pair, the phase $\phi$ of the ideal process is independent of both. We need this in the completeness proof of \cref{sec:single-completeness}, since the reversibility of $\MP$ is stated for a fixed phase error $Z^\phi$ (\cref{def:mp-properties}).

\paragraph{Simulation Security.} We require that the verification of a tag can be simulated by extracting $h$ from the commitment $\com$ and evaluating the predicate $\pred$ on it. We consider an adversary $\adve$ that chooses its own prefix $\pre$ and that also outputs an auxiliary bit $\aux$. For example, in the soundness proof of our single-copy protocol, this bit will indicate that the adversary has chosen a particular statement and has passed the earlier tests. Further, we treat a malformed output of $\adve$ as the bit $\aux = 0$ with an all-zero prefix, commitment and tag. Now, for a fixed predicate $\pred$, we compare the joint distribution of the bit $\aux$ and the verdict $v$ in the following two experiments.

\begin{algobox}{$\mathsf{TE\text{-}REAL}_{\adve}(1^\kap, \pred)$}
\begin{enumerate}[leftmargin=*,itemsep=2pt]
    \item The challenger samples $(\ok, \vk) \samp \TEGen(1^\kap, \pred)$ and sends $\ok$ to the adversary $\adve$.
    \item The adversary $\adve$ outputs a prefix $\pre$, a commitment $\com$, a tag $\tagg$ and a bit $\aux$.
    \item The challenger computes the verdict $v = \TEVer(\vk, \pre, \com, \tagg)$. The experiment outputs $(\aux, v)$.
\end{enumerate}
\end{algobox}

\begin{algobox}{$\mathsf{TE\text{-}SIM}_{\adve}(1^\kap, \pred)$}
\begin{enumerate}[leftmargin=*,itemsep=2pt]
    \item The challenger samples $(\ok, \vk^*) \samp \TESimGen(1^\kap)$ and sends $\ok$ to the adversary $\adve$.
    \item The adversary $\adve$ outputs a prefix $\pre$, a commitment $\com$, a tag $\tagg$ and a bit $\aux$.
    \item The challenger computes the extracted string $h = \TEExt(\vk^*, \com)$, and it sets the verdict $v = 1$ if
    \begin{equation*}
        \TESimVer(\vk^*, \pre, \com, \tagg) = 1, \qquad h \neq \bot, \qquad \pred(\pre, h) = 1,
    \end{equation*}
    and $v = 0$ otherwise. The experiment outputs $(\aux, v)$.
\end{enumerate}
\end{algobox}
We now require that the two outputs are close for every adversary of bounded size.

\begin{definition}[Simulation Security]\label{def:te-sim}
    We say that a tagged evaluation scheme $\TE$ is \emph{$(s, \epssim)$-simulation secure} if for every predicate $\pred$ of size at most $\lpred$ and every adversary $\adve$ of size at most $s$, which may depend on $\pred$,
    \begin{equation*}
        \SD\left(\mathsf{TE\text{-}REAL}_{\adve}(1^\kap, \pred),\; \mathsf{TE\text{-}SIM}_{\adve}(1^\kap, \pred)\right) \leq \epssim.
    \end{equation*}
\end{definition}
The point of this definition is that the simulated evaluation key $\ok$ is generated without the predicate $\pred$, which is used only after the extraction of $h$. In our single-copy protocol, the decoding key $\dk$ of each test is contained in the predicates of this test and of all later tests. Thus, once the evaluation keys of all these tests are simulated, a reduction can run the adversary and extract $h$ without $\dk$, which is then needed only to evaluate the predicate at the end.

%% file: sections/te.tex
\section{Tagged Evaluation: Construction}\label{sec:te}
In this section, we construct a tagged evaluation scheme (\cref{def:te}) from dual-mode classical commitments to qubits (\cref{def:qcm}), indistinguishability obfuscation (\cref{def:io}) and puncturable pseudorandom functions (\cref{def:pprf}), and we prove its correctness and its simulation security. We use this scheme in our single-copy protocol in \cref{sec:single}.

\paragraph{Parameters.} Recall from \cref{sec:te-def} that a predicate $\pred$ takes a prefix $\pre \in \zo^{D_1}$ and the standard basis value $h \in \zo^N$ of an $N$-qubit register $\rg{W}$, that it is given by a circuit of size at most $\lpred$, and that $\lout$ denotes the length of the tags. Our scheme uses one independent commitment key pair, with security parameter $\kap$, for each of the $N$ qubits of $\rg{W}$, and its commitment $\com$ consists of $N$ commitment strings of length $\ell_{\cm}(\kap)$ and $N$ additional bits. Hence, the addresses $\addr = (\pre, \com)$ have length
\begin{equation*}
    D = D_1 + N\cdot(\ell_{\cm}(\kap) + 1).
\end{equation*}
The obfuscation scheme $\io$ and the pseudorandom function $F$, which has input length $D$ and output length $\lout$, are used with a separate security parameter $\kap'$. Throughout this section, we assume that $\kap$, $D$, $\lout$ and $\lpred$ are bounded by polynomials in $\kap'$, so that the security of $\io$ (\cref{def:io}) applies to all the programs that we obfuscate. Finally, we write $t_{\TE}$ for a polynomial in these parameters that upper bounds the overhead of our reductions (\cref{sec:notation}), that is, the total size of all computations other than those of the adversary in any of the experiments of \cref{sec:te-simulation,sec:te-step}.

\paragraph{Error Probabilities.} We state the correctness of our scheme in terms of the following quantities, which appear only in the analysis. For a key pair $(\ok, \vk)$ of our scheme and a position $j \in [N]$, we write $\varepsilon^Z_j$ for the probability that, for a uniformly random bit $a \in \zo$, the $Z$ opening of an honest commitment to $\ket{a}$ under the $j$-th commitment key pair $(\ck_j, \td_j)$ is not read as $a$, and $\varepsilon^X_j$ for the same probability with $H\ket{a}$ and the $X$ opening. Since our scheme uses the hiding mode, these are also the probabilities that the respective opening of a Bell commitment disagrees with a measurement of the untouched half (\cref{lem:bell-open}). Further, for a prefix $\pre$ and a state $\ket{\psi}$ on $\rg{W}$ and a reference system $\rg{E}$, we write
\begin{equation}\label{eq:te-weight}
    p_1 = \left\|(\Pi_{\pred, \pre}\otimes I_{\rg{E}})\ket{\psi}\right\|^2
\end{equation}
for the weight of $\ket{\psi}$ on the values $h$ that satisfy the predicate, where $\Pi_{\pred, \pre}$ is the projector onto the span of the states $\ket{h}$ with $\pred(\pre, h) = 1$.

\begin{theorem}[Tagged Evaluation]\label{thm:te}
    Let $\Com$ be a dual-mode classical commitment scheme for qubits with correctness error $\epscorr$ that is $(s, \epscom)$-mode hiding, let $\io$ be an $(s, \epsio)$-secure indistinguishability obfuscation scheme, and let $F$ be an $(s, \epsprf)$-secure puncturable pseudorandom function. Then the scheme $\TE$ that we construct from them in \cref{sec:te-construction} is a tagged evaluation scheme with the following properties.
    \begin{enumerate}
        \item\label{item:te-correct} \textbf{Correctness.} $\TE$ is $\delta$-correct (\cref{def:te-correct}) for $\delta(\ok, \vk) = 2\sqrt{\sum_{j}\varepsilon^Z_j} + \sqrt{\sum_{j}\varepsilon^X_j}$. Further, if the prefix $\pre$ and the state $\ket{\psi}$ are fixed before the keys are generated, then the outputs of $\TEEval(\ok, \pre, \rg{W})$ and of the ideal tagged evaluation, together with the keys, are within trace distance $2\sqrt{1 - p_1} + 3\sqrt{N\epscorr(\kap)}$ for the weight $p_1$ of \cref{eq:te-weight}.
        \item\label{item:te-sim} \textbf{Simulation.} For all sufficiently large $\kap'$, $\TE$ is $(s', \epssim)$-simulation secure (\cref{def:te-sim}) for $s' = \min\{s(\kap), s(\kap')\} - t_{\TE}$ and
        \begin{equation}\label{eq:te-sim}
            \epssim = N\epscom(\kap) + 2\epsio(\kap') + 2^D\cdot\left(2\epsio(\kap') + 3\epsprf(\kap') + 2^{-\lout}\right).
        \end{equation}
    \end{enumerate}
\end{theorem}
By \cref{def:te-correct}, the first statement of \cref{item:te-correct} says that for every key pair $(\ok, \vk)$ in the support of $\TEGen(1^\kap, \pred)$, every prefix $\pre$ and every state $\ket{\psi}$ on $\rg{W}$ and a reference system $\rg{E}$, the outputs of $\TEEval(\ok, \pre, \rg{W})$ and of the ideal tagged evaluation, including the registers $\rg{W}$ and $\rg{E}$, are within trace distance
\begin{equation}\label{eq:te-fixed}
    2\sqrt{1 - p_1} + 2\sqrt{\textstyle\sum_{j}\varepsilon^Z_j} + \sqrt{\textstyle\sum_{j}\varepsilon^X_j},
\end{equation}
where the ideal tagged evaluation uses a distribution $\mathcal{D}_{\ok, \vk}$ that depends only on the key pair.

Note that the factor $2^D$ in \cref{eq:te-sim} arises since our proof changes the obfuscated program at one of the $2^D$ addresses at a time. However, the parameters $\kap'$ and $\lout$ do not affect the address length $D$, and thus they can be chosen after $D$ is known, which gives the following corollary.

\begin{corollary}[Tagged Evaluation with Small Simulation Error]\label{cor:te}
    Let the number of qubits $N(\lambda) \geq 1$, the precision $E''(\lambda) \geq \lambda$, the prefix length $D_1(\lambda)$ and the predicate size $\lpred(\lambda)$ be bounded by polynomials. Assume subexponentially secure dual-mode classical commitments to qubits, indistinguishability obfuscation, and puncturable pseudorandom functions whose input and output lengths are equal to their security parameter. Then there are polynomially bounded parameters $\kap, \kap' \geq \lambda$ and $\lout$ such that, for every polynomial $p$ and all sufficiently large $\lambda$, the scheme $\TE$ of \cref{thm:te} is $(p(\lambda), 2^{-E''})$-simulation secure. Moreover, for fixed primitives, $\kap$ depends only on $N$ and $E''$, and $\kap'$ and $\lout$ depend only on $E''$ and the address length $D$. In particular, $\kap$ can be chosen before $D_1$ is specified, and none of these parameters depends on $\lpred$.
\end{corollary}
Finally, by instantiating the commitments and the pseudorandom functions from LWE, we obtain the following corollary.

\begin{corollary}[Tagged Evaluation from LWE and iO]\label{cor:te-lwe}
    The conclusion of \cref{cor:te} holds assuming the subexponential hardness of LWE with a polynomial modulus (with the parameters of \cref{thm:poly-lwe}) and subexponentially secure indistinguishability obfuscation. Moreover, the commitments then have correctness error at most $4^{-\kap}$.
\end{corollary}
\begin{proof}
    By \cref{thm:poly-lwe}, the assumption on LWE gives subexponentially secure dual-mode commitments and a subexponentially secure two-round OSP scheme, both with correctness error at most $4^{-\kap}$. Since this error is negligible, \cref{thm:osp-prg} applies to the OSP scheme and gives subexponentially secure puncturable pseudorandom functions for all polynomially bounded input and output lengths, where the main step of the bound on the advantage is the security of one of the underlying candidate generators (\cref{clm:good-j}). The corollary thus follows from \cref{cor:te}.
\end{proof}

The rest of this section is organized as follows. In \cref{sec:te-construction}, we give the construction. In \cref{sec:te-correctness}, we prove correctness, and we also describe the output of $\TEEval$ on classical inputs (\cref{rem:te-classical}). In \cref{sec:te-simulation}, we prove simulation security by changing the obfuscated program at one address at a time, and in \cref{sec:te-step}, we prove the main claim of this proof, which bounds the effect of changing a single address. Finally, in \cref{sec:te-parameters}, we choose the parameters and prove \cref{cor:te}.

\subsection{Construction}\label{sec:te-construction}
In this section, we give our construction of the tagged evaluation scheme $\TE$ from a dual-mode classical commitment scheme for qubits $\Com$, an indistinguishability obfuscation scheme $\io$ and a puncturable pseudorandom function $F$.

\paragraph{Main Idea.} The prover commits to the content $h$ of the register $\rg{W}$ in superposition, which produces a classical commitment $\com$. To obtain a tag, it then uses an obfuscated program $\widetilde{O}$ in the evaluation key $\ok$, which takes a valid opening of $\com$ to a value $h$ and outputs a pseudorandom tag for the address $(\pre, \com)$, chosen among two tags according to the bit $\pred(\pre, h)$. Now, observe that all valid openings to values that satisfy the predicate lead to the same tag. Hence, if the state of $\rg{W}$ satisfies the predicate with high probability, then the prover can copy the tag out and undo the computation of the opening.

Further, the two modes of the commitment keys play different roles. In the hiding mode, which we use in the real scheme, the prover recovers the state of $\rg{W}$ up to a phase that the verifier can compute. In the binding mode, on the other hand, which we use in the simulation, all valid openings of $\com$ are to one and the same value $h$, and so the predicate can be removed from the program and evaluated by the simulated verifier on the extracted value.

\paragraph{Committing to a Qubit without Measuring It.} To commit to the $j$-th qubit $\rg{W}_j$ of $\rg{W}$ under a commitment key $\ck_j$, the prover first computes a Bell commitment $(\cm_j, \rg{Q}_j, \rg{R}_j) \samp \ComBell(\ck_j)$, that is, it commits to one half of a Bell pair and leaves the other half $\rg{Q}_j$ untouched (\cref{sec:qcm}). It then applies a $\CNOT$ gate from $\rg{W}_j$ to $\rg{Q}_j$, and measures $\rg{Q}_j$ in the standard basis to obtain a bit $c_j$. If $h_j$ is the standard basis value of $\rg{W}_j$ and $q_j$ is the value that $\rg{Q}_j$ had before the $\CNOT$ gate, then $c_j = h_j + q_j$. Hence, an opening of $\cm_j$ to the value $q_j = c_j + h_j$ serves as an opening of the pair $(\cm_j, c_j)$ to the value $h_j$. The prover computes such an opening coherently, and it undoes this computation after it obtains the tag. Finally, it opens $\cm_j$ in the $X$ basis, which lets the verifier compute the phase that remains on $\rg{W}_j$.

\paragraph{Valid Openings and the Program.} Accordingly, a commitment $\com$ consists of the pairs $(\cm_j, c_j)$ for all $j \in [N]$. In this section, we write $\mathsf{op}_{Z, j}$ and $\mathsf{op}_{X, j}$ for a $Z$ opening and an $X$ opening of the $j$-th commitment string $\cm_j$ (\cref{def:qcm}), and we say that $\opz = (\mathsf{op}_{Z, j})_{j \in [N]}$ is a \emph{valid opening} of $\com$ to $h \in \zo^N$ with respect to commitment keys $\ck = (\ck_j)_{j \in [N]}$ if
\begin{equation}\label{eq:te-open}
    \ReadZ(\ck_j, \cm_j, \mathsf{op}_{Z, j}) = c_j + h_j \qquad\text{for all } j \in [N].
\end{equation}
Now, for keys $K_0, K_1$ of the pseudorandom function $F$, we define the following program.
\begin{algobox}{$\Prog[\ck, K_0, K_1, \pred](\pre, \com, h, \opz)$}
\begin{enumerate}[leftmargin=*,itemsep=2pt]
    \item If $\opz$ is not a valid opening of $\com$ to $h$ with respect to $\ck$, output $\bot$.
    \item Otherwise, output $F(K_{\pred(\pre, h)}, (\pre, \com))$.
\end{enumerate}
\end{algobox}
Note that an input that does not satisfy the predicate also receives a tag, which is computed with the key $K_0$. Hence, whether the program outputs a tag does not depend on the predicate, which will allow us to remove the predicate from the program in the simulation. We also note that all the programs that we obfuscate, in the construction and in the proofs, are padded to a common size, which depends on $\pred$ only through the bound $\lpred$.

\paragraph{The Algorithms.} We now give the algorithms of the scheme $\TE$, where the key generation $\TEGen$ uses commitment keys in the hiding mode.

\begin{algobox}{$\TEGen(1^\kap, \pred)$}
\begin{enumerate}[leftmargin=*,itemsep=2pt]
    \item For each $j \in [N]$, sample a commitment key pair $(\ck_j, \td_j) \samp \ComGen(1^\kap, 1)$ in the hiding mode.
    \item Sample $K_0, K_1 \samp \PRFGen(1^{\kap'})$.
    \item Compute the obfuscated program $\widetilde{O} \samp \io(1^{\kap'}, \Prog[\ck, K_0, K_1, \pred])$.
    \item Output the evaluation key $\ok = (\ck, \widetilde{O})$ and the verification key $\vk = (K_1, \td)$, where $\ck = (\ck_j)_j$ and $\td = (\td_j)_j$.
\end{enumerate}
\end{algobox}

\begin{algobox}{$\TEEval(\ok, \pre, \rg{W})$}
\begin{enumerate}[leftmargin=*,itemsep=2pt]
    \item \emph{Commit.} For each $j \in [N]$, run $(\cm_j, \rg{Q}_j, \rg{R}_j) \samp \ComBell(\ck_j)$, apply a $\CNOT$ gate from $\rg{W}_j$ to $\rg{Q}_j$, and measure $\rg{Q}_j$ in the standard basis to obtain $c_j$. Let $\com = ((\cm_j, c_j))_{j \in [N]}$.
    \item \emph{Open coherently.} For each $j \in [N]$, run $\OpenZ(\ck_j, \cm_j, \rg{R}_j)$ coherently, that is, with all of its measurements deferred, so that an opening register holds a superposition of openings $\mathsf{op}_{Z, j}$. Then compute $\widetilde{O}(\pre, \com, h, \opz)$ coherently into a tag register, where $h$ is the standard basis value of $\rg{W}$.
    \item \emph{Erase.} Uncompute the coherent openings of the previous step, and measure the tag register to obtain $\tagg$.
    \item \emph{Open in the $X$ basis.} For each $j \in [N]$, run $\mathsf{op}_{X, j} \samp \OpenX(\ck_j, \cm_j, \rg{R}_j)$.
    \item Output $(\com, \opn, \tagg)$, where $\opn = (\mathsf{op}_{X, j})_{j \in [N]}$.
\end{enumerate}
\end{algobox}

\begin{algobox}{$\TEVer(\vk, \pre, \com, \tagg)$}
\noindent Output $1$ if $\tagg = F(K_1, (\pre, \com))$, and output $0$ otherwise.
\end{algobox}

\begin{algobox}{$\TEPhase(\vk, \com, \opn)$}
\noindent Output the phase $\phi \in \Ftwo^N$ with $\phi_j = \ReadX(\td_j, \cm_j, \mathsf{op}_{X, j})$ for each $j \in [N]$.
\end{algobox}
Observe that at every address $(\pre, \com)$, the verification $\TEVer$ accepts exactly one tag, namely $F(K_1, (\pre, \com)) \neq \bot$, and so this is the accepting tag at this address, as required by \cref{def:te}.

\paragraph{The Simulation Algorithms.} The simulation algorithms use commitment keys in the binding mode and a single key $K^*$ of the pseudorandom function $F$, and the simulated evaluation key contains an obfuscation of the following program, which does not contain the predicate.

\begin{algobox}{$\Prog^*[\ck, K^*](\pre, \com, h, \opz)$}
\begin{enumerate}[leftmargin=*,itemsep=2pt]
    \item If $\opz$ is not a valid opening of $\com$ to $h$ with respect to $\ck$, output $\bot$.
    \item Otherwise, output $F(K^*, (\pre, \com))$.
\end{enumerate}
\end{algobox}

\begin{algobox}{$\TESimGen(1^\kap)$}
\begin{enumerate}[leftmargin=*,itemsep=2pt]
    \item For each $j \in [N]$, sample a commitment key pair $(\ck_j, \td_j) \samp \ComGen(1^\kap, 0)$ in the binding mode.
    \item Sample $K^* \samp \PRFGen(1^{\kap'})$.
    \item Compute the obfuscated program $\widetilde{O} \samp \io(1^{\kap'}, \Prog^*[\ck, K^*])$.
    \item Output the evaluation key $\ok = (\ck, \widetilde{O})$ and the simulated verification key $\vk^* = (K^*, \td)$.
\end{enumerate}
\end{algobox}

\begin{algobox}{$\TESimVer(\vk^*, \pre, \com, \tagg)$}
\noindent Output $1$ if $\tagg = F(K^*, (\pre, \com))$, and output $0$ otherwise.
\end{algobox}

\begin{algobox}{$\TEExt(\vk^*, \com)$}
\begin{enumerate}[leftmargin=*,itemsep=2pt]
    \item For each $j \in [N]$, compute $q_j = \ComExt(\td_j, \cm_j)$, and output $\bot$ if some $q_j$ is $\bot$.
    \item Otherwise, output $h = (c_j + q_j)_{j \in [N]}$.
\end{enumerate}
\end{algobox}

\subsection{Proof of Correctness}\label{sec:te-correctness}
In this section, we prove the correctness of $\TE$, that is, \cref{item:te-correct} of \cref{thm:te}. Throughout, we fix a key pair $(\ok, \vk)$ in the support of $\TEGen(1^\kap, \pred)$, a prefix $\pre$ and a state $\ket{\psi} = \sum_{h}\ket{h}_{\rg{W}}\ket{\psi_h}_{\rg{E}}$.

\paragraph{The Ideal Tagged Evaluation.} Recall from \cref{sec:te-def} that the ideal tagged evaluation samples $(\com, \opn) \samp \mathcal{D}_{\ok, \vk}$, applies $Z^\phi$ to $\rg{W}$ for $\phi = \TEPhase(\vk, \com, \opn)$, and outputs $(\com, \opn)$ together with the accepting tag at the address $(\pre, \com)$. For our scheme, we use the following distribution, which depends only on the key pair.
\begin{algobox}{The distribution $\mathcal{D}_{\ok, \vk}$}
\begin{enumerate}[leftmargin=*,itemsep=2pt]
    \item For each $j \in [N]$, run $(\cm_j, \rg{Q}_j, \rg{R}_j) \samp \ComBell(\ck_j)$ and $\mathsf{op}_{X, j} \samp \OpenX(\ck_j, \cm_j, \rg{R}_j)$.
    \item Sample $c \samp \zo^N$, and output $\com = ((\cm_j, c_j))_j$ and $\opn = (\mathsf{op}_{X, j})_j$.
\end{enumerate}
\end{algobox}

\paragraph{Overview of the Proof.} We go from the real evaluation $\TEEval(\ok, \pre, \rg{W})$ to the ideal tagged evaluation through two intermediate processes. The \emph{first modified evaluation} is the same as $\TEEval(\ok, \pre, \rg{W})$, except that in the second step, the accepting tag $F(K_1, (\pre, \com))$ is written into the tag register for all values of $h$ and $\opz$. The \emph{second modified evaluation} is the following process.
\begin{algobox}{Second modified evaluation on a prefix $\pre$ and a register $\rg{W}$}
\begin{enumerate}[leftmargin=*,itemsep=2pt]
    \item For each $j \in [N]$, run $(\cm_j, \rg{Q}_j, \rg{R}_j) \samp \ComBell(\ck_j)$ and $\mathsf{op}_{X, j} \samp \OpenX(\ck_j, \cm_j, \rg{R}_j)$, and compute $\phi_j = \ReadX(\td_j, \cm_j, \mathsf{op}_{X, j})$.
    \item For each $j \in [N]$, replace the state of the register $\rg{Q}_j$ by $H\ket{\phi_j}$, apply a $\CNOT$ gate from $\rg{W}_j$ to $\rg{Q}_j$, and measure $\rg{Q}_j$ in the standard basis to obtain $c_j$.
    \item Output $(\com, \opn, \tagg)$, where $\com = ((\cm_j, c_j))_j$, $\opn = (\mathsf{op}_{X, j})_j$ and $\tagg = F(K_1, (\pre, \com))$.
\end{enumerate}
\end{algobox}
Intuitively, the real program outputs a tag different from the accepting one only if the predicate is not satisfied or if an opening is invalid. Further, once the tag depends only on the address, the coherent openings and their uncomputation cancel, and the $X$ opening then predicts the Hadamard basis value $\phi_j$ of the untouched half $\rg{Q}_j$, which the $\CNOT$ gate and the measurement turn into the phase $Z^{\phi_j}$ on $\rg{W}_j$. The following three claims make this precise, where the output of a process always includes the registers $\rg{W}$ and $\rg{E}$.

\begin{claim}[Fixing the Tag]\label{claim:te-tag}
    The outputs of $\TEEval(\ok, \pre, \rg{W})$ and of the first modified evaluation are within trace distance $2\sqrt{1 - p_1} + 2\sqrt{\sum_{j}\varepsilon^Z_j}$.
\end{claim}

\begin{claim}[Replacing the Untouched Halves]\label{claim:te-halves}
    The outputs of the first and the second modified evaluation are within trace distance $\sqrt{\sum_{j}\varepsilon^X_j}$.
\end{claim}

\begin{claim}[The Remaining Phase]\label{claim:te-phase}
    The output of the second modified evaluation is identical to the output of the ideal tagged evaluation.
\end{claim}

\paragraph{Completing the Proof.} We now prove correctness, assuming these three claims.
\begin{proof}[Proof of \cref{item:te-correct} of \cref{thm:te}]
    The first statement, that is, the bound \cref{eq:te-fixed}, follows from \cref{claim:te-tag,claim:te-halves,claim:te-phase} by the triangle inequality. For the second statement, note that the keys are classical, and hence the trace distance between the outputs together with the keys is the expectation, over the key generation, of the trace distance for fixed keys. Here, the weight $p_1$ does not depend on the keys, since $\pre$ and $\ket{\psi}$ are fixed before the key generation. Further, since $\Com$ has correctness error $\epscorr$ and all commitment key pairs are sampled in the hiding mode, the expectations of $\varepsilon^Z_j$ and $\varepsilon^X_j$ over the key generation are at most $\epscorr(\kap)$ (\cref{lem:bell-open}). Thus, by the concavity of the square root, the expectation of \cref{eq:te-fixed} is at most $2\sqrt{1 - p_1} + 3\sqrt{N\epscorr(\kap)}$.
\end{proof}

It remains to prove the three claims, and we begin with the comparison of the two tag computations.
\begin{proof}[Proof of \cref{claim:te-tag}]
    We defer all the measurements of the first two steps, so that the state $\ket{\Phi}$ after the coherent openings is pure and contains the values $\com$, $h$ and $\opz$ in the standard basis. We say that a value $(\com, h, \opz)$ is \emph{good} if $\opz$ is a valid opening of $\com$ to $h$ and $\pred(\pre, h) = 1$. Since the obfuscated program $\widetilde{O}$ computes the same function as $\Prog[\ck, K_0, K_1, \pred]$ (\cref{def:io}), both evaluations write the accepting tag for every good value. Hence, if $\ket{\Phi_{\mathsf{bad}}}$ denotes the component of $\ket{\Phi}$ on the values that are not good, then the states of the two evaluations after the tag computation differ by at most $2\left\|\ket{\Phi_{\mathsf{bad}}}\right\|$ in norm. Since the trace distance between two pure states is at most the norm of their difference, and since the remaining steps of the two evaluations, including the deferred measurements, are the same, their outputs are within trace distance $2\left\|\ket{\Phi_{\mathsf{bad}}}\right\|$.

    It remains to bound $\left\|\ket{\Phi_{\mathsf{bad}}}\right\|^2$, which is the probability that a standard basis measurement of $\ket{\Phi}$ gives a value that is not good. First, the commit step does not change the distribution of the value $h$ of $\rg{W}$, and so the predicate is not satisfied with probability $1 - p_1$. Second, the measured value $\mathsf{op}_{Z, j}$ is distributed as a $Z$ opening of the Bell commitment $\cm_j$, and it violates \cref{eq:te-open} exactly when its reading differs from the standard basis value $q_j = c_j + h_j$ of the untouched half, which happens with probability $\varepsilon^Z_j$ by \cref{lem:bell-open}. Thus, by a union bound, we have $\left\|\ket{\Phi_{\mathsf{bad}}}\right\|^2 \leq 1 - p_1 + \sum_{j}\varepsilon^Z_j$, and the claim follows since $\sqrt{a + b} \leq \sqrt{a} + \sqrt{b}$ for all $a, b \geq 0$.
\end{proof}

Next, we use that the $X$ openings predict the Hadamard basis values of the untouched halves.
\begin{proof}[Proof of \cref{claim:te-halves}]
    In the first modified evaluation, the tag depends only on $\com$ and not on the opening registers, and so the coherent $Z$ openings and their uncomputation cancel. Further, the $X$ openings act only on the registers $\rg{R}_j$, and hence they commute with the $\CNOT$ gates and the measurements of the commit step. Therefore, we can perform the $X$ openings right after the Bell commitments without changing the output, and the two modified evaluations then differ only in the replacement of the states of the registers $\rg{Q}_j$.

    Now, let $\rho_j$ be the state of $\rg{Q}_j$ conditioned on $(\cm_j, \mathsf{op}_{X, j})$, and let $e_j = 1 - \bra{\phi_j}H\rho_jH\ket{\phi_j}$ be the probability that a Hadamard basis measurement of $\rho_j$ does not give $\phi_j$. Since $\TEGen$ samples the commitment key pairs in the hiding mode, \cref{lem:bell-open} applies to the $X$ basis and gives $\E[e_j] = \varepsilon^X_j$, where the expectation is over $(\cm_j, \mathsf{op}_{X, j})$. Further, since the keys are fixed, the $N$ Bell commitments are independent. Hence, conditioned on $(\cm_j, \mathsf{op}_{X, j})_j$ and before the $\CNOT$ gates, the registers $\rg{Q}_1, \dots, \rg{Q}_N$ are in the product state $\bigotimes_j\rho_j$, independently of $(\rg{W}, \rg{E})$. Now, recall that if projecting a state onto a pure state fails with probability $e$, then the two states are within trace distance $\sqrt{e}$. Thus, replacing $\bigotimes_j\rho_j$ by the pure state $\bigotimes_jH\ket{\phi_j}$ changes the output by at most
    \begin{equation*}
        \E\left[\sqrt{1 - \textstyle\prod_{j}(1 - e_j)}\right] \leq \E\left[\sqrt{\textstyle\sum_{j}e_j}\right] \leq \sqrt{\textstyle\sum_{j}\varepsilon^X_j}
    \end{equation*}
    in trace distance, where the last inequality uses the concavity of the square root.
\end{proof}

Finally, we compute the output of the second modified evaluation.
\begin{proof}[Proof of \cref{claim:te-phase}]
    In the second modified evaluation, the values $(\cm_j, \mathsf{op}_{X, j})_j$ are distributed as in $\mathcal{D}_{\ok, \vk}$. Now, conditioned on these values and for $\phi = (\phi_j)_j$, the outcome $c_j$ arises from the value $q_j = c_j + h_j$ of $\rg{Q}_j$ before the $\CNOT$ gate, whose amplitude in $H\ket{\phi_j}$ is $2^{-1/2}(-1)^{\phi_j(c_j + h_j)}$. Hence, the unnormalized state of $(\rg{W}, \rg{E})$ for the outcome $c$ is
    \begin{equation*}
        2^{-N/2}\sum_{h}(-1)^{\phi\cdot(c + h)}\ket{h}\ket{\psi_h} = 2^{-N/2}(-1)^{\phi\cdot c}\,(Z^\phi\otimes I)\ket{\psi}.
    \end{equation*}
    Since its squared norm is $2^{-N}$ for every $c$, the string $c$ is uniformly random and independent of $(\cm_j, \mathsf{op}_{X, j})_j$, and so $(\com, \opn)$ is distributed according to $\mathcal{D}_{\ok, \vk}$. Moreover, conditioned on $(\com, \opn)$, the state of $(\rg{W}, \rg{E})$ is $(Z^\phi\otimes I)\ket{\psi}$ up to a global phase, where $\phi = \TEPhase(\vk, \com, \opn)$, and $\tagg$ is the accepting tag at the address $(\pre, \com)$. This is exactly the output of the ideal tagged evaluation.
\end{proof}

We end this section with a remark about classical inputs, which we will use in \cref{sec:proof-sim}.
\begin{remark}[Classical Inputs]\label{rem:te-classical}
    Fix the randomness of $\TEGen$, and hence the keys $K_0, K_1$ and the commitment key pairs, such that $\varepsilon^Z_j = 0$ for all $j$, and consider a prefix $\pre$ and a standard basis input $\ket{h}$. Then, by \cref{lem:bell-open}, every opening in the superposition of the second step of $\TEEval$ is a valid opening of $\com$ to $h$, and so the obfuscated program writes the same tag $F(K_{\pred(\pre, h)}, (\pre, \com))$ for all of them. Hence, the pair $(\com, \tagg)$ that $\TEEval(\ok, \pre, \ket{h})$ outputs has exactly the following distribution: For each $j$, sample $(\cm_j, \rg{Q}_j, \rg{R}_j) \samp \ComBell(\ck_j)$ and measure $\rg{Q}_j$ in the standard basis to obtain $q_j$, and let
    \begin{equation}\label{eq:te-classical}
        \com = \big((\cm_j,\, h_j + q_j)\big)_{j \in [N]} \qquad\text{and}\qquad \tagg = F\big(K_{\pred(\pre, h)},\, (\pre, \com)\big).
    \end{equation}
    In particular, if $\pred(\pre, h) = 1$, then $\tagg$ is the accepting tag at the address $(\pre, \com)$.
\end{remark}

\subsection{Proof of Simulation Security}\label{sec:te-simulation}
In this section, we prove the simulation security of $\TE$, that is, \cref{item:te-sim} of \cref{thm:te}. Throughout the proof, we assume that $\kap'$ is large enough for the security of $\io$ to apply to our programs, which all have the same size. By \cref{def:io}, this requirement depends only on a polynomial bound on this size, and not on the programs or the adversary. Now, fix a predicate $\pred$ of size at most $\lpred$ and an adversary $\adve$ of size at most $s' = \min\{s(\kap), s(\kap')\} - t_{\TE}$. Recall that $\mathsf{TE\text{-}REAL}_{\adve}(1^\kap, \pred)$ and $\mathsf{TE\text{-}SIM}_{\adve}(1^\kap, \pred)$ output the auxiliary bit $\aux$ of the adversary and the verdict $v$ on its tag (\cref{def:te-sim}). Since the statistical distance is the maximum advantage of a Boolean function in distinguishing the two outputs, it suffices to fix a Boolean function $G$ and to show that the probabilities of $G(\aux, v) = 1$ in the two experiments differ by at most $\epssim$.

\paragraph{Overview of the Proof.} We use the punctured programming technique of \cite{STOC:SahWat14}, where we change the program at one address at a time, as in \cite{TCC:CLTV15}. The proof has the following three steps.
\begin{enumerate}
    \item We switch the commitment keys to the binding mode (\cref{claim:te-mode}). Then, every commitment $\com$ has valid openings to at most one value $h$, which is the value that $\TEExt$ extracts (\cref{claim:te-unique}). Hence, the value $\pred(\pre, h)$ in the program is determined by the address $\addr = (\pre, \com)$.
    \item At one address $\addr$ at a time, we replace the tag $F(K_{\pred(\pre, h)}, \addr)$ in the program by $F(K^*, \addr)$, and we let the verifier evaluate the predicate on the extracted value (\cref{claim:te-step}). Intuitively, if the extracted value satisfies the predicate, then this only replaces one pseudorandom tag by another one. Otherwise, the program never uses the key $K_1$ at the address $\addr$, and so the adversary cannot guess the accepting tag $F(K_1, \addr)$.
    \item Once all $2^D$ addresses are changed, the program does not depend on the predicate anymore, and we have reached the simulated experiment (\cref{claim:te-ends}).
\end{enumerate}
We first state these claims and prove simulation security assuming them, and we then prove the claims, where we defer the proof of \cref{claim:te-step}, which is the main part of the argument, to \cref{sec:te-step}.

\paragraph{Binding Keys.} Let $\mathsf{TE\text{-}BIND}_{\adve}(1^\kap, \pred)$ be the experiment $\mathsf{TE\text{-}REAL}_{\adve}(1^\kap, \pred)$ with the only difference that the commitment key pairs are sampled in the binding mode, that is, $(\ck_j, \td_j) \samp \ComGen(1^\kap, 0)$ for each $j \in [N]$.
\begin{claim}[Switching to Binding Keys]\label{claim:te-mode}
    The probabilities of $G(\aux, v) = 1$ in $\mathsf{TE\text{-}REAL}_{\adve}(1^\kap, \pred)$ and in $\mathsf{TE\text{-}BIND}_{\adve}(1^\kap, \pred)$ differ by at most $N\epscom(\kap)$.
\end{claim}
Now, for commitment key pairs of the binding mode and an address $\addr = (\pre, \com)$, we define the \emph{extracted bit} $b_{\mathsf{ext}}(\addr) = \pred(\pre, \TEExt(\vk^*, \com))$ if the extraction succeeds, and $b_{\mathsf{ext}}(\addr) = \bot$ if $\TEExt(\vk^*, \com) = \bot$. Note that the extraction uses only the trapdoors $\td$ of $\vk^* = (K^*, \td)$, and so the extracted bit $b_{\mathsf{ext}}(\addr)$ is determined by the commitment key pairs and the address.
\begin{claim}[One Value per Address]\label{claim:te-unique}
    For all commitment key pairs in the support of $\ComGen(1^\kap, 0)$ and every address $\addr = (\pre, \com)$, if $\com$ has a valid opening to a value $h \in \zo^N$, then
    \begin{equation}\label{eq:te-binding}
        h = \TEExt(\vk^*, \com) \qquad\text{and}\qquad \pred(\pre, h) = b_{\mathsf{ext}}(\addr).
    \end{equation}
    In particular, if $b_{\mathsf{ext}}(\addr) = \bot$, then $\com$ has no valid opening.
\end{claim}

\paragraph{The Hybrids.} We identify the addresses with the integers $0, \dots, 2^D - 1$. For $i \in \{0, \dots, 2^D\}$, we consider the following program, which uses the key $K^*$ at the addresses below $i$ and the keys $K_0, K_1$ at all other addresses, and the following hybrid experiment, which changes the verdict in the same way.
\begin{algobox}{$\Prog_i[\ck, K_0, K_1, K^*, \pred](\pre, \com, h, \opz)$}
\begin{enumerate}[leftmargin=*,itemsep=2pt]
    \item If $\opz$ is not a valid opening of $\com$ to $h$ with respect to $\ck$, output $\bot$. Otherwise, let $\addr = (\pre, \com)$.
    \item If $\addr < i$, output $F(K^*, \addr)$.
    \item If $\addr \geq i$, output $F(K_{\pred(\pre, h)}, \addr)$.
\end{enumerate}
\end{algobox}

\begin{algobox}{$\hyb_i$}
\begin{enumerate}[leftmargin=*,itemsep=2pt]
    \item The challenger samples a commitment key pair $(\ck_j, \td_j) \samp \ComGen(1^\kap, 0)$ for each $j \in [N]$, and it samples independent keys $K_0, K_1, K^* \samp \PRFGen(1^{\kap'})$.
    \item The challenger computes $\widetilde{O} \samp \io(1^{\kap'}, \Prog_i[\ck, K_0, K_1, K^*, \pred])$ and sends the evaluation key $\ok = (\ck, \widetilde{O})$ to the adversary $\adve$.
    \item The adversary $\adve$ outputs a prefix $\pre$, a commitment $\com$, a tag $\tagg$ and a bit $\aux$. Let $\addr = (\pre, \com)$.
    \item The challenger computes the verdict
    \begin{equation*}
        v = \begin{cases} \ind{\tagg = F(K^*, \addr) \,\wedge\, b_{\mathsf{ext}}(\addr) = 1} & \text{if } \addr < i, \\ \ind{\tagg = F(K_1, \addr)} & \text{if } \addr \geq i. \end{cases}
    \end{equation*}
    The experiment outputs $(\aux, v)$.
\end{enumerate}
\end{algobox}

\begin{claim}[The End Points]\label{claim:te-ends}
    The probabilities of $G(\aux, v) = 1$ in $\mathsf{TE\text{-}BIND}_{\adve}(1^\kap, \pred)$ and in $\hyb_0$ differ by at most $\epsio(\kap')$, and the same holds for $\hyb_{2^D}$ and $\mathsf{TE\text{-}SIM}_{\adve}(1^\kap, \pred)$.
\end{claim}

\begin{claim}[Changing One Address]\label{claim:te-step}
    For every $i \in \{0, \dots, 2^D - 1\}$, the probabilities of $G(\aux, v) = 1$ in $\hyb_i$ and in $\hyb_{i + 1}$ differ by at most $2\epsio(\kap') + 3\epsprf(\kap') + 2^{-\lout}$.
\end{claim}

\paragraph{Completing the Proof.} We now prove simulation security, assuming these claims.
\begin{proof}[Proof of \cref{item:te-sim} of \cref{thm:te}]
    By \cref{claim:te-mode,claim:te-ends} and by applying \cref{claim:te-step} to each of the $2^D$ addresses, the probabilities of $G(\aux, v) = 1$ in the real and in the simulated experiment differ by at most
    \begin{equation*}
        N\epscom(\kap) + 2\epsio(\kap') + 2^D\cdot\left(2\epsio(\kap') + 3\epsprf(\kap') + 2^{-\lout}\right) = \epssim.
    \end{equation*}
    Here, we can apply \cref{claim:te-step} to all addresses with the same security parameter $\kap'$, since neither the requirement on $\kap'$ nor the security of the pseudorandom function $F$ (\cref{def:pprf}) depends on the address.
\end{proof}

It remains to prove the claims, and we begin with the switch to binding keys, which is a direct reduction to the mode hiding of $\Com$.
\begin{proof}[Proof of \cref{claim:te-mode}]
    We switch the $N$ commitment key pairs to the binding mode one at a time. Observe that neither the program $\Prog[\ck, K_0, K_1, \pred]$ nor the verdict $v = \TEVer(\vk, \pre, \com, \tagg)$ uses the trapdoors. Hence, a reduction that receives the $j$-th commitment key $\ck_j$ from its challenger can sample all other keys on its own, with the commitment keys before the $j$-th one in the binding mode and those after it in the hiding mode, run $\adve$ on the resulting evaluation key and output $G(\aux, v)$. Its size is at most $\size{\adve} + t_{\TE} \leq s(\kap)$, and so each switch changes the probability of $G(\aux, v) = 1$ by at most $\epscom(\kap)$, by the mode hiding of $\Com$ (\cref{def:qcm}).
\end{proof}

Next, we use perfect extraction to show that every address has at most one value.
\begin{proof}[Proof of \cref{claim:te-unique}]
    Let $\opz$ be a valid opening of $\com = ((\cm_j, c_j))_j$ to $h$. Then, by \cref{eq:te-open}, we have $\ReadZ(\ck_j, \cm_j, \mathsf{op}_{Z, j}) = c_j + h_j \neq \bot$ for every $j$. By perfect extraction (\cref{def:qcm}), this value is equal to $q_j = \ComExt(\td_j, \cm_j)$, and so $h_j = c_j + q_j$. Thus, the extraction succeeds and $\TEExt(\vk^*, \com) = h$, and by the definition of the extracted bit, we get $b_{\mathsf{ext}}(\addr) = \pred(\pre, h)$.
\end{proof}

Finally, we compare the two end points $\hyb_0$ and $\hyb_{2^D}$ of the hybrids with the experiments $\mathsf{TE\text{-}BIND}$ and $\mathsf{TE\text{-}SIM}$.
\begin{proof}[Proof of \cref{claim:te-ends}]
    The program $\Prog_0$ computes the same function as $\Prog[\ck, K_0, K_1, \pred]$, and the verdict of $\hyb_0$ is that of $\mathsf{TE\text{-}BIND}_{\adve}(1^\kap, \pred)$. Similarly, the program $\Prog_{2^D}$ computes the same function as $\Prog^*[\ck, K^*]$, and the verdict of $\hyb_{2^D}$ is that of $\mathsf{TE\text{-}SIM}_{\adve}(1^\kap, \pred)$, since $b_{\mathsf{ext}}(\addr) = 1$ holds exactly when the extraction succeeds and the extracted value satisfies the predicate. Hence, in both cases, for every fixed choice of the keys, the two experiments differ only in which of two programs with the same function and the same size is obfuscated. Thus, a reduction of size at most $\size{\adve} + t_{\TE} \leq s(\kap')$ can run $\adve$ on the obfuscated program and output $G(\aux, v)$, and so the probabilities differ by at most $\epsio(\kap')$ by the security of $\io$ (\cref{def:io}), for every fixed choice of the keys and hence also on average.
\end{proof}

\subsection{Changing the Program at One Address}\label{sec:te-step}
In this section, we prove \cref{claim:te-step}, in the setting of \cref{sec:te-simulation}. Fix $i \in \{0, \dots, 2^D - 1\}$, and let $\addr^* = i$, which is the only address at which the hybrids $\hyb_i$ and $\hyb_{i + 1}$ differ. By averaging, it suffices to prove the claim for every fixed choice of commitment key pairs in the support of $\ComGen(1^\kap, 0)$, which then determine the extracted bit $b_{\mathsf{ext}}(\addr^*)$.

\paragraph{The Intermediate Hybrids.} For a string $z \in \zo^{\lout}$, let $\Prog^{\mathsf{pun}}_i[z]$ be the program that is the same as $\Prog_i$, except that it contains the punctured keys $K_0\{\addr^*\}$, $K_1\{\addr^*\}$ and $K^*\{\addr^*\}$ (\cref{def:pprf}) in place of $K_0$, $K_1$ and $K^*$, and that it outputs the hardwired tag $z$ on every valid opening at the address $\addr^*$. We go from $\hyb_i$ to $\hyb_{i + 1}$ through two hybrids in which the challenger obfuscates this program instead.
\begin{itemize}
    \item In $\hyb^{(1)}_i$, the hardwired tag is $z = F(K_{b_{\mathsf{ext}}(\addr^*)}, \addr^*)$, and the verdict is computed as in $\hyb_i$.
    \item In $\hyb^{(2)}_i$, the hardwired tag is $z = F(K^*, \addr^*)$, and the verdict is computed as in $\hyb_{i + 1}$.
\end{itemize}
If $b_{\mathsf{ext}}(\addr^*) = \bot$, we instead set $z = 0^{\lout}$ in both hybrids, since there is no valid opening at the address $\addr^*$ and the hardwired tag is never output. The following two claims compare these hybrids.

\begin{claim}[Puncturing]\label{claim:te-puncture}
    The probabilities of $G(\aux, v) = 1$ in $\hyb_i$ and in $\hyb^{(1)}_i$ differ by at most $\epsio(\kap')$, and the same holds for $\hyb^{(2)}_i$ and $\hyb_{i + 1}$.
\end{claim}

\begin{claim}[Changing the Tag]\label{claim:te-swap}
    The probabilities of $G(\aux, v) = 1$ in $\hyb^{(1)}_i$ and in $\hyb^{(2)}_i$ differ by at most $3\epsprf(\kap') + 2^{-\lout}$.
\end{claim}
By the triangle inequality, \cref{claim:te-puncture,claim:te-swap} together prove \cref{claim:te-step}, and it remains to prove these two claims. In both proofs, a reduction runs $\adve$ once and performs the remaining computations of one of the experiments on its own, and hence its size is at most $\size{\adve} + t_{\TE} \leq s(\kap')$.

\begin{proof}[Proof of \cref{claim:te-puncture}]
    By \cref{claim:te-unique}, every valid opening at the address $\addr^* = (\pre, \com)$ is to a value $h$ with $\pred(\pre, h) = b_{\mathsf{ext}}(\addr^*)$, and there is no valid opening if $b_{\mathsf{ext}}(\addr^*) = \bot$. Hence, on valid openings at $\addr^*$, the program $\Prog_i$ outputs the hardwired tag of $\hyb^{(1)}_i$, and the program $\Prog_{i + 1}$ outputs the hardwired tag of $\hyb^{(2)}_i$. At all other addresses, the punctured keys give the same tags as the original ones, by functionality preservation (\cref{def:pprf}). Therefore, for every choice of the keys, the program of $\hyb^{(1)}_i$ computes the same function as $\Prog_i$, and the program of $\hyb^{(2)}_i$ computes the same function as $\Prog_{i + 1}$. Since all of these programs are padded to the same size and the verdicts are also computed in the same way, the claim follows from the security of $\io$ (\cref{def:io}) for every fixed choice of the keys, and hence also on average.
\end{proof}

Next, we use the pseudorandomness of the function $F$ to change the hardwired tag.
\begin{proof}[Proof of \cref{claim:te-swap}]
    Observe that in both hybrids, the challenger uses the keys $K_0$, $K_1$ and $K^*$ at the address $\addr^*$ only for the hardwired tag $z$ and for the verdict at $\addr^*$, and that the punctured keys suffice everywhere else. Moreover, the address $\addr^* = i$ is fixed before the keys are sampled. Hence, we can use the pseudorandomness of each of the three keys at the punctured point $\addr^*$ (\cref{def:pprf}), where the reduction samples the other two keys on its own. We consider two cases.

    First, suppose that $b_{\mathsf{ext}}(\addr^*) = 1$. Then in $\hyb^{(1)}_i$, both the hardwired tag and the tag that the verifier accepts at $\addr^*$ are $F(K_1, \addr^*)$, and in $\hyb^{(2)}_i$, both are $F(K^*, \addr^*)$. Thus, we replace this common value first by a uniformly random string, using the key $K_1$, and then by $F(K^*, \addr^*)$, using the key $K^*$, which changes the probability of $G(\aux, v) = 1$ by at most $2\epsprf(\kap')$.

    Second, suppose that $b_{\mathsf{ext}}(\addr^*) \neq 1$, so that in $\hyb^{(2)}_i$ the verifier always rejects at $\addr^*$. We first change the hardwired tag. If $b_{\mathsf{ext}}(\addr^*) = 0$, we replace $z = F(K_0, \addr^*)$ by a uniformly random string and then by $F(K^*, \addr^*)$, at a cost of at most $2\epsprf(\kap')$, and if $b_{\mathsf{ext}}(\addr^*) = \bot$, there is nothing to change. Now, the value $F(K_1, \addr^*)$ is used only by the verifier, for the verdict at $\addr^*$, and so we can replace it by an independent uniformly random string at a cost of at most $\epsprf(\kap')$. Since the adversary $\adve$ receives no information about this string, it outputs the string as its tag with probability at most $2^{-\lout}$. Hence, we can let the verifier reject at $\addr^*$ at a cost of at most $2^{-\lout}$, which gives $\hyb^{(2)}_i$.
\end{proof}
This completes the proof of \cref{claim:te-step}, and thus of \cref{thm:te}.

\subsection{Choosing the Parameters}\label{sec:te-parameters}
In this section, we choose the parameters of the scheme $\TE$ and prove \cref{cor:te}. Observe that in \cref{eq:te-sim}, the only advantage at the security parameter $\kap$ is the cost $N\epscom(\kap)$ of the switch to binding keys, which does not depend on the prefix length $D_1$. Hence, we can first choose $\kap$, which determines the address length $D$ together with $N$ and $D_1$, and then choose $\kap'$ and $\lout$ to compensate for the factor $2^D$.

\begin{proof}[Proof of \cref{cor:te}]
    Let $\alpha$ be a common constant of the subexponential security of the three primitives, where $1/\alpha$ is a positive integer. We set
    \begin{equation*}
        \kap = \left(\ceil{E''} + \ceil{\log N} + 2\right)^{1/\alpha},
    \end{equation*}
    and, once the prefix length $D_1$ and hence the address length $D$ is known,
    \begin{equation*}
        \lout = D + \ceil{E''} + 2 \qquad\text{and}\qquad \kap' = \left(D + \ceil{E''} + 6\right)^{1/\alpha}.
    \end{equation*}
    Since $1/\alpha \geq 1$, we have $D \leq \kap'$ and $\lout \leq \kap'$. Hence, we can obtain the pseudorandom function $F$ with input length $D$ and output length $\lout$ from one whose input and output lengths are equal to $\kap'$, by padding the inputs with zeros and truncating the outputs, which does not affect its security (\cref{sec:prelim-crypto}).

    Now fix a polynomial $p$. Observe that $\kap, \kap' \geq E'' \geq \lambda$, and that all of our parameters, and hence also $t_{\TE}$, are bounded by polynomials in $\lambda$. Thus, the parameters are bounded by polynomials in $\kap'$, as we assume for \cref{thm:te}, and there is a polynomial $s$ with $s(\kap), s(\kap') \geq p(\lambda) + t_{\TE}$. For this $s$, by subexponential security (\cref{def:subexp}), the three primitives satisfy the bounds $\epscom(\kap) = 2^{-\kap^\alpha}$ and $\epsio(\kap') = \epsprf(\kap') = 2^{-(\kap')^\alpha}$ for all sufficiently large $\lambda$, and so \cref{item:te-sim} of \cref{thm:te} applies to adversaries of size $p(\lambda)$. By our choice of the parameters, we then have
    \begin{gather*}
        N\epscom(\kap) \leq 2^{-E'' - 2}, \qquad 2^D\cdot 2^{-\lout} \leq 2^{-E'' - 2}, \\
        2\epsio(\kap') + 2^D\cdot\left(2\epsio(\kap') + 3\epsprf(\kap')\right) \leq 7\cdot 2^{-E'' - 6}.
    \end{gather*}
    The sum of these three bounds is at most $2^{-E''}$, and hence $\epssim \leq 2^{-E''}$.
\end{proof}

%% file: sections/single.tex
\section{Non-Interactive Verification of $\QMA$ with a Single Witness Copy}\label{sec:single}
In this section, we give our non-interactive classical verification protocol for $\QMA$ in which the honest prover uses a single copy of the witness. The protocol combines the reversible measurement protocol of \cref{sec:mp} with tagged evaluation (\cref{sec:te-def}).

Throughout the section, $V$ is a $\QMA$ verifier for a promise problem $\Lang = (\Lyes, \Lno)$ (\cref{def:qma}), and $n = n(\lambda)$ is a polynomial that bounds the length of the statements. Recall that $p_x(\xi) = \bra{\xi}A_x\ket{\xi}$ is the probability that $V_x$ accepts the witness $\ket{\xi}$, where $A_x$ is the acceptance operator of $V_x$. Further, we write $\mathcal{K}_x$ for the spectral subspace of $A_x$ for the interval $[1/2, 1]$. By witness-preserving amplification (\cref{lem:amplification}), the circuit $\Vseq_{x, \lambda}$ accepts the state $\ket{\xi}\ket{\varphi}$ with probability at least $1 - 2^{-\lambda}$ for every unit vector $\ket{\xi} \in \mathcal{K}_x$, where $\ket{\varphi}$ is the state of the additional qubit of \cref{sec:amplify}. Moreover, we will see that an arbitrary witness $\ket{\xi}$ has weight at least $2p_x(\xi) - 1$ on $\mathcal{K}_x$.

\begin{theorem}[Single-Copy Verification of $\QMA$]\label{thm:single}
    Assume that there are subexponentially secure dual-mode classical commitments to qubits (\cref{def:qcm,def:subexp}) with negligible correctness error and a subexponentially secure indistinguishability obfuscation scheme for classical circuits (\cref{def:io}). Then for every $\QMA$ verifier $V$, the protocol $(\Setup, \Prove, \Ver)$ of \cref{sec:single-protocol} is a single-copy non-interactive classical verification protocol for $V$ (\cref{def:single-copy}). Moreover, for every polynomial $n = n(\lambda)$, the protocol satisfies the following.
    \begin{enumerate}
        \item\label{item:single-complete} \textbf{Simultaneous completeness} (\cref{def:simultaneous})\textbf{.} There is a negligible function $\negl$ such that, except with probability $\negl(\lambda)$ over $(\pk, \sk) \samp \Setup(1^\lambda, 1^n)$, simultaneously for all $x \in \Lyes$ with $\size{x} \leq n$ and all witnesses $\ket{\xi}$, the honest proof is accepted with probability at least $2p_x(\xi) - 1 - \negl(\lambda)$, and with probability at least $1 - \negl(\lambda)$ if $\ket{\xi} \in \mathcal{K}_x$.
        \item\label{item:single-sound} \textbf{Adaptive soundness} (\cref{def:nicv})\textbf{.} For every QPT adversary $P^*$ and all sufficiently large $\lambda$, we have $\Pr[\mathsf{SOUND}_{P^*}(1^\lambda) = 1] \leq 2^{1 - \lambda}$.
    \end{enumerate}
\end{theorem}
The two primitives of the theorem suffice for all the tools that we use. Indeed, the commitments imply a two-round OSP scheme with the same correctness error and security (\cref{lem:osp-com}), which in turn gives the reversible measurement protocol (\cref{cor:mp}) and the puncturable pseudorandom functions (\cref{thm:osp-prg}) that are needed for tagged evaluation (\cref{cor:te}).

\begin{corollary}[Single-Copy Verification from LWE and iO]\label{cor:single-lwe}
    Assuming the subexponential hardness of LWE with a polynomial modulus (with the parameters of \cref{thm:poly-lwe}) and subexponentially secure indistinguishability obfuscation for classical circuits, the conclusion of \cref{thm:single} holds.
\end{corollary}
\begin{proof}
    By \cref{thm:poly-lwe}, the assumption on LWE gives subexponentially secure dual-mode classical commitments to qubits with correctness error at most $4^{-\kap}$, which is negligible, and so the corollary follows from \cref{thm:single}.
\end{proof}
In \cref{sec:reuse}, we extend the protocol of \cref{thm:single} so that the key can be reused for any number of proofs (\cref{cor:reuse}), and so that honest proofs can in addition be simulated from the setup randomness (\cref{cor:proof-sim}).

The section is organized as follows. In \cref{sec:single-protocol}, we give the protocol, and in \cref{sec:single-completeness}, we prove simultaneous completeness by following the state of the prover through the tests. Finally, in \cref{sec:single-soundness}, we prove adaptive soundness by replacing the evaluation keys by simulated ones in reverse order.

\subsection{The Protocol}\label{sec:single-protocol}
In this section, we give our single-copy protocol. The prover in the protocol of \cref{sec:qma} needs a fresh history state for every test, since it measures the state to obtain its response. Here, the prover instead stops right before this measurement, uses tagged evaluation (\cref{def:te}) to obtain a tag that certifies that the check passes, and then runs the measurement protocol backward. Thus, except for a negligible error, it recovers its state up to a Pauli correction that it does not know, and so every later check has to take the earlier Pauli corrections into account.

\paragraph{The Circuit and the Parameters.} For a statement $x$ with $\size{x} \leq n$, let $C_x$ be the circuit $\Vseq_{x, \lambda}$ of \cref{lem:amplification}, padded with identity gates and unused wires to a common size $n' = \poly(n, \lambda)$, which does not change its acceptance probabilities. Further, let $\ket{h_x}$ be the history state of $C_x$ on the state $\ket{\xi}\ket{\varphi}$ of its witness register (\cref{item:hist-complete} of \cref{thm:history}), where we omit $\ket{\xi}$ from the notation. For the polynomials $T_{n'}$ and $q_{n'}$ of \cref{thm:history}, let $\tau$ be the least integer with $2^\tau > T_{n'}$, and let
\begin{equation*}
    B = 2^\tau, \qquad T = B - 1, \qquad m = \tau + q_{n'}, \qquad g = 2^{-3\tau - 6}, \qquad M = \lambda/g, \qquad E' = n + \lambda + 3\tau + 9.
\end{equation*}
Recall from \cref{thm:history} that the decision test of a size-$n'$ circuit $C$ samples a uniformly random check $j \samp \{0, \dots, T\}$, measures $m$ qubits in a product basis $\theta_j \in \zo^m$ that does not depend on $C$, and rejects if the outcome is in the rejection set $\Rej_{C, j}$. We write $\Pi_{C, j}$ for the corresponding rejection projector, and our protocol performs $M$ such tests with independent uniformly random checks $j_1, \dots, j_M$. As for the remaining parameters, $g = 1/(64B^3)$ is half of the decision gap $1/(32B^3)$ of \cref{thm:history}, the number $M$ of tests satisfies $(1 - g)^M \leq e^{-\lambda}$, and the precision $E'$ contains $n$ additional bits that allow us to sum over all statements.

\paragraph{The Measurement Protocol.} We use the reversible measurement protocol $\MP$ of \cref{cor:mp} on $m$ qubits with the parameters $L$ and $E$ given by \cref{lem:single-test} for $(n', B, E')$, and we write $N$ for the number of qubits of its register $\rg{W}$. Here, $\MPGen(1^\lambda, \theta)$ stands for $\MPGen(1^{\kap(\lambda)}, \theta)$, where $\kap = \kap(\lambda)$ is the security parameter of $\MP$. Recall from \cref{def:mp} that the forward operation $\MPFwd(\qk, \rg{X})$ turns an $m$-qubit register $\rg{X}$ into the register $\rg{W}$ and outputs a forward string $\fw$, that a standard basis value $h$ of $\rg{W}$ is decoded as $\MPDec(\dk, (h, \fw))$, and that the backward operation $\MPBwd(\qk, \rg{W})$ returns an $m$-qubit register $\rg{X}$ together with the backward strings $(\bw, z)$. Further, by reversibility (\cref{def:mp-properties}), if a phase error $Z^\phi$ is applied to $\rg{W}$ between the two operations, then in the ideal experiment the final state is, up to a global phase, the input state multiplied by the Pauli correction $\MPFrame(\dk, \fw, \bw, \phi, z)$.

\paragraph{Records.} The \emph{record} of the $i$-th test is the tuple
\begin{equation*}
    \rec_i = (\fw_i, \com_i, \opn_i, \bw_i, z_i),
\end{equation*}
which consists of the forward string of $\MP$, the commitment and the opening of the tagged evaluation, and the backward strings of $\MP$, but not the tag $\tagg_i$. Recall that if most of the weight of the state of $\rg{W}$ is on values that satisfy the predicate, then an honest tagged evaluation leaves $\rg{W}$ nearly undisturbed, up to the phase $Z^\phi$ for $\phi = \TEPhase(\vk, \com, \opn)$ (\cref{def:te-correct}). Hence, from the record and the keys $\dk_i$ and $\vk_i$ of the $i$-th test, one can compute
\begin{equation}\label{eq:single-record}
    \phi_i = \TEPhase(\vk_i, \com_i, \opn_i) \qquad\text{and}\qquad P_i = \MPFrame(\dk_i, \fw_i, \bw_i, \phi_i, z_i).
\end{equation}
As we will show (\cref{claim:single-ideal}), in the ideal experiments of our completeness proof, the state that enters the $i$-th test is $P\ket{h_x}$ for the Pauli operator $P = P_{i-1}\cdots P_1$, and measuring this state in a basis $\theta$ shifts the outcome by $\frm_\theta(P)$ (\cref{eq:frame-shift}).

\paragraph{The Predicates.} The $i$-th test uses the following predicate $\pred_i$.
\begin{algobox}{$\pred_i(\pre_i, h)$}
\textbf{Hardwired:} the check $j_i$, the decoding key $\dk_i$, and the keys $(\dk_{i'}, \vk_{i'})$ for all $i' < i$.\\
\textbf{Input:} a prefix $\pre_i = (x, \rec_1, \dots, \rec_{i-1}, \fw_i)$ and a string $h \in \zo^N$.
\begin{enumerate}[leftmargin=*,itemsep=2pt]
    \item Output $0$ if $\size{x} > n$ or if the prefix is malformed.
    \item Compute the Pauli operators $P_1, \dots, P_{i-1}$ from the records as in \cref{eq:single-record}, and let $P = P_{i-1}\cdots P_1$.
    \item Compute $y = \MPDec(\dk_i, (h, \fw_i))$, and output $0$ if $y = \bot$.
    \item Output $1$ if $y + \frm_{\theta_{j_i}}(P) \notin \Rej_{C_x, j_i}$, and output $0$ otherwise.
\end{enumerate}
\end{algobox}
Note that $\pred_i$ uses only secrets of the tests $1, \dots, i$. Thus, the setup can generate all keys in the order $i = 1, \dots, M$ before any statement is known, and the verifier only needs to check tags.

\paragraph{The Tagged Evaluation Scheme.} We use the tagged evaluation scheme $\TE$ of \cref{cor:te} for $N$-qubit registers with the precision $E'' = E' + 2\ceil{\log M} \geq \lambda$, which accounts for the at most $M$ changes of evaluation keys per test in the soundness proof, and we write $\kap_{\TE}$ for the security parameter of its commitments. Since the records do not contain tags, their lengths are determined once $\MP$ and $\kap_{\TE}$ are fixed. Thus, we can pad all prefixes to a common length $D_1$ before we choose the security parameter $\kap'$ of the obfuscation scheme and the pseudorandom function and the tag length $\lout$, as \cref{cor:te} allows. Further, each predicate $\pred_i$ computes the Pauli operators directly from the keys and the records, without evaluating earlier predicates, and so all predicates have size at most a common polynomial bound $\lpred$. This bound depends on $\kap'$, since $\pred_i$ contains the verification keys of the earlier tests, but by \cref{cor:te}, no other parameter of $\TE$ depends on $\lpred$. Hence, the parameters are computed from $n$ and $\lambda$ in the order
\begin{equation*}
    n' \;\to\; (B, \tau, m) \;\to\; (g, M, E') \;\to\; (L, E) \;\to\; (N, \kap) \;\to\; (E'', \kap_{\TE}) \;\to\; D_1 \;\to\; (\kap', \lout) \;\to\; \lpred.
\end{equation*}

\begin{algobox}{$\Setup(1^\lambda, 1^n)$}
\begin{enumerate}[leftmargin=*,itemsep=2pt]
    \item For $i = 1, \dots, M$ in order:
    \begin{enumerate}
        \item Sample a check $j_i \samp \{0, \dots, T\}$ and $(\qk_i, \dk_i) \samp \MPGen(1^\lambda, \theta_{j_i})$.
        \item Sample $(\ok_i, \vk_i) \samp \TEGen(1^{\kap_{\TE}}, \pred_i)$ for the predicate $\pred_i$ defined above.
    \end{enumerate}
    \item Output the public key $\pk = (\qk_i, \ok_i)_{i \in [M]}$ and the secret key $\sk = (\vk_i)_{i \in [M]}$.
\end{enumerate}
\end{algobox}

\begin{algobox}{$\Prove(\pk, x, \ket{\xi})$}
\begin{enumerate}[leftmargin=*,itemsep=2pt]
    \item Prepare the history state $\ket{h_x}$ in a register $\rg{X}$.
    \item For $i = 1, \dots, M$ in order:
    \begin{enumerate}
        \item Run $(\rg{W}, \fw_i) \samp \MPFwd(\qk_i, \rg{X})$.
        \item Let $\pre_i = (x, \rec_1, \dots, \rec_{i-1}, \fw_i)$ and run $(\com_i, \opn_i, \tagg_i) \samp \TEEval(\ok_i, \pre_i, \rg{W})$.
        \item Run $(\rg{X}, \bw_i, z_i) \samp \MPBwd(\qk_i, \rg{W})$, and set $\rec_i = (\fw_i, \com_i, \opn_i, \bw_i, z_i)$.
    \end{enumerate}
    \item Output the proof $\pi = (\rec_i, \tagg_i)_{i \in [M]}$.
\end{enumerate}
\end{algobox}

\begin{algobox}{$\Ver(\sk, x, \pi)$}
\begin{enumerate}[leftmargin=*,itemsep=2pt]
    \item Reject if $\size{x} > n$ or if $\pi$ is malformed.
    \item For each $i \in [M]$, compute the prefix $\pre_i = (x, \rec_1, \dots, \rec_{i-1}, \fw_i)$, and reject if the tag is invalid, that is, if $\TEVer(\vk_i, \pre_i, \com_i, \tagg_i) = 0$.
    \item Accept if all tags are valid.
\end{enumerate}
\end{algobox}

\paragraph{Efficiency.} All three algorithms run in polynomial time, since all parameters are bounded by polynomials, and the circuit $C_x$ and the history state $\ket{h_x}$ are computed and prepared in polynomial time by \cref{lem:amplification,thm:history}. Thus, the protocol has the syntax of \cref{def:single-copy}. Moreover, the two items of \cref{thm:single} imply the completeness and the adaptive soundness of this definition, and so it remains to prove these two items.

\subsection{Proof of Simultaneous Completeness}\label{sec:single-completeness}
In this section, we prove the simultaneous completeness of our protocol, that is, \cref{item:single-complete} of \cref{thm:single}.

\paragraph{Overview of the Proof.} We first consider witnesses $\ket{\xi} \in \mathcal{K}_x$, for which $C_x$ rejects $\ket{\xi}\ket{\varphi}$ with probability at most $2^{-\lambda}$, and we compare the real experiment with a sequence of ideal experiments. First, we replace all forward and backward operations of $\MP$ by their ideal versions (\cref{cor:mp}), and then we replace the tagged evaluations one at a time by ideal tagged evaluations. Once the first $i$ tagged evaluations are ideal, the state of the prover after the first $i$ tests is $P_i\cdots P_1\ket{h_x}$ (\cref{claim:single-ideal}), and since $P_i\cdots P_1$ is exactly the Pauli operator that the next predicate takes into account, each replacement changes the output only negligibly (\cref{claim:single-step}). In the last experiment, the verifier always accepts, and \cref{lem:simultaneous} turns this into a bound that holds, for most setups, simultaneously for all statements and all witnesses in $\mathcal{K}_x$ (\cref{claim:single-high}). Finally, we handle an arbitrary witness by decomposing it along $\mathcal{K}_x$ and its orthogonal complement.

\paragraph{Witnesses in $\mathcal{K}_x$.} The main step of the proof is the following claim, which we prove at the end of this subsection.

\begin{claim}[Good Setups]\label{claim:single-high}
    There is a negligible function $\nu^*$ such that, except with probability $\nu^*(\lambda)$ over the setup, the honest proof is rejected with probability at most $\nu^*(\lambda)$ simultaneously for all $x \in \Lyes$ with $\size{x} \leq n$ and all unit vectors $\ket{\xi} \in \mathcal{K}_x$.
\end{claim}

\paragraph{Arbitrary Witnesses.} We now complete the proof, assuming \cref{claim:single-high}.

\begin{proof}[Proof of \cref{item:single-complete} of \cref{thm:single}]
    Fix a setup for which the conclusion of \cref{claim:single-high} holds, a statement $x \in \Lyes$ with $\size{x} \leq n$, and a witness $\ket{\xi}$ with $p = p_x(\xi)$. The honest prover and the verifier together define an operator $0 \preceq \Lambda \preceq I$ on the witness register such that the proof generated from a witness $\ket{\xi'}$ is accepted with probability $\bra{\xi'}\Lambda\ket{\xi'}$. Now, write $\ket{\xi} = \ket{u} + \ket{v}$, where $\ket{u} \in \mathcal{K}_x$ and $\ket{v}$ is orthogonal to $\mathcal{K}_x$. Since $\mathcal{K}_x$ and its orthogonal complement are invariant under $A_x$, we have $p = \bra{u}A_x\ket{u} + \bra{v}A_x\ket{v}$. Further, $\ket{v}$ lies in the span of the eigenvectors of $A_x$ with eigenvalues below $1/2$, and hence $p \leq \|u\|^2 + \frac{1}{2}\|v\|^2 = \frac{1}{2} + \frac{1}{2}\|u\|^2$, that is, $\|u\|^2 \geq 2p - 1$. Next, the cross terms of $\ket{u}$ and $\ket{v}$ with respect to $\Lambda$ need not vanish, but by the triangle inequality and \cref{claim:single-high},
    \begin{equation*}
        \left\|\sqrt{I - \Lambda}\,\ket{\xi}\right\| \leq \left\|\sqrt{I - \Lambda}\,\ket{u}\right\| + \left\|\sqrt{I - \Lambda}\,\ket{v}\right\| \leq \sqrt{\nu^*}\,\|u\| + \|v\|.
    \end{equation*}
    Squaring this bound and using $\|u\|^2 + \|v\|^2 = 1$, we obtain
    \begin{equation*}
        \bra{\xi}\Lambda\ket{\xi} \geq 1 - \|v\|^2 - \nu^* - 2\sqrt{\nu^*} = \|u\|^2 - \nu^* - 2\sqrt{\nu^*} \geq 2p - 1 - \nu^* - 2\sqrt{\nu^*}.
    \end{equation*}
    Since a setup violates the conclusion of \cref{claim:single-high} only with probability $\nu^*(\lambda)$, and since this conclusion also gives the bound for witnesses in $\mathcal{K}_x$, this proves \cref{item:single-complete} of \cref{thm:single} with the negligible function $\nu^* + 2\sqrt{\nu^*}$.
\end{proof}

\paragraph{The Ideal Hybrids.} It remains to prove \cref{claim:single-high}. Let $\hyb_0$ be the ideal experiment (\cref{def:ideal-exp}) for the honest execution of the protocol, in which the encrypted $\CCZ$ evaluations of all forward and backward operations of $\MP$ are ideal with respect to the family of response distributions of \cref{item:mp-honest} of \cref{cor:mp}, while the tagged evaluations are real. For $i \in [M]$, let $\hyb_i$ be the same experiment in which, in addition, the first $i$ tagged evaluations are replaced by ideal tagged evaluations (\cref{sec:te-def}), where the $i'$-th one uses the distribution $\mathcal{D}_{\ok_{i'}, \vk_{i'}}$ of the correctness of $\TE$ (\cref{def:te-correct,thm:te}). The output of each experiment consists of the proof and of all the values sampled by the setup, including the unpublished decoding keys $\dk_i$.

\begin{claim}[The Remaining Pauli Operator]\label{claim:single-ideal}
    Fix the randomness of the setup, a statement $x$ with $\size{x} \leq n$ and a witness $\ket{\xi}$. In the experiment $\hyb_i$, the tags $\tagg_1, \dots, \tagg_i$ are valid, and conditioned on the transcript of the first $i$ tests, the state of the prover after these tests is $P_i\cdots P_1\ket{h_x}$ up to a global phase.
\end{claim}
\begin{proof}
    Consider the $i'$-th test for some $i' \leq i$. An ideal tagged evaluation outputs the accepting tag, which is valid. Further, it samples $(\com_{i'}, \opn_{i'})$ from the distribution $\mathcal{D}_{\ok_{i'}, \vk_{i'}}$, which depends neither on the state of $\rg{W}$ nor on $\fw_{i'}$, and it applies $Z^{\phi_{i'}}$ to $\rg{W}$ for the phase $\phi_{i'}$ of \cref{eq:single-record}. Thus, we can assume that $\phi_{i'}$ is sampled before the forward operation. Then the $i'$-th test consists of the forward operation, the fixed phase error $Z^{\phi_{i'}}$ and the backward operation, and so, by the reversibility of $\MP$ (\cref{def:mp-properties}), conditioned on its transcript, it multiplies the state of the prover by $P_{i'}$ up to a global phase. The claim follows by induction on $i'$.
\end{proof}

\begin{claim}[Replacing One Evaluation]\label{claim:single-step}
    Fix the randomness of the setup, a statement $x \in \Lyes$ with $\size{x} \leq n$ and a unit vector $\ket{\xi} \in \mathcal{K}_x$. For every $i \in [M]$, the outputs of $\hyb_{i-1}$ and $\hyb_i$ are within trace distance
    \begin{equation*}
        2\cdot 2^{-\lambda/2} + 2\sqrt{\textstyle\sum_{\ell \in [N]}\varepsilon^Z_{i, \ell}} + \sqrt{\textstyle\sum_{\ell \in [N]}\varepsilon^X_{i, \ell}},
    \end{equation*}
    where $\varepsilon^Z_{i, \ell}$ and $\varepsilon^X_{i, \ell}$ are the error probabilities in the $Z$ and the $X$ basis of the $\ell$-th commitment key pair of $(\ok_i, \vk_i)$, as defined in \cref{sec:te}.
\end{claim}
\begin{proof}
    The two experiments are identical up to the $i$-th tagged evaluation. By \cref{claim:single-ideal} for $\hyb_{i-1}$, conditioned on the transcript of the first $i - 1$ tests, the $i$-th test starts with the state $P\ket{h_x}$, where $P = P_{i-1}\cdots P_1$ is the same Pauli operator that the predicate $\pred_i$ computes from the records. By the correctness of $\MP$ (\cref{def:mp-properties}), after the forward operation and conditioned on $\fw_i$, a standard basis measurement of $\rg{W}$ gives a value $h$ whose decoded outcome $y = \MPDec(\dk_i, (h, \fw_i))$ is distributed as a measurement of $P\ket{h_x}$ in the basis $\theta_{j_i}$, and no decoding fails. By \cref{eq:frame-shift}, the shifted outcome $y + \frm_{\theta_{j_i}}(P)$ is then distributed as a measurement of $\ket{h_x}$ itself. Hence, the weight $p_1$ of the state of $\rg{W}$ on the values $h$ with $\pred_i(\pre_i, h) = 1$ (\cref{eq:te-weight}) satisfies
    \begin{equation*}
        1 - p_1 = \bra{h_x}\Pi_{C_x, j_i}\ket{h_x} \leq 2^{-\lambda},
    \end{equation*}
    where we used \cref{item:hist-complete} of \cref{thm:history}: only the check $j_i = 0$ can reject the history state, with probability $B^{-1}\Pr[C_x \text{ rejects } \ket{\xi}\ket{\varphi}] \leq 2^{-\lambda}$ by \cref{lem:amplification}. We now apply \cref{eq:te-fixed} conditioned on the transcript of the first $i - 1$ tests and on $\fw_i$, which fix the prefix $\pre_i$ and the state of $\rg{W}$. Since this transcript is classical and part of the output, and since the remaining steps of the two experiments are the same, averaging over the transcript proves the claim.
\end{proof}

\begin{proof}[Proof of \cref{claim:single-high}]
    We compare the real experiment with $\hyb_M$ and then apply \cref{lem:simultaneous}, where the admissible inputs are the pairs $(x, \ket{\xi})$ of a statement $x \in \Lyes$ with $\size{x} \leq n$ and a unit vector $\ket{\xi} \in \mathcal{K}_x$. Thus, consider these experiments when the input is chosen as an arbitrary function, which need not be efficiently computable, of all the values sampled by the setup.

    First, consider the real experiment and $\hyb_0$. Given the checks, the $M$ key pairs of $\MP$ are sampled with independent randomness, and all other steps, including the generation of the evaluation keys, the choice of the input and the tagged evaluations, form a computationally unbounded algorithm that is given the checks and these key pairs and that requests one forward and one backward operation under each of them. Hence, by \cref{item:mp-honest} of \cref{cor:mp}, applied with $2M$ operations in total and with the checks as side information, the two experiments are within trace distance $\varepsilon_1(\lambda)$ for a negligible function $\varepsilon_1$ that does not depend on the algorithm, and thus not on the function that chooses the input.

    Second, by the triangle inequality, for every fixed setup, the experiments $\hyb_0$ and $\hyb_M$ are within the sum over $i \in [M]$ of the bounds of \cref{claim:single-step}. Every commitment key pair of $\TEGen$ is sampled by $\ComGen(1^{\kap_{\TE}}, 1)$, and so by \cref{lem:bell-open}, the expectations of $\varepsilon^Z_{i, \ell}$ and $\varepsilon^X_{i, \ell}$ over the setup are at most $\epscorr(\kap_{\TE})$. Hence, by the concavity of the square root, after averaging over the setup, $\hyb_0$ and $\hyb_M$ are within trace distance
    \begin{equation*}
        \varepsilon_2 = M\cdot\left(2\cdot 2^{-\lambda/2} + 3\sqrt{N\epscorr(\kap_{\TE})}\right),
    \end{equation*}
    which is negligible, since $M$ and $N$ are polynomial, $\kap_{\TE} \geq \lambda$, and the correctness error is negligible.

    Third, in $\hyb_M$ the verifier always accepts by \cref{claim:single-ideal}. Since the verdict is a function of the values sampled by the setup, the input and the proof, the joint states of these values and the verdict in the real experiment and in $\hyb_M$ are within trace distance $\varepsilon = \varepsilon_1 + \varepsilon_2$ for every such function. Therefore, by \cref{lem:simultaneous}, except with probability $\sqrt{\varepsilon}$ over the setup, the honest proof is rejected with probability at most $\sqrt{\varepsilon}$ simultaneously for all $x \in \Lyes$ with $\size{x} \leq n$ and all unit vectors $\ket{\xi} \in \mathcal{K}_x$, and the claim follows with $\nu^* = \sqrt{\varepsilon}$.
\end{proof}

\begin{remark}[Changing the Cutoff]\label{rem:threshold}
    The cutoff $1/2$ in the definition of $\mathcal{K}_x$ can be replaced by any cutoff $\zeta \in (1/3, 1)$ such that $(\zeta - 1/3)^{-1}$ is bounded by a polynomial, by using the circuit $\Vseq_{x, \lambda, \zeta}$ of \cref{rem:amp-cutoff} in place of $\Vseq_{x, \lambda}$. The proof of soundness does not change, since for $x \in \Lno$ this circuit also accepts every state with probability at most $1/2$. For completeness, the proof above now gives $p \leq \|u\|^2 + \zeta\|v\|^2$ for a witness with $p_x(\xi) = p$, that is, $\|u\|^2 \geq \frac{p - \zeta}{1 - \zeta}$, and hence the witness is accepted with probability at least $\frac{p - \zeta}{1 - \zeta} - \negl(\lambda)$. For example, let $\zeta = 1/3 + \delta/2$ for an inverse polynomial $\delta \in (0, 1/4]$. Then, for $p \geq 2/3$, a direct calculation gives $\frac{p - \zeta}{1 - \zeta} \geq \frac{1}{2} - \frac{\delta}{2}$, and so the acceptance probability is at least $1/2 - \delta$ for all sufficiently large $\lambda$.
\end{remark}

\subsection{Proof of Adaptive Soundness}\label{sec:single-soundness}
In this section, we prove the adaptive soundness of our protocol, that is, \cref{item:single-sound} of \cref{thm:single}.

\paragraph{Overview of the Proof.} As in the soundness proof of our protocol with many copies (\cref{sec:qma-proof}), we show that each test multiplies the probability that the adversary chooses a given false statement and passes the tests so far by a factor of at most $1 - g$, up to a small additive error. To apply the single-test bound (\cref{lem:single-test}) to the $i$-th test, we need a prover that receives the query key $\qk_i$ but neither the check $j_i$ nor the decoding key $\dk_i$. However, the evaluation key $\ok_i$, and every later one, is generated from a predicate that contains $\dk_i$. We resolve this by replacing the evaluation keys by simulated ones in \emph{reverse} order. In \cref{claim:single-suffix}, we show that simulating the evaluation keys of the positions $i, \dots, M$ changes these probabilities by at most $M\epssim$, where $\epssim$ is the simulation error of $\TE$ (\cref{cor:te}), and in \cref{claim:single-one-test}, we apply the single-test bound to the experiment with these simulated keys. Together, the two claims give a recursion, and we sum the resulting bound over all false statements.

\paragraph{Success Probabilities.} Fix a QPT adversary $P^*$. For a statement $x^* \in \Lno$ with $\size{x^*} \leq n$ and for $i \in \{0, \dots, M\}$, let $\mathsf{E}_i$ be the event that the statement output by $P^*$ is $x^*$, the proof is well formed, and the tags $\tagg_1, \dots, \tagg_i$ are valid, and let $q_i(x^*)$ be the probability of $\mathsf{E}_i$ in the experiment $\mathsf{SOUND}_{P^*}(1^\lambda)$ of \cref{def:nicv}. Note that the events $\mathsf{E}_0$ for different statements $x^*$ are disjoint, so that $\sum_{x^*}q_0(x^*) \leq 1$, and that $\Pr[\mathsf{SOUND}_{P^*}(1^\lambda) = 1] = \sum_{x^*}q_M(x^*)$, where both sums are over all $x^* \in \Lno$ with $\size{x^*} \leq n$.

\paragraph{Simulated Evaluation Keys.} For $r \in \{0, \dots, M\}$, let $\mathsf{Exp}_r$ be the experiment $\mathsf{SOUND}_{P^*}(1^\lambda)$ in which the first $r$ evaluation keys are generated honestly, by $\TEGen$, and the remaining ones are generated by $\TESimGen$. In particular, $\mathsf{Exp}_M$ is the real experiment. Since $\Ver$ needs honest verification keys, we consider in $\mathsf{Exp}_r$ only events that are determined by the output of $P^*$ and the keys of the positions $1, \dots, r$, together with the following event. In the experiment $\mathsf{Exp}_{i-1}$, the $i$-th evaluation key is simulated, with a simulated verification key $\vk_i^*$, and we define $h_i = \TEExt(\vk_i^*, \com_i)$ and the event
\begin{equation*}
    \mathsf{E}_i^* = \mathsf{E}_{i-1} \;\wedge\; \left[\TESimVer(\vk_i^*, \pre_i, \com_i, \tagg_i) = 1\right] \;\wedge\; \left[h_i \neq \bot\right] \;\wedge\; \left[\pred_i(\pre_i, h_i) = 1\right].
\end{equation*}

\begin{claim}[Simulating the Last Tests]\label{claim:single-suffix}
    For all sufficiently large $\lambda$, all $x^* \in \Lno$ with $\size{x^*} \leq n$ and all $i \in [M]$,
    \begin{equation*}
        q_i(x^*) \leq \Pr_{\mathsf{Exp}_{i-1}}\left[\mathsf{E}_i^*\right] + M\epssim \qquad\text{and}\qquad \Pr_{\mathsf{Exp}_{i-1}}\left[\mathsf{E}_{i-1}\right] \leq q_{i-1}(x^*) + M\epssim,
    \end{equation*}
    where $\epssim = 2^{-E''}$ is the simulation error of $\TE$ guaranteed by \cref{cor:te}.
\end{claim}

\begin{claim}[Embedding One Query Key]\label{claim:single-one-test}
    For all sufficiently large $\lambda$, all $x^* \in \Lno$ with $\size{x^*} \leq n$ and all $i \in [M]$,
    \begin{equation*}
        \Pr_{\mathsf{Exp}_{i-1}}\left[\mathsf{E}_i^*\right] \leq (1 - g)\cdot\Pr_{\mathsf{Exp}_{i-1}}\left[\mathsf{E}_{i-1}\right] + 2^{-E'}.
    \end{equation*}
\end{claim}
We first complete the proof using these two claims, and we then prove them.

\begin{proof}[Proof of \cref{item:single-sound} of \cref{thm:single}]
    Let $\lambda$ be large enough for both claims, and fix a statement $x^* \in \Lno$ with $\size{x^*} \leq n$. For every $i \in [M]$, we apply \cref{claim:single-suffix}, then \cref{claim:single-one-test}, and then \cref{claim:single-suffix} again, and we obtain
    \begin{equation}\label{eq:single-recursion}
        q_i(x^*) \leq (1 - g)\cdot q_{i-1}(x^*) + 2M\epssim + 2^{-E'}.
    \end{equation}
    Iterating this bound, we get $q_M(x^*) \leq (1 - g)^M q_0(x^*) + (2M\epssim + 2^{-E'})/g$. Hence, summing over the fewer than $2^{n+1}$ statements $x^*$ and using $\sum_{x^*}q_0(x^*) \leq 1$ and $\epssim = 2^{-E''}$, we obtain
    \begin{equation*}
        \sum_{x^*}q_M(x^*) \leq (1 - g)^M + \frac{2^{n+1}}{g}\cdot\left(2M\cdot 2^{-E''} + 2^{-E'}\right) \leq e^{-\lambda} + 2^{-\lambda - 1} + 2^{-\lambda - 2} \leq 2^{1 - \lambda}.
    \end{equation*}
    Here, we used that $(1 - g)^M \leq e^{-gM} \leq e^{-\lambda}$, that $2^{n+1}\cdot 2^{-E'}/g = 2^{-\lambda - 2}$, and that $2^{n+1}\cdot 2M\cdot 2^{-E''}/g = 2^{-\lambda - 1}\cdot M\cdot 2^{-2\ceil{\log M}} \leq 2^{-\lambda - 1}$. Since $\Pr[\mathsf{SOUND}_{P^*}(1^\lambda) = 1] = \sum_{x^*}q_M(x^*)$, this proves \cref{item:single-sound} of \cref{thm:single}.
\end{proof}

\begin{proof}[Proof of \cref{claim:single-suffix}]
    We change one evaluation key at a time, from $\mathsf{Exp}_r$ to $\mathsf{Exp}_{r-1}$ for $r = M, M - 1, \dots, i$. Fix $r$, and fix the checks and the key pairs of $\MP$ at the positions $1, \dots, r$ and the evaluation key pairs of the positions before $r$, which together determine the predicate $\pred_r$. Since these values have the same distribution in $\mathsf{Exp}_r$ and in $\mathsf{Exp}_{r-1}$, it suffices to compare the two experiments for fixed values. Now, consider the following adversary $\adve$, which has these values hardwired, in the experiments $\mathsf{TE\text{-}REAL}_{\adve}(1^{\kap_{\TE}}, \pred_r)$ and $\mathsf{TE\text{-}SIM}_{\adve}(1^{\kap_{\TE}}, \pred_r)$ of \cref{def:te-sim}.
    \begin{algobox}{$\adve(\ok)$}
    \begin{enumerate}[leftmargin=*,itemsep=2pt]
        \item Use $\ok$ as the evaluation key of the position $r$. Generate the checks and the key pairs of $\MP$ at the positions after $r$ honestly, and the evaluation keys of these positions by $\TESimGen$, which does not need their predicates.
        \item Run $P^*$ on the resulting public key to obtain a statement and a proof.
        \item If $r > i$, output a fixed triple $(\pre, \com, \tagg)$ and, as the bit $\aux$, the indicator of $\mathsf{E}_i$ for the first bound, or of $\mathsf{E}_{i-1}$ for the second bound.
        \item If $r = i$, output $(\pre_i, \com_i, \tagg_i)$ and, as the bit $\aux$, the indicator of $\mathsf{E}_{i-1}$.
    \end{enumerate}
    \end{algobox}
    Note that $\adve$ can compute these indicators with the verification keys of the positions before $r$, which it holds.

    One threshold on $\lambda$ suffices for all of these adversaries. Indeed, $\adve$ runs $P^*$ once and the algorithms of $\MP$ and $\TE$ at most $M$ times each, and the values that it has hardwired have polynomial length. Hence, over all choices of $x^*$, $i$, $r$ and of the fixed values, these adversaries have size at most $p(\lambda)$ for a common polynomial $p$, and since $\pred_r$ has size at most $\lpred$, \cref{cor:te} shows that for all sufficiently large $\lambda$, simulation security holds for all of them with the error $\epssim$.

    Now, if $r > i$, the events $\mathsf{E}_i$ and $\mathsf{E}_{i-1}$ depend only on the tags of the positions before $r$, and so simulation security shows that their probabilities in $\mathsf{Exp}_r$ and $\mathsf{Exp}_{r-1}$ differ by at most $\epssim$. If $r = i$, the verdict $v$ is the validity of the $i$-th tag in $\mathsf{Exp}_i$, and the simulated verdict in $\mathsf{Exp}_{i-1}$. Thus, the event $\aux = 1 \wedge v = 1$ is $\mathsf{E}_i$ in $\mathsf{Exp}_i$ and $\mathsf{E}_i^*$ in $\mathsf{Exp}_{i-1}$, and the event $\aux = 1$ is $\mathsf{E}_{i-1}$ in both. By simulation security, the probabilities of each of these events in the two experiments differ by at most $\epssim$. Summing over the at most $M$ changes proves both bounds.
\end{proof}

\begin{proof}[Proof of \cref{claim:single-one-test}]
    In the experiment $\mathsf{Exp}_{i-1}$, the evaluation keys of the positions $i, \dots, M$ are simulated and do not depend on any predicate, and the predicates of the positions before $i$ do not involve $j_i$ and $\dk_i$. Hence, the only part of the public key that depends on the check $j_i$ and the decoding key $\dk_i$ is the query key $\qk_i$. Now, consider the following prover $P^*_{x^*, i}$ for the experiment $\mathsf{SINGLE\text{-}TEST}_{P^*_{x^*, i}}(1^\lambda, C_{x^*})$ of \cref{sec:single-test}. Recall that there, the prover receives a query key $\qk$ for a uniformly random check $j$, and the test passes if the decoded outcome $y$ satisfies $y \neq \bot$ and $y + \frm_{\theta_j}(P) \notin \Rej_{C_{x^*}, j}$ for the Pauli operator $P$ output by the prover.
    \begin{algobox}{$P^*_{x^*, i}(\qk)$}
    \begin{enumerate}[leftmargin=*,itemsep=2pt]
        \item Set $\qk_i = \qk$. Generate the checks and the key pairs of $\MP$ at all other positions honestly, the evaluation keys of the positions before $i$ honestly, and the evaluation keys of the positions $i, \dots, M$ by $\TESimGen$.
        \item Run $P^*$ on the resulting public key to obtain a statement $x$ and a proof $\pi = (\rec_{i'}, \tagg_{i'})_{i' \in [M]}$, and compute $h_i = \TEExt(\vk_i^*, \com_i)$.
        \item Compute the Pauli operator $P = P_{i-1}\cdots P_1$ from the records, as in \cref{eq:single-record}.
        \item Set the flag $\flag = 1$ if the event $\mathsf{E}_{i-1}$ holds, $\TESimVer(\vk_i^*, \pre_i, \com_i, \tagg_i) = 1$ and $h_i \neq \bot$. Otherwise, set $\flag = 0$.
        \item Output the response $(h_i, \fw_i)$, the flag $\flag$ and the Pauli operator $P$, where $h_i$, $\fw_i$ and $P$ are replaced by fixed values if they are undefined, in which case $\flag = 0$.
    \end{enumerate}
    \end{algobox}
    Note that the prover computes the flag and the Pauli operator with $\vk_i^*$ and the keys of the positions before $i$, which it generates itself, and hence it needs neither $j_i$ nor $\dk_i$ for this. Since the challenger samples the check $j$ and the key pair $(\qk, \dk)$ exactly as the setup samples $j_i$ and $(\qk_i, \dk_i)$, the joint distribution of all keys and of the output of $P^*$ is the same as in $\mathsf{Exp}_{i-1}$. Further, by the definition of $\pred_i$, the event that $\flag = 1$ and the test passes is exactly the event $\mathsf{E}_i^*$, and $\flag = 1$ implies $\mathsf{E}_{i-1}$.

    It remains to verify the hypotheses of \cref{lem:single-test}. First, since $x^* \in \Lno$, the circuit $C_{x^*}$ accepts every state of its witness register with probability at most $1/2$ by \cref{lem:amplification}. Second, the prover $P^*_{x^*, i}$ runs $P^*$ once and the algorithms of $\MP$ and $\TE$ polynomially many times, and so its size is bounded by a polynomial that depends neither on $x^*$ nor on $i$. Hence, the threshold on $\lambda$ in \cref{lem:single-test} is the same for all $x^*$ and $i$, and above this threshold, the lemma gives
    \begin{equation*}
        \Pr_{\mathsf{Exp}_{i-1}}\left[\mathsf{E}_i^*\right] = \Pr\left[\flag = 1 \wedge \text{the test passes}\right] \leq (1 - g)\cdot\Pr[\flag = 1] + 2^{-E'} \leq (1 - g)\cdot\Pr_{\mathsf{Exp}_{i-1}}\left[\mathsf{E}_{i-1}\right] + 2^{-E'}.
    \end{equation*}
\end{proof}

%% file: references.tex
\newcommand{\etalchar}[1]{$^{#1}$}

%% file: appendices/amplify.tex
\section{Proof of the Amplification Lemma}\label{sec:amplify-proof}
In this section, we prove the amplification lemma (\cref{lem:amplification}), which turns a $\QMA$ verifier $V$ into the two circuits $\Vpar_{x, \lambda}$ and $\Vseq_{x, \lambda}$ that we use in our protocols for $\QMA$. Recall that $A_x$ is the acceptance operator of the circuit $V_x$ and that $p_x(\xi) = \bra{\xi}A_x\ket{\xi}$ is the probability that $V_x$ accepts the witness $\ket{\xi}$ (\cref{def:qma}). Further, the spectral subspace of $A_x$ for an interval is the span of its eigenvectors with eigenvalues in this interval, and each copy of the witness comes with an additional qubit in the state $\ket{\varphi} = \frac{1}{\sqrt{2}}(\ket{0} - i\ket{1})$.

\paragraph{Overview of the Proof.} The proof has the following steps.
\begin{enumerate}
    \item We replace the gates of $V_x$ by real gates, which gives a circuit $V_x^{\R}$ whose acceptance operator is the direct sum of $A_x$ and its complex conjugate (\cref{cl:amp-real}).
    \item We amplify the real circuit $V_x^{\R}$ in two ways, by the parallel amplification (\cref{cl:amp-par}) and by the witness-preserving amplification (\cref{cl:amp-mw}).
    \item We compile the two amplified circuits into the gate set $\{H, \Tof, I\}$ (\cref{cl:amp-compile}), which gives $\Vpar_{x, \lambda}$ and $\Vseq_{x, \lambda}$. Note that we compile only at the end, since even a small change of the circuit before the amplification could change the spectral subspace in \cref{item:amp-seq} of \cref{lem:amplification}.
\end{enumerate}
We state the four claims in \cref{sec:amplify-steps}, we use them to prove \cref{lem:amplification} in \cref{sec:amplify-main}, and we prove them in \cref{sec:amplify-claims}.

\subsection{Real Simulation, Amplification and Compilation}\label{sec:amplify-steps}
In this section, we describe the steps of the proof and state the corresponding claims. Here and below, $U$ is a circuit with a witness register and a workspace register that is initialized to zeros, and we also write $U$ for its unitary and $A$ for its acceptance operator, as in \cref{def:qma}.

\paragraph{Real Simulation.} We replace each gate $G$ of $U$ by the real gate $\mathrm{Re}(G) \otimes I + \mathrm{Im}(G) \otimes J$, where $\mathrm{Re}(G)$ and $\mathrm{Im}(G)$ are the entrywise real and imaginary parts of $G$ in the standard basis, and where $J = \ketbra{1}{0} - \ketbra{0}{1}$ acts on one additional qubit that is shared by all gates. Let $U^{\R}$ be the resulting \emph{real circuit}, where the additional qubit is a part of the witness register, and let $\widetilde{A}$ be its acceptance operator. Further, we write $\overline{\ket{\varphi}} = \frac{1}{\sqrt{2}}(\ket{0} + i\ket{1})$, $\overline{U}$ and $\overline{A}$ for the entrywise complex conjugates of $\ket{\varphi}$, $U$ and $A$, and we note that $\ket{\varphi}, \overline{\ket{\varphi}}$ is an orthonormal basis.
\begin{claim}[Real Simulation]\label{cl:amp-real}
    The real circuit $U^{\R}$ acts as $U$ when the additional qubit is in the state $\ket{\varphi}$ and as $\overline{U}$ when it is in the state $\overline{\ket{\varphi}}$. Hence, with respect to this basis of the additional qubit, we have $\widetilde{A} = A \oplus \overline{A}$. In particular, $\widetilde{A}$ and $A$ have the same largest eigenvalue, the state $\ket{\psi}\ket{\varphi}$ is accepted by $U^{\R}$ with probability $\bra{\psi}A\ket{\psi}$, and if $\ket{\psi}$ is in the spectral subspace of $A$ for an interval, then $\ket{\psi}\ket{\varphi}$ is in the spectral subspace of $\widetilde{A}$ for the same interval.
\end{claim}

\paragraph{Parallel Amplification.} Next, for an odd number $r$, we define the \emph{majority circuit} $U^{\mathsf{maj}}$ as the circuit that runs $U$ on $r$ separate registers and accepts if the majority of the runs accept. We write $\Bin(r, a)$ for the binomial distribution with $r$ trials and success probability $a$.
\begin{claim}[Parallel Amplification]\label{cl:amp-par}
    If the largest eigenvalue of $A$ is at most $1/3$, then the majority circuit $U^{\mathsf{maj}}$ accepts every state of its witness register, including entangled ones, with probability at most $\Pr[\Bin(r, 1/3) > r/2]$. Further, if $\bra{\psi}A\ket{\psi} \geq 2/3$, then $U^{\mathsf{maj}}$ rejects $\ket{\psi}^{\otimes r}$ with probability at most $\Pr[\Bin(r, 2/3) < r/2]$.
\end{claim}

\paragraph{Witness-Preserving Amplification.} For the case of a single copy, let $P$ be the projector onto the states in which the workspace of $U$ is zero, and let $Q = U^\herm\Pi_{\mathsf{acc}}U$ for the projector $\Pi_{\mathsf{acc}}$ onto the accepting outcome. The witness-preserving amplification procedure of \cite{MW05} alternates between the measurements $\{Q, I - Q\}$ and $\{P, I - P\}$, and it counts how often two consecutive outcomes agree.
\begin{algobox}{Witness-preserving amplification $U^{\mathsf{seq}}$ with $r'$ rounds and threshold $s$}
\begin{enumerate}[leftmargin=*,itemsep=2pt]
    \item Initialize the workspace to zeros, and set $c_0 = 1$.
    \item For $i = 1, \dots, r'$, measure $\{Q, I - Q\}$ if $i$ is odd and $\{P, I - P\}$ if $i$ is even. Set $c_i = 1$ if the outcome is the first element of the measurement, and set $c_i = 0$ otherwise.
    \item Accept if $\sum_{i=1}^{r'}\ind{c_i = c_{i-1}} \geq s \cdot r'$, and reject otherwise.
\end{enumerate}
\end{algobox}
\begin{claim}[Witness-Preserving Amplification]\label{cl:amp-mw}
    If the largest eigenvalue of $A$ is at most $1/3$, then the witness-preserving amplification procedure $U^{\mathsf{seq}}$ accepts every state of its witness register with probability at most $\Pr[\Bin(r', 1/3) \geq s \cdot r']$. Further, for every cutoff $\zeta \in [0, 1]$, it rejects every unit vector in the spectral subspace of $A$ for $[\zeta, 1]$ with probability at most $\Pr[\Bin(r', \zeta) < s \cdot r']$.
\end{claim}

\paragraph{Compilation.} Finally, we bring circuits with real gates into our circuit model.
\begin{claim}[Compilation]\label{cl:amp-compile}
    Any circuit with at most $\ell$ wires and at most $\ell$ real gates from a fixed finite gate set, whose entries are efficiently computable as in \cref{def:qma}, can be compiled in time $\poly(\ell, \lambda)$ into a circuit in the model of \cref{def:circuit} such that the acceptance probability of every state of the witness register changes by at most $2^{-\lambda - 1}$.
\end{claim}

\subsection{Proof of the Lemma from the Claims}\label{sec:amplify-main}
In this section, we prove \cref{lem:amplification} using the claims of \cref{sec:amplify-steps}, and we then prove \cref{rem:amp-cutoff}.
\begin{proof}[Proof of \cref{lem:amplification}]
    We first fix the parameters. For the parallel amplification, the threshold $1/2$ of the majority vote is at distance $1/6$ from both $1/3$ and $2/3$, and for the witness-preserving amplification, we use the threshold $s = 5/12$, which is at distance $1/12$ from both $1/3$ and $1/2$. Therefore, by Hoeffding's inequality (\cite{Hoe63}), the two binomial tails in \cref{cl:amp-par} are at most $e^{-r/18}$, and those in \cref{cl:amp-mw}, with the cutoff $\zeta = 1/2$, are at most $e^{-r'/72}$. Hence, there are an odd number $r = O(\lambda)$ and a number $r' = O(\lambda)$, which depend only on $\lambda$, such that all four tails are at most $2^{-\lambda - 1}$. We now define our two circuits.
    \begin{itemize}
        \item The circuit $\Vpar_{x, \lambda}$ is the compilation (\cref{cl:amp-compile}) of the majority circuit $(V_x^{\R})^{\mathsf{maj}}$ with $r$ runs.
        \item The circuit $\Vseq_{x, \lambda}$ is the compilation of the procedure $(V_x^{\R})^{\mathsf{seq}}$ with $r'$ rounds and threshold $s$, performed coherently. That is, for the measurement $\{Q, I - Q\}$, we apply $V_x^{\R}$, copy the output qubit into a fresh workspace qubit and apply the inverse of $V_x^{\R}$, and for the measurement $\{P, I - P\}$, we compute into a fresh workspace qubit whether the workspace of $V_x^{\R}$ is zero. At the end, we compute the decision from the recorded bits $c_1, \dots, c_{r'}$ and measure only the decision. Since the recorded bits do not change until then, this does not affect the acceptance probability.
    \end{itemize}
    Observe that before the compilation, the circuits $(V_x^{\R})^{\mathsf{maj}}$ and $(V_x^{\R})^{\mathsf{seq}}$ consist of gates of $V_x^{\R}$, their inverses and reversible classical gates. Hence, by the requirement on the gate set in \cref{def:qma}, these circuits satisfy the hypotheses of \cref{cl:amp-compile}. Further, since $V$ is a uniform family, they can be constructed in time $\poly(\size{x}, \lambda)$, and hence so can $\Vpar_{x, \lambda}$ and $\Vseq_{x, \lambda}$.

    Now, let $x \in \Lno$. By \cref{cl:amp-real}, the acceptance operator $\widetilde{A}_x$ of the real circuit $V_x^{\R}$ has the same largest eigenvalue as $A_x$, which is at most $1/3$. Hence, by \cref{cl:amp-par,cl:amp-mw} and the bound on the compilation error, both $\Vpar_{x, \lambda}$ and $\Vseq_{x, \lambda}$ accept every state of their witness register with probability at most $2^{-\lambda - 1} + 2^{-\lambda - 1} = 2^{-\lambda} \leq 1/2$.

    It remains to prove the two items of \cref{lem:amplification}, for an arbitrary $x$. For \cref{item:amp-par}, let $\ket{\xi}$ be a witness with $p_x(\xi) \geq 2/3$. By \cref{cl:amp-real}, the real circuit $V_x^{\R}$ accepts the state $\ket{\xi}\ket{\varphi}$ with probability $p_x(\xi) \geq 2/3$, and thus, by \cref{cl:amp-par} and the bound on the compilation error, the circuit $\Vpar_{x, \lambda}$ rejects the state $(\ket{\xi}\ket{\varphi})^{\otimes r}$ with probability at most $2^{-\lambda}$.

    Similarly, for \cref{item:amp-seq}, let $\ket{\xi}$ be a witness in the spectral subspace of $A_x$ for $[1/2, 1]$. By \cref{cl:amp-real}, the state $\ket{\xi}\ket{\varphi}$ is in the spectral subspace of $\widetilde{A}_x$ for $[1/2, 1]$, and thus, by \cref{cl:amp-mw} and the bound on the compilation error, the circuit $\Vseq_{x, \lambda}$ rejects this state with probability at most $2^{-\lambda}$.
\end{proof}
The same proof also gives \cref{rem:amp-cutoff}. Indeed, for a cutoff $\zeta \in (1/3, 1]$, we use the threshold $s = \frac{1}{2}\left(\frac{1}{3} + \zeta\right)$, which is at distance $\frac{1}{2}\left(\zeta - \frac{1}{3}\right)$ from both $1/3$ and $\zeta$, and hence $r' = O(\lambda/(\zeta - 1/3)^2)$ rounds suffice.

\subsection{Proofs of the Claims}\label{sec:amplify-claims}
In this section, we prove the four claims of \cref{sec:amplify-steps}.
\begin{proof}[Proof of \cref{cl:amp-real}]
    We have $J\ket{\varphi} = i\ket{\varphi}$ and $J\overline{\ket{\varphi}} = -i\overline{\ket{\varphi}}$. Hence, the gate $\mathrm{Re}(G) \otimes I + \mathrm{Im}(G) \otimes J$ acts as $G$ when the additional qubit is in the state $\ket{\varphi}$ and as the complex conjugate of $G$ when it is in the state $\overline{\ket{\varphi}}$. In particular, this gate is a real unitary, and composing all the gates gives the first statement. This implies $\widetilde{A} = A \oplus \overline{A}$, since the initial state of the workspace and the final measurement are real. The remaining statements follow from this decomposition, since $A$ and $\overline{A}$ have the same eigenvalues.
\end{proof}

\begin{proof}[Proof of \cref{cl:amp-par}]
    The acceptance operator of the majority circuit $U^{\mathsf{maj}}$ is the sum, over all sets $S \subseteq [r]$ with $\size{S} > r/2$, of the tensor product of $A$ on the registers in $S$ and $I - A$ on the others. This operator is diagonal in the basis of tensor products of eigenvectors of $A$, and its eigenvalue on such a product, with eigenvalues $a_1, \dots, a_r$ of $A$, is the probability that more than $r/2$ out of $r$ independent coins with biases $a_1, \dots, a_r$ come up heads. This probability is monotone in each $a_i$, which proves the first statement.

    For the second statement, note that on the input $\ket{\psi}^{\otimes r}$ the runs are independent and each run accepts with probability $\bra{\psi}A\ket{\psi} \geq 2/3$. Since $r$ is odd, $U^{\mathsf{maj}}$ rejects exactly when fewer than $r/2$ runs accept, and hence, again by monotonicity, it rejects with probability at most $\Pr[\Bin(r, 2/3) < r/2]$.
\end{proof}

\begin{proof}[Proof of \cref{cl:amp-mw}]
    Observe that $A$ is the restriction of $PQP$ to the witness register, and so the eigenvectors of $A$ correspond to the eigenvectors of $PQP$ in the image of $P$. We first consider a single eigenvector, and then superpositions of eigenvectors.

    Let $\ket{v}$ be a unit eigenvector of $PQP$ in the image of $P$ with eigenvalue $a$, so that $PQ\ket{v} = a\ket{v}$ and $\bra{v}Q\ket{v} = a$. Then, the subspace $\mathcal{S}_v$ spanned by $\ket{v}$ and $Q\ket{v}$ is invariant under $P$ and $Q$. We claim that, starting from $\ket{v}$, each bit $c_i$ equals the previous bit $c_{i-1}$ with probability $a$, independently for each $i$. If $a = 1$, then $Q\ket{v} = \ket{v}$ and all the bits are $1$, and if $a = 0$, then $Q\ket{v} = 0$ and the bits alternate. Otherwise, the subspace $\mathcal{S}_v$ has dimension two, and on this subspace the measurements $\{P, I - P\}$ and $\{Q, I - Q\}$ are the measurements in the orthonormal bases
    \begin{equation*}
        \ket{v}, \ket{v^\perp} \qquad\text{and}\qquad \ket{w} = \frac{1}{\sqrt{a}}\,Q\ket{v},\; \ket{w^\perp}, \qquad\text{where}\quad |\langle v | w\rangle|^2 = |\langle v^\perp | w^\perp\rangle|^2 = a.
    \end{equation*}
    Hence, after each measurement the state is one of these basis vectors, and the next measurement gives the same bit with probability $a$, regardless of the earlier bits. This proves our claim, and thus the number of agreements, that is, of indices $i$ with $c_i = c_{i-1}$, is distributed as $\Bin(r', a)$.

    Now, a general state of the witness register, together with the zero workspace, is a superposition $\sum_k \alpha_k\ket{v_k}$ of orthonormal eigenvectors $\ket{v_k}$ of this form with eigenvalues $a_k$. For $k \neq k'$, we have $\bra{v_k}Q\ket{v_{k'}} = \bra{v_k}PQP\ket{v_{k'}} = 0$, and so the subspaces $\mathcal{S}_{v_k}$ are mutually orthogonal. Since each of them is invariant under the measurements, the number of agreements is distributed as the mixture of the distributions $\Bin(r', a_k)$ with weights $|\alpha_k|^2$. Finally, all $a_k$ with $\alpha_k \neq 0$ are at most $1/3$ in the first statement and at least $\zeta$ in the second one, and so both statements follow from the monotonicity of binomial tails in the success probability.
\end{proof}

\begin{proof}[Proof of \cref{cl:amp-compile}]
    We compile each gate $G$ of the circuit separately, up to an error of $\varepsilon = 2^{-\lambda - 2}/\ell$. To this end, we first approximate $G$ by a circuit with complex gates, and we then make this circuit real by the real simulation, so that only the gates $H$ and $\Tof$ remain.

    Let $\mathsf{S} = \ketbra{0}{0} + i\ketbra{1}{1}$ be the phase gate. By the Solovay--Kitaev theorem (\cite{KSV02}), we can find in time $\poly(\lambda, \log \ell)$ a circuit $\widetilde{G}$ with gates from the set $\{H, \mathsf{S}, \mathsf{S}^\herm, \CNOT, \Tof\}$ that approximates $G$, up to a global phase, to within $\varepsilon$ in operator norm, on the constantly many wires of $G$ and a constant number of fresh zero wires.

    Now, we apply the real simulation of \cref{sec:amplify-steps} to the circuit $\widetilde{G}$, as in \cite{Aha03}, where the additional qubit is another fresh zero wire. The gates $H$, $\CNOT$ and $\Tof$ are real and do not change, and the gates $\mathsf{S}$ and $\mathsf{S}^\herm$ become a controlled-$J$ gate and a controlled-$J^\herm$ gate. Since $J = XZ$ and $J^\herm = ZX$, each of these two gates is a product of a $\CNOT$ gate and a $\CZ$ gate. Thus, all of the resulting gates can be written exactly in terms of $H$, $\Tof$ and wires that are fixed to $1$.

    We next bound the error. By \cref{cl:amp-real}, on the states $\ket{\varphi}$ and $\overline{\ket{\varphi}}$ of the additional qubit, the resulting real circuit acts as $\widetilde{G}$ and as its complex conjugate, respectively. Since $G$ is real, each of these two operators approximates $G$, up to a global phase, to within $\varepsilon$. Hence, the real circuit approximates to within $\varepsilon$ the tensor product of $G$ and a unitary on the additional qubit that multiplies $\ket{\varphi}$ and $\overline{\ket{\varphi}}$ by these phases, and this unitary does not affect the acceptance probability, since no other gate acts on this qubit. Thus, the errors of the at most $\ell$ gates add up to at most $2^{-\lambda - 2}$ in operator norm, which changes every acceptance probability by at most $2^{-\lambda - 1}$.

    Finally, we bring the circuit into the format of \cref{def:circuit}. We place the witness register first, we copy the output bit with a $\CNOT$ gate into a fresh zero wire, which we place last, and we add identity gates or unused wires before it until the numbers of gates and wires are equal. This does not change any acceptance probability.
\end{proof}

%% file: appendices/ntcf.tex
\section{Commitments and Oblivious State Preparation from Claw-Free Functions}\label{sec:ntcf}
In this section, we show that dual-mode noisy trapdoor claw-free functions imply dual-mode classical commitments to qubits (\cref{def:qcm}), and that the latter imply two-round oblivious state preparation (\cref{def:osp}). Our commitments follow the commitment that underlies the measurement protocol of \cite{FOCS:Mahadev18a}, which uses the noisy trapdoor claw-free functions of \cite{FOCS:BCMVV18} and is called a weak commitment to quantum states by \cite{STOC:GKNV25}, and they are closely related to the encrypted $\mathsf{CNOT}$ operation of \cite{FOCS:Mahadev18b}. In this commitment, the committed qubit selects the branch on which a function is evaluated in superposition, and the measured image is the commitment string. Then, in the binding mode, the image determines the branch, while in the hiding mode, the image has a preimage on both branches, and the relative phase of the two branches is preserved.

\begin{definition}[Dual-Mode Noisy Trapdoor Claw-Free Functions]\label{def:dtcf}
    A family of \emph{dual-mode noisy trapdoor claw-free functions} (NTCFs) consists of the following polynomial-time algorithms.
    \begin{itemize}
        \item $\NTCFGen(1^\kap, b)$: A classical probabilistic algorithm that takes the security parameter and a mode $b \in \zo$, where $b = 0$ is the \emph{injective} mode and $b = 1$ is the \emph{two-to-one} mode, and outputs a key $k$ and a trapdoor $\ftd$.
        \item $\NTCFChk(k, a, x, y)$: A classical deterministic algorithm that outputs a bit. If it outputs $1$, we say that $(a, x)$ is a \emph{preimage} of the image $y$ on the \emph{branch} $a \in \zo$.
        \item $\NTCFSamp(k)$: A quantum algorithm, the \emph{sampler}, that acts as an isometry on a control qubit. It leaves the standard basis value $a$ of the control qubit unchanged and adjoins two registers that hold a string $x$ and an image $y$, each of a fixed polynomial length.
        \item $\NTCFInv(\ftd, y)$: A classical deterministic algorithm, the \emph{inversion algorithm}, that takes the trapdoor and an image, and outputs a branch, a pair of strings or $\bot$, as specified below.
    \end{itemize}
    We require the following, where the two-to-one mode defines the \emph{correctness error} $\epscorr$ of the family.

    \paragraph{Injective Mode.} For every key pair $(k, \ftd)$ in the support of $\NTCFGen(1^\kap, 0)$ and every string $y$, there is at most one branch $a$ on which $y$ has a preimage, and $\NTCFInv(\ftd, y)$ outputs this branch, or $\bot$ if there is none.

    \paragraph{Two-to-One Mode.} There are distributions $\mathcal{D}_k$ on images with the following two properties. First, for every key pair $(k, \ftd)$ in the support of $\NTCFGen(1^\kap, 1)$ and every image $y$ in the support of $\mathcal{D}_k$, the inversion algorithm $\NTCFInv(\ftd, y)$ outputs a pair $(x_0, x_1)$ such that $(a, x_a)$ is a preimage of $y$ for each $a \in \zo$. Second, for every state $\sum_{a}\ket{a}\ket{\psi_a}$ of the control qubit and a reference system, if we sample $(k, \ftd) \samp \NTCFGen(1^\kap, 1)$, apply $\NTCFSamp(k)$ and measure the image $y$, then the joint state of $(k, \ftd, y)$ and the remaining registers is within trace distance $\epscorr(\kap)$ of the \emph{ideal state}, in which the key pair is sampled in the same way, the image is sampled as $y \samp \mathcal{D}_k$ independently of the input state, and the remaining registers are in the state
    \begin{equation*}
        \sum_{a \in \zo}\ket{a}\ket{x_a}\ket{\psi_a}, \qquad\text{where } (x_0, x_1) = \NTCFInv(\ftd, y).
    \end{equation*}

    \paragraph{Mode Hiding.} We say that the family is \emph{$(s, \varepsilon)$-mode hiding} if the keys of the two modes are $(s, \varepsilon)$-indistinguishable, that is, for every adversary $\adve$ of size at most $s(\kap)$,
    \begin{equation*}
        \left|\Pr_{(k, \ftd) \samp \NTCFGen(1^\kap, 0)}[\adve(k) = 1] - \Pr_{(k, \ftd) \samp \NTCFGen(1^\kap, 1)}[\adve(k) = 1]\right| \leq \varepsilon(\kap).
    \end{equation*}
\end{definition}
We note that in the injective mode, only the branch, and not the preimage, has to be unique. Further, the only computational requirement is mode hiding, which corresponds to the injective invariance of \cite{FOCS:Mahadev18a}, and we do not need the adaptive hardcore bit property of \cite{FOCS:BCMVV18}.

\begin{lemma}[Commitments from NTCFs]\label{lem:com-dtcf}
    Suppose that a family of dual-mode NTCFs has correctness error $\epscorr$ and is $(s, \varepsilon)$-mode hiding, where, for each $a \in \zo$, $s(\kap)$ is at least the size of a circuit that, given a key $k$, applies $\NTCFSamp(k)$ to the state $\ket{a}$, measures the string $x$ and the image $y$, and outputs $\NTCFChk(k, a, x, y)$. Then the commitment scheme that we construct from this family in \cref{sec:dtcf} is a dual-mode classical commitment scheme for qubits with correctness error $\epscorr + \varepsilon$ that is $(s, \varepsilon)$-mode hiding.
\end{lemma}

\begin{lemma}[OSP from Commitments]\label{lem:osp-com}
    Suppose that a dual-mode classical commitment scheme for qubits has correctness error $\epscorr$ and is $(s, \varepsilon)$-mode hiding. Then the scheme that we construct from it in \cref{sec:osp-com} is a two-round OSP scheme with correctness error $\epscorr$ that is $(s, \varepsilon)$-basis hiding.
\end{lemma}
We prove the two lemmas in \cref{sec:dtcf,sec:osp-com}, respectively. Since the two constructions do not depend on $s$ and $\varepsilon$, and since the proofs work for each $\kap$ separately, the conclusion of each lemma holds at every $\kap$ at which its hypotheses hold. Hence, since the circuit in the hypothesis of \cref{lem:com-dtcf} has polynomial size, both constructions preserve subexponential security (\cref{def:subexp}) and negligible correctness error. We use \cref{lem:com-dtcf} only for LWE with a superpolynomial modulus (\cref{cor:com-lwe}), since for a polynomial modulus (\cref{thm:poly-lwe}), we replace the two-to-one mode by paired images (\cref{sec:paired}) and apply only \cref{lem:osp-com}.

\subsection{Commitments from Claw-Free Functions}\label{sec:dtcf}
In this section, we prove \cref{lem:com-dtcf} with the following construction, in which the binding mode ($b = 0$) uses the injective mode and the hiding mode ($b = 1$) uses the two-to-one mode.

\begin{algobox}{$\ComGen(1^\kap, b)$}
\begin{enumerate}[leftmargin=*,itemsep=2pt]
    \item Sample $(k, \ftd) \samp \NTCFGen(1^\kap, b)$.
    \item Output the commitment key $\ck = k$ and the trapdoor $\td = (b, \ftd)$.
\end{enumerate}
\end{algobox}

\begin{algobox}{$\ComCommit(\ck, \rg{A})$}
\begin{enumerate}[leftmargin=*,itemsep=2pt]
    \item Apply $\NTCFSamp(k)$ with the control qubit $\rg{A}$, and measure the image to obtain $\cm$.
    \item Output $\cm$ and the residual register $\rg{R}$, which holds the control qubit and the string $x$.
\end{enumerate}
\end{algobox}

\begin{algobox}{$\OpenZ(\ck, \cm, \rg{R})$}
\noindent Measure $\rg{R}$ in the standard basis, and output the outcome $\opz = (a, x)$.
\end{algobox}

\begin{algobox}{$\ReadZ(\ck, \cm, \opz)$}
\noindent Output $a$ if $\opz = (a, x)$ for a bit $a$ and a string $x$ with $\NTCFChk(k, a, x, \cm) = 1$, and output $\bot$ otherwise.
\end{algobox}

\begin{algobox}{$\ComExt(\td, \cm)$}
\noindent Output $\NTCFInv(\ftd, \cm)$ if $b = 0$, and output $\bot$ if $b = 1$.
\end{algobox}

\begin{algobox}{$\OpenX(\ck, \cm, \rg{R})$}
\noindent Measure $\rg{R}$ in the Hadamard basis, and output the outcome $\opx = (d_0, d')$, where $d_0$ is the outcome of the control qubit and $d'$ is the outcome of the register that holds $x$.
\end{algobox}

\begin{algobox}{$\ReadX(\td, \cm, \opx)$}
\begin{enumerate}[leftmargin=*,itemsep=2pt]
    \item If $b = 0$, output $0$.
    \item Otherwise, compute $(x_0, x_1) = \NTCFInv(\ftd, \cm)$ and parse the opening as $\opx = (d_0, d')$. If $\NTCFInv$ does not output a pair of strings or if $\opx$ is malformed, output $0$.
    \item Output the bit $d_0 + d'\cdot(x_0 + x_1)$.
\end{enumerate}
\end{algobox}

\begin{proof}[Proof of \cref{lem:com-dtcf}]
    We verify the requirements of \cref{def:qcm} in turn, where the main step is correctness in the hiding mode, which follows from the ideal state of the two-to-one mode and which we transfer to the $Z$ opening in the binding mode by mode hiding.

    First, since the commitment key $\ck = k$ is the key of the NTCF family, mode hiding of the commitments is exactly mode hiding of the family. For perfect extraction, observe that $\ComExt$ outputs a value in $\{0, 1, \bot\}$ by its definition and the injective mode. Now, consider a key pair of the binding mode and strings $\cm$ and $\opz$ with $\ReadZ(\ck, \cm, \opz) \neq \bot$. Then $\opz = (a, x)$ for a preimage $(a, x)$ of $\cm$ on the branch $a$, and so, by the injective mode, $a$ is the unique such branch and $\ComExt(\td, \cm) = \NTCFInv(\ftd, \cm) = a = \ReadZ(\ck, \cm, \opz)$.

    Next, for correctness in the hiding mode, note that the openings and their readings act on the joint state of $(k, \ftd, \cm)$ and the residual register $\rg{R}$. Hence, by the two-to-one mode, it suffices to consider the ideal state, at a cost of $\epscorr$ in the probability that the opening is read correctly. On the input $\ket{a}$, the residual register is then in the state $\ket{a}\ket{x_a}$, and since $(a, x_a)$ is a preimage of $\cm$, the $Z$ opening is read as $a$. On the input $H\ket{a}$, the residual register is in the state $\frac{1}{\sqrt{2}}(\ket{0}\ket{x_0} + (-1)^a\ket{1}\ket{x_1})$, and so the amplitude of a Hadamard basis outcome $(d_0, d')$ is proportional to
    \begin{equation*}
        (-1)^{d'\cdot x_0} + (-1)^{a + d_0 + d'\cdot x_1},
    \end{equation*}
    which is nonzero only if $d_0 + d'\cdot(x_0 + x_1) = a$. Since $\ReadX$ uses the same pair $(x_0, x_1) = \NTCFInv(\ftd, \cm)$, the $X$ opening is read as $a$.

    Finally, for correctness of the $Z$ opening in the binding mode, fix $a \in \zo$, and let $\adve_a$ be the circuit of size at most $s(\kap)$ in the hypothesis of \cref{lem:com-dtcf}. Since the sampler leaves the control value $a$ unchanged, the image $y$ that $\adve_a$ measures is a commitment $\cm = y$ to $\ket{a}$ under the key $\ck = k$, and the pair $\opz = (a, x)$ is its $Z$ opening. Hence, $\adve_a$ outputs $1$ if and only if $\ReadZ(\ck, \cm, \opz) = a$. Now, by the correctness in the hiding mode, $\adve_a$ outputs $1$ with probability at least $1 - \epscorr$ on a key of the two-to-one mode, and hence, by mode hiding, it outputs $1$ with probability at least $1 - \epscorr - \varepsilon$ on a key of the injective mode, as required.
\end{proof}

\subsection{Oblivious State Preparation from Commitments}\label{sec:osp-com}
In this section, we prove \cref{lem:osp-com}. Intuitively, the mode of the commitment key is a hidden choice of the basis in which the sender can read the committed qubit. Thus, the receiver commits to one half of a Bell pair and keeps the other half as its qubit, and from the reply, the sender decodes the outcome of measuring this qubit in the hidden basis.

\begin{algobox}{$\OSPSen(1^\kap, b)$}
\begin{enumerate}[leftmargin=*,itemsep=2pt]
    \item Sample $(\ck, \td) \samp \ComGen(1^\kap, b)$.
    \item Output the sender message $\msgS = \ck$ and the secret state $\stS = (b, \td)$.
\end{enumerate}
\end{algobox}

\begin{algobox}{$\OSPRec(\ck)$}
\begin{enumerate}[leftmargin=*,itemsep=2pt]
    \item Run the Bell commitment $(\cm, \rg{Q}, \rg{R}) \samp \ComBell(\ck)$ of \cref{sec:qcm}, which commits to one half of a Bell pair and leaves the other half $\rg{Q}$ untouched.
    \item Run $\opx \samp \OpenX(\ck, \cm, \rg{R})$.
    \item Output the qubit register $\rg{O} = \rg{Q}$ and the reply $\msgR = (\cm, \opx)$.
\end{enumerate}
\end{algobox}

\begin{algobox}{$\OSPDec(\stS, \msgR)$}
\begin{enumerate}[leftmargin=*,itemsep=2pt]
    \item Parse the reply as $\msgR = (\cm, \opx)$. If this fails, output $0$.
    \item If $b = 0$, output $\ComExt(\td, \cm)$, or $0$ if this value is $\bot$.
    \item If $b = 1$, output $\ReadX(\td, \cm, \opx)$.
\end{enumerate}
\end{algobox}

\begin{proof}[Proof of \cref{lem:osp-com}]
    Basis hiding is exactly mode hiding, since the sender message $\msgS = \ck$ is the commitment key. For correctness, recall from \cref{def:osp} that a measurement of the qubit register $\rg{O} = \rg{Q}$ in the basis $b$ has to give the decoded bit $s = \OSPDec(\stS, \msgR)$ except with probability $\epscorr$. To show this, we use \cref{lem:bell-open}, which says that, for a key pair sampled by $\ComGen(1^\kap, b)$, the reading of an opening of a Bell commitment disagrees with the outcome of measuring $\rg{Q}$ in the same basis with probability at most $\epscorr$, where the $X$ basis requires the hiding mode.

    For $b = 1$, the key pair is of the hiding mode, and the decoded bit is the reading $s = \ReadX(\td, \cm, \opx)$ of the $X$ opening of the Bell commitment. Hence, by \cref{lem:bell-open} for the $X$ basis, the Hadamard basis measurement of $\rg{Q}$ gives $s$ except with probability $\epscorr$.

    For $b = 0$, the key pair is of the binding mode, and the decoded bit $s$ is determined by $\ComExt(\td, \cm)$ and does not depend on the opening $\opx$. Hence, the probability that the standard basis measurement of $\rg{Q}$ gives $s$ does not change if the receiver performs a $Z$ opening $\opz \samp \OpenZ(\ck, \cm, \rg{R})$ instead of the $X$ opening, since both act only on $\rg{R}$. Now, let $q$ be the standard basis outcome of $\rg{Q}$. By \cref{lem:bell-open} for the $Z$ basis, we have $\ReadZ(\ck, \cm, \opz) = q$ except with probability $\epscorr$. Whenever this holds, the reading is not $\bot$, and so perfect extraction gives $q = \ComExt(\td, \cm) = s$, as required.
\end{proof}

%% file: appendices/lwe.tex
\section{Instantiation from Learning with Errors}\label{sec:lwe}
In this section, we construct dual-mode classical commitments to qubits (\cref{def:qcm}), and hence two-round oblivious state preparation (\cref{def:osp}), from the learning with errors (LWE) problem (\cite{STOC:Regev05}) with a polynomial modulus.

\paragraph{The LWE Assumption.} As usual for lattice problems, the symbols $n$, $m$ and $q$ denote LWE parameters throughout this section. Let $n = \max\{\kap, n_{\min}\}$ for a constant $n_{\min}$ that we fix in \cref{sec:lwe-keys}, so that $n = \kap$ for all sufficiently large $\kap$, and let $q = 2^{\ell}$ be the modulus. We set
\begin{equation*}
    m_0 = (n + 1)\ell + 4n, \qquad h = n\ell, \qquad m = m_0 + h + 1,
\end{equation*}
where $h$ is the number of rows of the gadget matrix of our trapdoor (\cref{sec:lwe-keys}), the additional row of the key encodes the branch in the injective mode, and $m_0$ is large enough for the leftover hashing argument of \cref{clm:keys}. The decisional LWE problem with $m$ samples is to distinguish $(A, As + e)$ from $(A, u)$, where $A \in \Z_q^{m\times n}$, $s \in \Z_q^n$ and $u \in \Z_q^m$ are uniformly random, and the entries of $e$ are sampled independently from the discrete Gaussian distribution of width $n^2$, that is, with probability proportional to $\exp(-\pi z^2/n^4)$ for $z \in \Z$. We say that LWE with these parameters is \emph{subexponentially hard} if the two distributions are subexponentially indistinguishable in the sense of \cref{def:subexp}. Note that LWE with a power-of-two modulus, such as $q = 2^{\ell}$, is as hard as worst-case lattice problems (\cite{STOC:BLPRS13}).

\begin{theorem}[Commitments and OSP from LWE with a Polynomial Modulus]\label{thm:poly-lwe}
    Assume the subexponential hardness of decisional LWE with $\ell = \ceil{10\log n}$. Then there are a subexponentially secure dual-mode classical commitment scheme for qubits and a subexponentially secure two-round OSP scheme, both with correctness error at most $4^{-\kap}$. Moreover, there is a classical polynomial-time algorithm, which we call the \emph{classical sampler}, such that the following hold for every key pair $(\ck, \td)$ of the hiding mode of the commitment scheme.
    \begin{enumerate}
        \item For each $a \in \zo$, the $Z$ opening of an honest commitment to $\ket{a}$ is read as $a$ with certainty.
        \item Given $\ck$, the classical sampler samples from exactly the distribution of the commitment string $\cm$ of the Bell commitment $\ComBell(\ck)$ (\cref{sec:qcm}).
        \item Let $q_0$ be the outcome of a standard basis measurement of the register $\rg{Q}$ that $\ComBell(\ck)$ leaves untouched, and let $U_1$ be an independent uniformly random bit. Then the pairs $(\cm, q_0)$ and $(\cm, U_1)$ are within statistical distance $4^{-\kap}$.
    \end{enumerate}
\end{theorem}
By \cref{lem:bell-open}, the first property implies that the reading of the honest $Z$ opening of a Bell commitment equals $q_0$ with certainty, and so the three properties say that the commitments hide the standard basis outcome in the sense of \cref{def:proof-mask}, with $\nu = 4^{-\kap}$, which we use in \cref{sec:proof-sim}. For completeness, we also state the simpler result for a superpolynomial modulus, where the function family that we construct is already a family of dual-mode NTCFs (\cref{def:dtcf}), so that \cref{lem:com-dtcf} applies directly.

\begin{corollary}[Commitments from LWE with a Superpolynomial Modulus]\label{cor:com-lwe}
    Assume the subexponential hardness of decisional LWE with $\ell = \ceil{\log^2 n}$. Then there is a subexponentially secure dual-mode classical commitment scheme for qubits with negligible correctness error.
\end{corollary}

\paragraph{Overview of the Proof.} The two-to-one mode of dual-mode NTCFs asks for a nearly exact superposition of the two preimages of an image. With a polynomial modulus, however, the noise of an image can exceed the LWE error only by a polynomial factor, and so a sampled image fails to have equal weight on the two branches with an inverse polynomial probability, rather than a negligible one. We overcome this with \emph{parity sharing}: The committed bit is the parity of several shares, each share is committed separately, and the phase of the committed qubit can be read as soon as the image of a single share has equal weight on the two branches.\footnote{The work of \cite{C:BarKhu25} uses the amplification technique of \cite{C:GupVai24} to obtain OSP with a polynomial modulus-to-noise ratio. Our commitments additionally need perfect extraction on arbitrary commitment strings, and parity sharing preserves it, since the extraction works share by share.} Concretely, in \cref{sec:paired}, we define function families with paired images and show that parity sharing turns them into dual-mode commitments (\cref{lem:paired}). Then, in \cref{sec:lwe-keys}, we construct such a family from LWE, and in \cref{sec:lwe-proofs}, we analyze it and prove \cref{thm:poly-lwe,cor:com-lwe}.

\subsection{Commitments from Paired Images}\label{sec:paired}
In this section, we define function families with paired images, and we show that parity sharing turns them into dual-mode classical commitments to qubits (\cref{lem:paired}).

\paragraph{Function Families with Paired Images.} We consider function families with the syntax, the injective mode and the mode hiding of dual-mode NTCFs (\cref{def:dtcf}). In place of the two-to-one mode, we require that for every key $k$ of either mode and each branch $a \in \zo$, the sampler $\NTCFSamp(k)$ maps a control qubit in the state $\ket{a}$ to a state
\begin{equation}\label{eq:paired-sampler}
    \ket{a}\otimes\sum_{y}\alpha_{a, y}\ket{x_{a, y}}\ket{y},
\end{equation}
where $(a, x_{a, y})$ is a preimage of $y$ whenever $\alpha_{a, y} \neq 0$. That is, the sampler always outputs a valid preimage, and it outputs at most one preimage of every image on each branch.

\begin{definition}[Paired Images]\label{def:paired}
    Let $\beta = \beta(\kap) \in (0, 1]$. A function family as above, with a sampler as in \cref{eq:paired-sampler}, has \emph{$\beta$-paired images} if for every key pair $(k, \ftd)$ of the two-to-one mode there is a set $P_k$ of \emph{paired images} such that $\NTCFInv(\ftd, y)$ outputs the two preimages $(x_{0, y}, x_{1, y})$ if $y \in P_k$ and $\bot$ otherwise, and such that
    \begin{equation*}
        \alpha_{0, y} = \alpha_{1, y} \neq 0 \;\text{ for all } y \in P_k \qquad\text{and}\qquad \sum_{y \in P_k}|\alpha_{a, y}|^2 \geq \beta \;\text{ for each } a \in \zo.
    \end{equation*}
\end{definition}

\paragraph{Parity Sharing.} Given such a family, the \emph{commitments with $r$ shares} split the committed qubit into $r$ shares whose parity is the committed bit, and they commit to each share separately, using a single key $k$ of the family for all $r$ shares. As in \cref{sec:dtcf}, the binding mode ($b = 0$) uses the injective mode of the family and the hiding mode ($b = 1$) uses the two-to-one mode.

\begin{algobox}{$\ComGen(1^\kap, b)$}
\noindent Sample $(k, \ftd) \samp \NTCFGen(1^\kap, b)$, and output $\ck = k$ and $\td = (b, \ftd)$.
\end{algobox}

\begin{algobox}{$\ComCommit(\ck, \rg{A})$}
\begin{enumerate}[leftmargin=*,itemsep=2pt]
    \item Prepare $r - 1$ qubits in the state $\ket{+}$ and add their parity into $\rg{A}$, which maps $\ket{a}$ to the uniform superposition of all $\ket{a_1, \dots, a_r}$ with $a_1 + \cdots + a_r = a$.
    \item Apply $\NTCFSamp(k)$ to each of the $r$ share qubits, and measure the $r$ images to obtain $\cm = (y_1, \dots, y_r)$.
    \item Output $\cm$ and the residual register $\rg{R}$, which consists of the share qubits and the registers that hold the strings $x_i$.
\end{enumerate}
\end{algobox}

\begin{algobox}{$\OpenZ(\ck, \cm, \rg{R})$}
\noindent Measure $\rg{R}$ in the standard basis, and output the outcome $\opz = ((a_i, x_i))_{i \in [r]}$.
\end{algobox}

\begin{algobox}{$\OpenX(\ck, \cm, \rg{R})$}
\noindent Measure $\rg{R}$ in the Hadamard basis, and output the outcome $\opx = ((d_{i, 0}, d_i'))_{i \in [r]}$, where $d_{i, 0}$ and $d_i'$ come from the $i$-th share qubit and the register of $x_i$.
\end{algobox}

\begin{algobox}{$\ReadZ(\ck, \cm, \opz)$}
\noindent Output $\bot$ if $\NTCFChk(k, a_i, x_i, y_i) = 0$ for some $i \in [r]$, and output $a_1 + \cdots + a_r$ otherwise.
\end{algobox}

\begin{algobox}{$\ComExt(\td, \cm)$}
\noindent Output $\bot$ if $b = 1$. Otherwise, compute the branch $a_i = \NTCFInv(\ftd, y_i)$ for each $i \in [r]$, and output $a_1 + \cdots + a_r$, or $\bot$ if some inversion fails.
\end{algobox}

\begin{algobox}{$\ReadX(\td, \cm, \opx)$}
\noindent Output $0$ if $b = 0$. Otherwise, find the least $i$ such that $\NTCFInv(\ftd, y_i)$ outputs a pair $(x_0, x_1)$, and output $d_{i, 0} + d_i'\cdot(x_0 + x_1)$, or $0$ if there is no such $i$.
\end{algobox}
Note that, by \cref{def:paired}, in the hiding mode the index $i$ that $\ReadX$ finds is the least index with $y_i \in P_k$, and the pair that it uses is $(x_{0, y_i}, x_{1, y_i})$.

\begin{lemma}[Commitments from Paired Images]\label{lem:paired}
    Suppose that a function family has $\beta$-paired images and is $(s, \varepsilon)$-mode hiding, and let $r \geq 1$ be a polynomial. Then the commitments with $r$ shares for this family form a dual-mode classical commitment scheme for qubits (\cref{def:qcm}) with correctness error $(1 - \beta)^r$ that is $(s, \varepsilon)$-mode hiding. More precisely, for each $a \in \zo$, the $Z$ opening of an honest commitment to $\ket{a}$ is read as $a$ with certainty in either mode, and for every key pair of the hiding mode, the $X$ opening of an honest commitment to $H\ket{a}$ is read as $a$ except with probability $(1 - \beta)^r$.
\end{lemma}

In the proof of \cref{lem:paired}, we say that a commitment string $\cm = (y_1, \dots, y_r)$ is \emph{good} if at least one of its images $y_i$ is paired, that is, $y_i \in P_k$, and we use the following bound.
\begin{claim}[Good Commitment Strings]\label{clm:good-tuple}
    For a function family with $\beta$-paired images, every key pair of the hiding mode and every input state, the commitment string $\cm$ of an honest commitment with $r$ shares is good except with probability $(1 - \beta)^r$.
\end{claim}
\begin{proof}
    Since each sampler leaves the standard basis value of its control qubit unchanged, a standard basis measurement of the share qubits commutes with the samplers, and so the distribution of $\cm$ does not change if the share qubits are measured before the samplers are applied. For every value of the shares, the images are then independent, and each of them is paired with probability at least $\beta$ by \cref{def:paired}.
\end{proof}

\begin{proof}[Proof of \cref{lem:paired}]
    We verify the requirements of \cref{def:qcm} in turn. All of them except the correctness of the $X$ opening are immediate, and for the latter, we show that the bit $a$ of a commitment to $H\ket{a}$ can be read from the first share whose image is paired, which exists except with probability $(1 - \beta)^r$ by \cref{clm:good-tuple}.

    First, since the commitment key $\ck = k$ is a single key of the family, mode hiding of the commitments is exactly mode hiding of the family. Next, in either mode, since the sampler always outputs a valid preimage, a $Z$ opening of an honest commitment to $\ket{a}$ consists of preimages of the images $y_i$ on the branches $a_i$, and so it is never rejected and its reading is the parity $a_1 + \cdots + a_r = a$ of the shares. Finally, for perfect extraction, consider a key pair of the binding mode and strings $\cm$ and $\opz$ with $\ReadZ(\ck, \cm, \opz) \neq \bot$. Then each $(a_i, x_i)$ is a preimage of $y_i$ on the branch $a_i$, and so, by the injective mode, $\NTCFInv(\ftd, y_i) = a_i$ for each $i$, which gives $\ComExt(\td, \cm) = a_1 + \cdots + a_r = \ReadZ(\ck, \cm, \opz)$.

    It remains to analyze the $X$ opening for a key pair of the hiding mode. Consider the input $H\ket{a}$ and a good commitment string $\cm$, and let $i$ be the least index with $y_i \in P_k$. After the commitment, the residual register is in the state
    \begin{equation*}
        \ket{\psi_{\cm}} \propto \sum_{a_1, \dots, a_r \in \zo}(-1)^{a\cdot(a_1 + \cdots + a_r)}\Big(\prod_{j}\alpha_{a_j, y_j}\Big)\bigotimes_{j}\ket{a_j}\ket{x_{a_j, y_j}}.
    \end{equation*}
    Let $\Delta$ be the string that is $(1, x_{0, y_i} + x_{1, y_i})$ on the registers of the $i$-th share and zero elsewhere. Observe that the operator $X^\Delta$ flips the $i$-th share and exchanges the two preimages of $y_i$. Since $\alpha_{0, y_i} = \alpha_{1, y_i}$, this maps each term of the sum to the term in which $a_i$ is flipped, up to the sign $(-1)^a$, and thus $X^\Delta\ket{\psi_{\cm}} = (-1)^a\ket{\psi_{\cm}}$. Now, conjugating by Hadamard gates turns $X^\Delta$ into $Z^\Delta$, and so every outcome $d$ of the Hadamard basis measurement satisfies $(-1)^{d\cdot\Delta} = (-1)^a$, that is, $d\cdot\Delta = a$, which is exactly the statement that $\ReadX$ outputs $a$. Together with \cref{clm:good-tuple}, this completes the proof.
\end{proof}

\subsection{The Function Family from LWE}\label{sec:lwe-keys}
In this section, we construct our function family from LWE. The idea is to sample the noise of each image uniformly from a \emph{box}. Then the images of the two branches are two translates of the box that differ by an LWE error, and every point in the intersection has the same amplitude on both branches. Further, a trapdoor in the style of Micciancio and Peikert (\cite{EC:MicPei12}) recognizes the intersection, and it gives the extraction for every key of the injective mode.

\paragraph{The Noise and the Box.} We sample each entry of the LWE error from the discrete Gaussian distribution of width $n^2$ truncated to $[-e_{\max}, e_{\max}]$ for $e_{\max} = n^4$, and since its probabilities are not dyadic, we in fact use an efficiently samplable distribution on $[-e_{\max}, e_{\max}]$ within statistical distance $2^{-n}$ of it. Since the truncation changes each entry by only $2^{-\Omega(n^4)}$ in statistical distance, the error vector changes by at most $m(2^{-n} + 2^{-\Omega(n^4)}) = 2^{-\Omega(n)}$. The box is $\{0, \dots, \Xi - 1\}^m$, where the side length $\Xi$ is a power of two, so that, as for $\Z_q^n$, the uniform superposition over the box can be prepared exactly. For the polynomial modulus, with $\ell = \ceil{10\log n}$, we let $\Xi$ be the least power of two with $\Xi \geq 4m\,e_{\max}$, and for the superpolynomial modulus, with $\ell = \ceil{\log^2 n}$, we let $\Xi = 2^{\floor{\ell/2}}$. In both cases, the box is small enough for the inversion below, that is, there is a constant $n_{\min}$ such that for all $n \geq n_{\min}$,
\begin{equation}\label{eq:box-small}
    (m_0 + 1)\cdot\Xi < q/8.
\end{equation}
Indeed, in the first case, we have $\Xi < 8m\,e_{\max}$ and $m = O(n\log n)$, so that $(m_0 + 1)\Xi = O(n^6\log^2 n)$, while $q \geq n^{10}$, and in the second case, we have $m_0 + 1 = O(n\log^2 n)$, while $q/(8\Xi) \geq 2^{\ell/2 - 3}$ is superpolynomial in $n$. We fix such a constant $n_{\min}$, so that \cref{eq:box-small} holds for every $n = \max\{\kap, n_{\min}\}$.

\paragraph{Key Generation.} The gadget matrix $G \in \Z_q^{h\times n}$ consists of the $\ell$ blocks $I_n, 2I_n, \dots, 2^{\ell - 1}I_n$, stacked on top of each other, and a key is a pair $k = (A, u)$ with $A \in \Z_q^{m\times n}$ and $u \in \Z_q^m$.
\begin{algobox}{$\NTCFGen(1^\kap, b)$}
\begin{enumerate}[leftmargin=*,itemsep=2pt]
    \item Sample a uniformly random binary matrix $R \samp \zo^{(h + 1)\times m_0}$.
    \item If $b = 1$ (two-to-one mode): Sample uniformly random $A_0 \samp \Z_q^{m_0\times n}$ and $s \samp \Z_q^n$, sample an error vector $e \in \Z^m$ as above, and let
    \begin{equation*}
        A = \begin{pmatrix} A_0 \\ RA_0 + \begin{pmatrix} G \\ 0 \end{pmatrix} \end{pmatrix} \qquad\text{and}\qquad u = As + e.
    \end{equation*}
    \item If $b = 0$ (injective mode): Sample $M_0 \samp \Z_q^{m_0\times(n + 1)}$, and let
    \begin{equation*}
        \big(A \mid u\big) = \begin{pmatrix} M_0 \\ RM_0 + \begin{pmatrix} G & 0 \\ 0 & q/2 \end{pmatrix} \end{pmatrix}.
    \end{equation*}
    \item Output the key $k = (A, u)$ and the trapdoor $\ftd = (R, k, b)$.
\end{enumerate}
\end{algobox}

\paragraph{The Sampler and the Check.} A preimage on the branch $a$ is a pair $(x, v)$ with $x \in \Z_q^n$ and $v \in \{0, \dots, \Xi - 1\}^m$, and its image is
\begin{equation}\label{eq:image-box}
    y = Ax + v + a\cdot u \pmod q.
\end{equation}
The pair $(x, v)$, with each entry written in binary, serves as the preimage string of \cref{def:dtcf}, and so the sum $x_0 + x_1$ in $\ReadX$ (\cref{sec:paired}) is the bitwise sum of two such strings.
\begin{algobox}{$\NTCFSamp(k)$}
\noindent On a control qubit with standard basis value $a$, prepare the uniform superposition over all pairs $(x, v)$, and compute the image $Ax + v + a\cdot u$ into a new register.
\end{algobox}

\begin{algobox}{$\NTCFChk(k, a, (x, v), y)$}
\noindent Output $1$ if $(x, v)$ is in the domain and \cref{eq:image-box} holds, and output $0$ otherwise.
\end{algobox}

\paragraph{Inversion.} For a vector $z \in \Z_q^m$, we write $z_{\mathsf{top}}$ for its first $m_0$ coordinates and $z_{\mathsf{bot}}$ for its last $h + 1$ coordinates. We first define the inversion on a fixed branch $a$, where, for an image of $(x, v)$, the vector $z'$ below is a noisy copy of $(Gx, 0)$.
\begin{algobox}{$\mathsf{Inv}_a(\ftd, y)$}
\begin{enumerate}[leftmargin=*,itemsep=2pt]
    \item Let $z = y - a\cdot u$, and compute $z' = z_{\mathsf{bot}} - Rz_{\mathsf{top}}$.
    \item Recover the bits of the entries of $x$ from the least significant to the most significant: For $i = 0, \dots, \ell - 1$, the block $2^{\ell - 1 - i}I_n$ of $G$ determines the coefficients of $2^i$ in the entries of $x$, after the contribution of the lower bits is subtracted, by rounding to the nearest of $0$ and $q/2$. Output $\bot$ if some value is not within $q/8$ of $0$ or $q/2$.
    \item Let $v = z - Ax$. Output $(x, v)$ if $v \in \{0, \dots, \Xi - 1\}^m$, and $\bot$ otherwise.
\end{enumerate}
\end{algobox}
The inversion algorithm $\NTCFInv$ then depends on the mode $b$ in the trapdoor $\ftd = (R, k, b)$.
\begin{algobox}{$\NTCFInv(\ftd, y)$}
\begin{enumerate}[leftmargin=*,itemsep=2pt]
    \item If $b = 1$ (two-to-one mode): Output $(\mathsf{Inv}_0(\ftd, y), \mathsf{Inv}_1(\ftd, y))$ if both inversions succeed, and $\bot$ otherwise.
    \item If $b = 0$ (injective mode): If the last coordinate of $y_{\mathsf{bot}} - Ry_{\mathsf{top}}$ is within $q/8$ of $a\cdot q/2$ for a bit $a$, which is then unique, and $\mathsf{Inv}_a(\ftd, y) \neq \bot$, output $a$. Otherwise, output $\bot$.
\end{enumerate}
\end{algobox}
For a key pair $(k, \ftd)$ of the two-to-one mode, we let $P_k$ be the set of all images $y$ such that $\NTCFInv(\ftd, y) \neq \bot$.

\begin{claim}[Correctness of the Inversion]\label{clm:inversion}
    For every key pair, every branch $a$ and every $y$, the algorithm $\mathsf{Inv}_a(\ftd, y)$ outputs the unique preimage of $y$ on the branch $a$ if there is one, and $\bot$ otherwise. Consequently, the keys of the injective mode satisfy the injective mode of \cref{def:dtcf}, and for the keys of the two-to-one mode, $P_k$ is the set of images that have a preimage on both branches.
\end{claim}
\begin{proof}
    Suppose that $y$ is the image of $(x, v)$ on the branch $a$. Then $z = Ax + v$, and by the form of $A$ we have $z' = (Gx, 0) + \tilde{v}$ for the vector $\tilde{v} = v_{\mathsf{bot}} - Rv_{\mathsf{top}}$, whose entries are at most $(m_0 + 1)(\Xi - 1) < q/8$ in absolute value by \cref{eq:box-small}. Hence, the rounding recovers every bit of $x$ correctly, and then the algorithm recovers $v$, so that, in particular, the preimage is unique. Conversely, the final check ensures that every output of the algorithm is a preimage. Finally, in the injective mode, the last coordinate of $y_{\mathsf{bot}} - Ry_{\mathsf{top}}$ for an image $y$ on the branch $a$ is $a\cdot q/2$ plus an entry of $\tilde{v}$, and so it is within $q/8$ of $a\cdot q/2$. Since no value is within $q/8$ of both $0$ and $q/2$, no image has preimages on both branches, and by the first statement, $\NTCFInv(\ftd, y)$ outputs the branch of $y$, or $\bot$ if $y$ has no preimage.
\end{proof}

\subsection{Analysis and Proofs of the Instantiations}\label{sec:lwe-proofs}
In this section, we analyze the function family of \cref{sec:lwe-keys} and prove \cref{thm:poly-lwe,cor:com-lwe}.

\begin{claim}[Overlap of the Two Branches]\label{clm:overlap}
    For every key of the two-to-one mode and each branch $a$, the image of a uniformly random preimage on the branch $a$ is paired except with probability $m\,e_{\max}/\Xi$. Moreover, the amplitude $\alpha_{a, y}$ of every image $y$ that has a preimage on the branch $a$ is $(q^n\Xi^m)^{-1/2}$.
\end{claim}
\begin{proof}
    Since $u = As + e$, the image $y = Ax + v + a\cdot u$ of $(x, v)$ on the branch $a$ is also the image of $(x + (2a - 1)s,\; v + (2a - 1)e)$ on the other branch, provided that $v + (2a - 1)e$ is in the box. Since the entries of $e$ are at most $e_{\max}$ in absolute value, for each coordinate at most $e_{\max}$ of the $\Xi$ values of $v$ leave the box, and so, by a union bound over the $m$ coordinates, $y$ has a preimage on both branches, which by \cref{clm:inversion} means that it is paired, except with probability $m\,e_{\max}/\Xi$. Further, the second statement holds since the sampler prepares a uniform superposition over the $q^n\Xi^m$ preimages and every image has at most one preimage on each branch (\cref{clm:inversion}).
\end{proof}

\begin{claim}[Distribution of the Keys]\label{clm:keys}
    In the two-to-one mode, the key $(A, u)$ is within statistical distance $2^{-\Omega(n)}$ of an LWE sample $(A, As + e)$ with a uniformly random $A$. In the injective mode, the key is within statistical distance $2^{-\Omega(n)}$ of a uniformly random pair $(A, u)$.
\end{claim}
\begin{proof}
    Recall that the error vector of the key generation is within statistical distance $2^{-\Omega(n)}$ of an error vector $e$ of the LWE problem, and so it suffices to prove the first statement for the latter. Both statements then follow from the fact that for a uniformly random matrix $M$ with $m_0$ rows and $c \leq n + 1$ columns over $\Z_q$, the matrix $RM$ is statistically close to uniform given $M$. We show this one row of $R$ at a time, by a standard leftover hashing argument. For two distinct binary row vectors $\rho \neq \rho'$, the difference $\rho - \rho'$ has an entry that is a unit in $\Z_q$, and thus $\Pr_M[\rho M = \rho'M] = q^{-c}$. Hence, for a uniformly random binary row $\rho$, the collision probability of $\rho M$ exceeds $q^{-c}$ by at most $2^{-m_0}$ on average over $M$, and so, by the Cauchy--Schwarz inequality and the concavity of the square root, the statistical distance of $\rho M$ from uniform given $M$ is at most $\frac{1}{2}\sqrt{q^c/2^{m_0}}$. Summing over the $h + 1$ rows of $R$, the total distance is at most
    \begin{equation*}
        \frac{1}{2}(h + 1)\sqrt{\frac{q^{n + 1}}{2^{m_0}}} = \frac{1}{2}(h + 1)\sqrt{2^{(n + 1)\ell - m_0}} = \frac{1}{2}(h + 1)\,2^{-2n}
    \end{equation*}
    by our choice $m_0 = (n + 1)\ell + 4n$, and this is $2^{-\Omega(n)}$ since $h = n\ell$ is polynomial in $n$.
\end{proof}

\begin{claim}[Classical Sampling of Bell Commitments]\label{clm:bell-classical}
    Let $(\ck, \td)$ be a key pair of the hiding mode of the commitments with $r$ shares for the family of \cref{sec:lwe-keys}, where $\ck = (A, u)$, and let $q_0$ be the standard basis outcome of the register $\rg{Q}$ of a Bell commitment $(\cm, \rg{Q}, \rg{R}) \samp \ComBell(\ck)$. Then $(\cm, q_0)$ has exactly the distribution of $\big((y_1, \dots, y_r),\, a_1 + \cdots + a_r\big)$, where, independently for each $i \in [r]$, the bit $a_i$ and the pair $(x, v)$ are uniformly random and $y_i = Ax + v + a_i\cdot u$.
\end{claim}
\begin{proof}
    Since the commitment does not act on $\rg{Q}$ and the samplers leave the standard basis values of the shares unchanged, we may measure $\rg{Q}$ before the commitment and the $r$ shares before the samplers are applied, both in the standard basis. Then the shares $a_1, \dots, a_r$ are independent uniformly random bits, and the outcome $q_0$ of $\rg{Q}$ is their parity. Finally, since the sampler prepares the uniform superposition over all pairs $(x, v)$, the image $y_i$ of the $i$-th share is the image of a uniformly random pair on the branch $a_i$, independently for each $i$.
\end{proof}

\begin{proof}[Proof of \cref{thm:poly-lwe}]
    We show that the family of \cref{sec:lwe-keys} has $\frac{3}{4}$-paired images and is subexponentially mode hiding, so that \cref{lem:paired} with $r = n$ shares and \cref{lem:osp-com} give the two schemes and the first property, and we derive the other two properties from \cref{clm:bell-classical}.

    First, by \cref{clm:inversion}, the family has the injective mode of \cref{def:dtcf} and a sampler of the form \cref{eq:paired-sampler}, and $\NTCFInv$ outputs the two preimages exactly on the set $P_k$ of images with a preimage on both branches. Further, by \cref{clm:overlap} and our choice $\Xi \geq 4m\,e_{\max}$, the two amplitudes of every $y \in P_k$ are equal and nonzero, and each branch puts weight at least $1 - m\,e_{\max}/\Xi \geq \frac{3}{4}$ on $P_k$.

    Next, by \cref{clm:keys}, a distinguisher for the two modes yields a distinguisher for decisional LWE with polynomial overhead and an additive loss of $2^{-\Omega(n)}$ in the advantage, and hence the subexponential hardness of LWE implies that the family is subexponentially mode hiding. Now, the commitments with $n$ shares do not depend on the bounds on the adversaries in \cref{lem:paired}, and the proof of this lemma works for each $\kap$ separately. Hence, \cref{lem:paired} with $r = n$ gives a subexponentially secure commitment scheme in which the $Z$ opening of a commitment to $\ket{a}$ is read as $a$ with certainty, which is the first property, and the $X$ opening fails with probability at most $4^{-n} \leq 4^{-\kap}$ for every key pair of the hiding mode. In particular, its correctness error is at most $4^{-\kap}$, and \cref{lem:osp-com}, applied in the same way, turns it into a subexponentially secure two-round OSP scheme with the same correctness error.

    For the second property, we let the classical sampler, given $\ck = (A, u)$, sample the bits $a_i$ and the pairs $(x, v)$ as in \cref{clm:bell-classical} and output $(y_1, \dots, y_r)$, which by this claim has exactly the distribution of $\cm$. For the third property, we may thus assume that $\cm$ and $q_0$ are sampled as in \cref{clm:bell-classical}. Recall that $\cm$ is good if some $y_i$ is paired (\cref{clm:good-tuple}), and for a good $\cm$, let $i$ be the least index with $y_i \in P_k$, which is determined by $\cm$. By \cref{clm:inversion}, the image $y_i$ has exactly one preimage on each branch, and since the pair $(x, v)$ is uniformly random for either value of the share $a_i$, the two values of $a_i$ are equally likely given $y_i$. Since the pairs $(a_j, y_j)$ are independent for different $j$, it follows that $a_i$, and hence the parity $q_0$ of the shares, is uniformly random given a good $\cm$. Finally, $\cm$ is good except with probability $4^{-n}$ by \cref{clm:good-tuple}, and therefore $\SD\big((\cm, q_0), (\cm, U_1)\big) \leq 4^{-n} \leq 4^{-\kap}$.
\end{proof}

For the superpolynomial modulus, the family is a family of dual-mode NTCFs in the sense of \cref{def:dtcf}, as in the constructions of \cite{FOCS:BCMVV18,FOCS:Mahadev18a} from which it is adapted.\footnote{Since we use a uniformly random secret $s$, the reduction to LWE is direct. The variant of LWE with a binary secret that is used in \cite{FOCS:BCMVV18} is needed only for the adaptive hardcore bit property, which we avoid, and this is what allows us to keep the additive loss exponentially small.}
\begin{lemma}[Dual-Mode NTCFs from LWE]\label{lem:dtcf-lwe}
    For $\ell = \ceil{\log^2 n}$, the function family of \cref{sec:lwe-keys} is a family of dual-mode NTCFs with negligible correctness error, and a distinguisher for its modes yields a distinguisher for decisional LWE with an additive loss of $2^{-\Omega(n)}$.
\end{lemma}
\begin{proof}
    The injective mode and mode hiding follow from \cref{clm:inversion,clm:keys}, as in the proof of \cref{thm:poly-lwe}. For the two-to-one mode, let $\mathcal{D}_k$ be the uniform distribution on $P_k$. By \cref{clm:inversion} and the definition of $P_k$, the inversion algorithm $\NTCFInv(\ftd, y)$ outputs the two preimages of every $y \in P_k$. Further, by \cref{clm:overlap}, every paired image is measured with probability $(q^n\Xi^m)^{-1}$, independently of the input state, and conditioned on a paired image $y$, the state after the sampler is exactly the ideal state of \cref{def:dtcf}. Hence, the correctness error is at most the probability that the image is not paired, which is at most $m\,e_{\max}/\Xi$ by \cref{clm:overlap}, and this is negligible for $\Xi = 2^{\floor{\ell/2}}$.
\end{proof}

\begin{proof}[Proof of \cref{cor:com-lwe}]
    By \cref{lem:dtcf-lwe} and the subexponential hardness of LWE, the family has a negligible correctness error $\epscorr$, and there is a constant $\alpha_0 > 0$ such that for every polynomial $p$ and all sufficiently large $\kap$, it is $(p(\kap), 2^{-\kap^{\alpha_0}})$-mode hiding. Since the circuit in the hypothesis of \cref{lem:com-dtcf} runs the sampler and the check, its size is bounded by a polynomial, and so applying \cref{lem:com-dtcf} for every polynomial $p$ that is at least this bound shows that the commitment scheme of \cref{sec:dtcf} for this family, which does not depend on $p$, is subexponentially mode hiding and has correctness error at most $\epscorr + 2^{-\kap^{\alpha_0}}$ for all sufficiently large $\kap$, which is negligible.
\end{proof}

%% file: appendices/prf.tex
\section[Puncturable Pseudorandom Functions from Oblivious State Preparation]{Puncturable Pseudorandom Functions from Oblivious\\ State Preparation}\label{sec:prf}
In this section, we construct puncturable pseudorandom functions (\cref{def:pprf}) from any two-round OSP scheme (\cref{def:osp}) with negligible correctness error. We note that their existence also follows from known results, since two-round OSP implies public-key encryption with classical keys (\cite{C:BarKhu25}) and hence one-way functions, which in turn imply pseudorandom generators (\cite{HILL99}) and puncturable pseudorandom functions by the tree construction of \cite{GolGolMic86}. However, in the simulation proof of our tagged evaluation scheme (\cref{sec:te-simulation}), we use the security of the pseudorandom function up to three times for each of exponentially many addresses, and so we need a quantitative statement, namely that subexponential security (\cref{def:subexp}) is preserved with a constant that does not depend on the input and output lengths. Thus, instead of tracking the advantage bounds through the generic route, we give a direct and self-contained proof, where we build a pseudorandom generator from the sender algorithm $\OSPSen$ and then apply the same tree construction.

Recall that a \emph{pseudorandom generator} $G : \zo^{d} \to \zo^{2d}$ is a deterministic polynomial-time algorithm, and that the advantage of an adversary $\adve$ against $G$ is
\begin{equation*}
    \left|\Pr_{z \samp \zo^{d}}[\adve(G(z)) = 1] - \Pr_{r \samp \zo^{2d}}[\adve(r) = 1]\right|.
\end{equation*}
Similarly, the advantage of $\adve$ against a puncturable pseudorandom function $F$ is the largest difference, over all punctured points $a^*$, between its acceptance probabilities in the two experiments of \cref{def:pprf}, for $b = 0$ and $b = 1$. As in \cref{def:concrete-security}, we say that $G$ is \emph{$(s, \varepsilon)$-secure} if every adversary of size at most $s(\kap)$ has advantage at most $\varepsilon(\kap)$ against it, so that subexponential security is also defined for $G$.

\begin{theorem}[Pseudorandom Generators and Puncturable PRFs from OSP]\label{thm:osp-prg}
    Let $\OSP$ be a two-round OSP scheme with negligible correctness error. Then the algorithms $G$ and $F$ that we construct from it in \cref{sec:osp-construction} are a pseudorandom generator $G : \zo^{d} \to \zo^{2d}$ for a polynomial $d = d(\kap)$ and, for all polynomially bounded input and output lengths, a puncturable pseudorandom function $F$. For each choice of these lengths, there is a polynomial $p$ such that for all functions $s_{\OSP}$ and $\epsosp$, if $\OSP$ is $(s_{\OSP}, \epsosp)$-basis hiding, then every adversary $\adve$ with $\size{\adve} + p(\kap) \leq s_{\OSP}(\kap)$ has advantage at most $p(\kap)\cdot(\epsosp(\kap) + 2^{-\kap})$ against each of $G$ and $F$.

    In particular, if $\OSP$ is subexponentially secure (\cref{def:subexp}), then so are $G$ and $F$, with a constant that does not depend on the input and output lengths of $F$.
\end{theorem}

The section is organized as follows. In \cref{sec:osp-construction}, we give the construction, which combines several candidate generators into the generator $G$ and then builds the function $F$ from $G$. In \cref{sec:osp-entropy}, we show that the sender message of the OSP scheme nearly determines the basis bit (\cref{clm:osp-entropy}), and in \cref{sec:osp-stretch}, we use this to prove that one of the candidate generators is secure (\cref{clm:good-j}). Finally, in \cref{sec:osp-ggm}, we deduce the security of $G$ and of $F$ (\cref{clm:osp-g,clm:osp-f}) and prove \cref{thm:osp-prg}.

\subsection{Construction}\label{sec:osp-construction}
In this section, we construct the generator $G$ and the puncturable pseudorandom function $F$. From now on, we fix a two-round OSP scheme $\OSP$ with negligible correctness error.

\paragraph{Main Idea.} Our starting observation is that the sender message hides the basis bit computationally, although this bit is nearly determined by the message, since the honest receiver can use the message to prepare a qubit in the corresponding basis. To use this, let $X$ be a uniformly random seed of $s_0 = s_0(\kap)$ bits that consists of a basis bit $B$ and the random coins of $\OSPSen(1^\kap, B)$, and let $Y$ be the resulting sender message, where we assume without loss of generality that $\OSPSen$ uses exactly $s_0 - 1$ coins and that its messages have a fixed length. We write $\mathsf{H}(\cdot)$ for the Shannon entropy, and we let
\begin{equation*}
    \mathsf{H}^* = \mathsf{H}(X \mid Y, B)
\end{equation*}
be the \emph{remaining entropy} of the seed once the sender message $Y$ and the basis bit $B$ are known. Since $X$ determines $Y$ and $B$, the pair $(Y, B)$ has entropy $s_0 - \mathsf{H}^*$. Now, suppose that we replace the basis bit $B$ by a fresh uniformly random bit $\widetilde{B}$. By basis hiding, no efficient adversary can detect this change (\cref{clm:osp-fresh}). However, since $Y$ nearly determines $B$, the change increases the entropy of the pair by almost one bit, to at least $s_0 - \mathsf{H}^* + 7/8$ (\cref{clm:osp-entropy}).

This entropy may still be smaller than the seed length $s_0$, and so the pair $(Y, \widetilde{B})$ alone is not enough to stretch the seed. Following \cite{HILL99}, we therefore use two hash functions, where the first hash function $h_1$ extracts most of the remaining entropy $\mathsf{H}^*$ from the seed $X$. Then, basis hiding allows us to replace $B$ by $\widetilde{B}$, and the second hash function $h_2$ extracts a uniformly random string from the pair $(Y, \widetilde{B})$ and the output of $h_1$, which together have more entropy than the seed. To obtain concentration, we apply the hash functions to $t = 256\,\kap\,s_0^2$ independent copies $(X^t, Y^t, B^t)$ of $(X, Y, B)$.

\paragraph{The Candidate Generators.} Since the remaining entropy $\mathsf{H}^*$ may not be efficiently computable, we define one candidate generator $G_j$ for each possible output length $j$ of the first hash function $h_1$.

\begin{algobox}{Candidate generator $G_j$, for $j \in \{0, \dots, s_0t\}$}
\textbf{Seed:} a string $X^t \in \zo^{s_0t}$ and the descriptions of two hash functions, which are independent uniformly random affine maps over $\Ftwo$, namely $h_1 : \zo^{s_0t} \to \zo^{j}$ and $h_2$, which maps the encodings of triples $(Y^t, B^t, w)$ with $w \in \zo^j$ to $\zo^{s_0t + 1}$.
\begin{enumerate}[leftmargin=*,itemsep=2pt]
    \item Compute the basis bits $B^t$ and the sender messages $Y^t$ from the $t$ blocks of $X^t$.
    \item Compute $w = h_1(X^t)$.
    \item Output $(h_1, h_2, h_2(Y^t, B^t, w))$.
\end{enumerate}
\end{algobox}
Note that the output of $G_j$ is one bit longer than its seed.

\paragraph{The Generator $G$.} We will show that one of the candidates is secure (\cref{clm:good-j}), but the construction cannot depend on the index of this candidate. Therefore, we run all the candidates on independent seeds and take the bitwise sum of their outputs, where we first iterate each candidate so that its output is long enough.

\begin{algobox}{Length-doubling generator $G : \zo^d \to \zo^{2d}$}
Let $d_j$ be the seed length of $G_j$ and let $d = \sum_{j=0}^{s_0t}d_j$.
\begin{enumerate}[leftmargin=*,itemsep=2pt]
    \item Split the seed into strings $u_0, \dots, u_{s_0t}$ with $u_j \in \zo^{d_j}$.
    \item For each $j$, iterate $G_j$ for $2d$ steps starting from $u_j$, where in each step the first $d_j$ bits of the output are used as the next seed and the last bit is emitted. Let $r_j \in \zo^{2d}$ be the string of emitted bits.
    \item Output the bitwise sum of $r_0, \dots, r_{s_0t}$.
\end{enumerate}
\end{algobox}

\paragraph{The Pseudorandom Function $F$.} Finally, we obtain a puncturable pseudorandom function $F$ with input length $D$ and output length $\lout$ from the generator $G$ with the tree construction of \cite{GolGolMic86}. Here, we write $G(z) = G^{(0)}(z)\,\|\,G^{(1)}(z)$ for the two halves of the output of $G$. Then, the key $K$ is the seed at the root of a binary tree of depth $D$, in which the two children of a node with seed $z$ have the seeds $G^{(0)}(z)$ and $G^{(1)}(z)$, and an input $a \in \zo^D$ specifies a path from the root to a leaf. The punctured key $K\{a^*\}$ consists of the seeds of the siblings of the nodes on the path of $a^*$, which suffice to evaluate $F$ at all other inputs.

\begin{algobox}{$\PRFGen(1^\kap)$}
\noindent Output a uniformly random root seed $K \samp \zo^d$.
\end{algobox}

\begin{algobox}{$F(K, a)$}
\begin{enumerate}[leftmargin=*,itemsep=2pt]
    \item Compute the seeds $z_0 = K$ and $z_i = G^{(a_i)}(z_{i-1})$ for $i \in [D]$ on the path of $a$.
    \item Expand the leaf seed $z_D$ by iterating $G$ for $\ceil{\lout/d}$ steps, where in each step the first half of the output is used as the next seed and the second half is emitted. Output the first $\lout$ emitted bits.
\end{enumerate}
\end{algobox}

\begin{algobox}{$\PRFPunc(K, a^*)$}
\begin{enumerate}[leftmargin=*,itemsep=2pt]
    \item Compute the seeds $z_0, \dots, z_D$ on the path of $a^*$ as in $F(K, a^*)$.
    \item Output $K\{a^*\} = (a^*, \bar{z}_1, \dots, \bar{z}_D)$, where $\bar{z}_i = G^{(1 - a^*_i)}(z_{i-1})$ is the seed of the sibling of the $i$-th node on this path.
\end{enumerate}
\end{algobox}

\begin{algobox}{$F(K\{a^*\}, a)$ with a punctured key $K\{a^*\} = (a^*, \bar{z}_1, \dots, \bar{z}_D)$}
\begin{enumerate}[leftmargin=*,itemsep=2pt]
    \item If $a = a^*$, output $0^{\lout}$.
    \item Otherwise, let $i$ be the first position where $a$ and $a^*$ differ. Starting from the seed $\bar{z}_i$, compute the remaining seeds on the path of $a$ using the bits $a_{i+1}, \dots, a_D$, and expand the leaf seed as in $F(K, a)$.
\end{enumerate}
\end{algobox}

\subsection{An Entropy Bound for the Sender Message}\label{sec:osp-entropy}
In this section, we show that the sender message of the scheme $\OSP$ nearly determines the basis bit, and hence that the entropy of this message is large. Recall from \cref{sec:osp-construction} that the uniformly random seed $X$ of $s_0$ bits consists of the basis bit $B$ and the coins of $\OSPSen(1^\kap, B)$, that $Y$ is the resulting sender message, and that $\mathsf{H}^* = \mathsf{H}(X \mid Y, B)$ is the remaining entropy of the seed.

\begin{claim}[Entropy of the Sender Message]\label{clm:osp-entropy}
    For all sufficiently large $\kap$, we have $\mathsf{H}(B \mid Y) \leq 1/8$ and $\mathsf{H}(Y) \geq s_0 - \mathsf{H}^* - 1/8$.
\end{claim}
\begin{proof}
    The idea is that the honest receiver can use the message $Y$ to prepare a qubit that is predictable in the basis $B$, whereas no qubit is predictable in both bases. To make this precise, for a message $y$ and a basis $b$, let
    \begin{equation*}
        v_b(y) = \E\left[\max_{a \in \zo}\,\bra{a}H^b\rho H^b\ket{a}\right],
    \end{equation*}
    where the expectation is over the reply of the honest receiver $\OSPRec(y)$, and $\rho$ is the state of its qubit given this reply. That is, $v_b(y)$ is the best probability of predicting a measurement of the receiver's qubit in the basis $b$. By the correctness of $\OSP$ (\cref{def:osp}), we have $\E[1 - v_{B}(Y)] \leq \epscorr(\kap)$, since the decoded bit is one of the two values of $a$ in the maximum, and since the state $\rho$ depends on the secret state of the sender only through the message and the reply. On the other hand, for every qubit state $\rho$ and all bits $a, a'$, we have $\bra{a}\rho\ket{a} + \bra{a'}H\rho H\ket{a'} \leq 1 + 1/\sqrt{2}$, which is the largest eigenvalue of $\ketbra{a} + H\ketbra{a'}H$. Hence, $v_0(y) + v_1(y) \leq 1 + 1/\sqrt{2}$ for every $y$.

    Now, consider the (possibly inefficient) guess for $B$ that outputs the bit $b$ that maximizes $v_b(Y)$. If this guess is wrong, then $v_{B}(Y) \leq (1 + 1/\sqrt{2})/2$, and so $1 - v_{B}(Y)$ is at least the positive constant $(1 - 1/\sqrt{2})/2$. Thus, by Markov's inequality, the guess is wrong with probability $O(\epscorr(\kap))$, which is negligible. By Fano's inequality, $\mathsf{H}(B \mid Y)$ is at most the binary entropy of this probability, which is at most $1/8$ for all sufficiently large $\kap$. Finally, since $X$ determines $Y$ and $B$, the chain rule gives
    \begin{equation*}
        s_0 = \mathsf{H}(X) = \mathsf{H}(Y) + \mathsf{H}(B \mid Y) + \mathsf{H}(X \mid Y, B) \leq \mathsf{H}(Y) + 1/8 + \mathsf{H}^*,
    \end{equation*}
    which is the second bound.
\end{proof}

\subsection{Security of One Candidate Generator}\label{sec:osp-stretch}
In this section, we show that for a suitable index $j$, the output of the candidate generator $G_j$ is pseudorandom (\cref{clm:good-j}). We begin with three tools. The first one, which allows us to replace the output of a hash function by a uniformly random string, is the following standard form of the leftover hash lemma (\cite{STOC:ImpLevLub89,HILL99}).

\begin{claim}[Leftover Hashing with Exceptional Inputs]\label{clm:lhl}
    Let $(Z, I)$ be jointly distributed random variables, where $Z$ takes values in $\zo^n$, such that $\Pr[Z = z \mid I = i] \leq 2^{-k}$ for all pairs $(z, i)$ outside a set of probability at most $\tau$. Let $h : \zo^n \to \zo^m$ be a uniformly random affine map over $\Ftwo$ that is independent of $(Z, I)$, and let $U$ be uniformly random in $\zo^m$ and independent of $(h, I)$. Then
    \begin{equation*}
        \SD\big((h, I, h(Z)),\; (h, I, U)\big) \leq \tau + \frac{1}{2}\cdot 2^{(m - k)/2}.
    \end{equation*}
\end{claim}
\begin{proof}
    We call the pairs $(z, i)$ in the given set \emph{exceptional}. Fix a value $i$ of $I$, let $S$ be the set of the values $z$ for which the pair $(z, i)$ is not exceptional, and let $M = \Pr[Z \in S \mid I = i]$. Further, for a map $h$ and a string $w \in \zo^m$, let $M_w = \Pr[Z \in S \wedge h(Z) = w \mid I = i]$. Since the values outside $S$ have total probability $1 - M$, for every map $h$, the statistical distance between $h(Z)$ given $I = i$ and $U$ is at most
    \begin{equation*}
        \frac{1}{2}\sum_{w}\left|M_w - 2^{-m}M\right| + (1 - M).
    \end{equation*}
    Now, a uniformly random affine map is pairwise independent, that is, $h(z)$ and $h(z')$ are uniformly random and independent for all $z \neq z'$. Hence, over the choice of $h$, each $M_w$ has expectation $2^{-m}M$, and by adding up the variances, we obtain
    \begin{equation*}
        \E_{h}\Big[\sum_{w}\big(M_w - 2^{-m}M\big)^2\Big] = (1 - 2^{-m})\sum_{z \in S}\Pr[Z = z \mid I = i]^2 \leq 2^{-k}M \leq 2^{-k}.
    \end{equation*}
    Thus, by the Cauchy--Schwarz inequality over the $2^m$ values of $w$ and by Jensen's inequality, $\E_{h}[\sum_{w}|M_w - 2^{-m}M|] \leq 2^{(m - k)/2}$. Finally, since $h$ is independent of $(Z, I)$, the statistical distance in the claim is the average of the above distance over $h$ and $i$, where the average of $1 - M$ is the probability of the exceptional pairs, which is at most $\tau$.
\end{proof}

The second tool is the following consequence of basis hiding, which allows us to replace the basis bit $B$ of \cref{sec:osp-construction} by a fresh bit.

\begin{claim}[A Fresh Basis Bit]\label{clm:osp-fresh}
    Suppose that $\OSP$ is $(s_{\OSP}, \epsosp)$-basis hiding, and let $\widetilde{B}$ be a uniformly random bit that is independent of $(Y, B)$. Then every adversary $\adve$ with $\size{\adve} + 1 \leq s_{\OSP}(\kap)$ distinguishes $(Y, B)$ from $(Y, \widetilde{B})$ with advantage at most $\epsosp(\kap)$.
\end{claim}
\begin{proof}
    Since the bits $B$ and $\widetilde{B}$ are uniformly random and independent, the advantage of $\adve$ is
    \begin{align*}
        &\left|\frac{1}{2}\sum_{c \in \zo}\Pr[\adve(Y, c) = 1 \mid B = c] - \frac{1}{4}\sum_{b, c \in \zo}\Pr[\adve(Y, c) = 1 \mid B = b]\right| \\
        &\qquad = \frac{1}{4}\left|\sum_{c \in \zo}\big(\Pr[\adve(Y, c) = 1 \mid B = c] - \Pr[\adve(Y, c) = 1 \mid B = 1 - c]\big)\right|.
    \end{align*}
    Now, for each fixed bit $c$, the algorithm $\adve(\cdot, c)$ is an adversary of size at most $\size{\adve} + 1 \leq s_{\OSP}(\kap)$ against the basis hiding of $\OSP$, and so each of the two differences is at most $\epsosp(\kap)$ in absolute value. Hence, the advantage of $\adve$ is at most $\epsosp(\kap)/2 \leq \epsosp(\kap)$.
\end{proof}

Finally, the third tool turns entropies into the probability bounds that leftover hashing needs. Here, for the independent copies $(X^t, Y^t, B^t)$, we write $\Pr[X^t \mid Y^t, B^t]$ and $\Pr[Y^t]$ for the probabilities of the sampled values.

\begin{claim}[Concentration]\label{clm:osp-concentration}
    Each of the two bounds
    \begin{equation}\label{eq:osp-concentration}
        \Pr[X^t \mid Y^t, B^t] \leq 2^{-t\mathsf{H}^* + t/8} \qquad\text{and}\qquad \Pr[Y^t] \leq 2^{-t\mathsf{H}(Y) + t/8}
    \end{equation}
    holds for the sampled values except with probability at most $e^{-8\kap}$.
\end{claim}
\begin{proof}
    Consider the random variables $-\log\Pr[X \mid Y, B]$ and $-\log\Pr[Y]$, whose expectations are $\mathsf{H}^*$ and $\mathsf{H}(Y)$. Since every value of the seed $X$ has probability $2^{-s_0}$ and $X$ determines $Y$, both of them take values in $[0, s_0]$. Moreover, since the $t$ copies are independent, $-\log\Pr[X^t \mid Y^t, B^t]$ and $-\log\Pr[Y^t]$ are sums of $t$ independent copies of these random variables. Hence, by Hoeffding's inequality (\cite{Hoe63}), each of the two sums is more than $t/8$ below its expectation with probability at most
    \begin{equation*}
        \exp\left(-\frac{2(t/8)^2}{t\,s_0^2}\right) = \exp\left(-\frac{t}{32\,s_0^2}\right) = e^{-8\kap},
    \end{equation*}
    by our choice $t = 256\,\kap\,s_0^2$.
\end{proof}

We now show that $G_j$ is secure when the output length $j$ of the first hash function $h_1$ is slightly smaller than the remaining entropy $t\,\mathsf{H}^*$ of the $t$ copies.

\begin{claim}[A Secure Candidate]\label{clm:good-j}
    Let $j = \max\{0, \floor{t\,\mathsf{H}^* - t/4}\}$, where $j \leq s_0t$ since $\mathsf{H}^* \leq s_0$. There is a polynomial $p_0$ such that for all sufficiently large $\kap$ and all functions $s_{\OSP}$ and $\epsosp$, if $\OSP$ is $(s_{\OSP}, \epsosp)$-basis hiding, then every adversary $\adve$ with $\size{\adve} + p_0(\kap) \leq s_{\OSP}(\kap)$ distinguishes the output of $G_j$ on a uniformly random seed from a uniformly random string with advantage at most $t\,\epsosp(\kap) + 2^{-\kap}$.
\end{claim}
\begin{proof}
    We change the output $(h_1, h_2, h_2(Y^t, B^t, w))$ of $G_j$ into a uniformly random string in three steps, where we first replace the string $w = h_1(X^t)$, then the basis bits $B^t$, and finally the output of $h_2$.

    \emph{Step 1: Extracting the remaining entropy.} If $j = 0$, then $w$ is the empty string and there is nothing to change. Otherwise, we have $j \leq t\,\mathsf{H}^* - t/4$, and so $\Pr[X^t \mid Y^t, B^t] \leq 2^{-j - t/8}$ except with probability at most $e^{-8\kap}$ (\cref{clm:osp-concentration}). Hence, by leftover hashing (\cref{clm:lhl}) for $Z = X^t$ and $I = (Y^t, B^t)$ with $k = j + t/8$ and $m = j$, we can replace $w = h_1(X^t)$ by a uniformly random string in $\zo^j$, at a cost of $e^{-8\kap} + 2^{-t/16}$ in statistical distance.

    \emph{Step 2: Using basis hiding.} After the first step, the output depends on the seed $X^t$ only through the sender messages $Y^t$ and the basis bits $B^t$. We now replace the basis bits $B^t$ by fresh uniformly random bits $\widetilde{B}^t$ that are independent of the messages $Y^t$, one position at a time. Here, an adversary that is given the message and the bit at the current position can sample the other pairs, the string $w$ and the maps $h_1$ and $h_2$ on its own and run $\adve$ on the resulting output, and its size is at most $\size{\adve} + p_0(\kap) - 1$ for a suitable polynomial $p_0$. Hence, by basis hiding (\cref{clm:osp-fresh}), each replacement changes the acceptance probability of $\adve$ by at most $\epsosp(\kap)$, and so the total cost is at most $t\,\epsosp(\kap)$.

    \emph{Step 3: Extracting the output.} Now, the messages $Y^t$, the fresh bits $\widetilde{B}^t$ and the uniformly random string $w$ are independent. Hence, whenever the second bound of \cref{eq:osp-concentration} holds, the probability of the triple $(Y^t, \widetilde{B}^t, w)$ is at most
    \begin{equation*}
        2^{-t\mathsf{H}(Y) + t/8}\cdot 2^{-t}\cdot 2^{-j} \leq 2^{-t(s_0 - \mathsf{H}^* - 1/4) - t - j} \leq 2^{-s_0t - t/2 + 1},
    \end{equation*}
    where we used the bound $\mathsf{H}(Y) \geq s_0 - \mathsf{H}^* - 1/8$ of \cref{clm:osp-entropy} and $j \geq t\,\mathsf{H}^* - t/4 - 1$. Therefore, by leftover hashing (\cref{clm:lhl}) for this triple and a constant $I$, with $k = s_0t + t/2 - 1$ and $m = s_0t + 1$, we can replace $h_2(Y^t, \widetilde{B}^t, w)$ by a uniformly random string, at a cost of $e^{-8\kap} + 2^{-t/4 + 1}$ in statistical distance.

    After the third step, the output is a uniformly random string. Thus, the advantage of $\adve$ is at most
    \begin{equation*}
        t\,\epsosp(\kap) + 2e^{-8\kap} + 2^{-t/16} + 2^{-t/4 + 1} \leq t\,\epsosp(\kap) + 2^{-\kap},
    \end{equation*}
    where the inequality holds since $t \geq 256\,\kap$.
\end{proof}

\subsection{Security of the Generator and the Pseudorandom Function}\label{sec:osp-ggm}
In this section, we complete the proof of \cref{thm:osp-prg}.

\paragraph{Overview of the Proof.} We first show that the generator $G$ is secure, by replacing the outputs of the secure candidate $G_j$ one after the other (\cref{clm:osp-g}), and we then show that the security of $G$ implies that of the function $F$, by replacing the seeds on the path of the punctured point (\cref{clm:osp-f}).

\begin{claim}[Security of the Generator]\label{clm:osp-g}
    There is a polynomial $p_G$ such that for all sufficiently large $\kap$ and all functions $s_{\OSP}$ and $\epsosp$, if $\OSP$ is $(s_{\OSP}, \epsosp)$-basis hiding, then every adversary $\adve$ with $\size{\adve} + p_G(\kap) \leq s_{\OSP}(\kap)$ has advantage at most $2d\cdot(t\,\epsosp(\kap) + 2^{-\kap})$ against $G$.
\end{claim}

\begin{claim}[Security of the Tree Construction]\label{clm:osp-f}
    The function $F$ satisfies functionality preservation (\cref{def:pprf}). Moreover, there is a polynomial $p_F$ such that for all $\kap$, $s$ and $\varepsilon$, if every adversary of size at most $s$ has advantage at most $\varepsilon$ against $G$, then every adversary $\adve$ with $\size{\adve} + p_F(\kap) \leq s$ has advantage at most $(2D + \ceil{\lout/d})\cdot\varepsilon$ against $F$.
\end{claim}

\paragraph{Completing the Proof.} We now prove the theorem, assuming these two claims.
\begin{proof}[Proof of \cref{thm:osp-prg}]
    Suppose that $\OSP$ is $(s_{\OSP}, \epsosp)$-basis hiding. By \cref{clm:osp-g}, for all sufficiently large $\kap$, every adversary of size at most $s = s_{\OSP}(\kap) - p_G(\kap)$ has advantage at most $\varepsilon = 2d\cdot(t\,\epsosp(\kap) + 2^{-\kap})$ against $G$. Hence, by \cref{clm:osp-f}, every adversary $\adve$ with $\size{\adve} + p_G(\kap) + p_F(\kap) \leq s_{\OSP}(\kap)$ has advantage at most $(2D + \ceil{\lout/d})\cdot\varepsilon$ against $F$. Thus, the first part of the theorem holds for every polynomial $p \geq p_G + p_F + 2dt\cdot(2D + \ceil{\lout/d})$ that also satisfies $p(\kap)\cdot 2^{-\kap} \geq 1$ for the finitely many remaining values of $\kap$, and this choice does not depend on $s_{\OSP}$ and $\epsosp$.

    For the second part, suppose that $\OSP$ is subexponentially secure with a constant $\alpha$, fix a positive constant $\alpha' < \min\{\alpha, 1\}$, and let $q$ be a polynomial. Then, for all sufficiently large $\kap$, the scheme $\OSP$ is $(q(\kap) + p(\kap), 2^{-\kap^\alpha})$-basis hiding. Hence, by the first part of the theorem, where we set $\epsosp(\kap) = 1$ for the remaining values of $\kap$, every adversary of size at most $q(\kap)$ has advantage at most
    \begin{equation*}
        p(\kap)\cdot\left(2^{-\kap^\alpha} + 2^{-\kap}\right) \leq 2^{-\kap^{\alpha'}}
    \end{equation*}
    against $G$ and $F$ for all sufficiently large $\kap$. Thus, $G$ and $F$ are subexponentially secure with the constant $\alpha'$, which does not depend on the input and output lengths of $F$.
\end{proof}

It remains to prove the two claims.
\begin{proof}[Proof of \cref{clm:osp-g}]
    Let $j$ be the index of the secure candidate $G_j$ of \cref{clm:good-j}, which a non-uniform reduction can have hardwired, and consider the iteration of $G_j$ on its seed $u_j$. We replace the outputs of its $2d$ steps by uniformly random strings, one after the other. Once the earlier outputs are replaced, the seed of the next step is uniformly random and independent of the bits emitted so far and of the seeds of the other candidates. Hence, a reduction that receives either the output of $G_j$ or a uniformly random string can use it as the output of this step, compute the rest of the output of $G$ and run $\adve$ on the result, with an overhead of at most a polynomial $p'(\kap)$. Thus, for $p_G = p' + p_0$, where $p_0$ is the polynomial of \cref{clm:good-j}, each replacement changes the acceptance probability of $\adve$ by at most $t\,\epsosp(\kap) + 2^{-\kap}$. After all $2d$ replacements, the string $r_j$ of emitted bits is uniformly random and independent of the strings of the other candidates, and hence the bitwise sum of $r_0, \dots, r_{s_0t}$, which is the output of $G$, is uniformly random.
\end{proof}

\begin{proof}[Proof of \cref{clm:osp-f}]
    For functionality preservation, let $i$ be the first position where $a$ and $a^*$ differ. Then the paths of $a$ and $a^*$ share the seed $z_{i-1}$, and since $a_i = 1 - a^*_i$, the seed $\bar{z}_i = G^{(1 - a^*_i)}(z_{i-1})$ in the punctured key $K\{a^*\}$ is the $i$-th seed on the path of $a$. Hence, $F(K\{a^*\}, a) = F(K, a)$.

    For the pseudorandomness at the punctured point $a^*$, recall that $\adve$ receives the punctured key $K\{a^*\}$ and either the value $F(K, a^*)$ or a uniformly random string. We go from the first case to the second one as follows, where each replacement uses the security of $G$ once.
    \begin{enumerate}
        \item For $i = 1, \dots, D$, we replace the two halves of $G(z_{i-1})$, which are the seed $z_i$ on the path of $a^*$ and the seed $\bar{z}_i$ of its sibling, by uniformly random strings. This is possible since at this point, $z_{i-1}$ is uniformly random and independent of $\bar{z}_1, \dots, \bar{z}_{i-1}$.
        \item Now, the leaf seed $z_D$ is uniformly random and independent of the punctured key $K\{a^*\}$. Hence, as in the proof of \cref{clm:osp-g}, we can replace the outputs of the $\ceil{\lout/d}$ steps of its expansion one after the other, which replaces the value $F(K, a^*)$ by a uniformly random string.
        \item Finally, we undo the $D$ replacements of the first step in the reverse order, so that the punctured key $K\{a^*\}$ is again generated by $\PRFPunc$.
    \end{enumerate}
    In each of these $2D + \ceil{\lout/d}$ replacements, the reduction only runs the honest algorithms in addition to $\adve$, with the point $a^*$ hardwired, and so its overhead is at most a polynomial $p_F(\kap)$ that is the same for all $a^*$.
\end{proof}

%% file: appendices/reuse.tex
\section{Reusing the Key and Simulating Honest Proofs}\label{sec:reuse}
In this section, we give two extensions of our single-copy protocol (\cref{thm:single}). In the first one, the key of the verifier can be reused for any number of proofs (\cref{cor:reuse}), and in the second one, the honest proofs can in addition be simulated from the setup randomness, without the witness (\cref{cor:proof-sim}).

\paragraph{Reusing the Key.} The adaptive soundness of \cref{def:nicv} is stated for a single proof. However, if the key of the verifier is reused, then a prover learns the verdict on each of its proofs before it chooses the next statement and proof. We first observe that both of our $\QMA$ protocols (\cref{thm:qma,thm:single}) can handle any polynomial number of proofs that is fixed before the setup, by increasing the security parameter (\cref{rem:bounded-reuse}). We then show that for a variant of our single-copy protocol, no bound is needed in advance. In fact, the prover can even be given \emph{quantum} oracle access to the verification algorithm, as in the following definition.

\begin{definition}[Adaptive Soundness with Quantum Access to the Verifier]\label{def:reuse-sound}
    For a secret key $\sk$ of a non-interactive classical verification protocol (\cref{def:nicv}), the \emph{verification oracle} $U_{\sk}$ is the unitary that maps $\ket{x, \pi}\ket{c}$ to $\ket{x, \pi}\ket{c + \Ver(\sk, x, \pi)}$ for every statement $x$, every proof $\pi$ and every $c \in \Ftwo$. Consider the following experiment for an adversary $P^*$.
    \begin{algobox}{$\mathsf{ORACLE\text{-}SOUND}_{P^*}(1^\lambda)$}
    \begin{enumerate}[leftmargin=*,itemsep=2pt]
        \item The challenger samples $(\pk, \sk) \samp \Setup(1^\lambda, 1^n)$ and sends $\pk$ to the adversary $P^*$.
        \item The adversary $P^*$ makes quantum queries to the verification oracle $U_{\sk}$, and it then outputs a statement $x$ and a proof $\pi$.
        \item The experiment outputs $1$ if $x \in \Lno$ and $\Ver(\sk, x, \pi) = 1$. Otherwise, it outputs $0$.
    \end{enumerate}
    \end{algobox}
    We say that the protocol satisfies \emph{adaptive soundness with quantum access to the verifier} if for every polynomial $n = n(\lambda)$ and every QPT adversary $P^*$, there is a negligible function $\negl$ such that $\Pr[\mathsf{ORACLE\text{-}SOUND}_{P^*}(1^\lambda) = 1] \leq \negl(\lambda)$ for all $\lambda$.
\end{definition}

\begin{corollary}[Soundness with Quantum Access to the Verifier]\label{cor:reuse}
    Assume that there are subexponentially secure dual-mode classical commitments to qubits with negligible correctness error and a subexponentially secure indistinguishability obfuscation scheme for classical circuits. Then for every $\QMA$ verifier, there is a single-copy non-interactive classical verification protocol (\cref{def:single-copy}) that satisfies the simultaneous completeness of \cref{thm:single} and adaptive soundness with quantum access to the verifier (\cref{def:reuse-sound}). The setup does not depend on the number of queries.
\end{corollary}

\paragraph{Simulating Honest Proofs.} In the protocol of \cref{cor:reuse}, a proof is a pair $(z, \pi)$, where $z$ is a uniformly random string, which we call the \emph{index}, and $\pi$ is a proof of the protocol of \cref{thm:single}, which we call the \emph{original proof}. Similarly, we call the verifier of \cref{thm:single} the \emph{original verifier}. Since the original proof $\pi$ may reveal information about the witness, we also give a variant of this protocol that hides $\pi$ from a verifier that generated its key honestly. There, the prover sends a commitment $\com$ to $\pi$ and a tag $\tagg$ of our tagged evaluation scheme (\cref{def:te}) in place of $\pi$. In this commitment, each bit of $\pi$ is masked by the standard basis outcome of one half of a Bell pair (\cref{rem:te-classical}), and so we need that this outcome is nearly uniform given the commitment to the other half, as in the following definition.

\begin{definition}[Hiding the Standard Basis Outcome]\label{def:proof-mask}
    We say that a dual-mode classical commitment scheme for qubits \emph{hides the standard basis outcome} if there are a negligible function $\nu$ and a classical polynomial-time algorithm, which we call the \emph{classical sampler}, such that the following hold for every key pair $(\ck, \td)$ in the support of $\ComGen(1^\kap, 1)$, where $(\cm, \rg{Q}, \rg{R}) \samp \ComBell(\ck)$ and $q$ is the outcome of a standard basis measurement of $\rg{Q}$.
    \begin{enumerate}
        \item The reading of the honest $Z$ opening of $\cm$ equals $q$ with certainty.
        \item On input $\ck$, the output of the classical sampler has exactly the distribution of $\cm$.
        \item For an independent uniformly random bit $U_1$, we have
        \begin{equation}\label{eq:proof-mask}
            \SD\big((\cm, q),\, (\cm, U_1)\big) \leq \nu(\kap).
        \end{equation}
    \end{enumerate}
\end{definition}
Note that we require this for every key pair of the hiding mode, since we simulate proofs for every fixed setup, but only for the commitments to $\pi$, and not for those inside the protocol of \cref{thm:single}.

\begin{corollary}[Simulating Proofs from the Setup Randomness]\label{cor:proof-sim}
    Assume the primitives of \cref{cor:reuse}, where the commitments additionally hide the standard basis outcome with a negligible function $\nu$. Then there is a protocol with all the guarantees of \cref{cor:reuse} whose proofs have the form $(z, \com, \tagg)$, together with a classical polynomial-time simulator $\mathsf{Sim}$, such that the following holds for every fixed setup randomness, every statement $x$ with $\size{x} \leq n$ and every witness. Let $z$ be the index of the honest prover, let $\pi$ be its original proof, of padded length $N$, let $b$ be the verdict of the original verifier on $\pi$, and let $\kap \geq \lambda$ be the security parameter of the commitments to $\pi$.
    \begin{itemize}
        \item Given $x$ and the setup randomness, the output of $\mathsf{Sim}$ is within statistical distance $N\cdot\nu(\kap) + \Pr[b = 0]$ of the honest proof, where the probability is over the randomness of the honest prover.
        \item Given, in addition, a pair $(z, b)$ that has nonzero probability, the output of $\mathsf{Sim}$ is within statistical distance $N\cdot\nu(\kap)$ of the honest proof conditioned on this pair.
    \end{itemize}
\end{corollary}
Finally, we instantiate the commitments of both corollaries from LWE.

\begin{corollary}[Extensions from LWE and iO]\label{cor:extensions-lwe}
    The conclusions of \cref{cor:reuse,cor:proof-sim} hold assuming the subexponential hardness of LWE with a polynomial modulus (with the parameters of \cref{thm:poly-lwe}) and subexponentially secure indistinguishability obfuscation for classical circuits.
\end{corollary}
\begin{proof}
    By \cref{thm:poly-lwe}, the assumption on LWE gives commitments as in \cref{cor:reuse}, with correctness error at most $4^{-\kap}$. Moreover, by their additional properties in \cref{thm:poly-lwe} and by \cref{lem:bell-open}, these commitments hide the standard basis outcome with $\nu(\kap) = 4^{-\kap}$. Hence, both corollaries apply.
\end{proof}

The section is organized as follows. In \cref{sec:classical-verdicts}, we handle a bounded number of proofs. In \cref{sec:reuse-proof}, we give the protocol of \cref{cor:reuse} and prove its completeness, and in \cref{sec:reuse-oracle}, we prove its soundness. Finally, in \cref{sec:proof-sim}, we give the protocol and the simulator of \cref{cor:proof-sim} and prove this corollary.

\subsection{A Bounded Number of Proofs}\label{sec:classical-verdicts}
In this section, we show that any protocol with a sufficiently small soundness error for a single proof remains sound for a bounded number of proofs.

\paragraph{Soundness Error.} We say that a non-interactive classical verification protocol has \emph{soundness error $\varepsilon = \varepsilon(\lambda)$ for a single proof} if for every polynomial $s$ and all sufficiently large $\lambda$, every adversary $P^*$ of size at most $s(\lambda)$ satisfies $\Pr[\mathsf{SOUND}_{P^*}(1^\lambda) = 1] \leq \varepsilon(\lambda)$. Here, how large $\lambda$ has to be depends only on the polynomial $s$, and so we can apply such a bound to exponentially many adversaries at once. Observe that our protocols of \cref{thm:qma,thm:single} have soundness error $2^{1 - \lambda}$ in this sense. Indeed, otherwise there is a polynomial $s$ such that for infinitely many $\lambda$, some adversary of size at most $s(\lambda)$ violates this bound. Since our adversaries are non-uniform, these adversaries together form a single QPT adversary, which contradicts the corresponding theorem. The same argument, applied to the worst bound $n \leq s(\lambda)$ on the length of the statements for each $\lambda$, shows that this holds for all such $n$ at once, and so we can increase the security parameter while keeping $n$.

\begin{lemma}[Guessing the Earlier Verdicts]\label{rem:bounded-reuse}
    Consider a non-interactive classical verification protocol with soundness error $\varepsilon$ for a single proof. Let $P^*$ be a QPT adversary that submits up to $Q = Q(\lambda)$ pairs of a statement and a proof, one after the other, and that learns the verdict of the verifier on each pair before it submits the next one. Then for all sufficiently large $\lambda$, the probability that the verifier accepts a submitted pair whose statement is in $\Lno$ is at most $(2^Q - 1)\cdot\varepsilon$.
\end{lemma}
\begin{proof}
    For $i \in [Q]$, let $p_i$ be the probability that the $i$-th submitted pair has a statement in $\Lno$ and is accepted. Consider the adversary for the experiment $\mathsf{SOUND}$ that runs $P^*$, answers its first $i - 1$ submissions with independent uniformly random bits, and outputs its $i$-th submission. For every $v \in \zo^{i - 1}$, these bits are equal to $v$ with probability $2^{1 - i}$, and in this case the simulation is identical to the real execution on the event that the first $i - 1$ verdicts are $v$. Summing over $v$, we get that this adversary succeeds with probability at least $2^{1 - i}\cdot p_i$. Now, all of these $Q$ adversaries have size at most $\size{P^*} + \poly(\lambda)$, and hence for all sufficiently large $\lambda$, we have $2^{1 - i}\cdot p_i \leq \varepsilon$ for every $i \in [Q]$. Thus, the probability in the lemma is at most $\sum_{i = 1}^{Q}p_i \leq \sum_{i = 1}^{Q}2^{i - 1}\cdot\varepsilon = (2^Q - 1)\cdot\varepsilon$.
\end{proof}
Therefore, for a polynomial number $Q$ of proofs that is fixed before the setup, we can run our protocols of \cref{thm:qma,thm:single} with the security parameter $\lambda + Q + 2$ in place of $\lambda$. Then their soundness error for a single proof is $2^{-\lambda - Q - 1}$, and hence the probability in \cref{rem:bounded-reuse} is at most $(2^Q - 1)\cdot 2^{-\lambda - Q - 1} \leq 2^{-\lambda - 1}$ for all sufficiently large $\lambda$.

\subsection{The Reusable Protocol and Its Completeness}\label{sec:reuse-proof}
In this section, we give the protocol of \cref{cor:reuse}, which we call the \emph{reusable protocol}, and we prove its completeness.

\paragraph{Main Idea.} Following \cite{STOC:BGLPT15,STOC:BKNY23}, we use a puncturable pseudorandom function to derive a separate key pair of our single-copy protocol for every statement $x$. In our case, the honest prover additionally chooses a uniformly random index $z$, and the value of the pseudorandom function at the pair $(x, z)$ is used as the random tape of the setup. For soundness, puncturing will allow us to replace the tape at a single pair by a fresh one. Completeness, however, requires a statistical guarantee, since the witness may depend on the published circuit. To obtain it, we add a uniformly random affine function of the index $z$ to the value of the pseudorandom function, which makes the tapes for a fixed statement pairwise independent, and we then average over the index.

\paragraph{Parameters.} We encode the statements of length at most $n$ as strings of $n + 1$ bits, and we let $n_{\mathsf{w}}$ be a bound on the number of qubits of a witness. Then, we set the length of the index and the security parameter of the single-copy protocol to
\begin{equation*}
    \ell_z = n + n_{\mathsf{w}} + 4\lambda + 3 \qquad\text{and}\qquad \lambda' = 4\cdot(n + \ell_z + \lambda + 2).
\end{equation*}
Let $(\Setup', \Prove', \Ver')$ be the protocol of \cref{thm:single}, run with the security parameter $\lambda'$ and the same bound $n$, which we call the \emph{original protocol}, and let $\ell_{\mathsf{tape}}$ be the length of the random tape of $\Setup'$.

\paragraph{The Tapes.} We use a puncturable pseudorandom function $F_{\mathsf{tape}}$ with input length $n + 1 + \ell_z$ and output length $\ell_{\mathsf{tape}}$, which exists by \cref{lem:osp-com,thm:osp-prg}, and an indistinguishability obfuscation scheme $\io$. We use both of them with the security parameter $\kap_0 = (\lambda')^{1/\alpha}$, where $\alpha$ is a common constant of their subexponential security (\cref{def:subexp}), which does not depend on the input and output lengths of $F_{\mathsf{tape}}$ (\cref{thm:osp-prg}). Thus, since the circuits that we obfuscate have polynomial size, for every polynomial $s$ and all sufficiently large $\lambda$, every adversary of size at most $s(\lambda)$ has advantage at most $2^{-\lambda'}$ against each of them. Now, for a key $K$ of $F_{\mathsf{tape}}$, a matrix $\Upsilon \in \Ftwo^{\ell_{\mathsf{tape}}\times\ell_z}$ and a vector $\upsilon \in \Ftwo^{\ell_{\mathsf{tape}}}$, we define the \emph{tape} of the pair $(x, z)$ as
\begin{equation}\label{eq:reuse-tape}
    r_{x, z} = F_{\mathsf{tape}}(K, (x, z)) + \Upsilon z + \upsilon,
\end{equation}
and we write $(\pk_{x, z}, \sk_{x, z})$ for the output of $\Setup'$ with the random tape $r_{x, z}$.

\paragraph{The Protocol.} We now give the three algorithms of the reusable protocol.
\begin{algobox}{$\Setup(1^\lambda, 1^n)$}
\begin{enumerate}[leftmargin=*,itemsep=2pt]
    \item Sample a key $K \samp \PRFGen(1^{\kap_0})$, and sample $\Upsilon \in \Ftwo^{\ell_{\mathsf{tape}}\times\ell_z}$ and $\upsilon \in \Ftwo^{\ell_{\mathsf{tape}}}$ uniformly at random.
    \item Let $\pk$ be an obfuscation, using $\io(1^{\kap_0}, \cdot)$, of the \emph{public circuit} that maps a pair $(x, z)$ to $\pk_{x, z}$, padded to the size of its punctured version in \cref{sec:reuse-oracle}.
    \item Output the public key $\pk$ and the secret key $\sk = (K, \Upsilon, \upsilon)$.
\end{enumerate}
\end{algobox}

\begin{algobox}{$\Prove(\pk, x, \ket{\xi})$}
\begin{enumerate}[leftmargin=*,itemsep=2pt]
    \item Sample an index $z \samp \zo^{\ell_z}$, and evaluate the circuit $\pk$ at $(x, z)$ to obtain $\pk_{x, z}$.
    \item Run $\pi \samp \Prove'(\pk_{x, z}, x, \ket{\xi})$ and output the proof $(z, \pi)$.
\end{enumerate}
\end{algobox}

\begin{algobox}{$\Ver(\sk, x, (z, \pi))$}
\begin{enumerate}[leftmargin=*,itemsep=2pt]
    \item Reject if $\size{x} > n$ or if the proof is malformed.
    \item Compute the tape $r_{x, z}$, and run $\Setup'$ on it to obtain $\sk_{x, z}$.
    \item Output the verdict $\Ver'(\sk_{x, z}, x, \pi)$ of the original verifier.
\end{enumerate}
\end{algobox}

\paragraph{The Acceptance Operators.} To prove completeness, we show that for every statement, the average of the acceptance probability over the index is close to its expectation over a uniformly random tape. Fix a statement $x$, which we omit from the notation, and for an index $z$, let $\Lambda_z$ be the operator on the witness register, padded to $n_{\mathsf{w}}$ qubits, such that the honest execution of the original protocol with the setup tape $r_{x, z}$ accepts a witness $\ket{\xi}$ with probability $\bra{\xi}\Lambda_z\ket{\xi}$, and let $\bar{\Lambda}$ be the expectation of this operator for a uniformly random tape.
\begin{claim}[Averaging over the Index]\label{claim:reuse-mean}
    Except with probability $2^{-2\lambda - 2}$ over the setup, for every statement $x$ with $\size{x} \leq n$ we have
    \begin{equation*}
        \Big\|2^{-\ell_z}\sum_{z \in \zo^{\ell_z}}\Lambda_z - \bar{\Lambda}\Big\|_{\mathrm{op}} \leq 2^{-\lambda}.
    \end{equation*}
\end{claim}
\begin{proof}
    Fix $x$ and the key $K$, let $D_z = \Lambda_z - \bar{\Lambda}$, and consider the random choice of $\Upsilon$ and $\upsilon$. For two indices $z \neq z'$, the vectors $\Upsilon z + \upsilon$ and $\Upsilon(z + z')$ are uniformly random and independent, since $z + z' \neq 0$ and since $\upsilon$ is uniformly random and independent of $\Upsilon$. Hence, the tapes $r_{x, z}$ and $r_{x, z'}$ are uniformly random and independent as well, and so the operators $D_z$ have expectation zero and are pairwise independent. In particular, we have $\E[\tr(D_zD_{z'})] = 0$ for $z \neq z'$. Moreover, since $0 \preceq \Lambda_z \preceq I$ and $0 \preceq \bar{\Lambda} \preceq I$, the squared Frobenius norm of $D_z$ is $\tr(D_z^2) \leq 2^{n_{\mathsf{w}}}$. Therefore, the expected squared Frobenius norm of the average of the operators $D_z$ is
    \begin{equation*}
        \E\bigg[\tr\bigg(\Big(2^{-\ell_z}\sum_{z}D_z\Big)^2\bigg)\bigg] = 2^{-2\ell_z}\sum_{z}\E\big[\tr(D_z^2)\big] \leq 2^{n_{\mathsf{w}} - \ell_z}.
    \end{equation*}
    Since the operator norm is at most the Frobenius norm, Markov's inequality shows that the operator norm of this average exceeds $2^{-\lambda}$ with probability at most $2^{n_{\mathsf{w}} - \ell_z + 2\lambda}$. Finally, by a union bound over the at most $2^{n + 1}$ statements, the claim fails with probability at most $2^{n + 1 + n_{\mathsf{w}} - \ell_z + 2\lambda} = 2^{-2\lambda - 2}$, by our choice of $\ell_z$.
\end{proof}

\paragraph{Completeness.} We now prove that the reusable protocol satisfies the simultaneous completeness of \cref{thm:single}. Since the honest prover samples the index $z$ uniformly at random and independently of the witness, a witness $\ket{\xi}$ is accepted with probability $\bra{\xi}2^{-\ell_z}\sum_{z}\Lambda_z\ket{\xi}$. By \cref{claim:reuse-mean}, except with probability $2^{-2\lambda - 2}$ over the setup, this is at least $\bra{\xi}\bar{\Lambda}\ket{\xi} - 2^{-\lambda}$ simultaneously for all statements and witnesses, and so it remains to bound $\bra{\xi}\bar{\Lambda}\ket{\xi}$, which is the acceptance probability of the original protocol averaged over its setup. Now, \cref{thm:single} bounds the acceptance probability for all setups outside a set of negligible probability, which changes the average only by a negligible amount. Hence, since $\lambda' \geq \lambda$ and since the theorem holds for every polynomial $n$, there is a negligible function $\negl$ such that for all $x \in \Lyes$ with $\size{x} \leq n$ and all witnesses $\ket{\xi}$,
\begin{equation*}
    \bra{\xi}\bar{\Lambda}\ket{\xi} \geq 2p_x(\xi) - 1 - \negl(\lambda) \qquad\text{and}\qquad \bra{\xi}\bar{\Lambda}\ket{\xi} \geq 1 - \negl(\lambda) \;\text{ if } \ket{\xi} \in \mathcal{K}_x,
\end{equation*}
where $p_x(\xi) = \bra{\xi}A_x\ket{\xi}$ is the probability that the $\QMA$ verifier accepts $\ket{\xi}$, and $\mathcal{K}_x$ is the spectral subspace of its acceptance operator $A_x$ for the interval $[1/2, 1]$. This proves simultaneous completeness, and the same argument applies to the variant of \cref{rem:threshold}.

\subsection{Soundness against Quantum Queries to the Verifier}\label{sec:reuse-oracle}
In this section, we prove that the reusable protocol satisfies adaptive soundness with quantum access to the verifier (\cref{def:reuse-sound}), which completes the proof of \cref{cor:reuse}.

\paragraph{Overview of the Proof.} We bound the probability that the adversary outputs an accepted proof for a false statement $x^*$ with the index $z^*$ separately for each pair $(x^*, z^*)$, and we then sum over the at most $2^{n + 1 + \ell_z}$ pairs. For a fixed pair, the proof has the following two steps.
\begin{enumerate}
    \item We use puncturing to replace the tape of the pair $(x^*, z^*)$ by a fresh uniformly random string (\cref{claim:reuse-tape}). Then, the keys of this pair are fresh keys of the original protocol.
    \item We show that quantum queries at the pair $(x^*, z^*)$ hardly help the adversary (\cref{claim:reuse-oracle}). Intuitively, by the soundness of the original protocol for a single proof, every query has only a small weight on accepted proofs for this pair, and so the adversary hardly notices if all the queries at this pair are rejected.
\end{enumerate}

\paragraph{Soundness at One Pair.} We will also use this argument in \cref{sec:proof-sim}, and hence we state it for every protocol that is obtained from the reusable protocol by changing which keys are computed from the tapes.
\begin{definition}[Soundness at One Pair]\label{def:one-pair}
    Consider a protocol with the same setup as the reusable protocol, except that its public circuit, which is again padded to the size of its punctured version, maps a pair $(x, z)$ to a \emph{public key of the pair}. A proof consists of an index $z$ and a string $\pi$, and the verifier rejects if $\size{x} > n$ or if the proof is malformed, and otherwise checks the proof using only a \emph{secret key of the pair}. Here, both keys of a pair $(x, z)$ are computed in deterministic polynomial time from the pair and its tape $r_{x, z}$ (\cref{eq:reuse-tape}), whose length $\ell_{\mathsf{tape}}$ may be larger than in the reusable protocol. For a statement $x^* \in \Lno$ with $\size{x^*} \leq n$, an index $z^* \in \zo^{\ell_z}$ and an adversary $\adve$, consider the following experiment.
    \begin{algobox}{$\mathsf{ONE\text{-}PAIR}_{\adve}(1^\lambda, x^*, z^*)$}
    \begin{enumerate}[leftmargin=*,itemsep=2pt]
        \item The challenger computes the public and the secret key of the pair $(x^*, z^*)$ using a uniformly random tape in place of $r_{x^*, z^*}$, and it sends the public key of the pair to the adversary $\adve$.
        \item The adversary $\adve$ outputs a string $\pi$.
        \item The experiment outputs $1$ if the proof $(z^*, \pi)$ for the statement $x^*$ is accepted under the secret key of the pair. Otherwise, it outputs $0$.
    \end{enumerate}
    \end{algobox}
    We say that the protocol has \emph{soundness error $\varepsilon_1 = \varepsilon_1(\lambda)$ at one pair} if for every polynomial $s$ and all sufficiently large $\lambda$, we have $\Pr[\mathsf{ONE\text{-}PAIR}_{\adve}(1^\lambda, x^*, z^*) = 1] \leq \varepsilon_1(\lambda)$ for all such pairs $(x^*, z^*)$ and every adversary $\adve$ of size at most $s(\lambda)$.
\end{definition}
In the reusable protocol, the keys of a pair $(x, z)$ are $\pk_{x, z}$ and $\sk_{x, z}$. The following lemma extends soundness from one pair to all pairs.

\begin{lemma}[From One Pair to All Pairs]\label{lem:reuse-sound}
    Consider a protocol as in \cref{def:one-pair} that has soundness error $\varepsilon_1 \leq 3\cdot 2^{-\lambda'}$ at one pair, and let $P^*$ be a QPT adversary that makes at most $Q = Q(\lambda)$ queries to the verification oracle. Then for all sufficiently large $\lambda$,
    \begin{equation}\label{eq:reuse-bound}
        \begin{split}
            \Pr[\mathsf{ORACLE\text{-}SOUND}_{P^*}(1^\lambda) = 1] &\leq 2^{n + 1 + \ell_z}\cdot\left(2\cdot 2^{-\lambda'} + (2Q + 1)^2\cdot\varepsilon_1\right) \\
            &\leq 2^{-4\lambda}\cdot\left(1 + (2Q + 1)^2\right).
        \end{split}
    \end{equation}
\end{lemma}
We first use this lemma to complete the proof of \cref{cor:reuse}.
\begin{proof}[Proof of \cref{cor:reuse}]
    All three algorithms run in polynomial time, and we have proved simultaneous completeness in \cref{sec:reuse-proof}. Further, since adaptive soundness as in \cref{def:nicv} is the special case without queries, it remains to prove soundness with quantum access to the verifier. For this, observe that an adversary for the experiment $\mathsf{ONE\text{-}PAIR}$ of the reusable protocol gives an adversary for the experiment $\mathsf{SOUND}$ of the original protocol, which outputs the statement $x^*$ together with $\pi$. Since the original protocol, which is run with the security parameter $\lambda'$, has soundness error $2^{1 - \lambda'}$ for a single proof (\cref{sec:classical-verdicts}), the reusable protocol has soundness error $2^{1 - \lambda'} \leq 3\cdot 2^{-\lambda'}$ at one pair. Thus, by \cref{lem:reuse-sound}, a QPT adversary that makes $Q$ queries succeeds with probability at most $2^{-4\lambda}\cdot(1 + (2Q + 1)^2)$, which is negligible. Finally, none of our parameters depends on $Q$.
\end{proof}
We note that for classical queries, no false statement is accepted at any intermediate query either, except with negligible probability. Indeed, we can stop the adversary at a uniformly random query and output this query, which costs only a factor of $Q$, and then apply \cref{lem:reuse-sound}.

\paragraph{The Hybrids.} We now prove \cref{lem:reuse-sound}. Fix the adversary $P^*$ and a pair $(x^*, z^*)$ with $x^* \in \Lno$ and $\size{x^*} \leq n$, and consider the following experiments.
\begin{itemize}
    \item $\hyb_0$: The experiment $\mathsf{ORACLE\text{-}SOUND}_{P^*}(1^\lambda)$.
    \item $\hyb_1$: The same as $\hyb_0$, except that the public circuit contains the punctured key $K\{(x^*, z^*)\}$ in place of $K$, and the public key of the pair $(x^*, z^*)$ is hardwired into it.
    \item $\hyb_2$: The same as $\hyb_1$, except that the value $F_{\mathsf{tape}}(K, (x^*, z^*))$ is replaced by a uniformly random string, both in the hardwired public key of the pair and in the verification.
\end{itemize}
For $i \in \{0, 1, 2\}$, let $p_i(x^*, z^*)$ be the probability that in $\hyb_i$, the adversary $P^*$ outputs the statement $x^*$ and an accepted proof with the index $z^*$. The following two claims correspond to the two steps of the overview.

\begin{claim}[Replacing One Tape]\label{claim:reuse-tape}
    For all sufficiently large $\lambda$ and all pairs $(x^*, z^*)$ with $x^* \in \Lno$ and $\size{x^*} \leq n$, we have $p_0(x^*, z^*) \leq p_2(x^*, z^*) + 2\cdot 2^{-\lambda'}$.
\end{claim}

\begin{claim}[Quantum Queries at One Pair]\label{claim:reuse-oracle}
    For all sufficiently large $\lambda$ and all pairs $(x^*, z^*)$ with $x^* \in \Lno$ and $\size{x^*} \leq n$, we have $p_2(x^*, z^*) \leq (2Q + 1)^2\cdot\varepsilon_1$.
\end{claim}
\begin{proof}[Proof of \cref{lem:reuse-sound}]
    The probability that $\mathsf{ORACLE\text{-}SOUND}_{P^*}(1^\lambda)$ outputs $1$ is the sum of $p_0(x^*, z^*)$ over the at most $2^{n + 1 + \ell_z}$ pairs, and so the first inequality of \cref{eq:reuse-bound} follows from \cref{claim:reuse-tape,claim:reuse-oracle}. For the second inequality, since $\varepsilon_1 \leq 3\cdot 2^{-\lambda'}$, the sum is at most $2^{n + 1 + \ell_z}\cdot 4\cdot 2^{-\lambda'}\cdot(1 + (2Q + 1)^2)$, and $\lambda' = 4\cdot(n + \ell_z + \lambda + 2) \geq n + \ell_z + 4\lambda + 3$.
\end{proof}

It remains to prove the two claims.
\begin{proof}[Proof of \cref{claim:reuse-tape}]
    We first compare $\hyb_0$ and $\hyb_1$ for fixed $K$, $\Upsilon$ and $\upsilon$. Then their public circuits have the same size, by our padding, and they compute the same function, by the functionality preservation of $F_{\mathsf{tape}}$ (\cref{def:pprf}). Moreover, a reduction with $K$, $\Upsilon$ and $\upsilon$ hardwired can answer all the queries of $P^*$ and check its output. Hence, by the security of $\io$ (\cref{def:io}), the probabilities $p_0(x^*, z^*)$ and $p_1(x^*, z^*)$ differ by at most $2^{-\lambda'}$ for every such choice, and thus also on average.

    Next, we compare $\hyb_1$ and $\hyb_2$. Consider the reduction that receives the punctured key $K\{(x^*, z^*)\}$ and a challenge value $r^*$, samples $\Upsilon$ and $\upsilon$ on its own, and uses $r^*$ in place of $F_{\mathsf{tape}}(K, (x^*, z^*))$, both in the hardwired public key and in the verification. For all other pairs, the punctured key suffices. Thus, the reduction runs $\hyb_1$ if $r^* = F_{\mathsf{tape}}(K, (x^*, z^*))$, and it runs $\hyb_2$ if $r^*$ is uniformly random, and so $p_1(x^*, z^*)$ and $p_2(x^*, z^*)$ differ by at most $2^{-\lambda'}$ by the pseudorandomness of $F_{\mathsf{tape}}$ at the punctured point $(x^*, z^*)$. Finally, both reductions have size at most $\size{P^*} + \poly(\lambda)$ for every pair, and so both bounds hold for all pairs once $\lambda$ is sufficiently large.
\end{proof}

For the second claim, observe that in $\hyb_2$, the tape of the pair $(x^*, z^*)$ is the sum of $\Upsilon z^* + \upsilon$ and a fresh uniformly random string. Hence, it is uniformly random and independent of $K$, $\Upsilon$ and $\upsilon$, and so are the keys of the pair, which are thus distributed as in the experiment $\mathsf{ONE\text{-}PAIR}$.
\begin{proof}[Proof of \cref{claim:reuse-oracle}]
    Let $U$ be the verification oracle of $\hyb_2$, and let $\widetilde{U}$ be the oracle that agrees with $U$, except that it rejects all the queries at the pair $(x^*, z^*)$, that is, all queries with the statement $x^*$ and the index $z^*$. Note that $\widetilde{U}$ can be implemented without the secret key of this pair. We consider a purification of the experiment, including the setup, and we let $\ket{\psi_j}$ be the state right before the $j$-th query when all the queries are answered by $\widetilde{U}$. Let $\Pi$ be the projector onto the queries at the pair $(x^*, z^*)$ that $U$ accepts.

    We first show that $\|\Pi\ket{\psi_j}\|^2 \leq \varepsilon_1$ for every $j \in [Q]$. Consider the following adversary for the experiment $\mathsf{ONE\text{-}PAIR}$ at the pair $(x^*, z^*)$. Given the public key of the pair, it samples $K$, $\Upsilon$ and $\upsilon$ on its own, and it obfuscates the punctured public circuit with the given key hardwired. It then runs $P^*$ with the oracle $\widetilde{U}$ until the $j$-th query, measures this query, and outputs the string $\pi$ of the measured proof. This adversary succeeds with probability at least $\|\Pi\ket{\psi_j}\|^2$, and its size is at most $\size{P^*} + \poly(\lambda)$ for all pairs and all $j$. Thus, the bound follows for all sufficiently large $\lambda$, since the protocol has soundness error $\varepsilon_1$ at one pair.

    Now, since $U$ and $\widetilde{U}$ differ only on the image of $\Pi$, we get $\|(U - \widetilde{U})\ket{\psi_j}\| \leq 2\|\Pi\ket{\psi_j}\| \leq 2\sqrt{\varepsilon_1}$. We replace $\widetilde{U}$ by $U$ in the $Q$ queries one at a time, starting from the last one, so that the state right before the replaced query is always the corresponding state $\ket{\psi_j}$. Hence, in total, the final state changes by at most $2Q\sqrt{\varepsilon_1}$ in norm. Further, with the oracle $\widetilde{U}$, the same reduction, applied to the output of $P^*$ in place of the $j$-th query, shows that the projection of the final state onto the accepted outputs for the pair $(x^*, z^*)$ has norm at most $\sqrt{\varepsilon_1}$. Thus, with the oracle $U$, this norm is at most $(2Q + 1)\sqrt{\varepsilon_1}$, and the claim follows by squaring it.
\end{proof}

\subsection{Simulating Honest Proofs}\label{sec:proof-sim}
In this section, we give the protocol of \cref{cor:proof-sim}, which we call the \emph{simulatable protocol}, and we prove its soundness and completeness. We then give its simulator $\mathsf{Sim}$ and prove the corollary.

\paragraph{Main Idea.} We certify the verdict of the original verifier on the original proof $\pi$ by a tagged evaluation, so that a proof consists of the index $z$, a commitment $\com$ to $\pi$ and a tag $\tagg$. A simulator that knows the setup randomness can then compute the tag for either verdict, and it can sample the commitment without knowing $\pi$ if the commitments hide the standard basis outcome (\cref{def:proof-mask}). Note that two different notions of simulation appear in the proof. For soundness, we use the simulation security of the tagged evaluation scheme (\cref{def:te-sim}) to extract an original proof from the proof of a cheating prover. To simulate an honest proof under the real keys, on the other hand, we use the exact distribution of the output of a tagged evaluation on a classical input (\cref{rem:te-classical}).

\paragraph{The Predicate.} For a pair $(x, z)$, let $\pred_{x, z}$ be the predicate that maps a string $\pi \in \zo^N$, where $N$ is the padded length of an original proof, to the verdict $\Ver'(\sk_{x, z}, x, \pi)$ of the original verifier. Its prefix is empty (that is, $D_1 = 0$), and hence we omit the prefix from the inputs of all tagged evaluation algorithms, so that an address is simply a commitment $\com$.

\paragraph{The Tagged Evaluation Scheme.} We use the tagged evaluation scheme $\TE$ of \cref{cor:te} for $N$-qubit registers with the precision $E'' = \lambda'$, that is, with simulation error at most $2^{-\lambda'}$, instantiated with commitments that hide the standard basis outcome, and we write $\kap$ for the security parameter of these commitments. Note that the hypotheses of \cref{cor:te} hold, since $N$ is polynomially bounded, $\lambda' \geq \lambda$, all predicates $\pred_{x, z}$ have size at most a common polynomial bound $\lpred$, and the puncturable pseudorandom functions exist by \cref{lem:osp-com,thm:osp-prg}. Further, we increase $\ell_{\mathsf{tape}}$ so that the tape $r_{x, z}$ of \cref{eq:reuse-tape} also contains the randomness of $\TEGen$, and we write $(\ok_{x, z}, \vk_{x, z})$ for the output of $\TEGen(1^\kap, \pred_{x, z})$ with this randomness.

\paragraph{The Protocol.} We now give the simulatable protocol, which is a protocol as in \cref{def:one-pair}, where the public key of a pair $(x, z)$ is $(\pk_{x, z}, \ok_{x, z})$ and the secret key of the pair is $\vk_{x, z}$.
\begin{algobox}{$\Setup(1^\lambda, 1^n)$}
\noindent The same as $\Setup$ of the reusable protocol, except that the public circuit maps a pair $(x, z)$ to $(\pk_{x, z}, \ok_{x, z})$.
\end{algobox}

\begin{algobox}{$\Prove(\pk, x, \ket{\xi})$}
\begin{enumerate}[leftmargin=*,itemsep=2pt]
    \item Sample an index $z \samp \zo^{\ell_z}$, and evaluate the circuit $\pk$ at $(x, z)$ to obtain $(\pk_{x, z}, \ok_{x, z})$.
    \item Run $\pi \samp \Prove'(\pk_{x, z}, x, \ket{\xi})$, and prepare the state $\ket{\pi}$ in a register $\rg{W}$.
    \item Run $(\com, \opn, \tagg) \samp \TEEval(\ok_{x, z}, \rg{W})$ and output the proof $(z, \com, \tagg)$.
\end{enumerate}
\end{algobox}

\begin{algobox}{$\Ver(\sk, x, (z, \com, \tagg))$}
\begin{enumerate}[leftmargin=*,itemsep=2pt]
    \item Reject if $\size{x} > n$ or if the proof is malformed.
    \item Compute the tape $r_{x, z}$, and use it to compute the verification key $\vk_{x, z}$.
    \item Output $\TEVer(\vk_{x, z}, \com, \tagg)$.
\end{enumerate}
\end{algobox}

\paragraph{Soundness.} By \cref{lem:reuse-sound}, the simulatable protocol satisfies adaptive soundness with quantum access to the verifier if its soundness error at one pair is at most $3\cdot 2^{-\lambda'}$, which we show in the following claim.
\begin{claim}[Soundness at One Pair with Tagged Evaluation]\label{claim:proof-sim-pair}
    The simulatable protocol has soundness error $2^{1 - \lambda'} + 2^{-\lambda'} = 3\cdot 2^{-\lambda'}$ at one pair.
\end{claim}
\begin{proof}
    Fix a polynomial $s$, a pair $(x^*, z^*)$ as in \cref{def:one-pair}, and an adversary $\adve$ of size at most $s(\lambda)$ for the experiment $\mathsf{ONE\text{-}PAIR}$. We first fix the part of the tape that $\Setup'$ uses, and hence a key pair $(\pk', \sk')$ of the original protocol and the predicate $\pred = \pred_{x^*, z^*}$. Then $\adve$ receives $\pk'$ and an evaluation key $\ok$, where $(\ok, \vk) \samp \TEGen(1^\kap, \pred)$, and it succeeds if its output $(\com, \tagg)$ satisfies $\TEVer(\vk, \com, \tagg) = 1$. Thus, with $\pk'$ hardwired and with the auxiliary bit $\aux = 1$, it is an adversary for the simulation security of the tagged evaluation scheme (\cref{def:te-sim}), and it succeeds only if the verdict in the experiment $\mathsf{TE\text{-}REAL}$ is $v = 1$. By \cref{cor:te}, for all sufficiently large $\lambda$, the probability of $v = 1$ changes by at most $2^{-\lambda'}$ if we replace this experiment by $\mathsf{TE\text{-}SIM}$, where how large $\lambda$ has to be depends only on $s$.

    Now, in $\mathsf{TE\text{-}SIM}$, the evaluation key does not depend on the predicate $\pred$, and $v = 1$ implies that the string $h = \TEExt(\vk^*, \com)$ that is extracted with the simulated verification key $\vk^*$ satisfies $\Ver'(\sk', x^*, h) = 1$. Consider the following adversary for the experiment $\mathsf{SOUND}$ of the original protocol. Given $\pk'$, it samples $(\ok, \vk^*) \samp \TESimGen(1^\kap)$, runs $\adve$ on $(\pk', \ok)$ to obtain $(\com, \tagg)$, and outputs the statement $x^*$ together with the original proof $\TEExt(\vk^*, \com)$. Averaging over $(\pk', \sk')$, it succeeds with at least the probability of $v = 1$ in $\mathsf{TE\text{-}SIM}$, and its size is at most $s(\lambda) + \poly(\lambda)$. Therefore, since the original protocol has soundness error $2^{1 - \lambda'}$ for a single proof, $\adve$ succeeds with probability at most $2^{1 - \lambda'} + 2^{-\lambda'}$.
\end{proof}

\paragraph{The Honest Proof.} We now describe the honest proof, both for completeness and for the simulation. By the first requirement of \cref{def:proof-mask} and \cref{lem:bell-open}, all the error probabilities $\varepsilon^Z_j$ in \cref{rem:te-classical} are zero. Hence, by this remark, for every fixed setup, index $z$ and original proof $\pi$, the honest proof has exactly the distribution of $(z, \com, \tagg)$ for
\begin{equation}\label{eq:honest-message}
    \com = \big((\cm_j,\, \pi_j + q_j)\big)_{j \in [N]} \qquad\text{and}\qquad \tagg = F\big(K_b,\, \com\big) \;\text{ for } b = \pred_{x, z}(\pi).
\end{equation}
Here, $F$ is the pseudorandom function of the tagged evaluation scheme, $K_0$ and $K_1$ are its two keys, which $\TEGen$ samples (\cref{sec:te-construction}), and the pairs $(\cm_j, q_j)$ are sampled independently for all $j \in [N]$ as in \cref{def:proof-mask}, under the $j$-th commitment key $\ck_j$ of the pair $(x, z)$.

\paragraph{Completeness.} Since the verifier accepts the tag $F(K_1, \com)$, it accepts whenever the original verifier accepts $\pi$. Hence, a witness $\ket{\xi}$ is accepted with probability at least $\bra{\xi}2^{-\ell_z}\sum_{z}\Lambda_z\ket{\xi}$, where the operators $\Lambda_z$ are defined as in \cref{sec:reuse-proof}, using the part of the tape $r_{x, z}$ that $\Setup'$ uses. Since this part of the tape also has the form of \cref{eq:reuse-tape}, \cref{claim:reuse-mean} and the proof of simultaneous completeness in \cref{sec:reuse-proof} apply to these operators.

\paragraph{The Simulator.} We now give the simulator $\mathsf{Sim}$ of \cref{cor:proof-sim}, which guesses the verdict $b = 1$ if it is not given.
\begin{algobox}{$\mathsf{Sim}$ on a statement $x$, the setup randomness and, optionally, a pair $(z, b)$}
\begin{enumerate}[leftmargin=*,itemsep=2pt]
    \item If no pair $(z, b)$ is given, sample $z \samp \zo^{\ell_z}$ and set $b = 1$.
    \item Compute the keys of the pair $(x, z)$ from the setup randomness, including the commitment keys $\ck_1, \dots, \ck_N$ and both keys $K_0, K_1$ of the tagged evaluation.
    \item For each $j \in [N]$, sample $\cm_j$ with the classical sampler of \cref{def:proof-mask} for the key $\ck_j$, and sample a uniformly random bit $c_j$.
    \item Output $(z, \com, F(K_b, \com))$ for $\com = ((\cm_j, c_j))_{j \in [N]}$.
\end{enumerate}
\end{algobox}

\begin{proof}[Proof of \cref{cor:proof-sim}]
    We have shown above that the simulatable protocol has the guarantees of \cref{cor:reuse}, and so it remains to analyze the simulator $\mathsf{Sim}$. Fix the setup randomness, the statement $x$ and the witness. We begin with the second statement, for which we fix a pair $(z, b)$ and an original proof $\pi$ with verdict $b$. By \cref{eq:proof-mask}, each pair $(\cm_j, \pi_j + q_j)$ of the honest proof in \cref{eq:honest-message} is within statistical distance $\nu(\kap)$ of the pair $(\cm_j, c_j)$ of the simulator, and in both cases the pairs are independent across $j$. Since the tag is computed from the commitment in the same way in both cases, the honest proof for this $\pi$ and the output of the simulator on $(z, b)$ are within statistical distance $N\cdot\nu(\kap)$. This bound holds for every $\pi$, and the randomness of the commitments is independent of $\pi$, so that it also holds on average over the original proofs conditioned on the pair $(z, b)$, which proves the second statement.

    For the first statement, consider the simulator that is given the pair $(z, b)$ of the honest prover. By the second statement, averaged over this pair, its output is within statistical distance $N\cdot\nu(\kap)$ of the honest proof. Now, the simulator that is not given a pair samples its index from the same distribution, and then it differs only in that it uses the verdict $1$ in place of $b$. Hence, the outputs of these two simulators are within statistical distance $\Pr[b = 0]$, and the first statement follows from the triangle inequality.
\end{proof}

\begin{remark}[Rejected Proofs and Several Proofs]\label{rem:proof-sim}
    We end with two observations about the bounds of \cref{cor:proof-sim}.
    \begin{itemize}
        \item \emph{Rejected proofs.} Except with negligible probability over the setup, the probability $\Pr[b = 0]$ is negligible simultaneously for all $x \in \Lyes$ with $\size{x} \leq n$ and all witnesses $\ket{\xi} \in \mathcal{K}_x$. Indeed, the original verifier accepts the original proof with probability exactly $\bra{\xi}2^{-\ell_z}\sum_{z}\Lambda_z\ket{\xi}$, which we bounded in our proof of completeness.
        \item \emph{Several proofs.} Fix the setup, and suppose that $J$ statements and witnesses are chosen one after the other, where each choice may be any randomized function of the setup and the earlier proofs. Then, by replacing the honest proofs by simulated ones one at a time, starting from the last one, we get that the joint distribution of the $J$ proofs changes by at most
        \begin{equation*}
            J\cdot N\cdot\nu(\kap) + \sum_{i = 1}^{J}\Pr[b_i = 0]
        \end{equation*}
        in statistical distance, where $b_i$ is the verdict of the original verifier on the $i$-th original proof when all proofs are honest.
    \end{itemize}
\end{remark}